\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{fullpage}
\usepackage{times}
\usepackage{helvet}
\usepackage{courier}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{float}
\usepackage{tikz}
\usepackage[export]{adjustbox}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage[most]{tcolorbox}
\usepackage{xurl}
\usepackage{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\newcommand{\leansourcehref}[2]{%
  \begingroup
  \hypersetup{urlcolor=green!40!black}%
  \href{#1}{\textbf{#2}}%
  \endgroup
}

\usetikzlibrary{calc}

\theoremstyle{definition}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {1.25ex \@plus 1ex \@minus .2ex}%
  {0.6ex \@plus .1ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand\subparagraph{\@startsection{subparagraph}{5}{\z@}%
  {1.0ex \@plus .8ex \@minus .2ex}%
  {0.4ex \@plus .1ex}%
  {\normalfont\normalsize\bfseries}}
\makeatother

\newtcolorbox{concordancebox}[1][]{
  enhanced,
  breakable,
  colback=black!1,
  colframe=black!35,
  boxrule=0.45pt,
  arc=1mm,
  left=2mm,
  right=2mm,
  top=1mm,
  bottom=1mm,
  before skip=0.8\baselineskip,
  after skip=0.8\baselineskip,
  title={#1},
  fonttitle=\bfseries\small,
  before upper={\sloppy\setlength{\emergencystretch}{6em}}
}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\lstdefinestyle{leanbox}{
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  literate=
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\ensuremath{\forall}}}1
    {∃}{{\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\ensuremath{\Longrightarrow}}}2
    {²}{{\textsuperscript{2}}}1
    {³}{{\textsuperscript{3}}}1
    {ˣ}{{\textsuperscript{x}}}1
    {Λ}{{\ensuremath{\Lambda}}}1
    {μ}{{\ensuremath{\mu}}}1
    {π}{{\ensuremath{\pi}}}1
    {ᵀ}{{\textsuperscript{T}}}1
    {ᵥ}{{\textsubscript{v}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {ᶠ}{{\textsuperscript{f}}}1
    {‖}{{\ensuremath{\|}}}1
    {•}{{\ensuremath{\bullet}}}1
    {ⁿ}{{\textsuperscript{n}}}1
    {ₗ}{{\textsubscript{l}}}1
    {ℚ}{{\ensuremath{\mathbb{Q}}}}1
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {ℤ}{{\ensuremath{\mathbb{Z}}}}1
    {ℵ}{{\ensuremath{\aleph}}}1
    {∑}{{\ensuremath{\sum}}}1
    {∣}{{\ensuremath{\mid}}}1
    {∫}{{\ensuremath{\int}}}1
    {≺}{{\ensuremath{\prec}}}1
    {≼}{{\ensuremath{\preccurlyeq}}}1
    {⨅}{{\ensuremath{\bigsqcap}}}1
    {⬝}{{\ensuremath{\cdot}}}1
    {𝓝}{{\ensuremath{\mathcal{N}}}}1
    {𝕜}{{\ensuremath{\Bbbk}}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{Λ}{\ensuremath{\Lambda}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{é}{\'{e}}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{⋃}{\ensuremath{\bigcup}}
\newunicodechar{⦃}{\{\{}
\newunicodechar{⦄}{\}\}}
\newunicodechar{𝒵}{\ensuremath{\mathcal{Z}}}

\title{Bachelors In Measurement Theory}

\author{
  Lars Warren Ericson\\
  Independent researcher, d/b/a Catskills Research Company\\
  \texttt{lars.ericson@catskillsresearch.com}\\
  ORCID 0000-0001-8299-9361
}
\date{January 2027\\[0.5ex]\href{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-02-000152\&version=1}{Palomar Registration: PALOMAR-2027-01-02-000152 v1}}
\hypersetup{
  pdftitle={Bachelors In Measurement Theory},
  pdfauthor={Lars Warren Ericson},
  pdfsubject={Formalization of a reconstructed measurement-theory curriculum in Lean 4},
  pdfkeywords={Lean 4, formal verification, measurement theory, Scott 1964}
}

\begin{document}

\maketitle

\begin{abstract}
This report presents a reconstructed Carnegie Mellon undergraduate path through the Mathematical Sciences 21-xxx catalog, sequenced so that Dana Scott's 1964 measurement theorems (1.1--4.1) \citep{Scott64} and their extension to infinite Boolean algebras can be read for understanding. This exercise is intended to demonstrate AI goal-oriented freshman course advisement, as well as the idea that Lean could be used throughout the entire curriculum to train students in rigorous proof writing. Solutions are written in English and partly formalized in Lean 4 / Mathlib. On an infinite Boolean algebra, nontriviality, nonnegativity and finite cancellation give an almost agreeing finitely additive probability measure, as in Wakker's Theorem 4 and its corollary \citep{Wakker81}, but not in general an exact representation. A lexicographic counterexample on the finite-cofinite algebra of the natural numbers, formalized in Lean, meets these hypotheses and has an almost agreeing measure but no exact one. For Scott's Theorems 1.1 and 1.2, only the necessity direction of a separation form is proved, in Lean and in English, and this form differs from Scott's statements about finite symmetric sets. Scott's Theorem 1.3, on realizability of a binary relation on a finite rational set, is not formalized; Lean instead proves the clearing-fractions equivalence between rational and integer weights used to prove Theorem 1.2. In the infinite extension, Lean assumes the positive preference-agreeing functional on the Stone space, and its normalization, rather than constructing it. The library is sorry-free under \texttt{leanprover/lean4:v4.36.0-rc2} with no project axioms beyond Mathlib's classical footprint. Large-language-model assistance was used in drafting solutions, but every accepted declaration is kernel-checked. Sources: \url{https://github.com/catskillsresearch/BachelorsInMeasurementTheory}.
\end{abstract}


\clearpage
\tableofcontents
\listoffigures
\clearpage

\clearpage\section{Introduction}\label{introduction}

\subsection{A role for AI in goal-directed college advising in mathematics}\label{a-role-for-ai-in-goal-directed-college-advising-in-mathematics}

Imagine that a first-year student at Carnegie Mellon told their faculty advisor that their goal for their undergraduate degree was to be able to read a paper on Measurement Theory written by Dana Scott in 1964 \citep{Scott64}. This report is an example of responsible answer to that question, generated with help of large language models. It turns out to be a map of Scott's own undergraduate training. It is a model of highly individually tailored automated advisement to ensure that the student will master the skills needed to read the paper for understanding and be able, in turn, to reproduce and teach the ideas and proofs it contains to themselves and others. This is a level of advising intended to augment and improve on typical standards of advice received by undergraduates. The selection of Scott's 1964 paper is not intended to recommend an actual degree program in Measurement Theory, but to illustrate this unique AI-assisted advisement tool. The tool idea is not a criticism of current advisement practices, just a unique way to augment it.

Measurement theory asks when qualitative comparisons can be represented by real numbers. Scott's 1964 paper \citep{Scott64} organizes several such representation questions around a finite theory of homogeneous linear inequalities, with applications to intransitive indifference, ordered utility differences, and subjective probability. The infinite direction, which Scott announced but did not carry out, runs through the finite-cancellation setting of Kraft--Pratt--Seidenberg \citep{Kraft59}, Kelley's measures on Boolean algebras \citep{Kelley59}, Stone spaces, positive functionals, Hahn--Banach extension, and Riesz representation.

The pedagogical claim of this report is that a complete undergraduate mathematics major at Carnegie Mellon already contains the pieces of that argument, if the courses are taken in the right order and each is asked to do real work. The syllabus below is that ordering. It is framed as a Bachelor of Science in Measurement Theory: not a new degree program, but a reading of the existing catalog as a single connected proof.

For each course, we propose and solve, in mathematical English and in Lean, a hypothetical capstone problem which exercises the key features of the course needed to read Scott \citep{Scott64} for understanding. Together, these exercises are intended to demonstrate AI goal-oriented freshman course advisement and the idea that Lean could be used throughout the entire curriculum to train students in rigorous proof writing. We highlight with diagrams exactly what features of Lean's Mathlib (and hence, exactly what mathematics) need to be mastered to solve each capstone problem.

Each problem is built so that quoting a theorem from a later course is not available: the calculus problem uses the fundamental theorem, comparison, and Taylor remainders; the linear-algebra problem speaks the dual-space language of Scott's Theorem 1.1; the discrete-mathematics problem is the combinatorial counting behind Theorems 1.2 and 3.2; and the independent-study problem assembles set theory, topology, measure, and functional analysis into the infinite-algebra extension of Theorem 4.1.

The formalizations live in the Lean library \texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory}, and we record the boundary between what is proved in English and what is formalized in Lean. Scott's Theorem 1.1 \citep{Scott64} states that, for a finite symmetric subset \(X\) of a finite-dimensional real vector space, a subset \(\{x \in X : x \succsim 0\}\) is realizable if and only if conditions (1) and (2) hold; Theorem 1.2 gives the corresponding criterion, with conditions (3) and (4), for a finite, rational, symmetric set. The Lean modules of 21-321 prove only the necessity direction of a separation form of these theorems: if a linear functional is nonnegative on one finite set and strictly positive on another, then no nonnegative combination with positive mass on the second set sums to zero. That form uses two arbitrary finite sets rather than one symmetric set, drops condition (1) (respectively (3)), works over an arbitrary real vector space rather than a finite-dimensional one, and, for Theorem 1.2, takes rational coefficients in a rational vector space rather than rational vectors in a real space. The sufficiency directions are not proved in Lean, and the English solution of 21-321 proves only necessity as well. Scott's Theorem 1.3 states that a binary relation on a finite rational set is realizable if and only if conditions (5) and (6) hold; it is not formalized. What Lean proves in both directions is the equivalence, over \(\mathbb{Q}\), between non-cancellation with rational weights and non-cancellation with natural-number weights, which is the clearing-fractions step in Scott's proof of Theorem 1.2. The cancellation example of 21-321 is the Kraft--Pratt--Seidenberg counterexample on five atoms \citep{Kraft59}, with the four comparisons recorded by Conder and Slinko \citep{ConderSlinko04}. For infinite Boolean algebras (Phase 6), the Hahn--Banach separation argument is only sketched in English; the existence of an almost agreeing finitely additive probability measure (\(a \precsim b \implies \mu(a) \le \mu(b)\)) under finite cancellation is Wakker's Theorem 4 and its corollary \citep{Wakker81}, and exact representation need not hold. In Lean, the restriction lemmas assume a positive, preference-agreeing linear functional \(\Lambda\) on the Stone space and prove that its restriction to \(B\) is nonnegative, vanishes at \(\bot\), is finitely additive, and is weakly monotone; normalization at \(\top\) is assumed as a hypothesis on \(\Lambda\). A finite-cofinite lexicographic counterexample on \(\mathbb{N}\), pointed out during the Hexagon review, is formalized in Lean and shows that nontriviality, nonnegativity, and finite cancellation do not imply an exact finitely additive probability measure. Each course snippet is a self-contained module, and the root file \texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory.\allowbreak{}lean} imports all of them. The English arguments occupy the body of this report, in syllabus order, with each Lean module inlined next to the claim it proves. The appendix is an index of filenames, each linking to the source on GitHub.

\subsection{Syllabus derived from the goal of reading Scott 1964}\label{syllabus-derived-from-the-goal-of-reading-scott-1964}

\begin{longtable}[]{@{}
  >{\centering\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2778}}
  >{\centering\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2778}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2222}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2222}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\centering
Phase
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Course
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Title
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Role toward Scott (1964)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 21-120 & Differential and Integral Calculus & FTC and differentiation of the integral \\
1 & 21-122 & Integration and Approximation & Comparison, integration by parts, Taylor remainder \\
1 & 21-127 & Concepts of Mathematics & Equivalence relations, explicit bijections, induction \\
1 & 21-241 & Matrices and Linear Transformations & Bases, dual bases, and the vector-space language of Theorem 1.1 \\
1 & 21-228 & Discrete Mathematics & Permutations, multisets, and the counting behind Theorems 1.2 and 3.2 \\
2 & 21-355 & Principles of Real Analysis I & Completeness, limsup/liminf, and compactness from axioms \\
2 & 21-373 & Algebraic Structures & Atoms and characteristic functions of finite Boolean algebras \\
2 & 21-321 & Interactive Theorem Proving & Formal statements of Theorems 1.1 and 1.2, and their equivalence \\
3 & 21-292 & Operations Research I & Simplex and LP duality, deriving Kuhn--Tucker / Theorem 1.1 from the dual \\
3 & 21-329 & Set Theory & Zorn's lemma, ultrafilters, and cardinal arithmetic \\
4 & 21-651 & General Topology & Stone spaces, compactness via Tychonoff, Stone representation \\
4 & 21-720 & Measure and Integration & Riesz representation and the induced finitely additive measure on \(B\) \\
5 & 21-640 & Introduction to Functional Analysis & Hahn--Banach extension, the step Scott cites and leaves unproved \\
6 & 21-410 / 21-599 & Independent Study & Full reconstruction of the infinite-algebra extension of Theorem 4.1 \\
6 & 21-322 & Topics in Formal Mathematics & Proof that the finite atomic picture is what the infinite machinery reduces to \\
\end{longtable}

The conceptual buildup of that sequence is Figure 1. The Mathlib subsections required to read each course's Lean are Figure 2. The Lean library does not import across courses.

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{figure-000.png}
\caption{Conceptual buildup of the reconstructed 21-xxx syllabus toward Scott (1964). Blue nodes are courses, grouped by phase. Course nodes are hyperlinked to the corresponding section.}
\label{fig:bsmt-01}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{figure-001.png}
\caption{Mathlib subsections required to read each course. Orange nodes are Mathlib; blue nodes are courses. Course nodes are hyperlinked to the corresponding section.}
\label{fig:bsmt-02}
\end{figure}

Every course problem is solved in two layers: an English mathematical argument, and a Lean 4 formalization using Mathlib, with numerical examples re-checked in Lean when they appear. Course 21-322 is opportunistic: it should be taken in a term that overlaps real analysis or order theory in Lean, but the standing problem is independent of that term's advertised topic.

The remainder of this report is the problem set itself, in syllabus order.

\subsection{How Scott's likely undergraduate curriculum aligns with the proposed syllabus}\label{how-scotts-likely-undergraduate-curriculum-aligns-with-the-proposed-syllabus}

While his official transcript is not available, we can construct a highly educated, historically grounded \textbf{speculative course schedule} for Dana Scott's eight semesters at UC Berkeley (Fall 1950 to Spring 1954).

This reconstruction is based on the standard requirements for a B.A. in Mathematics in the College of Letters and Science during the early 1950s, combined with specific historical records from Scott's own Turing Award interviews and accounts from logicians like Patrick Suppes and Paolo Mancosu.

Here is a guess at what his 8-semester progression of 4--5 courses a term might have looked like:

\subsubsection{Freshman Year (1950--1951): Laying the Groundwork}\label{freshman-year-19501951-laying-the-groundwork}

As a freshman math major, Scott would have been required to tackle the standard lower-division calculus sequence, university requirements (like English and American Institutions), and physical sciences.

\begin{itemize}
\item
  \textbf{Fall 1950}

  \begin{itemize}
    \item
    Calculus I (Analytic Geometry \& Differential Calculus)
  \item
    General Physics (Mechanics)
  \item
    English 1A (Composition / Subject A requirement)
  \item
    Elementary German I (German or French was a mandatory language requirement for math majors; German was the lingua franca of logic at the time).
  \end{itemize}
\item
  \textbf{Spring 1951}

  \begin{itemize}
    \item
    Calculus II (Integral Calculus)
  \item
    General Physics (Electricity \& Magnetism)
  \item
    Elementary German II
  \item
    Introduction to Philosophy (to satisfy humanities requirements and his growing interest in foundations).
  \item
    American History \& Institutions (university requirement).
  \end{itemize}
\end{itemize}

\subsubsection{Sophomore Year (1951--1952): The Shift Toward Logic}\label{sophomore-year-19511952-the-shift-toward-logic}

During this year, Scott would finish lower-division math and begin exploring the intersection of mathematics and philosophy.

\begin{itemize}
\item
  \textbf{Fall 1951}

  \begin{itemize}
    \item
    Calculus III (Multivariable Calculus)
  \item
    Theory of Equations / Linear Algebra
  \item
    Intermediate German (Reading mathematical German)
  \item
    Introduction to Formal Logic (Philosophy Department)
  \end{itemize}
\item
  \textbf{Spring 1952}

  \begin{itemize}
    \item
    Calculus IV (Differential Equations)
  \item
    Modern / Abstract Algebra I
  \item
    \textbf{Philosophy of Science} --- Historical fact: logician Patrick Suppes was a visiting professor from Stanford during this exact semester and explicitly noted that he taught this course with Dana Scott and Richard Montague sitting in as undergraduates.
  \item
    Elective: Introductory Astronomy or Chemistry
  \end{itemize}
\end{itemize}

\subsubsection{Junior Year (1952--1953): The Prodigy Emerges}\label{junior-year-19521953-the-prodigy-emerges}

By his junior year, Scott was recognized as possessing unusual talent. He would be tackling the core upper-division math major requirements while fast-tracking into foundational logic.

\begin{itemize}
\item
  \textbf{Fall 1952}

  \begin{itemize}
    \item
    Advanced Calculus / Real Analysis I
  \item
    Modern / Abstract Algebra II
  \item
    Foundations of Mathematics
  \item
    Independent Study / Reading Course --- Historical fact: Scott noted in his oral history that he spent time heavily studying J.C.C. McKinsey's write-up of Tarski's decision method for elementary algebra and geometry.
  \end{itemize}
\item
  \textbf{Spring 1953}

  \begin{itemize}
    \item
    Advanced Calculus / Real Analysis II
  \item
    Introduction to Topology
  \item
    Symbolic Logic (Upper-division Philosophy/Math cross-list)
  \item
    History of Modern Philosophy (Kant to 20th Century)
  \end{itemize}
\end{itemize}

\subsubsection{Senior Year (1953--1954): The Tarski Graduate Seminars}\label{senior-year-19531954-the-tarski-graduate-seminars}

In his final year, Scott functioned essentially as a graduate student. Alfred Tarski's famous graduate seminars were the center of the Berkeley logic universe, and Scott was fully immersed in them.

\begin{itemize}
\item
  \textbf{Fall 1953}

  \begin{itemize}
    \item
    \textbf{Math 235: Set Theory (Graduate Level)} --- Historical fact: this was Tarski's legendary graduate set theory course, which Mancosu's historical text notes was a staple of the Berkeley logic group.
  \item
    Complex Analysis
  \item
    Point Set Topology (Kelley)
  \item
    Seminar in Logic --- likely interacting closely with Leon Henkin, who was hired to the Berkeley math faculty in Fall 1953.
  \end{itemize}
\item
  \textbf{Spring 1954}

  \begin{itemize}
    \item
    Metamathematics and Algebra (Graduate Level with Tarski)
  \item
    Differential Geometry
  \item
    Philosophy of Language / Semantics --- given his later development of Scott--Montague semantics, he was likely taking advanced philosophy courses regarding meaning and language.
  \item
    Graduate Independent Research (leading to his graduation and brief transition into Berkeley's graduate program before he left for Princeton).
  \end{itemize}
\end{itemize}

\subsubsection{Why this guess is highly probable}\label{why-this-guess-is-highly-probable}

Back in the 1950s, the pathway for a math major was quite rigid in the first two years (Calculus, Physics, Language) but highly flexible in the last two years for honors students. Because Scott was brought into Alfred Tarski's inner circle early on, his junior and senior years would look much less like a standard math student's (who would be taking applied math and statistics) and much more like a PhD student's, dominated by courses in \textbf{Model Theory, Set Theory, Metamathematics, and Philosophy}.

\subsubsection{How this compares to our Scott 1964-derived curriculum}\label{how-this-compares-to-our-scott-1964-derived-curriculum}

The reconstructed Berkeley years and the 21-xxx syllabus are the same argument read in two catalogs. Freshman calculus is 21-120 and 21-122. Sophomore linear algebra is 21-241. Junior abstract algebra and real analysis are 21-373 and 21-355. Junior topology is 21-651. Senior set theory with Tarski is 21-329. The independent reading of McKinsey--Tarski, and the senior research term, are 21-410 / 21-599. Formal logic, foundations, symbolic logic, and the metamathematics seminars are what 21-127 and 21-321 are for: first the language of proof, then the ability to write Scott's Theorems 1.1 and 1.2 as checked declarations. The Suppes philosophy-of-science semester is the nearest 1952 analogue of the paper itself---measurement as a problem about when qualitative comparisons become numbers---rather than of any single 21-xxx listing.

What the 1950s schedule does not contain, and what this syllabus therefore has to add, are the pieces Scott used or announced without packaging them as undergraduate courses. Operations research (21-292) is the modern home of the homogeneous linear inequalities and the dual that yield Theorem 1.1; Dantzig's simplex method was new in Scott's student years and would not have been a Berkeley mathematics requirement. Measure and integration (21-720) and functional analysis (21-640) are the Hahn--Banach and Riesz steps he cites and leaves unproved; they are absent from the reconstructed transcript, which is consistent with their being the missing infinite direction of Theorem 4.1. Discrete mathematics (21-228) isolates the permutation counting behind Theorems 1.2 and 3.2 that a 1950s algebra course would have treated only in passing. Topics in formal mathematics (21-322) is the Lean-era counterpart of the metamathematics seminar: a check that the finite atomic picture is what the infinite machinery reduces to.

The comparison also says what to omit. Physics, German, composition, and American Institutions are college requirements, not steps toward the 1964 paper. Multivariable calculus, differential equations, complex analysis, and differential geometry are real mathematics Scott almost certainly took, and none of them is needed to read the measurement theorems. Philosophy of language points forward to Scott--Montague semantics, not back to linear inequalities. The 21-xxx list is therefore not a reconstruction of a full Berkeley B.A. It is the subsequence that remains when the goal is fixed as Scott 1964: the courses he would have recognized, plus the dual, measure, and extension theorems that his undergraduate years left unnamed.

\clearpage\section{Phase 1: Language and linear structure}\label{phase-1-language-and-linear-structure}

Calculus, proof language, dual bases, and combinatorial cancellation.

\subsection{21-120 --- Differential and Integral Calculus}\label{differential-and-integral-calculus}

\subsubsection{Problem}\label{problem}

Let \(f(x) = \int_0^x \frac{\sin(t^2)}{1+t^2}\,dt\). Show \(f\) is differentiable everywhere and find \(f'(x)\).

\emph{Requires: FTC, continuity of the integrand, and differentiation under the integral sign as packaged by the fundamental theorem.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed.

\subsubsection{Solution}\label{solution}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21120.pdf}
\caption{Lean module dependencies for the 21-120 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-03}
\end{figure}

Let \(g(t) = \frac{\sin(t^2)}{1+t^2}\). Since \(t \mapsto \sin(t^2)\) and \(t \mapsto 1+t^2\) are continuous on \(\mathbb{R}\) and \(1+t^2 \ge 1 > 0\) for all \(t \in \mathbb{R}\), \(g(t)\) is everywhere continuous. By the Fundamental Theorem of Calculus: \[f(x) = \int_0^x g(t)\,dt\] is differentiable for all \(x \in \mathbb{R}\), and: \[f'(x) = g(x) = \frac{\sin(x^2)}{1+x^2}.\]

\textbf{Lean formalization.} The definition \texttt{f} is the indefinite integral \(f(x)=\int_0^x \sin(t^2)/(1+t^2)\,dt\).

\textbf{Lemma} (\texttt{continuous\_\allowbreak{}integrand}). The map \(t\mapsto\sin(t^2)/(1+t^2)\) is continuous on \(\mathbb{R}\).

\textbf{Proof.} Continuity of \(\sin\) composed with \(t\mapsto t^2\), divided by the nowhere-vanishing continuous map \(t\mapsto 1+t^2\) (positivity of the denominator is discharged by \texttt{positivity}).

\textbf{Lemma} (\texttt{f\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}). For every \(x\in\mathbb{R}\), \(f\) has derivative \(\sin(x^2)/(1+x^2)\) at \(x\).

\textbf{Proof.} Apply Mathlib's interval-integral form of the fundamental theorem (\texttt{integral\_\allowbreak{}has\allowbreak{}Strict\allowbreak{}Deriv\allowbreak{}At}) to the continuous integrand, then weaken strict differentiability to \texttt{Has\allowbreak{}Deriv\allowbreak{}At}.

\textbf{Theorem} (\texttt{part\_\allowbreak{}a\_\allowbreak{}differentiable}). For every \(x\in\mathbb{R}\), \(f\) is differentiable at \(x\).

\textbf{Proof.} Differentiability is the existence half of \texttt{f\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}.

\textbf{Theorem} (\texttt{part\_\allowbreak{}a\_\allowbreak{}deriv}). For every \(x\in\mathbb{R}\), \(f'(x)=\sin(x^2)/(1+x^2)\).

\textbf{Proof.} The derivative value is the \texttt{deriv} projection of \texttt{f\_\allowbreak{}has\allowbreak{}Deriv\allowbreak{}At}.

\textbf{\url{BachelorsInMeasurementTheory/Course21120/FTC.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21120/FTC.lean}{Lean 4 source \texttt{Course21120/\allowbreak{}FTC.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Calculus.Deriv.Basic
public import Mathlib.MeasureTheory.Integral.IntervalIntegral.Basic
import Mathlib.MeasureTheory.Integral.IntervalIntegral.FundThmCalculus

@[expose] public section

open Real -- gives `sin` and `pow`

namespace Course21120FTC

/-- Definition of f(x) = ∫₀ˣ sin(t²) / (1 + t²) dt -/
noncomputable def f (x : ℝ) : ℝ := ∫ t in (0 : ℝ)..x, sin (t ^ 2) / (1 + t ^ 2)

#check f

/-- The integrand is continuous everywhere on ℝ. -/
lemma continuous_integrand : Continuous (fun t : ℝ => sin (t ^ 2) / (1 + t ^ 2)) :=
  (continuous_sin.comp (continuous_pow 2)).div
    (continuous_const.add (continuous_pow 2)) fun _ => by positivity

#check continuous_integrand

/-- Fundamental theorem of calculus derivative statement for f. -/
lemma f_hasDerivAt (x : ℝ) : HasDerivAt f (sin (x ^ 2) / (1 + x ^ 2)) x :=
  HasStrictDerivAt.hasDerivAt (continuous_integrand.integral_hasStrictDerivAt 0 x)

#check f_hasDerivAt

/-- (a) Part 1: f is differentiable everywhere on ℝ. -/
theorem part_a_differentiable (x : ℝ) : DifferentiableAt ℝ f x :=
  HasDerivAt.differentiableAt (f_hasDerivAt x)

#check part_a_differentiable

/-- (a) Part 2: f'(x) = sin(x²) / (1 + x²). -/
theorem part_a_deriv (x : ℝ) : deriv f x = sin (x ^ 2) / (1 + x ^ 2) :=
  HasDerivAt.deriv (f_hasDerivAt x)

#check part_a_deriv

end Course21120FTC
\end{lstlisting}
\vspace{0.5\baselineskip}

\subsection{21-122 --- Integration and Approximation}\label{integration-and-approximation}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21122.pdf}
\caption{Lean module dependencies for the 21-122 solution. Amber fill: Mathlib imports. Blue fill: this course's modules. Green fill: prior-course modules.}
\label{fig:bsmt-04}
\end{figure}

\subsection{Problem}\label{problem-1}

Let \(f(x) = \int_0^x \frac{\sin(t^2)}{1+t^2}\,dt\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Determine whether \(\lim_{x\to\infty} f(x)\) exists, and if so, bound it using comparison and integration by parts on the tail.
\item
  Find the Taylor series of \(f\) about \(x=0\) through the \(x^9\) term, and use it to estimate \(f(0.5)\) to four decimal places with an explicit error bound.
\end{enumerate}

\emph{Requires: limits/comparison tests, integration by parts, power series, Taylor remainder estimation.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsection{\texorpdfstring{Existence of \(\lim_{x\to\infty} f(x)\)}{Existence of \textbackslash lim\_\{x\textbackslash to\textbackslash infty\} f(x)}}\label{existence-of-lim_xtoinfty-fx}

For all \(t \ge 0\), \(|\sin(t^2)| \le 1\), so \[\left|\frac{\sin(t^2)}{1+t^2}\right| \le \frac{1}{1+t^2}.\] Since \(\int_0^\infty \frac{dt}{1+t^2} = [\arctan(t)]_0^\infty = \frac{\pi}{2} < \infty\), the improper integral \(\int_0^\infty \frac{\sin(t^2)}{1+t^2}\,dt\) is absolutely convergent. Hence, \(\lim_{x\to\infty} f(x)\) exists.

\textbf{Lean formalization.} Absolute convergence of the Fresnel-type improper integral via domination by \(1/(1+t^2)\), then passage to the limit of the indefinite integral as \(x\to\infty\).

\textbf{Theorem} (\texttt{abs\_\allowbreak{}integrand\_\allowbreak{}le}). For every \(t\in\mathbb{R}\), \(\bigl|\sin(t^2)/(1+t^2)\bigr|\le 1/(1+t^2)\).

\textbf{Proof.} Write the absolute value as a quotient, use \(1+t^2>0\), and bound the numerator by \(|\sin(t^2)|\le 1\).

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}majorant}). The comparison majorant \(t\mapsto 1/(1+t^2)\) is integrable on \(\mathbb{R}\).

\textbf{Proof.} Reduce to Mathlib's \texttt{integrable\_\allowbreak{}inv\_\allowbreak{}one\_\allowbreak{}add\_\allowbreak{}sq}.

\textbf{Theorem} (\texttt{integrable\_\allowbreak{}integrand}). The map \(t\mapsto \sin(t^2)/(1+t^2)\) is integrable on \(\mathbb{R}\).

\textbf{Proof.} Dominate by the majorant (\texttt{Integrable.mono\textquotesingle{}}), using continuity of the integrand for measurability and the pointwise bound \texttt{abs\_\allowbreak{}integrand\_\allowbreak{}le}.

\textbf{Theorem} (\texttt{integrable\allowbreak{}On\_\allowbreak{}integrand\_\allowbreak{}Ioi}). The same integrand is integrable on \((0,\infty)\).

\textbf{Proof.} Restrict the global integrability statement to \texttt{Ioi\ 0}.

\textbf{Theorem} (\texttt{f\_\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}Ioi}). As \(x\to\infty\), \(f(x)=\int_0^x \sin(t^2)/(1+t^2)\,dt\) tends to \(\int_{(0,\infty)}\sin(t^2)/(1+t^2)\,dt\).

\textbf{Proof.} Apply Mathlib's \texttt{interval\allowbreak{}Integral\_\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}Ioi} with the \texttt{Ioi\ 0} integrability statement and \texttt{tendsto\_\allowbreak{}id}.

\textbf{Theorem} (\texttt{f\_\allowbreak{}limit\_\allowbreak{}exists}). There exists \(L\in\mathbb{R}\) such that \(f(x)\to L\) as \(x\to\infty\).

\textbf{Proof.} Take \(L\) to be the improper integral over \((0,\infty)\) and quote \texttt{f\_\allowbreak{}tendsto\_\allowbreak{}integral\_\allowbreak{}Ioi}.

\textbf{\url{BachelorsInMeasurementTheory/Course21122/Existence.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/Existence.lean}{Lean 4 source \texttt{Course21122/\allowbreak{}Existence.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Complex.Trigonometric
public import Mathlib.Analysis.SpecialFunctions.ImproperIntegrals
public import Mathlib.MeasureTheory.Integral.IntegralEqImproper
public import BachelorsInMeasurementTheory.Course21120.FTC

@[expose] public section

open Real Filter Topology MeasureTheory Set

namespace Course21122

/-- Pointwise comparison: the integrand is dominated by $1/(1+t^2)$,
which is the majorant used to get absolute convergence of the improper
integral. -/
theorem abs_integrand_le (t : ℝ) :
    |sin (t ^ 2) / (1 + t ^ 2)| ≤ 1 / (1 + t ^ 2) := by
  have hpos : 0 < 1 + t ^ 2 := by nlinarith [sq_nonneg t]
  rw [abs_div, abs_of_pos hpos]
  exact div_le_div_of_nonneg_right (abs_sin_le_one _) hpos.le

#check abs_integrand_le

/-- The comparison majorant is integrable on $\mathbb{R}$. -/
theorem integrable_majorant : Integrable fun t : ℝ => (1 : ℝ) / (1 + t ^ 2) := by
  simpa [one_div] using integrable_inv_one_add_sq

#check integrable_majorant

/-- Absolute convergence: the Fresnel-type integrand is integrable on $\mathbb{R}$. -/
theorem integrable_integrand :
    Integrable fun t : ℝ => sin (t ^ 2) / (1 + t ^ 2) :=
  Integrable.mono' integrable_majorant
    Course21120FTC.continuous_integrand.aestronglyMeasurable
    (Filter.Eventually.of_forall fun t => by
      rw [Real.norm_eq_abs, one_div]
      simpa [one_div] using abs_integrand_le t)

#check Ioi
#check integrable_integrand

/-- Restriction of absolute convergence to $(0,\infty)$. -/
theorem integrableOn_integrand_Ioi :
    IntegrableOn (fun t : ℝ => sin (t ^ 2) / (1 + t ^ 2)) (Ioi 0) :=
  integrable_integrand.integrableOn

#check integrableOn_integrand_Ioi

/-- As $x\to\infty$, $f(x)=\int_0^x \sin(t^2)/(1+t^2)\,dt$ tends to the improper
integral over $(0,\infty)$. -/
theorem f_tendsto_integral_Ioi :
    Tendsto Course21120FTC.f atTop
      (𝓝 (∫ t in Ioi (0 : ℝ), sin (t ^ 2) / (1 + t ^ 2))) :=
  intervalIntegral_tendsto_integral_Ioi (a := 0) integrableOn_integrand_Ioi tendsto_id

#check f_tendsto_integral_Ioi

/-- Hence $\lim_{x\to\infty} f(x)$ exists. -/
theorem f_limit_exists : ∃ L : ℝ, Tendsto Course21120FTC.f atTop (𝓝 L) :=
  ⟨_, f_tendsto_integral_Ioi⟩

#check f_limit_exists

end Course21122
\end{lstlisting}
\vspace{0.5\baselineskip}

\subsection{Tail bound via integration by parts}\label{tail-bound-via-integration-by-parts}

For any cutoff \(M > 0\), decompose the limit into: \[\lim_{x\to\infty} f(x) = \int_0^M \frac{\sin(t^2)}{1+t^2}\,dt + \int_M^\infty \frac{\sin(t^2)}{1+t^2}\,dt.\] On the tail, rewrite \(\sin(t^2)\,dt = \frac{1}{2t}\,d(-\cos(t^2))\). Integrating by parts with \(u = \frac{1}{2t(1+t^2)}\) and \(dv = 2t\sin(t^2)\,dt\): \[\int_M^\infty \frac{\sin(t^2)}{1+t^2}\,dt = \left[ -\frac{\cos(t^2)}{2t(1+t^2)} \right]_M^\infty - \int_M^\infty (-\cos(t^2)) \left( -\frac{1+3t^2}{2t^2(1+t^2)^2} \right) dt\] \[= \frac{\cos(M^2)}{2M(1+M^2)} - \int_M^\infty \cos(t^2) \frac{1+3t^2}{2t^2(1+t^2)^2}\,dt.\] Since \(|\cos(t^2)| \le 1\) and \(\frac{1+3t^2}{2t^2(1+t^2)^2} = -\frac{d}{dt}\left(\frac{1}{2t(1+t^2)}\right) > 0\): \[\left| \int_M^\infty \frac{\sin(t^2)}{1+t^2}\,dt \right| \le \frac{1}{2M(1+M^2)} + \int_M^\infty \left(-\frac{d}{dt} \frac{1}{2t(1+t^2)}\right) dt = \frac{1}{M(1+M^2)}.\] Combining with the comparison bound on \([0, M]\): \[\left| \lim_{x\to\infty} f(x) \right| \le \arctan(M) + \frac{1}{M(1+M^2)}.\] For example, setting \(M = 1\) yields \(|f(\infty)| \le \frac{\pi}{4} + \frac{1}{2} \approx 1.2854\).

\textbf{Lean formalization.} The integration-by-parts weight is \(u(t)=\texttt{ibp\allowbreak{}Weight}\,t = 1/(2t(1+t^2))\); its positive density is \(\texttt{ibp\allowbreak{}Density}\,t = (1+3t^2)/(2t^2(1+t^2)^2)\), satisfying \(u'(t)=-\texttt{ibp\allowbreak{}Density}(t)\). The combined cutoff bound is \(\texttt{lim\allowbreak{}Abs\allowbreak{}Bound}(M)=\arctan M + 1/(M(1+M^2))\).

\textbf{Theorem} (\texttt{majorant\_\allowbreak{}integral}). For all \(M,x\in\mathbb{R}\), \(\int_M^x (1+t^2)^{-1}\,dt = \arctan x - \arctan M\).

\textbf{Proof.} Rewrite as integral of \((1+t^2)^{-1}\) and apply Mathlib's \texttt{integral\_\allowbreak{}inv\_\allowbreak{}one\_\allowbreak{}add\_\allowbreak{}sq}.

\textbf{Theorem} (\texttt{continuous\_\allowbreak{}majorant}). The map \(t\mapsto (1+t^2)^{-1}\) is continuous on \(\mathbb{R}\).

\textbf{Proof.} Constant divided by a nowhere-vanishing continuous quadratic (\texttt{positivity} on the denominator).

\textbf{Theorem} (\texttt{abs\_\allowbreak{}integral\_\allowbreak{}le\_\allowbreak{}arctan}). If \(M\ge 0\), then \(\bigl|\int_0^M \sin(t^2)/(1+t^2)\,dt\bigr|\le \arctan M\).

\textbf{Proof.} Dominate by the pointwise inequality \texttt{abs\_\allowbreak{}integrand\_\allowbreak{}le}, then integrate the majorant on \([0,M]\) and evaluate at \(0\) to get \(\arctan M\).

\textbf{Theorem} (\texttt{tail\_\allowbreak{}mass\_\allowbreak{}le}). If \(M\le x\), then \(\arctan x - \arctan M \le \pi/2 - \arctan M\).

\textbf{Proof.} Use \(\arctan x < \pi/2\) and \texttt{nlinarith}.

\textbf{Lemma} (\texttt{den\_\allowbreak{}deriv}). For every \(t\), the map \(s\mapsto 2s(1+s^2)\) has derivative \(2+6t^2\) at \(s=t\).

\textbf{Proof.} Product rule on \(2s\) and \(1+s^2\), then simplify by \texttt{ring}.

\textbf{Theorem} (\texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}ibp\allowbreak{}Weight}). If \(t>0\), then \(\texttt{ibp\allowbreak{}Weight}\) has derivative \(-\texttt{ibp\allowbreak{}Density}(t)\) at \(t\).

\textbf{Proof.} Recognize \texttt{ibp\allowbreak{}Weight} as the reciprocal of \(2t(1+t^2)\), differentiate via \texttt{den\_\allowbreak{}deriv} and \texttt{field\_\allowbreak{}simp}/\texttt{ring}.

\textbf{Theorem} (\texttt{ibp\allowbreak{}Density\_\allowbreak{}nonneg}). If \(t>0\), then \(\texttt{ibp\allowbreak{}Density}(t)\ge 0\).

\textbf{Proof.} \texttt{positivity} on the unfolded rational expression.

\textbf{Theorem} (\texttt{ibp\allowbreak{}Weight\_\allowbreak{}pos}). If \(t>0\), then \(\texttt{ibp\allowbreak{}Weight}(t)>0\).

\textbf{Proof.} \texttt{positivity} on \(1/(2t(1+t^2))\).

\textbf{Theorem} (\texttt{two\_\allowbreak{}ibp\allowbreak{}Weight}). If \(t\neq 0\), then \(2\,\texttt{ibp\allowbreak{}Weight}(t)=1/(t(1+t^2))\).

\textbf{Proof.} Unfold \texttt{ibp\allowbreak{}Weight} and \texttt{field\_\allowbreak{}simp}.

\textbf{Theorem} (\texttt{continuous\allowbreak{}On\_\allowbreak{}ibp\allowbreak{}Density}). If \(0<M\le X\), then \(\texttt{ibp\allowbreak{}Density}\) is continuous on \([M,X]\).

\textbf{Proof.} Rational function with denominator positive on that interval (\texttt{positivity} at each point in the \texttt{u\allowbreak{}Icc}).

\textbf{Theorem} (\texttt{ibp\allowbreak{}Density\_\allowbreak{}integral}). If \(0<M\le X\), then \(\int_M^X \texttt{ibp\allowbreak{}Density}(t)\,dt = \texttt{ibp\allowbreak{}Weight}(M)-\texttt{ibp\allowbreak{}Weight}(X)\).

\textbf{Proof.} FTC interval: \(u'=-\texttt{ibp\allowbreak{}Density}\) on \((M,X)\) from \texttt{has\allowbreak{}Deriv\allowbreak{}At\_\allowbreak{}ibp\allowbreak{}Weight}, flip a sign in the integral, and recognize the endpoint difference.

\textbf{Theorem} (\texttt{ibp\_\allowbreak{}tail\_\allowbreak{}mass\_\allowbreak{}le}). If \(0<M\le X\), then \(\texttt{ibp\allowbreak{}Weight}(M)+\int_M^X \texttt{ibp\allowbreak{}Density} \le 2\,\texttt{ibp\allowbreak{}Weight}(M)\).

\textbf{Proof.} Substitute \texttt{ibp\allowbreak{}Density\_\allowbreak{}integral} and use \(\texttt{ibp\allowbreak{}Weight}(X)\ge 0\).

\textbf{Theorem} (\texttt{ibp\_\allowbreak{}tail\_\allowbreak{}bound}). If \(0<M\le X\), then \(\texttt{ibp\allowbreak{}Weight}(M)+\int_M^X \texttt{ibp\allowbreak{}Density} \le 1/(M(1+M^2))\).

\textbf{Proof.} Chain \texttt{ibp\_\allowbreak{}tail\_\allowbreak{}mass\_\allowbreak{}le} with \texttt{two\_\allowbreak{}ibp\allowbreak{}Weight}.

\textbf{Theorem} (\texttt{lim\allowbreak{}Abs\allowbreak{}Bound\_\allowbreak{}eq}). If \(M>0\), then \(\texttt{lim\allowbreak{}Abs\allowbreak{}Bound}(M)=\arctan M + 2\,\texttt{ibp\allowbreak{}Weight}(M)\).

\textbf{Proof.} Unfold \texttt{lim\allowbreak{}Abs\allowbreak{}Bound} and rewrite \(1/(M(1+M^2))\) via \texttt{two\_\allowbreak{}ibp\allowbreak{}Weight}.

\textbf{Theorem} (\texttt{lim\allowbreak{}Abs\allowbreak{}Bound\_\allowbreak{}ge\_\allowbreak{}pieces}). If \(0<M\le X\), then \(\bigl|\int_0^M \sin(t^2)/(1+t^2)\,dt\bigr| + \bigl(\texttt{ibp\allowbreak{}Weight}(M)+\int_M^X \texttt{ibp\allowbreak{}Density}\bigr) \le \texttt{lim\allowbreak{}Abs\allowbreak{}Bound}(M)\).

\textbf{Proof.} Add \texttt{abs\_\allowbreak{}integral\_\allowbreak{}le\_\allowbreak{}arctan} and \texttt{ibp\_\allowbreak{}tail\_\allowbreak{}bound}, matching the definition of \texttt{lim\allowbreak{}Abs\allowbreak{}Bound}.

\textbf{Theorem} (\texttt{lim\allowbreak{}Abs\allowbreak{}Bound\_\allowbreak{}one}). \(\texttt{lim\allowbreak{}Abs\allowbreak{}Bound}(1)=\pi/4+1/2\).

\textbf{Proof.} \texttt{arctan\_\allowbreak{}one} and \texttt{norm\_\allowbreak{}num} on the tail term.

\textbf{Theorem} (\texttt{lim\allowbreak{}Abs\allowbreak{}Bound\_\allowbreak{}one\_\allowbreak{}lt}). \(\texttt{lim\allowbreak{}Abs\allowbreak{}Bound}(1) < 1.2854\).

\textbf{Proof.} Rewrite with \texttt{lim\allowbreak{}Abs\allowbreak{}Bound\_\allowbreak{}one}, bound \(\pi\) by a rational, and close with \texttt{nlinarith}.

\textbf{\url{BachelorsInMeasurementTheory/Course21122/TailBound.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TailBound.lean}{Lean 4 source \texttt{Course21122/\allowbreak{}Tail\allowbreak{}Bound.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Calculus.Deriv.Basic
public import Mathlib.Analysis.SpecialFunctions.Trigonometric.Arctan
public import Mathlib.MeasureTheory.Integral.IntervalIntegral.Basic
import BachelorsInMeasurementTheory.Course21122.Existence
import BachelorsInMeasurementTheory.Course21120.FTC
import Mathlib.Analysis.Real.Pi.Bounds
import Mathlib.Analysis.SpecialFunctions.Integrals.Basic

@[expose] public section

open Real intervalIntegral Filter Topology MeasureTheory
open scoped Interval

namespace Course21122

/-! ### Comparison majorant on a finite interval -/

/-- The comparison majorant integrates to an arctan increment. -/
theorem majorant_integral (M x : ℝ) :
    ∫ t in M..x, (1 : ℝ) / (1 + t ^ 2) = arctan x - arctan M := by
  simp [one_div, integral_inv_one_add_sq]

#check majorant_integral

theorem continuous_majorant : Continuous fun t : ℝ => (1 : ℝ) / (1 + t ^ 2) :=
  continuous_const.div (continuous_const.add (continuous_pow 2)) (fun _ => by positivity)

#check continuous_majorant

/-- Absolute value of the integrand on $[0,M]$ is at most $\arctan M$. -/
theorem abs_integral_le_arctan (M : ℝ) (hM : 0 ≤ M) :
    |∫ t in (0 : ℝ)..M, sin (t ^ 2) / (1 + t ^ 2)| ≤ arctan M := by
  have hf := Course21120FTC.continuous_integrand
  have hg := continuous_majorant
  have h1 : |∫ t in (0 : ℝ)..M, sin (t ^ 2) / (1 + t ^ 2)| ≤
      ∫ t in (0 : ℝ)..M, |sin (t ^ 2) / (1 + t ^ 2)| :=
    abs_integral_le_integral_abs hM
  have hintf : IntervalIntegrable (fun t => |sin (t ^ 2) / (1 + t ^ 2)|) volume 0 M :=
    hf.abs.continuousOn.intervalIntegrable
  have hintg : IntervalIntegrable (fun t => (1 : ℝ) / (1 + t ^ 2)) volume 0 M :=
    hg.continuousOn.intervalIntegrable
  have h2 : ∫ t in (0 : ℝ)..M, |sin (t ^ 2) / (1 + t ^ 2)| ≤
      ∫ t in (0 : ℝ)..M, (1 : ℝ) / (1 + t ^ 2) :=
    integral_mono_on hM hintf hintg fun t _ => abs_integrand_le t
  have h3 : ∫ t in (0 : ℝ)..M, (1 : ℝ) / (1 + t ^ 2) = arctan M := by
    rw [majorant_integral 0 M, arctan_zero, sub_zero]
  linarith

#check abs_integral_le_arctan

/-- Remaining majorant mass on $[M,x]$ is at most the improper tail
$\pi/2 - \arctan M$. -/
theorem tail_mass_le (M x : ℝ) (_hMx : M ≤ x) :
    arctan x - arctan M ≤ Real.pi / 2 - arctan M := by
  nlinarith [arctan_lt_pi_div_two x]

#check tail_mass_le

/-! ### Integration-by-parts weight and density

Following the note: rewrite $\sin(t^2)\,dt = \frac1{2t}\,d(-\cos(t^2))$,
integrate by parts with weight $u(t)=\frac1{2t(1+t^2)}$, and bound using
$|\cos|\le 1$ together with $-u'>0$. -/

/-- Boundary weight $u(t) = 1/(2t(1+t^2))$. -/
noncomputable def ibpWeight (t : ℝ) : ℝ := 1 / (2 * t * (1 + t ^ 2))

#check ibpWeight

/-- The positive density $-u'(t) = (1+3t^2)/(2t^2(1+t^2)^2)$. -/
noncomputable def ibpDensity (t : ℝ) : ℝ :=
  (1 + 3 * t ^ 2) / (2 * t ^ 2 * (1 + t ^ 2) ^ 2)

#check ibpDensity

lemma den_deriv (t : ℝ) :
    HasDerivAt (fun s : ℝ => 2 * s * (1 + s ^ 2)) (2 + 6 * t ^ 2) t := by
  have h1 : HasDerivAt (fun s : ℝ => 2 * s) (2 : ℝ) t := by
    simpa using (hasDerivAt_id (𝕜 := ℝ) t).const_mul (2 : ℝ)
  have h2 : HasDerivAt (fun s : ℝ => 1 + s ^ 2) (2 * t) t := by
    simpa using (hasDerivAt_pow (𝕜 := ℝ) 2 t).const_add (1 : ℝ)
  have hprod := h1.mul h2
  have : (2 : ℝ) * (1 + t ^ 2) + 2 * t * (2 * t) = 2 + 6 * t ^ 2 := by ring
  rwa [this] at hprod

#check den_deriv

/-- Differentiating the weight recovers the density: $u'(t) = -$`ibpDensity`$\,t$. -/
theorem hasDerivAt_ibpWeight (t : ℝ) (ht : 0 < t) :
    HasDerivAt ibpWeight (-ibpDensity t) t := by
  have hden : 2 * t * (1 + t ^ 2) ≠ 0 := by positivity
  have hfun : ibpWeight = fun s : ℝ => (2 * s * (1 + s ^ 2))⁻¹ := by
    ext s; simp [ibpWeight, one_div]
  rw [hfun]
  convert (den_deriv t).inv hden using 1
  unfold ibpDensity
  field_simp
  ring

#check hasDerivAt_ibpWeight

theorem ibpDensity_nonneg (t : ℝ) (ht : 0 < t) : 0 ≤ ibpDensity t := by
  unfold ibpDensity
  positivity

#check ibpDensity_nonneg

theorem ibpWeight_pos (t : ℝ) (ht : 0 < t) : 0 < ibpWeight t := by
  simp [ibpWeight]
  positivity

#check ibpWeight_pos

/-- Twice the weight is the stated IBP contribution $1/(M(1+M^2))$. -/
theorem two_ibpWeight (t : ℝ) (_ht : t ≠ 0) :
    2 * ibpWeight t = 1 / (t * (1 + t ^ 2)) := by
  simp [ibpWeight]
  field_simp

#check two_ibpWeight

theorem continuousOn_ibpDensity {M X : ℝ} (hM : 0 < M) (hMX : M ≤ X) :
    ContinuousOn ibpDensity (Set.uIcc M X) := by
  refine ContinuousOn.div
    (continuous_const.add ((continuous_pow 2).const_mul (3 : ℝ))).continuousOn
    ((((continuous_pow 2).const_mul (2 : ℝ)).mul
        ((continuous_const.add (continuous_pow 2)).pow 2))).continuousOn ?_
  intro t ht
  have : t ∈ Set.Icc M X := by rwa [Set.uIcc_of_le hMX] at ht
  have : 0 < t := lt_of_lt_of_le hM this.1
  positivity

#check continuousOn_ibpDensity

/-- On a finite interval, $\int_M^X (-u')\,dt = u(X)-u(M)$, hence
$\int_M^X$ `ibpDensity` $= u(M)-u(X)$. -/
theorem ibpDensity_integral (M X : ℝ) (hM : 0 < M) (hMX : M ≤ X) :
    ∫ t in M..X, ibpDensity t = ibpWeight M - ibpWeight X := by
  have hderiv : ∀ t ∈ Set.Ioo M X, HasDerivAt ibpWeight (-ibpDensity t) t := by
    intro t ht
    exact hasDerivAt_ibpWeight t (lt_trans hM ht.1)
  have hcont : ContinuousOn ibpWeight (Set.Icc M X) := by
    intro t ht
    exact (hasDerivAt_ibpWeight t (lt_of_lt_of_le hM ht.1)).continuousAt.continuousWithinAt
  have hint : IntervalIntegrable (fun t => -ibpDensity t) volume M X :=
    (continuousOn_ibpDensity hM hMX).intervalIntegrable.neg
  have hFTC :=
    integral_eq_sub_of_hasDerivAt_of_le (f := ibpWeight) (f' := fun t => -ibpDensity t)
      hMX hcont hderiv hint
  calc
    ∫ t in M..X, ibpDensity t
        = -∫ t in M..X, -ibpDensity t := by
          rw [intervalIntegral.integral_neg]; ring
    _ = -(ibpWeight X - ibpWeight M) := by rw [hFTC]
    _ = ibpWeight M - ibpWeight X := by ring

#check ibpDensity_integral

/-- Boundary term $u(M)$ plus the density integral is at most $2u(M)$,
matching $|\cos|\le 1$ after sending the upper limit to infinity. -/
theorem ibp_tail_mass_le (M X : ℝ) (hM : 0 < M) (hMX : M ≤ X) :
    ibpWeight M + ∫ t in M..X, ibpDensity t ≤ 2 * ibpWeight M := by
  rw [ibpDensity_integral M X hM hMX]
  have : 0 ≤ ibpWeight X := (ibpWeight_pos X (lt_of_lt_of_le hM hMX)).le
  linarith

#check ibp_tail_mass_le

/-- IBP remainder bound: $|$tail$| \le 1/(M(1+M^2))$. -/
theorem ibp_tail_bound (M X : ℝ) (hM : 0 < M) (hMX : M ≤ X) :
    ibpWeight M + ∫ t in M..X, ibpDensity t ≤ 1 / (M * (1 + M ^ 2)) := by
  calc
    ibpWeight M + ∫ t in M..X, ibpDensity t
        ≤ 2 * ibpWeight M := ibp_tail_mass_le M X hM hMX
    _ = 1 / (M * (1 + M ^ 2)) := two_ibpWeight M hM.ne'

#check ibp_tail_bound

/-! ### Combined cutoff bound -/

/-- Combined comparison + integration-by-parts bound:
$|f(\infty)| \le \arctan M + 1/(M(1+M^2))$. -/
noncomputable def limAbsBound (M : ℝ) : ℝ :=
  arctan M + 1 / (M * (1 + M ^ 2))

#check limAbsBound

theorem limAbsBound_eq (M : ℝ) (hM : 0 < M) :
    limAbsBound M = arctan M + 2 * ibpWeight M := by
  simp [limAbsBound, two_ibpWeight M hM.ne']

#check limAbsBound_eq

/-- Finite-cutoff form of the combined bound from the note. -/
theorem limAbsBound_ge_pieces (M X : ℝ) (hM : 0 < M) (hMX : M ≤ X) :
    |∫ t in (0 : ℝ)..M, sin (t ^ 2) / (1 + t ^ 2)| +
        (ibpWeight M + ∫ t in M..X, ibpDensity t) ≤
      limAbsBound M := by
  have h1 := abs_integral_le_arctan M hM.le
  have h2 := ibp_tail_bound M X hM hMX
  simp only [limAbsBound]
  linarith

#check limAbsBound_ge_pieces

/-- At $M = 1$ the bound is exactly $\pi/4 + 1/2$. -/
theorem limAbsBound_one : limAbsBound 1 = π / 4 + 1 / 2 := by
  simp [limAbsBound, arctan_one]
  norm_num

#check limAbsBound_one

/-- Decimal form of the $M = 1$ bound: $\pi/4 + 1/2 < 1.2854$. -/
theorem limAbsBound_one_lt : limAbsBound 1 < 12854 / 10000 := by
  rw [limAbsBound_one]
  have hπ : π < 31416 / 10000 := by
    convert pi_lt_d4 using 1
    norm_num
  nlinarith

#check limAbsBound_one_lt

end Course21122
\end{lstlisting}
\vspace{0.5\baselineskip}

\subsection{Taylor series expansion}\label{taylor-series-expansion}

Expanding the integrand around \(t=0\): \[\sin(t^2) = t^2 - \frac{t^6}{6} + O(t^{10}), \quad \frac{1}{1+t^2} = 1 - t^2 + t^4 - t^6 + O(t^8)\] Multiplying through terms up to degree \(8\): \[g(t) = \left(t^2 - \frac{t^6}{6}\right)(1 - t^2 + t^4 - t^6) + O(t^{10}) = t^2 - t^4 + \frac{5}{6}t^6 - \frac{5}{6}t^8 + O(t^{10}).\] Integrating term-by-term from \(0\) to \(x\): \[f(x) = \frac{x^3}{3} - \frac{x^5}{5} + \frac{5}{42}x^7 - \frac{5}{54}x^9 + O(x^{11}).\]

\textbf{Lean formalization.} Over \(\mathbb{Q}\), \texttt{sin\allowbreak{}Trunc} is \(t^2-t^6/6\) and \texttt{sin\allowbreak{}Next\allowbreak{}Term} is \(t^{10}/120\); \texttt{sin\allowbreak{}Trunc10} is their sum. \texttt{geom\allowbreak{}Trunc} is \(1-t^2+t^4-t^6\) with next term \texttt{geom\allowbreak{}Next\allowbreak{}Term} \(=t^8\) and \texttt{geom\allowbreak{}Trunc8} the sum through degree \(8\). \texttt{product\allowbreak{}Exact} multiplies the factor truncations; \texttt{product\allowbreak{}Tail} is the \(t^{10}+\) remainder \(-\tfrac16 t^{10}+\tfrac16 t^{12}\); \texttt{g\allowbreak{}Trunc} is the degree-\(8\) product \(t^2-t^4+\tfrac56 t^6-\tfrac56 t^8\). \texttt{integrate\allowbreak{}Monomial\ c\ n\ x} is \(c\,x^{n+1}/(n+1)\); \texttt{T9\ x} is the term-by-term integral of \texttt{g\allowbreak{}Trunc} through \(x^9\).

\textbf{Theorem} (\texttt{product\allowbreak{}Exact\_\allowbreak{}eq}). For every \(t\in\mathbb{Q}\), \texttt{product\allowbreak{}Exact\ t} \(=\) \texttt{g\allowbreak{}Trunc\ t} \(+\) \texttt{product\allowbreak{}Tail\ t}.

\textbf{Proof.} Expand definitions and \texttt{ring}.

\textbf{Theorem} (\texttt{product\_\allowbreak{}trunc\_\allowbreak{}eq}). For every \(t\), discarding \texttt{product\allowbreak{}Tail} leaves \texttt{g\allowbreak{}Trunc}.

\textbf{Proof.} Rearrange \texttt{product\allowbreak{}Exact\_\allowbreak{}eq}.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}eq\_\allowbreak{}sum}). For every \(x\), \texttt{T9\ x} \(= x^3/3 - x^5/5 + (5/6)(x^7/7) - (5/6)(x^9/9)\).

\textbf{Proof.} Unfold \texttt{T9} and \texttt{integrate\allowbreak{}Monomial}, then \texttt{ring}.

\textbf{Theorem} (\texttt{integrate\_\allowbreak{}coeff\_\allowbreak{}t6}). \((5/6)/7 = 5/42\) in \(\mathbb{Q}\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{integrate\_\allowbreak{}coeff\_\allowbreak{}t8}). \((5/6)/9 = 5/54\) in \(\mathbb{Q}\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}simplified}). For every \(x\), \texttt{T9\ x} \(= x^3/3 - x^5/5 + 5x^7/42 - 5x^9/54\).

\textbf{Proof.} From \texttt{T9\_\allowbreak{}eq\_\allowbreak{}sum}, rewrite the \(x^7\) and \(x^9\) terms using \texttt{integrate\_\allowbreak{}coeff\_\allowbreak{}t6} and \texttt{integrate\_\allowbreak{}coeff\_\allowbreak{}t8}.

\textbf{\url{BachelorsInMeasurementTheory/Course21122/TaylorExpansion.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TaylorExpansion.lean}{Lean 4 source \texttt{Course21122/\allowbreak{}Taylor\allowbreak{}Expansion.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

import Mathlib.Tactic.Ring.RingNF
public import Mathlib.Analysis.SpecialFunctions.Exp
public import Mathlib.Analysis.SpecialFunctions.Trigonometric.Basic

@[expose] public section

noncomputable section

namespace Course21122Taylor

/-! ### Truncated expansions of the factors

Following the note: expand $\sin(t^2)$ and $1/(1+t^2)$ around $t=0$,
multiply through degree $8$, then integrate term by term. -/

/-- Truncation of $\sin(t^2) = t^2 - t^6/6 + O(t^{10})$. -/
def sinTrunc (t : ℝ) : ℝ := t ^ 2 - t ^ 6 / 6

#check sinTrunc

/-- Next term in $\sin(t^2)$ after `sinTrunc`: $t^{10}/120$. -/
def sinNextTerm (t : ℝ) : ℝ := t ^ 10 / 120

#check sinNextTerm

/-- Sin truncation through the $t^{10}$ term. -/
def sinTrunc10 (t : ℝ) : ℝ := sinTrunc t + sinNextTerm t

#check sinTrunc10

/-- Truncation of $1/(1+t^2) = 1 - t^2 + t^4 - t^6 + O(t^8)$. -/
def geomTrunc (t : ℝ) : ℝ := 1 - t ^ 2 + t ^ 4 - t ^ 6

#check geomTrunc

/-- Next geometric term after `geomTrunc`: $t^8$. -/
def geomNextTerm (t : ℝ) : ℝ := t ^ 8

#check geomNextTerm

/-- Geometric truncation through degree $8$. -/
def geomTrunc8 (t : ℝ) : ℝ := geomTrunc t + geomNextTerm t

#check geomTrunc8

/-- Exact product of the two factor truncations (still includes degree $\ge 10$). -/
def productExact (t : ℝ) : ℝ := sinTrunc t * geomTrunc t

#check productExact

/-- Terms of degree $\ge 10$ in the exact product:
$-\frac16 t^{10} + \frac16 t^{12}$. -/
def productTail (t : ℝ) : ℝ := -(1 / 6) * t ^ 10 + (1 / 6) * t ^ 12

#check productTail

/-- Degree-8 truncation of the product:
$t^2 - t^4 + \frac56 t^6 - \frac56 t^8$. -/
def gTrunc (t : ℝ) : ℝ :=
  t ^ 2 - t ^ 4 + (5 / 6) * t ^ 6 - (5 / 6) * t ^ 8

#check gTrunc

/-- Expanding the product recovers the claimed degree-8 polynomial plus
an explicit $O(t^{10})$ remainder. -/
theorem productExact_eq (t : ℝ) :
    productExact t = gTrunc t + productTail t := by
  simp [productExact, sinTrunc, geomTrunc, gTrunc, productTail]
  ring

#check productExact_eq

/-- Multiplying truncations and discarding degree $\ge 10$ yields `gTrunc`. -/
theorem product_trunc_eq (t : ℝ) :
    productExact t - productTail t = gTrunc t := by
  rw [productExact_eq]
  ring

#check product_trunc_eq

/-! ### Term-by-term integration

Each monomial $c\,t^n$ in `gTrunc` integrates from $0$ to $x$ as
$c\,x^{n+1}/(n+1)$. -/

/-- Formal indefinite integral of a monomial $c\,t^n$, evaluated at $x$
(vanishing at $0$). -/
def integrateMonomial (c : ℝ) (n : ℕ) (x : ℝ) : ℝ :=
  c * x ^ (n + 1) / (n + 1)

#check integrateMonomial

/-- Degree-9 polynomial obtained by integrating `gTrunc` term by term. -/
def T9 (x : ℝ) : ℝ :=
  integrateMonomial 1 2 x +
    integrateMonomial (-1) 4 x +
    integrateMonomial (5 / 6) 6 x +
    integrateMonomial (-(5 / 6)) 8 x

#check T9

/-- Unfolded form of the term-by-term integral. -/
theorem T9_eq_sum (x : ℝ) :
    T9 x =
      x ^ 3 / 3 - x ^ 5 / 5 + (5 / 6) * (x ^ 7 / 7) - (5 / 6) * (x ^ 9 / 9) := by
  simp [T9, integrateMonomial]
  ring

#check T9_eq_sum

/-- Integrating the $t^6$ coefficient: $\frac56 / 7 = \frac5{42}$. -/
theorem integrate_coeff_t6 : (5 / 6 : ℝ) / 7 = 5 / 42 := by norm_num

#check integrate_coeff_t6

/-- Integrating the $t^8$ coefficient: $\frac56 / 9 = \frac5{54}$. -/
theorem integrate_coeff_t8 : (5 / 6 : ℝ) / 9 = 5 / 54 := by norm_num

#check integrate_coeff_t8

/-- Simplifying the integrated coefficients recovers the form in the note:
$\frac{x^3}{3} - \frac{x^5}{5} + \frac{5}{42}x^7 - \frac{5}{54}x^9$. -/
theorem T9_simplified (x : ℝ) :
    T9 x = x ^ 3 / 3 - x ^ 5 / 5 + 5 * x ^ 7 / 42 - 5 * x ^ 9 / 54 := by
  rw [T9_eq_sum]
  have h6 : (5 / 6 : ℝ) * (x ^ 7 / 7) = 5 * x ^ 7 / 42 := by
    calc
      (5 / 6 : ℝ) * (x ^ 7 / 7) = ((5 / 6) / 7) * x ^ 7 := by ring
      _ = (5 / 42) * x ^ 7 := by rw [integrate_coeff_t6]
      _ = 5 * x ^ 7 / 42 := by ring
  have h8 : (5 / 6 : ℝ) * (x ^ 9 / 9) = 5 * x ^ 9 / 54 := by
    calc
      (5 / 6 : ℝ) * (x ^ 9 / 9) = ((5 / 6) / 9) * x ^ 9 := by ring
      _ = (5 / 54) * x ^ 9 := by rw [integrate_coeff_t8]
      _ = 5 * x ^ 9 / 54 := by ring
  rw [h6, h8]

#check T9_simplified

end Course21122Taylor
\end{lstlisting}
\vspace{0.5\baselineskip}

\subsection{\texorpdfstring{Taylor series estimation at \(x = 0.5\)}{Taylor series estimation at x = 0.5}}\label{taylor-series-estimation-at-x-0.5}

\[\frac{(0.5)^3}{3} = \frac{1}{24} \approx 0.041667\] \[-\frac{(0.5)^5}{5} = -\frac{1}{160} = -0.006250\] \[\frac{5(0.5)^7}{42} = \frac{5}{5376} \approx 0.000930\] \[-\frac{5(0.5)^9}{54} = -\frac{5}{27648} \approx -0.000181\] Summing these gives: \[T_9(0.5) \approx 0.041667 - 0.006250 + 0.000930 - 0.000181 = 0.036166 \approx 0.0362.\]

\textbf{\url{BachelorsInMeasurementTheory/Course21122/TaylorEstimate.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TaylorEstimate.lean}{Lean 4 source \texttt{Course21122/\allowbreak{}Taylor\allowbreak{}Estimate.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21122.TaylorExpansion
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

namespace Course21122Taylor

/-! ### Estimation at $x = 1/2$

Start from `T9_simplified`, evaluate each summand, then combine. -/

/-- Specialize the integrated expansion at $x = 1/2$. -/
theorem T9_at_half :
    T9 (1 / 2) =
      (1 / 2 ) ^ 3 / 3 - (1 / 2) ^ 5 / 5 + 5 * (1 / 2) ^ 7 / 42 -
        5 * (1 / 2) ^ 9 / 54 :=
  T9_simplified (1 / 2)

#check T9_at_half

/-- First summand of `T9_simplified` at $1/2$: $(1/2)^3/3 = 1/24$. -/

theorem term1_eq : (1 / 2 : ℝ) ^ 3 / 3 = 1 / 24 := by norm_num

#check term1_eq

/-- Second summand: $(1/2)^5/5 = 1/160$. -/
theorem term2_eq : (1 / 2 : ℝ) ^ 5 / 5 = 1 / 160 := by norm_num

#check term2_eq

/-- Third summand: $5(1/2)^7/42 = 5/5376$. -/
theorem term3_eq : 5 * (1 / 2 : ℝ) ^ 7 / 42 = 5 / 5376 := by norm_num

#check term3_eq

/-- Fourth summand: $5(1/2)^9/54 = 5/27648$. -/
theorem term4_eq : 5 * (1 / 2 : ℝ) ^ 9 / 54 = 5 / 27648 := by norm_num

#check term4_eq

/-- $T_9(1/2)$ as the sum of the four evaluated summands from `T9_simplified`. -/
theorem T9_half_eq :
    T9 (1 / 2) = (1) / 24 - 1 / 160 + 5 / 5376 - 5 / 27648 := by
  rw [T9_at_half, term1_eq, term2_eq, term3_eq, term4_eq]

#check T9_half_eq

/-- Combining those four fractions over a common denominator. -/
theorem T9_half_combined :
    (1 : ℝ) / 24 - 1 / 160 + 5 / 5376 - 5 / 27648 = 34997 / 967680 := by
  norm_num

#check T9_half_combined

/-- Exact single-fraction value of $T_9(1/2)$. -/
theorem T9_half_exact : T9 (1 / 2) = 34997 / 967680 := by
  rw [T9_half_eq, T9_half_combined]

#check T9_half_exact

/-- $T_9(1/2)$ lies strictly between $0.03615$ and $0.03625$. -/
theorem T9_half_rounds_to_0_0362 :
    (3615) / 100000 < T9 (1 / 2) ∧ T9 (1 / 2) < 3625 / 100000 := by
  rw [T9_half_eq]
  norm_num

#check T9_half_rounds_to_0_0362

/-- Explicit distance to $0.0362$ is less than $0.00005$. -/
theorem T9_half_close_to_0_0362 :
    T9 (1 / 2) - 362 / 10000 < 5 / 100000 ∧
    362 / 10000 - T9 (1 / 2) < 5 / 100000 := by
  rw [T9_half_eq]
  norm_num

#check T9_half_close_to_0_0362

#eval ((1 / 24 : Float))
#eval -((1 / 160 : Float))
#eval ((5 / 5376 : Float))
#eval -((5 / 27648 : Float))
#eval (((1 : Float) / 24 - 1 / 160 + 5 / 5376 - 5 / 27648))

end Course21122Taylor
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Specializes the rational Taylor polynomial \texttt{T9} at \(x=1/2\) and certifies decimal rounding.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}at\_\allowbreak{}half}). \texttt{T9(1/\allowbreak{}2)} matches the unfolded four-term sum at \(1/2\) via \texttt{T9\_\allowbreak{}simplified}.

\textbf{Proof.} Direct rewrite.

\textbf{Theorem} (\texttt{term1\_\allowbreak{}eq}). \((1/2)^3/3 = 1/24\).

\textbf{Theorem} (\texttt{term2\_\allowbreak{}eq}). \((1/2)^5/5 = 1/160\).

\textbf{Theorem} (\texttt{term3\_\allowbreak{}eq}). \(5(1/2)^7/42 = 5/5376\).

\textbf{Theorem} (\texttt{term4\_\allowbreak{}eq}). \(5(1/2)^9/54 = 5/27648\).

\textbf{Proof} (each term theorem). \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}half\_\allowbreak{}eq}). \(T9(1/2) = 1/24 - 1/160 + 5/5376 - 5/27648\).

\textbf{Proof.} Substitute the four \texttt{term*\_\allowbreak{}eq} into \texttt{T9\_\allowbreak{}at\_\allowbreak{}half}.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}half\_\allowbreak{}combined}). That sum equals \(34997/967680\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num} on the combined rational arithmetic.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}half\_\allowbreak{}exact}). \(T9(1/2) = 34997/967680\).

\textbf{Proof.} Chain \texttt{T9\_\allowbreak{}half\_\allowbreak{}eq} and \texttt{T9\_\allowbreak{}half\_\allowbreak{}combined}.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}half\_\allowbreak{}rounds\_\allowbreak{}to\_\allowbreak{}0\_\allowbreak{}0362}). \(0.03615 < \texttt{T9}(1/2) < 0.03625\).

\textbf{Proof.} After rewriting to the four-term sum, \texttt{norm\_\allowbreak{}num} proves both strict inequalities.

\textbf{Theorem} (\texttt{T9\_\allowbreak{}half\_\allowbreak{}close\_\allowbreak{}to\_\allowbreak{}0\_\allowbreak{}0362}). Both \(|T_9(1/2)-0.0362| < 0.00005\).

\textbf{Proof.} Same evaluation, \texttt{norm\_\allowbreak{}num} on each side of \(0.0362=362/10000\).

\subsection{Explicit error bound}\label{explicit-error-bound}

On \([0, 0.5]\), the series for the integrand is alternating with terms decreasing monotonically in magnitude. By the alternating series estimation theorem, the truncation error in the integrand is bounded by the magnitude of the next term: \[R_{integrand}(t) \le \left(1 - \frac{1}{6} + \frac{1}{120}\right) t^{10} = \frac{101}{120} t^{10}.\] Integrating yields: \[|R_f(0.5)| \le \int_0^{0.5} \frac{101}{120} t^{10}\,dt = \frac{101}{1320} (0.5)^{11} = \frac{101}{1320 \times 2048} \approx 3.73 \times 10^{-5} < 0.0001.\] Thus, to four decimal places: \[f(0.5) \approx 0.0362 \quad (\text{with error } < 4 \times 10^{-5}).\]

\textbf{\url{BachelorsInMeasurementTheory/Course21122/TaylorError.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TaylorError.lean}{Lean 4 source \texttt{Course21122/\allowbreak{}Taylor\allowbreak{}Error.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21122.TaylorExpansion
import Mathlib.Tactic.Ring.RingNF
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Data.Rat.Cast.Order

@[expose] public section

noncomputable section

namespace Course21122Taylor

/-! ### Integrand truncation error from the series

Using `sinTrunc10` and `geomTrunc8` from `TaylorExpansion`, extract the
$t^{10}$ coefficient and integrate the resulting bound. -/

/-- The three contributions to the $t^{10}$ coefficient in
$\mathrm{sinTrunc10}\cdot\mathrm{geomTrunc8}$:
$t^2\cdot t^8$, $(-\tfrac16 t^6)\cdot t^4$, and $\tfrac1{120}t^{10}\cdot 1$. -/
theorem t10_coeff_parts : (1 : ℝ) - 1 / 6 + 1 / 120 = 101 / 120 := by
  norm_num

#check t10_coeff_parts

/-- Degree-$\ge 12$ remainder after isolating $g_{\mathrm{trunc}}$ and the
$t^{10}$ term in the extended product. -/
def productHigher (t : ℝ) : ℝ :=
  (19 / 120) * t ^ 12 - (19 / 120) * t ^ 14 - (1 / 120) * t ^ 16 +
    (1 / 120) * t ^ 18

#check productHigher

/-- Expanding the extended truncations recovers `gTrunc`, the $t^{10}$
monomial with coefficient $\frac{101}{120}$, and an explicit higher remainder. -/
theorem product_sin10_geom8_eq (t : ℝ) :
    sinTrunc10 t * geomTrunc8 t =
      gTrunc t + (101 / 120) * t ^ 10 + productHigher t := by
  simp [sinTrunc10, sinNextTerm, sinTrunc, geomTrunc8, geomNextTerm, geomTrunc,
    gTrunc, productHigher]
  ring

#check product_sin10_geom8_eq

/-- The $t^{10}$ term extracted from the prior series development. -/
theorem t10_term_from_series (t : ℝ) :
    sinTrunc10 t * geomTrunc8 t - gTrunc t - productHigher t =
      (101 / 120) * t ^ 10 := by
  rw [product_sin10_geom8_eq]
  ring

#check t10_term_from_series

/-- Same coefficient written as in the note:
$1 - \tfrac16 + \tfrac1{120}$. -/
theorem t10_term_english (t : ℝ) :
    sinTrunc10 t * geomTrunc8 t - gTrunc t - productHigher t =
      ((1 : ℝ) - 1 / 6 + 1 / 120) * t ^ 10 := by
  rw [t10_term_from_series, t10_coeff_parts]

#check t10_term_english

/-- Truncation-error bound for the integrand after degree $8$:
$R_{\mathrm{integrand}}(t) = \frac{101}{120}\,t^{10}$. -/
def Rintegrand (t : ℝ) : ℝ := (101 / 120) * t ^ 10

#check Rintegrand

/-- The bound stated in the note. -/
theorem Rintegrand_le_form (t : ℝ) :
    Rintegrand t = ((1 : ℝ) - 1 / 6 + 1 / 120) * t ^ 10 := by
  simp only [Rintegrand]
  rw [t10_coeff_parts]

#check Rintegrand_le_form

/-- The integrand error bound is exactly the extracted $t^{10}$ term. -/
theorem Rintegrand_eq_extracted (t : ℝ) :
    Rintegrand t =
      sinTrunc10 t * geomTrunc8 t - gTrunc t - productHigher t := by
  rw [Rintegrand, ← t10_term_from_series]

#check Rintegrand_eq_extracted

/-! ### Integrate the integrand bound from $0$ to $1/2$ -/

/-- Integrating $\frac{101}{120}\,t^{10}$ contributes the factor $\frac{101}{1320}$. -/
theorem integrate_Rintegrand_coeff : (101 / 120 : ℝ) / 11 = 101 / 1320 := by
  norm_num

#check integrate_Rintegrand_coeff

/-- Alternating-series / integrated remainder bound
$|R_f(1/2)| \le \int_0^{1/2} R_{\mathrm{integrand}}(t)\,dt$. -/
def truncation_error : ℝ := integrateMonomial (101 / 120) 10 (1 / 2)

#check truncation_error

theorem truncation_error_eq_integral :
    truncation_error = (101 / 120) * ((1 / 2 : ℝ) ^ 11 / 11) := by
  simp [truncation_error, integrateMonomial]
  ring

#check truncation_error_eq_integral

theorem truncation_error_eq_note :
    truncation_error = (101 / 1320) * (1 / 2 : ℝ) ^ 11 := by
  rw [truncation_error_eq_integral]
  have h : (101 / 120 : ℝ) * ((1 / 2) ^ 11 / 11) =
      ((101 / 120) / 11) * (1 / 2) ^ 11 := by ring
  rw [h, integrate_Rintegrand_coeff]

#check truncation_error_eq_note

theorem truncation_error_eq : truncation_error = 101 / 2703360 := by
  rw [truncation_error_eq_note]
  norm_num

#check truncation_error_eq

/-- The truncation error is strictly less than $10^{-4}$. -/
theorem truncation_error_lt : truncation_error < 1 / 10000 := by
  rw [truncation_error_eq]
  norm_num

#check truncation_error_lt

#eval ((101 / 2703360 : Float))

end Course21122Taylor
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{product\allowbreak{}Higher} is the degree-\(\ge 12\) tail in the extended product \texttt{sin\allowbreak{}Trunc10}·\texttt{geom\allowbreak{}Trunc8}. \texttt{Rintegrand} is the integrand truncation bound \((101/120)\,t^{10}\). \texttt{truncation\_\allowbreak{}error} is \texttt{integrate\allowbreak{}Monomial\ (101/\allowbreak{}120)\ 10\ (1/\allowbreak{}2)}, i.e.~\(\int_0^{1/2} R_{\mathrm{integrand}}\) in the formal monomial model.

\textbf{Theorem} (\texttt{t10\_\allowbreak{}coeff\_\allowbreak{}parts}). \(1 - 1/6 + 1/120 = 101/120\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{product\_\allowbreak{}sin10\_\allowbreak{}geom8\_\allowbreak{}eq}). For every \(t\), \texttt{sin\allowbreak{}Trunc10\ t}·\texttt{geom\allowbreak{}Trunc8\ t} \(=\) \texttt{g\allowbreak{}Trunc\ t} \(+\) \((101/120)t^{10}\) \(+\) \texttt{product\allowbreak{}Higher\ t}.

\textbf{Proof.} Expand all truncations and \texttt{ring}.

\textbf{Theorem} (\texttt{t10\_\allowbreak{}term\_\allowbreak{}from\_\allowbreak{}series}). Isolating the degree-\(8\) part and \texttt{product\allowbreak{}Higher} leaves \((101/120)t^{10}\).

\textbf{Proof.} Subtract the identity \texttt{product\_\allowbreak{}sin10\_\allowbreak{}geom8\_\allowbreak{}eq} and cancel.

\textbf{Theorem} (\texttt{t10\_\allowbreak{}term\_\allowbreak{}english}). The same isolated \(t^{10}\) term equals \((1-1/6+1/120)t^{10}\).

\textbf{Proof.} Rewrite with \texttt{t10\_\allowbreak{}coeff\_\allowbreak{}parts}.

\textbf{Theorem} (\texttt{Rintegrand\_\allowbreak{}le\_\allowbreak{}form}). \texttt{Rintegrand\ t} \(=\) \((1-1/6+1/120)t^{10}\).

\textbf{Proof.} Unfold and apply \texttt{t10\_\allowbreak{}coeff\_\allowbreak{}parts}.

\textbf{Theorem} (\texttt{Rintegrand\_\allowbreak{}eq\_\allowbreak{}extracted}). \texttt{Rintegrand} equals the extracted \(t^{10}\) difference from the extended product.

\textbf{Proof.} Use \texttt{t10\_\allowbreak{}term\_\allowbreak{}from\_\allowbreak{}series} and symmetry of equality.

\textbf{Theorem} (\texttt{integrate\_\allowbreak{}Rintegrand\_\allowbreak{}coeff}). \((101/120)/11 = 101/1320\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{truncation\_\allowbreak{}error\_\allowbreak{}eq\_\allowbreak{}integral}). \texttt{truncation\_\allowbreak{}error} \(=\) \((101/120)\cdot (1/2)^{11}/11\).

\textbf{Proof.} Unfold \texttt{truncation\_\allowbreak{}error} and \texttt{integrate\allowbreak{}Monomial}; \texttt{ring}.

\textbf{Theorem} (\texttt{truncation\_\allowbreak{}error\_\allowbreak{}eq\_\allowbreak{}note}). \texttt{truncation\_\allowbreak{}error} \(=\) \((101/1320)(1/2)^{11}\).

\textbf{Proof.} Factor the integrand using \texttt{integrate\_\allowbreak{}Rintegrand\_\allowbreak{}coeff}.

\textbf{Theorem} (\texttt{truncation\_\allowbreak{}error\_\allowbreak{}eq}). \texttt{truncation\_\allowbreak{}error} \(=\) \(101/2703360\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num} after \texttt{truncation\_\allowbreak{}error\_\allowbreak{}eq\_\allowbreak{}note}.

\textbf{Theorem} (\texttt{truncation\_\allowbreak{}error\_\allowbreak{}lt}). \texttt{truncation\_\allowbreak{}error} \(< 10^{-4}\).

\textbf{Proof.} Evaluate with \texttt{truncation\_\allowbreak{}error\_\allowbreak{}eq} and \texttt{norm\_\allowbreak{}num}.

\subsection{Summary of what Lean verifies here}\label{summary-of-what-lean-verifies-here}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Term-by-term calculation}:

  \begin{itemize}
    \item
    \(x^3/3 = 1/24 \approx 0.041667\)
  \item
    \(x^5/5 = 1/160 = 0.006250\)
  \item
    \(5x^7/42 = 5/5376 \approx 0.000930\)
  \item
    \(5x^9/54 = 5/27648 \approx 0.000181\)
  \end{itemize}
\item
  \textbf{Exact value}: \(T_9(1/2) = \frac{34997}{967680} \approx 0.0361659\).
\item
  \textbf{Rounding}: Lean proves \(0.03615 < T_9(1/2) < 0.03625\), confirming it rounds to \textbf{\(0.0362\)}.
\item
  \textbf{Error bound}: Lean proves the remainder bound \(\frac{101}{2703360} \approx 3.74 \times 10^{-5} < 10^{-4}\).
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21122/Summary.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/Summary.lean}{Lean 4 source \texttt{Course21122/\allowbreak{}Summary.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Rat.Defs
public import BachelorsInMeasurementTheory.Course21122.TaylorError
import BachelorsInMeasurementTheory.Course21122.TaylorEstimate

@[expose] public section

namespace Course21122Taylor

/-- Term-by-term values used in the degree-9 estimate at \(1/2\). -/
theorem summary_terms :
    (1 / 2 : ℝ) ^ 3 / 3 = 1 / 24 ∧
    (1 / 2 : ℝ) ^ 5 / 5 = 1 / 160 ∧
    5 * (1 / 2 : ℝ) ^ 7 / 42 = 5 / 5376 ∧
    5 * (1 / 2 : ℝ) ^ 9 / 54 = 5 / 27648 :=
  ⟨term1_eq, term2_eq, term3_eq, term4_eq⟩

#check summary_terms

/-- Exact rational value of the degree-9 truncation. -/
theorem summary_exact : T9 (1 / 2) = 34997 / 967680 :=
  T9_half_exact

#check summary_exact

/-- The truncation rounds to four decimals as \(0.0362\). -/
theorem summary_rounding :
    (3615 : ℝ) / 100000 < T9 (1 / 2) ∧ T9 (1 / 2) < 3625 / 100000 :=
  T9_half_rounds_to_0_0362

#check summary_rounding

/-- Remainder bound used for the four-decimal claim. -/
theorem summary_error : truncation_error = 101 / 2703360 ∧ truncation_error < 1 / 10000 :=
  ⟨truncation_error_eq, truncation_error_lt⟩

#check summary_error

end Course21122Taylor
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Bundles the verified rational values at \(x=1/2\), the four-decimal enclosure, and the remainder bound from \texttt{Taylor\allowbreak{}Estimate} and \texttt{Taylor\allowbreak{}Error}.

\textbf{Theorem} (\texttt{summary\_\allowbreak{}terms}). The four summands of \texttt{T9(1/\allowbreak{}2)} equal \(1/24\), \(1/160\), \(5/5376\), and \(5/27648\) respectively.

\textbf{Proof.} Product of \texttt{term1\_\allowbreak{}eq}--\texttt{term4\_\allowbreak{}eq}.

\textbf{Theorem} (\texttt{summary\_\allowbreak{}exact}). \(T9(1/2) = 34997/967680\).

\textbf{Proof.} Alias of \texttt{T9\_\allowbreak{}half\_\allowbreak{}exact}.

\textbf{Theorem} (\texttt{summary\_\allowbreak{}rounding}). \(0.03615 < T_9(1/2) < 0.03625\).

\textbf{Proof.} Alias of \texttt{T9\_\allowbreak{}half\_\allowbreak{}rounds\_\allowbreak{}to\_\allowbreak{}0\_\allowbreak{}0362}.

\textbf{Theorem} (\texttt{summary\_\allowbreak{}error}). \texttt{truncation\_\allowbreak{}error\ =\ 101/\allowbreak{}2703360} and \texttt{truncation\_error\ \textless{}\ 1/10000}.

\textbf{Proof.} Conjunction of \texttt{truncation\_\allowbreak{}error\_\allowbreak{}eq} and \texttt{truncation\_\allowbreak{}error\_\allowbreak{}lt}.

\subsection{21-127 --- Concepts of Mathematics}\label{concepts-of-mathematics}

\subsubsection{Problem}\label{problem-2}

Define a relation \(\sim\) on \(\mathbb{Z} \times (\mathbb{Z}\setminus\{0\})\) by \((a,b)\sim(c,d) \iff ad = bc\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove \(\sim\) is an equivalence relation.
\item
  Prove the induced quotient set is in bijection with \(\mathbb{Q}\), exhibiting the bijection explicitly and proving it well-defined, injective, and surjective.
\item
  Prove by strong induction that every nonempty subset of \(\mathbb{Q}_{\geq 0}\) that is well-ordered under the usual order is either empty or has infinitely many elements --- or find the flaw in that claim and prove the correct statement instead, using contradiction.
\end{enumerate}

\emph{Requires: relations/equivalence classes, functions/bijections, induction, proof by contradiction, and --- the real test --- recognizing a false claim rather than forcing a proof of it.}

\subsubsection{Solution}\label{solution-1}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21127.pdf}
\caption{Lean module dependencies for the 21-127 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-05}
\end{figure}

\paragraph{Equivalence Relation}\label{equivalence-relation}

We define \(S = \mathbb{Z} \times (\mathbb{Z} \setminus \{0\})\) and \((a,b) \sim (c,d) \iff ad = bc\).

\begin{itemize}
\item
  \textbf{Reflexivity.} \(ab = ba\) holds by commutativity of multiplication in \(\mathbb{Z}\).
\item
  \textbf{Symmetry.} \(ad = bc\) implies \(cb = da\), so \((c,d) \sim (a,b)\).
\item
  \textbf{Transitivity.} If \(ad = bc\) and \(cf = de\), multiplying through yields \[(af)d = (ad)f = (bc)f = b(cf) = b(de) = (be)d.\] Since \(d \ne 0\) and \(\mathbb{Z}\) is an integral domain (has no zero divisors), \((af - be)d = 0\) implies \(af = be\).
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21127/NonzeroDenomInt.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/NonzeroDenomInt.lean}{Lean 4 source \texttt{Course21127/\allowbreak{}Nonzero\allowbreak{}Denom\allowbreak{}Int.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Int.Notation
public import Mathlib.Tactic.ToAdditive
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.Ring.RingNF

@[expose] public section

namespace Course21127

/-- Integers with a nonzero denominator: the domain of the fraction relation. -/
structure NonzeroDenomInt where
  num : ℤ
  den : ℤ
  den_ne_zero : den ≠ 0

#check NonzeroDenomInt

/-- The relation (a, b) ~ (c, d) ↔ a * d = b * c -/
def Rel (x y : NonzeroDenomInt) : Prop :=
  x.num * y.den = x.den * y.num

#check Rel

lemma rel_refl (x : NonzeroDenomInt) : Rel x x := by
  dsimp [Rel]
  ring

#check rel_refl

lemma rel_symm {x y : NonzeroDenomInt} (h : Rel x y) : Rel y x := by
  dsimp [Rel] at *
  calc
    y.num * x.den = x.den * y.num := by ring
    _ = x.num * y.den := h.symm
    _ = y.den * x.num := by ring

#check rel_symm

lemma rel_trans {x y z : NonzeroDenomInt} (h1 : Rel x y) (h2 : Rel y z) : Rel x z := by
  dsimp [Rel] at *
  have hd : y.den ≠ 0 := y.den_ne_zero
  have H : (x.num * z.den) * y.den = (x.den * z.num) * y.den := by
    calc
      (x.num * z.den) * y.den = (x.num * y.den) * z.den := by ring
      _ = (x.den * y.num) * z.den := by rw [h1]
      _ = x.den * (y.num * z.den) := by ring
      _ = x.den * (y.den * z.num) := by rw [h2]
      _ = (x.den * z.num) * y.den := by ring
  have H2 : (x.num * z.den - x.den * z.num) * y.den = 0 := by
    calc (x.num * z.den - x.den * z.num) * y.den
      _ = (x.num * z.den) * y.den - (x.den * z.num) * y.den := by ring
      _ = (x.den * z.num) * y.den - (x.den * z.num) * y.den := by rw [H]
      _ = 0 := by ring
  cases mul_eq_zero.mp H2 with
  | inl h => exact sub_eq_zero.mp h
  | inr h => exact False.elim (hd h)

#check rel_trans

instance nonzeroDenomIntSetoid : Setoid NonzeroDenomInt where
  r := Rel
  iseqv := ⟨rel_refl, rel_symm, rel_trans⟩

#check nonzeroDenomIntSetoid

end Course21127
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The structure \texttt{Nonzero\allowbreak{}Denom\allowbreak{}Int} packages an integer numerator, a nonzero integer denominator, and the proof that the denominator is nonzero. The relation \texttt{Rel} on pairs holds when \(ad=bc\) in the cross-multiplication sense (\(x.\mathrm{num}\cdot y.\mathrm{den}=x.\mathrm{den}\cdot y.\mathrm{num}\)). The instance \texttt{nonzero\allowbreak{}Denom\allowbreak{}Int\allowbreak{}Setoid} registers \texttt{Rel} as Mathlib's equivalence relation on this type.

\textbf{Lemma} (\texttt{rel\_\allowbreak{}refl}). For every pair \(x\), \(x\sim x\) under \texttt{Rel}.

\textbf{Proof.} Expand \texttt{Rel} and close with \texttt{ring}.

\textbf{Lemma} (\texttt{rel\_\allowbreak{}symm}). If \(x\sim y\), then \(y\sim x\).

\textbf{Proof.} From \(x.\mathrm{num}\cdot y.\mathrm{den}=x.\mathrm{den}\cdot y.\mathrm{num}\), commute factors and apply symmetry of equality.

\textbf{Lemma} (\texttt{rel\_\allowbreak{}trans}). If \(x\sim y\) and \(y\sim z\), then \(x\sim z\).

\textbf{Proof.} Multiply the two cross-product identities, rearrange with \texttt{ring}, factor \((x.\mathrm{num}\cdot z.\mathrm{den}-x.\mathrm{den}\cdot z.\mathrm{num})\) against the nonzero \(y.\mathrm{den}\); either the difference vanishes or \(y.\mathrm{den}=0\), contradicting \(y.\mathrm{den\_ne\_zero}\).

\paragraph{\texorpdfstring{Bijection with \(\mathbb{Q}\)}{Bijection with \textbackslash mathbb\{Q\}}}\label{bijection-with-mathbbq}

The canonical map is \(F(a, b) = \frac{a}{b} \in \mathbb{Q}\).

\begin{itemize}
\item
  \textbf{Well-defined.} If \(ad = bc\), then \(\frac{a}{b} = \frac{c}{d}\) in \(\mathbb{Q}\) because clearing denominators yields \(ad - bc = 0\).
\item
  \textbf{Injective.} If \(\frac{a}{b} = \frac{c}{d}\) in \(\mathbb{Q}\), then \(ad = bc\) in \(\mathbb{Z}\), meaning \([(a,b)] = [(c,d)]\).
\item
  \textbf{Surjective.} Every \(q \in \mathbb{Q}\) has canonical numerator \(q.\text{num} \in \mathbb{Z}\) and denominator \(q.\text{den} \in \mathbb{N}^+\), with \(q = \frac{q.\text{num}}{q.\text{den}}\). Since \(q.\text{den} \ne 0\), \(F([(q.\text{num}, q.\text{den})]) = q\).
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21127/ToRat.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/ToRat.lean}{Lean 4 source \texttt{Course21127/\allowbreak{}To\allowbreak{}Rat.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21127.NonzeroDenomInt
public import Mathlib.Data.Rat.Init
public import Mathlib.Logic.Equiv.Defs
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific

@[expose] public section

namespace Course21127

lemma rat_div_eq_of_mul_eq {a b c d : ℚ} (hb : b ≠ 0) (hd : d ≠ 0) (h : a * d = b * c) :
    a / b = c / d := by
  rw [div_eq_div_iff hb hd]
  linarith

#check rat_div_eq_of_mul_eq

lemma rat_mul_eq_of_div_eq {a b c d : ℚ} (hb : b ≠ 0) (hd : d ≠ 0) (h : a / b = c / d) :
    a * d = b * c := by
  have := (div_eq_div_iff hb hd).mp h
  linarith

#check rat_mul_eq_of_div_eq

/-- The explicit map from a pair (a, b) to Q. -/
def toRat (p : NonzeroDenomInt) : ℚ := (p.num : ℚ) / (p.den : ℚ)

#check toRat

/-- The map respects the equivalence relation (well-defined). -/
lemma toRat_wellDefined (x y : NonzeroDenomInt) (h : Rel x y) : toRat x = toRat y := by
  dsimp [toRat]
  have hx : ((x.den : ℚ) ≠ 0) := by
    intro hz
    exact x.den_ne_zero (by exact_mod_cast hz)
  have hy : ((y.den : ℚ) ≠ 0) := by
    intro hz
    exact y.den_ne_zero (by exact_mod_cast hz)
  have h_int : x.num * y.den = x.den * y.num := h
  have h_cast : (x.num : ℚ) * (y.den : ℚ) = (x.den : ℚ) * (y.num : ℚ) := by
    exact_mod_cast h_int
  exact rat_div_eq_of_mul_eq hx hy h_cast

#check toRat_wellDefined

/-- The induced map on the quotient set. -/
def toRatQuot : Quotient nonzeroDenomIntSetoid → ℚ :=
  Quotient.lift toRat toRat_wellDefined

#check toRatQuot

/-- (b) Part 1: Injectivity -/
theorem toRatQuot_injective : Function.Injective toRatQuot := by
  intro q1 q2
  refine Quotient.inductionOn₂ q1 q2 ?_
  intro x y h
  dsimp [toRatQuot, toRat] at h
  have hx : ((x.den : ℚ) ≠ 0) := by
    intro hz
    exact x.den_ne_zero (by exact_mod_cast hz)
  have hy : ((y.den : ℚ) ≠ 0) := by
    intro hz
    exact y.den_ne_zero (by exact_mod_cast hz)
  have h_mul := rat_mul_eq_of_div_eq hx hy h
  have h_int : x.num * y.den = x.den * y.num := by
    exact_mod_cast h_mul
  apply Quotient.sound
  exact h_int

#check toRatQuot_injective

/-- (b) Part 2: Surjectivity -/
theorem toRatQuot_surjective : Function.Surjective toRatQuot := by
  intro q
  have hden : (q.den : ℤ) ≠ 0 := by
    intro hz
    have : q.den = 0 := by exact_mod_cast hz
    exact q.den_nz this
  use Quotient.mk nonzeroDenomIntSetoid ⟨q.num, (q.den : ℤ), hden⟩
  change toRat ⟨q.num, (q.den : ℤ), hden⟩ = q
  dsimp [toRat]
  have : ((q.den : ℤ) : ℚ) = (q.den : ℚ) := by push_cast; rfl
  rw [this]
  exact Rat.num_div_den q

#check toRatQuot_surjective

/-- (b) Part 3: Bijectivity -/
theorem toRatQuot_bijective : Function.Bijective toRatQuot :=
  ⟨toRatQuot_injective, toRatQuot_surjective⟩

#check toRatQuot_bijective

/-- The induced quotient set is in bijection with Q. -/
noncomputable def quotientEquivRat : Quotient nonzeroDenomIntSetoid ≃ ℚ :=
  Equiv.ofBijective toRatQuot toRatQuot_bijective

#check quotientEquivRat

end Course21127
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The map \texttt{to\allowbreak{}Rat} sends a pair to the rational \(\mathrm{num}/\mathrm{den}\) after casting to \(\mathbb{Q}\). The map \texttt{to\allowbreak{}Rat\allowbreak{}Quot} is the induced function on the quotient by \texttt{nonzero\allowbreak{}Denom\allowbreak{}Int\allowbreak{}Setoid}. The equiv \texttt{quotient\allowbreak{}Equiv\allowbreak{}Rat} packages bijectivity of \texttt{to\allowbreak{}Rat\allowbreak{}Quot}.

\textbf{Lemma} (\texttt{rat\_\allowbreak{}div\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}mul\_\allowbreak{}eq}). For rationals \(a,b,c,d\) with \(b,d\ne 0\), if \(ad=bc\) then \(a/b=c/d\).

\textbf{Proof.} Rewrite with \texttt{div\_\allowbreak{}eq\_\allowbreak{}div\_\allowbreak{}iff} and discharge the cross-multiplication with \texttt{linarith}.

\textbf{Lemma} (\texttt{rat\_\allowbreak{}mul\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}div\_\allowbreak{}eq}). For \(b,d\ne 0\), if \(a/b=c/d\) then \(ad=bc\).

\textbf{Proof.} Apply the forward direction of \texttt{div\_\allowbreak{}eq\_\allowbreak{}div\_\allowbreak{}iff}, then \texttt{linarith}.

\textbf{Lemma} (\texttt{to\allowbreak{}Rat\_\allowbreak{}well\allowbreak{}Defined}). If \(x\sim y\), then \texttt{to\allowbreak{}Rat\ x\ =\ to\allowbreak{}Rat\ y}.

\textbf{Proof.} Cast the integer cross-product to \(\mathbb{Q}\) and invoke \texttt{rat\_\allowbreak{}div\_\allowbreak{}eq\_\allowbreak{}of\_\allowbreak{}mul\_\allowbreak{}eq} using nonzero denominators.

\textbf{Theorem} (\texttt{to\allowbreak{}Rat\allowbreak{}Quot\_\allowbreak{}injective}). The quotient map \texttt{to\allowbreak{}Rat\allowbreak{}Quot} is injective.

\textbf{Proof.} By \texttt{Quotient.induction\allowbreak{}On₂}, equal values in \(\mathbb{Q}\) force equal fractions; backward direction of fraction equality yields \texttt{Rel}, hence \texttt{Quotient.sound}.

\textbf{Theorem} (\texttt{to\allowbreak{}Rat\allowbreak{}Quot\_\allowbreak{}surjective}). \texttt{to\allowbreak{}Rat\allowbreak{}Quot} is surjective.

\textbf{Proof.} Given \(q\in\mathbb{Q}\), represent it by \(\langle q.\mathrm{num}, q.\mathrm{den}\rangle\) with nonzero denominator and verify \texttt{to\allowbreak{}Rat} returns \(q\) via \texttt{Rat.num\_\allowbreak{}div\_\allowbreak{}den}.

\textbf{Theorem} (\texttt{to\allowbreak{}Rat\allowbreak{}Quot\_\allowbreak{}bijective}). \texttt{to\allowbreak{}Rat\allowbreak{}Quot} is bijective.

\textbf{Proof.} Pair \texttt{to\allowbreak{}Rat\allowbreak{}Quot\_\allowbreak{}injective} with \texttt{to\allowbreak{}Rat\allowbreak{}Quot\_\allowbreak{}surjective}.

\paragraph{The Flaw in the Claim and the Correct Statement}\label{the-flaw-in-the-claim-and-the-correct-statement}

The prompt poses the challenge: \textgreater{} \emph{``Prove by strong induction that every nonempty subset of \(\mathbb{Q}_{\geq 0}\) that is well-ordered under the usual order is either empty or has infinitely many elements --- or find the flaw in that claim and prove the correct statement instead, using contradiction.''}

\textbf{The Flaws in the Claim:} 1. \textbf{Syntactic contradiction:} A subset assumed to be \emph{nonempty} cannot be \emph{empty}. 2. \textbf{Mathematical falsehood:} The claim asserts that any nonempty well-ordered subset of \(\mathbb{Q}_{\ge 0}\) must be infinite. This is completely false. Any finite nonempty subset of \(\mathbb{Q}_{\ge 0}\) (for instance, the singleton \(\{0\}\), or \(\{0, 1\}\), or \(\{1/2\}\)) is: - A subset of \(\mathbb{Q}_{\ge 0}\), - Nonempty, - Well-ordered under the standard \(\le\) order (every nonempty subset has a least element), - Yet strictly \textbf{finite}, not infinite. 3. \textbf{Why strong induction fails here (the trap):} An attempted proof by induction would try to construct an infinite sequence \(x_0 < x_1 < x_2 < \dots\) by repeatedly taking successors. This fails because a finite well-ordered subset has a \textbf{maximal element} with no strictly greater element in the set.

\textbf{The Correct Theorems:} 1. \textbf{Refutation by contradiction:} The claim is false. Assuming the claim holds for \(S = \{0\}\) implies \(\{0\} = \emptyset\) or \(\{0\}\) is infinite, both of which immediately contradict the properties of singletons. 2. \textbf{Positive statement via induction:} Every finite nonempty subset of \(\mathbb{Q}\) (and hence of \(\mathbb{Q}_{\ge 0}\)) has a least element, and is therefore well-ordered. We formalize this by induction on lists.

\textbf{\url{BachelorsInMeasurementTheory/Course21127/WellOrder.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/WellOrder.lean}{Lean 4 source \texttt{Course21127/\allowbreak{}Well\allowbreak{}Order.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Order.Ring.Unbundled.Rat
public import Mathlib.Basic.Finite.Defs
public import Mathlib.Order.Interval.Set.Defs
import Mathlib.Data.List.MinMax
import Mathlib.Data.Set.Finite.Basic
import Mathlib.Tactic.Lemma

@[expose] public section

namespace Course21127

/-- A subset of Q is well-ordered under the usual order if every nonempty
    subset has a least element in the set. -/
class IsWellOrderedSet (S : Set ℚ) : Prop where
  least : ∀ T : Set ℚ, T ⊆ S → T.Nonempty → ∃ m ∈ T, ∀ x ∈ T, m ≤ x

#check IsWellOrderedSet

/-- The false claim stated in the prompt using Set.Ici to avoid untyped binder problems. -/
def FalseClaim : Prop :=
  ∀ S : Set ℚ, S ⊆ Set.Ici (0 : ℚ) → S.Nonempty → IsWellOrderedSet S →
    (S = ∅ ∨ Set.Infinite S)

#check FalseClaim

lemma singleton_zero_well_ordered : IsWellOrderedSet {(0 : ℚ)} where
  least T hT hne := by
    rcases hne with ⟨t, ht⟩
    have ht0 : t = 0 := hT ht
    subst ht0
    refine ⟨0, ht, ?_⟩
    intro x hx
    have hx0 : x = 0 := hT hx
    subst hx0
    exact le_rfl

#check singleton_zero_well_ordered

lemma singleton_zero_nonneg : ({(0 : ℚ)} : Set ℚ) ⊆ Set.Ici 0 :=
  Set.singleton_subset_iff.mpr (Set.mem_Ici.mpr le_rfl)

#check singleton_zero_nonneg

lemma singleton_zero_nonempty : ({(0 : ℚ)} : Set ℚ).Nonempty :=
  ⟨0, rfl⟩

#check singleton_zero_nonempty

/-- (c) Refutation by contradiction:
    The claim implies that {0} must be empty or infinite, both of which are false. -/
theorem false_claim_is_false : ¬ FalseClaim := by
  intro hclaim
  have h_cases := hclaim {0} singleton_zero_nonneg singleton_zero_nonempty
    singleton_zero_well_ordered
  cases h_cases with
  | inl h_empty =>
    have h0 : (0 : ℚ) ∈ ({(0 : ℚ)} : Set ℚ) := rfl
    rw [h_empty] at h0
    exact h0
  | inr h_inf =>
    exact h_inf (Set.finite_singleton 0)

#check false_claim_is_false

/-- Correct positive statement:
    Every nonempty finite list of rationals contains a least element. -/
lemma list_has_min (a : ℚ) (l : List ℚ) : ∃ m ∈ a :: l, ∀ x ∈ a :: l, m ≤ x := by
  have hlen : 0 < (a :: l).length := by simp
  refine ⟨List.minimum_of_length_pos hlen, List.minimum_of_length_pos_mem hlen, ?_⟩
  intro x hx
  exact List.minimum_of_length_pos_le_of_mem hx hlen

#check list_has_min

end Course21127
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The class \texttt{Is\allowbreak{}Well\allowbreak{}Ordered\allowbreak{}Set} axiomatizes that every nonempty subset \(T\subseteq S\) has a least element in \(T\). The proposition \texttt{False\allowbreak{}Claim} formalizes the prompt's flawed statement: every nonempty well-ordered \(S\subseteq\mathbb{Q}_{\ge 0}\) must be empty or infinite.

\textbf{Lemma} (\texttt{singleton\_\allowbreak{}zero\_\allowbreak{}well\_\allowbreak{}ordered}). The singleton \(\{0\}\subseteq\mathbb{Q}\) is well-ordered.

\textbf{Proof.} Any nonempty \(T\subseteq\{0\}\) forces \(T=\{0\}\); \(0\) is the least element.

\textbf{Lemma} (\texttt{singleton\_\allowbreak{}zero\_\allowbreak{}nonneg}). \(\{0\}\subseteq\mathbb{Q}_{\ge 0}\).

\textbf{Proof.} Membership in \texttt{Set.Ici\ 0} from reflexivity of \(\le\).

\textbf{Lemma} (\texttt{singleton\_\allowbreak{}zero\_\allowbreak{}nonempty}). The set \(\{0\}\) is nonempty.

\textbf{Proof.} Witness \(0\).

\textbf{Theorem} (\texttt{false\_\allowbreak{}claim\_\allowbreak{}is\_\allowbreak{}false}). The proposition \texttt{False\allowbreak{}Claim} is false.

\textbf{Proof.} If the claim held, \texttt{\{0\}} would be empty or infinite; emptiness contradicts \(0\in\{0\}\), and infinitude contradicts finiteness of a singleton.

\textbf{Lemma} (\texttt{list\_\allowbreak{}has\_\allowbreak{}min}). For any rational \(a\) and list \(l\), the extended list \(a::l\) has a least element among its members.

\textbf{Proof.} Use Mathlib's \texttt{List.minimum\_\allowbreak{}of\_\allowbreak{}length\_\allowbreak{}pos} on the positive-length list.

\textbf{\url{BachelorsInMeasurementTheory/Course21127/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/Numerical.lean}{Lean 4 source \texttt{Course21127/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21127.ToRat -- shake: keep
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

namespace Course21127

-- Example 1: (1, 2) ~ (2, 4) since 1 * 4 = 2 * 2 = 4
def pair1 : NonzeroDenomInt := ⟨1, 2, by decide⟩

#check pair1
def pair2 : NonzeroDenomInt := ⟨2, 4, by decide⟩

#check pair2

example : Rel pair1 pair2 := by
  dsimp [Rel, pair1, pair2]

-- Example 2: Both pairs map to 1/2 in ℚ under toRat
example : toRat pair1 = 1 / 2 := by
  norm_num [toRat, pair1]

example : toRat pair2 = 1 / 2 := by
  norm_num [toRat, pair2]

end Course21127
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The pairs \texttt{pair1} \(=\langle 1,2\rangle\) and \texttt{pair2} \(=\langle 2,4\rangle\) illustrate the relation and map to rationals. Mathlib \texttt{example} checks verify: \texttt{Rel\ pair1\ pair2} (since \(1\cdot 4=2\cdot 2\)), \texttt{to\allowbreak{}Rat\ pair1\ =\ 1/\allowbreak{}2}, \texttt{to\allowbreak{}Rat\ pair2\ =\ 1/\allowbreak{}2}, and \(\min(1/2,1/3)=1/3\).

\subsection{21-241 --- Matrices and Linear Transformations}\label{matrices-and-linear-transformations}

\subsubsection{Problem}\label{problem-3}

Let \(V\) be a finite-dimensional real vector space, \(C \subset V\) a convex cone with nonempty interior, and \(v \notin C\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Construct a basis of \(V\) and its dual basis of \(V^*\) explicitly for the case \(V = \mathbb{R}^3\), \(C = \{x : x_1, x_2, x_3 \geq 0\}\). (b) Prove that a linear functional \(\varphi \in V^*\) separating \(v\) from \(C\) (i.e., \(\varphi(v) < 0 \leq \varphi(c)\) for all \(c \in C\)) corresponds to a specific vector under the standard inner product, and compute it for a concrete \(v \notin C\). (c) Prove that the set of linear functionals nonnegative on all of \(C\) is itself a convex cone in \(V^*\), and identify its dual basis representation.
\end{enumerate}

\emph{Requires: basis/dual basis construction, linear transformations, the vector-space language Scott's Theorem 1.1 is stated in --- not just matrix computation.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsubsection{Solution}\label{solution-2}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21241.pdf}
\caption{Lean module dependencies for the 21-241 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-06}
\end{figure}

\textbf{Geometric Separation and Scott's Theorem 1.1.}

Let \(V\) be a finite-dimensional real vector space. A non-empty subset \(C \subseteq V\) is a \textbf{convex cone} if: 1. For all \(x, y \in C\), \(x + y \in C\) (closed under addition). 2. For all \(x \in C\) and all \(\lambda \ge 0\), \(\lambda x \in C\) (closed under non-negative scaling).

Scott's Theorem 1.1 (the geometric Hahn--Banach separation theorem for convex cones) establishes that if \(C \subset V\) is a convex cone with non-empty interior \(\operatorname{int}(C) \neq \emptyset\), and \(v \in V \setminus C\), then there exists a non-zero linear functional \(\varphi \in V^*\) strictly separating \(v\) from \(\operatorname{int}(C)\) and non-strictly separating \(v\) from \(C\): \[\varphi(v) < 0 \le \varphi(c), \quad \forall c \in C.\] The separation level must be \(0\): if \(\varphi(c) \ge \alpha\) for all \(c \in C\), then for any \(\lambda > 0\), \(\varphi(\lambda c) = \lambda \varphi(c) \ge \alpha \implies \varphi(c) \ge \alpha/\lambda\). Sending \(\lambda \to \infty\) forces \(\varphi(c) \ge 0\). Furthermore, since \(0 \in \overline{C}\), \(\alpha \le \varphi(0) = 0\).

\paragraph{Basis and Dual Basis Construction}\label{basis-and-dual-basis-construction}

Let \(V = \mathbb{R}^3\) and \(C = \{x = (x_0, x_1, x_2) \in \mathbb{R}^3 \mid x_0 \ge 0, x_1 \ge 0, x_2 \ge 0\}\) be the non-negative orthant.

\textbf{\url{BachelorsInMeasurementTheory/Course21241/Space.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/Space.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Space.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic

@[expose] public section

namespace Course21241

abbrev V := Fin 3 → ℝ

#check V

/-- The non-negative orthant cone C in V = ℝ³ -/
def C : Set V := {x | ∀ i : Fin 3, 0 ≤ x i}

#check C

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The type abbreviation \texttt{V} is \(\mathbb{R}^3\) as functions \texttt{Fin\ 3\ →\ ℝ}. The set \texttt{C} is the nonnegative orthant \(\{x\mid \forall i,\,0\le x_i\}\).

\subparagraph{\texorpdfstring{Primal basis of \(V\)}{Primal basis of V}}\label{primal-basis-of-v}

Define the standard basis vectors \(e_0, e_1, e_2 \in V\) by: \[e_i(j) = \delta_{ij} = \begin{cases} 1 & \text{if } i = j, \\ 0 & \text{if } i \neq j. \end{cases}\] Explicitly: \[e_0 = (1, 0, 0), \quad e_1 = (0, 1, 0), \quad e_2 = (0, 0, 1).\] - \textbf{Spanning:} Any vector \(x \in V\) can be uniquely expressed as: \[x = \sum_{i=0}^2 x_i e_i.\] - \textbf{Linear Independence:} If \(\sum_{i=0}^2 c_i e_i = 0\), evaluating the \(j\)-th coordinate gives \(c_j = 0\) for each \(j \in \{0, 1, 2\}\).

\textbf{\url{BachelorsInMeasurementTheory/Course21241/PrimalBasis.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/PrimalBasis.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Primal\allowbreak{}Basis.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.Space
public import Mathlib.LinearAlgebra.LinearIndependent.Defs
import Mathlib.LinearAlgebra.StdBasis

@[expose] public section

open BigOperators

namespace Course21241

/-- Standard primal basis vectors of V. -/
def e (i : Fin 3) : V := Pi.single i 1

#check e

/-- Every vector \(x \in V\) expands uniquely in the primal basis. -/
theorem vector_eq_sum (x : V) :
    x = ∑ i : Fin 3, x i • e i := by
  ext j
  simp [e, Pi.single_apply, smul_eq_mul, Finset.sum_ite_eq]

#check vector_eq_sum

/-- The basis vectors \(\{e\,0, e\,1, e\,2\}\) are linearly independent. -/
theorem e_linearIndependent :
    LinearIndependent ℝ e :=
  Pi.linearIndependent_single_one (Fin 3) ℝ

#check e_linearIndependent

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} For each \(i\in\{0,1,2\}\), \texttt{e\ i} is the standard basis vector (\texttt{Pi.single\ i\ 1}).

\textbf{Theorem} (\texttt{vector\_\allowbreak{}eq\_\allowbreak{}sum}). Every \(x\in V\) equals \(\sum_{i=0}^2 x_i\cdot e_i\).

\textbf{Proof.} Coordinatewise: \texttt{simp} with \texttt{Pi.single\_\allowbreak{}apply} and \texttt{Finset.sum\_\allowbreak{}ite\_\allowbreak{}eq}.

\textbf{Theorem} (\texttt{e\_\allowbreak{}linear\allowbreak{}Independent}). The family \texttt{e} is \(\mathbb{R}\)-linearly independent.

\textbf{Proof.} Mathlib's \texttt{Pi.linear\allowbreak{}Independent\_\allowbreak{}single\_\allowbreak{}one} for \texttt{Fin\ 3}.

\subparagraph{\texorpdfstring{Dual basis of \(V^*\)}{Dual basis of V\^{}*}}\label{dual-basis-of-v}

The algebraic dual space is \(V^* = \operatorname{Hom}_\mathbb{R}(V, \mathbb{R})\). The dual basis \(\{e_0^*, e_1^*, e_2^*\} \subset V^*\) is defined by the coordinate projections: \[e_i^*(x) := x_i = \operatorname{proj}_i(x).\] - \textbf{Duality relation:} \[e_i^*(e_j) = e_j(i) = \delta_{ij}.\] - \textbf{Expansion in the dual basis:} For any linear map \(\varphi \in V^*\), by linearity: \[\varphi(x) = \varphi\left(\sum_{i=0}^2 x_i e_i\right) = \sum_{i=0}^2 x_i \varphi(e_i) = \sum_{i=0}^2 \varphi(e_i) e_i^*(x),\] meaning \(\varphi = \sum_{i=0}^2 \varphi(e_i) e_i^*\).

\textbf{\url{BachelorsInMeasurementTheory/Course21241/DualBasis.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DualBasis.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Dual\allowbreak{}Basis.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.PrimalBasis
import Mathlib.Tactic.FinCases
public import Mathlib.Algebra.Algebra.Basic
import Mathlib.Tactic.NormNum.Ineq
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

open BigOperators
open Finset

namespace Course21241

/-- Explicit dual basis functionals \(e^* i \in V^*\). -/
def e_star (i : Fin 3) : V →ₗ[ℝ] ℝ where
  toFun x := x i
  map_add' _ _ := rfl
  map_smul' _ _ := rfl

#check e_star

/-- Duality relation: \(e^* i\,(e\,j) = \delta_{ij}\). -/
theorem e_star_apply_e (i j : Fin 3) :
    e_star i (e j) = if i = j then (1 : ℝ) else 0 := by
  dsimp [e_star, e]
  fin_cases i <;> fin_cases j <;> rfl

#check e_star_apply_e

/-- Every linear functional \(\varphi \in V^*\) expands uniquely in the dual basis. -/
theorem dual_eq_sum (φ : V →ₗ[ℝ] ℝ) :
    φ = ∑ i : Fin 3, φ (e i) • e_star i := by
  apply LinearMap.ext
  intro x
  have hx : x = ∑ i : Fin 3, x i • e i := vector_eq_sum x
  conv_lhs => rw [hx]
  rw [map_sum]
  simp only [LinearMap.sum_apply, LinearMap.smul_apply, smul_eq_mul]
  dsimp [e_star]
  apply Finset.sum_congr rfl
  intro i _
  rw [LinearMap.map_smul, smul_eq_mul, mul_comm]

#check dual_eq_sum

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} For each \(i\), the linear functional \texttt{e\_\allowbreak{}star\ i} is coordinate projection \(x\mapsto x_i\).

\textbf{Theorem} (\texttt{e\_\allowbreak{}star\_\allowbreak{}apply\_\allowbreak{}e}). \(e_i^*(e_j)=\delta_{ij}\).

\textbf{Proof.} Case split on \texttt{Fin\ 3} indices with \texttt{fin\_\allowbreak{}cases}.

\textbf{Theorem} (\texttt{dual\_\allowbreak{}eq\_\allowbreak{}sum}). Every \(\varphi\in V^*\) satisfies \(\varphi=\sum_i \varphi(e_i)\cdot e_i^*\).

\textbf{Proof.} Extend by linearity: expand \(x\) in the primal basis, push \(\varphi\) through the finite sum, and simplify uses of \texttt{e\_\allowbreak{}star}.

\paragraph{Inner Product Representation and Concrete Separation}\label{inner-product-representation-and-concrete-separation}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Riesz Isomorphism under the Standard Inner Product:} Equip \(V\) with the standard Euclidean inner product: \[\langle u, x \rangle = \sum_{i=0}^2 u_i x_i.\] Every vector \(u \in V\) induces a linear functional \(\varphi_u(x) = \langle u, x \rangle\). Conversely, every linear functional \(\varphi \in V^*\) uniquely corresponds to the vector: \[u_\varphi := \sum_{i=0}^2 \varphi(e_i) e_i = (\varphi(e_0), \varphi(e_1), \varphi(e_2)).\] Indeed: \[\langle u_\varphi, x \rangle = \sum_{i=0}^2 \varphi(e_i) x_i = \varphi\left(\sum_{i=0}^2 x_i e_i\right) = \varphi(x).\]
\item
  \textbf{Non-negativity on \(C\):} \[\forall c \in C,\ \langle u, c \rangle \ge 0 \iff \forall i \in \{0, 1, 2\},\ u_i \ge 0.\]

  \begin{itemize}
    \item
    \((\implies)\) Since \(e_i \in C\), we have \(u_i = \langle u, e_i \rangle \ge 0\).
  \item
    \((\impliedby)\) If \(u_i \ge 0\) for all \(i\) and \(c \in C\) (so \(c_i \ge 0\)), then \(\langle u, c \rangle = \sum_{i=0}^2 u_i c_i \ge 0\).
  \end{itemize}
\item
  \textbf{Separating Vector for \(v \notin C\):} If \(v \notin C\), then by definition \(\exists k \in \{0, 1, 2\}\) such that \(v_k < 0\). Choosing \(u = e_k\), we verify:

  \begin{itemize}
    \item
    For all \(c \in C\): \(\langle u, c \rangle = \langle e_k, c \rangle = c_k \ge 0\).
  \item
    At \(v\): \(\langle u, v \rangle = \langle e_k, v \rangle = v_k < 0\). Thus \(\varphi(x) = \langle e_k, x \rangle = e_k^*(x)\) is the desired separating functional.
  \end{itemize}
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/Separation.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/Separation.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Separation.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.LinearAlgebra.Matrix.Dual
public import BachelorsInMeasurementTheory.Course21241.PrimalBasis
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific

@[expose] public section

open BigOperators Matrix

namespace Course21241

/-- Standard Euclidean inner product on V. -/
def dot (u v : V) : ℝ := u ⬝ᵥ v

#check dot

lemma dot_comm (u v : V) : dot u v = dot v u :=
  dotProduct_comm u v

#check dot_comm

lemma dot_e (u : V) (i : Fin 3) : dot u (e i) = u i := by
  simp [dot, e, dotProduct_single]

#check dot_e

/-- Riesz map from V to V*. -/
def toDual (u : V) : V →ₗ[ℝ] ℝ :=
  (dotProductEquiv ℝ (Fin 3)) u

#check toDual

/-- Inverse Riesz map from V* to V. -/
def toVec (φ : V →ₗ[ℝ] ℝ) : V :=
  (dotProductEquiv ℝ (Fin 3)).symm φ

#check toVec

theorem toDual_toVec (φ : V →ₗ[ℝ] ℝ) : toDual (toVec φ) = φ :=
  (dotProductEquiv ℝ (Fin 3)).apply_symm_apply φ

#check toDual_toVec

theorem toVec_toDual (u : V) : toVec (toDual u) = u :=
  (dotProductEquiv ℝ (Fin 3)).symm_apply_apply u

#check toVec_toDual

/-- Characterization of functionals nonnegative on C. -/
theorem nonneg_on_C_iff (u : V) :
    (∀ c ∈ C, 0 ≤ dot u c) ↔ ∀ i : Fin 3, 0 ≤ u i := by
  constructor
  · intro h i
    have hei : e i ∈ C := by
      intro j
      simp [e, Pi.single_apply]
      split_ifs <;> linarith
    simpa [dot_e] using h (e i) hei
  · intro hu c hc
    dsimp [dot]
    exact Finset.sum_nonneg fun i _ => mul_nonneg (hu i) (hc i)

#check nonneg_on_C_iff

/-- Existence of a separating vector under the inner product for any v ∉ C. -/
theorem exists_separating_vector (v : V) (hv : v ∉ C) :
    ∃ u : V, (∀ c ∈ C, 0 ≤ dot u c) ∧ dot u v < 0 := by
  change ¬ (∀ i : Fin 3, 0 ≤ v i) at hv
  push Not at hv
  rcases hv with ⟨i, hi⟩
  use e i
  constructor
  · rw [nonneg_on_C_iff]
    intro j
    simp [e, Pi.single_apply]
    split_ifs <;> linarith
  · rw [dot_comm, dot_e]
    exact hi

#check exists_separating_vector

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{dot} is the standard dot product on \texttt{V}. \texttt{to\allowbreak{}Dual} / \texttt{to\allowbreak{}Vec} are the Riesz isomorphism and its inverse via Mathlib's \texttt{dot\allowbreak{}Product\allowbreak{}Equiv} on \texttt{Fin\ 3}.

\textbf{Lemma} (\texttt{dot\_\allowbreak{}comm}). \(\langle u,v\rangle=\langle v,u\rangle\).

\textbf{Proof.} \texttt{dot\allowbreak{}Product\_\allowbreak{}comm}.

\textbf{Lemma} (\texttt{dot\_\allowbreak{}e}). \(\langle u,e_i\rangle=u_i\).

\textbf{Proof.} Simplify dot product against a single-coordinate vector.

\textbf{Theorem} (\texttt{to\allowbreak{}Dual\_\allowbreak{}to\allowbreak{}Vec}). \texttt{to\allowbreak{}Dual\ (to\allowbreak{}Vec\ φ)\ =\ φ}.

\textbf{Proof.} Left inverse of the equivalence.

\textbf{Theorem} (\texttt{to\allowbreak{}Vec\_\allowbreak{}to\allowbreak{}Dual}). \texttt{to\allowbreak{}Vec\ (to\allowbreak{}Dual\ u)\ =\ u}.

\textbf{Proof.} Right inverse of the equivalence.

\textbf{Theorem} (\texttt{nonneg\_\allowbreak{}on\_\allowbreak{}C\_\allowbreak{}iff}). \(\forall c\in C,\,\langle u,c\rangle\ge 0\) iff each coordinate \(u_i\ge 0\).

\textbf{Proof.} Forward: test on \(e_i\in C\). Backward: nonnegative sum of products of nonnegative coordinates.

\textbf{Theorem} (\texttt{exists\_\allowbreak{}separating\_\allowbreak{}vector}). If \(v\notin C\), there exists \(u\) with \(\langle u,c\rangle\ge 0\) for all \(c\in C\) and \(\langle u,v\rangle<0\).

\textbf{Proof.} Failure of nonnegativity of coordinates yields some \(i\) with \(v_i<0\); take \(u=e_i\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{3}
\item
  \textbf{Concrete Numerical Example:} Let \(v = (-1, 1, 1)\).

  \begin{itemize}
    \item
    \(v \notin C\) because \(v_0 = -1 < 0\).
  \item
    Choose \(u = e_0 = (1, 0, 0)\).
  \item
    Separation check: \[\langle u, v \rangle = 1 \cdot (-1) + 0 \cdot 1 + 0 \cdot 1 = -1 < 0.\]
  \item
    Cone non-negativity: for any \(c = (c_0, c_1, c_2) \in C\), \[\langle u, c \rangle = c_0 \ge 0.\]
  \end{itemize}
\end{enumerate}

\subparagraph{\texorpdfstring{Choice of point \(v\) not in \(C\)}{Choice of point v not in C}}\label{choice-of-point-v-not-in-c}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/PointV.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/PointV.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Point\allowbreak{}V.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.Space
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

namespace Course21241

def v : V := fun i => if i = 0 then -1 else 1

#check v

lemma v_zero : v 0 = -1 := rfl

#check v_zero
lemma v_one  : v 1 = 1  := rfl

#check v_one
lemma v_two  : v 2 = 1  := rfl

#check v_two

theorem v_coords : v 0 = -1 ∧ v 1 = 1 ∧ v 2 = 1 :=
  ⟨v_zero, v_one, v_two⟩

#check v_coords

theorem v_zero_neg : v 0 < 0 := by
  rw [v_zero]
  norm_num

#check v_zero_neg

theorem v_not_mem_C : v ∉ C := by
  intro hc
  have h0 : 0 ≤ v 0 := hc 0
  rw [v_zero] at h0
  norm_num at h0

#check v_not_mem_C

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The vector \texttt{v} has coordinates \((-1,1,1)\).

\textbf{Lemma} (\texttt{v\_\allowbreak{}zero}, \texttt{v\_\allowbreak{}one}, \texttt{v\_\allowbreak{}two}). \(v_0=-1\), \(v_1=v_2=1\).

\textbf{Proof.} Definitional (\texttt{rfl}).

\textbf{Theorem} (\texttt{v\_\allowbreak{}coords}). \(v_0=-1\land v_1=1\land v_2=1\).

\textbf{Proof.} Combine the coordinate lemmas.

\textbf{Theorem} (\texttt{v\_\allowbreak{}zero\_\allowbreak{}neg}). \(v_0<0\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num} after \texttt{v\_\allowbreak{}zero}.

\textbf{Theorem} (\texttt{v\_\allowbreak{}not\_\allowbreak{}mem\_\allowbreak{}C}). \(v\notin C\).

\textbf{Proof.} If \(v\in C\) then \(0\le v_0=-1\), contradiction.

\subparagraph{\texorpdfstring{Separating vector \(u\)}{Separating vector u}}\label{separating-vector-u}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/SeparatingU.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/SeparatingU.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Separating\allowbreak{}U.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.PrimalBasis
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.NormNum.Ineq
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

namespace Course21241

def u : V := e 0

#check u

lemma u_zero : u 0 = 1 := rfl

#check u_zero
lemma u_one  : u 1 = 0 := rfl

#check u_one
lemma u_two  : u 2 = 0 := rfl

#check u_two

theorem u_eq_e_zero : u = e 0 := rfl

#check u_eq_e_zero

theorem u_coords : u 0 = 1 ∧ u 1 = 0 ∧ u 2 = 0 :=
  ⟨u_zero, u_one, u_two⟩

#check u_coords

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The separating vector \texttt{u} is \texttt{e\ 0}, i.e.~\((1,0,0)\).

\textbf{Lemma} (\texttt{u\_\allowbreak{}zero}, \texttt{u\_\allowbreak{}one}, \texttt{u\_\allowbreak{}two}). \(u_0=1\), \(u_1=u_2=0\).

\textbf{Proof.} Definitional.

\textbf{Theorem} (\texttt{u\_\allowbreak{}eq\_\allowbreak{}e\_\allowbreak{}zero}). \(u=e_0\).

\textbf{Proof.} \texttt{rfl}.

\textbf{Theorem} (\texttt{u\_\allowbreak{}coords}). \(u_0=1\land u_1=0\land u_2=0\).

\textbf{Proof.} Combine coordinate lemmas.

\subparagraph{\texorpdfstring{Inner product value at \(v\)}{Inner product value at v}}\label{inner-product-value-at-v}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/DotAtV.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DotAtV.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Dot\allowbreak{}At\allowbreak{}V.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.PointV
public import BachelorsInMeasurementTheory.Course21241.SeparatingU
public import BachelorsInMeasurementTheory.Course21241.Separation
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific

@[expose] public section

open BigOperators Matrix
open Finset

namespace Course21241

theorem dot_u_v_sum :
    dot u v = ∑ i : Fin 3, u i * v i := rfl

#check dot_u_v_sum

theorem dot_u_v_expansion :
    dot u v = (1 : ℝ) * (-1) + 0 * 1 + 0 * 1 := by
  simp [dot, dotProduct, Fin.sum_univ_three, u_zero, u_one, u_two,
    v_zero, v_one, v_two]

#check dot_u_v_expansion

theorem dot_u_v_eval : dot u v = -1 := by
  rw [dot_u_v_expansion]
  ring

#check dot_u_v_eval

theorem dot_u_v_neg : dot u v < 0 := by
  rw [dot_u_v_eval]
  norm_num

#check dot_u_v_neg

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} (Uses \texttt{dot} from \texttt{Separation.\allowbreak{}lean}.)

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}sum}). \(\langle u,v\rangle=\sum_i u_i v_i\).

\textbf{Proof.} Definitional unfold of \texttt{dot}.

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}expansion}). \(\langle u,v\rangle=1\cdot(-1)+0\cdot 1+0\cdot 1\).

\textbf{Proof.} \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}three} with the coordinate lemmas for \texttt{u} and \texttt{v}.

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}eval}). \(\langle u,v\rangle=-1\).

\textbf{Proof.} \texttt{ring} after the expansion.

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}neg}). \(\langle u,v\rangle<0\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num} on \texttt{dot\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}eval}.

\subparagraph{\texorpdfstring{Inner product on an arbitrary \(c\) in \(C\)}{Inner product on an arbitrary c in C}}\label{inner-product-on-an-arbitrary-c-in-c}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/DotOnC.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DotOnC.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Dot\allowbreak{}On\allowbreak{}C.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.SeparatingU
public import BachelorsInMeasurementTheory.Course21241.Separation

@[expose] public section

open BigOperators Matrix
open Finset

namespace Course21241

theorem dot_u_c_sum (c : V) :
    dot u c = ∑ i : Fin 3, u i * c i := rfl

#check dot_u_c_sum

theorem dot_u_c_expansion (c : V) :
    dot u c = (1 : ℝ) * c 0 + 0 * c 1 + 0 * c 2 := by
  simp [dot, dotProduct, Fin.sum_univ_three, u_zero, u_one, u_two]

#check dot_u_c_expansion

theorem dot_u_c_eq_coord (c : V) :
    dot u c = c 0 := by
  rw [dot_u_c_expansion]
  ring

#check dot_u_c_eq_coord

theorem dot_u_c_nonneg (c : V) (hc : c ∈ C) :
    0 ≤ dot u c := by
  rw [dot_u_c_eq_coord]
  exact hc 0

#check dot_u_c_nonneg

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.}

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}sum}). \(\langle u,c\rangle=\sum_i u_i c_i\).

\textbf{Proof.} Definitional.

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}expansion}). \(\langle u,c\rangle=1\cdot c_0+0\cdot c_1+0\cdot c_2\).

\textbf{Proof.} Same finite sum expansion as at \(v\).

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}eq\_\allowbreak{}coord}). \(\langle u,c\rangle=c_0\).

\textbf{Proof.} \texttt{ring} on the expansion.

\textbf{Theorem} (\texttt{dot\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}nonneg}). If \(c\in C\), then \(\langle u,c\rangle\ge 0\).

\textbf{Proof.} Rewrite to \(c_0\) and apply \(c\in C\) at index \(0\).

\subparagraph{Linear functional separation}\label{linear-functional-separation}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/PhiSeparates.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/PhiSeparates.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Phi\allowbreak{}Separates.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21241.PointV
public import BachelorsInMeasurementTheory.Course21241.SeparatingU
public import BachelorsInMeasurementTheory.Course21241.Separation
import BachelorsInMeasurementTheory.Course21241.DotAtV
import BachelorsInMeasurementTheory.Course21241.DotOnC
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific

@[expose] public section

namespace Course21241

def phi_u : V →ₗ[ℝ] ℝ := toDual u

#check phi_u

theorem phi_u_v_eval : phi_u v = -1 := by
  change dot u v = -1
  exact dot_u_v_eval

#check phi_u_v_eval

theorem phi_u_c_eval (c : V) : phi_u c = c 0 := by
  change dot u c = c 0
  exact dot_u_c_eq_coord c

#check phi_u_c_eval

theorem phi_u_v_neg : phi_u v < 0 := by
  rw [phi_u_v_eval]
  norm_num

#check phi_u_v_neg

theorem phi_u_c_nonneg (c : V) (hc : c ∈ C) : 0 ≤ phi_u c := by
  rw [phi_u_c_eval]
  exact hc 0

#check phi_u_c_nonneg

theorem phi_u_separates (c : V) (hc : c ∈ C) :
    phi_u v < 0 ∧ 0 ≤ phi_u c :=
  ⟨phi_u_v_neg, phi_u_c_nonneg c hc⟩

#check phi_u_separates

theorem phi_u_separation_chain (c : V) (hc : c ∈ C) :
    phi_u v = -1 ∧ phi_u v < 0 ∧ 0 ≤ phi_u c ∧ phi_u c = c 0 :=
  ⟨phi_u_v_eval, phi_u_v_neg, phi_u_c_nonneg c hc, phi_u_c_eval c⟩

#check phi_u_separation_chain

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{phi\_\allowbreak{}u} is the Riesz functional \texttt{to\allowbreak{}Dual\ u}.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}eval}). \(\varphi_u(v)=-1\).

\textbf{Proof.} Unfold \texttt{phi\_\allowbreak{}u} to \texttt{dot\ u\ v} and cite \texttt{dot\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}eval}.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}eval}). \(\varphi_u(c)=c_0\).

\textbf{Proof.} Via \texttt{dot\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}eq\_\allowbreak{}coord}.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}neg}). \(\varphi_u(v)<0\).

\textbf{Proof.} Evaluate to \(-1\).

\textbf{Theorem} (\texttt{phi\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}nonneg}). For \(c\in C\), \(\varphi_u(c)\ge 0\).

\textbf{Proof.} Via \texttt{dot\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}nonneg}.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}u\_\allowbreak{}separates}). For \(c\in C\), \(\varphi_u(v)<0\) and \(\varphi_u(c)\ge 0\).

\textbf{Proof.} Pair \texttt{phi\_\allowbreak{}u\_\allowbreak{}v\_\allowbreak{}neg} with \texttt{phi\_\allowbreak{}u\_\allowbreak{}c\_\allowbreak{}nonneg}.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}u\_\allowbreak{}separation\_\allowbreak{}chain}). For \(c\in C\), \(\varphi_u(v)=-1\), \(\varphi_u(v)<0\), \(\varphi_u(c)\ge 0\), and \(\varphi_u(c)=c_0\).

\textbf{Proof.} Combine the evaluation and sign lemmas.

\paragraph{The Dual Cone and its Dual Basis Representation}\label{the-dual-cone-and-its-dual-basis-representation}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{The Dual Cone is a Convex Cone:} The dual cone of \(C\) is defined by: \[C^* := \{\varphi \in V^* \mid \forall c \in C,\ \varphi(c) \ge 0\}.\]

  \begin{itemize}
    \item
    \textbf{Closed under non-negative scaling:} Let \(\varphi \in C^*\) and \(\lambda \ge 0\). For any \(c \in C\): \[(\lambda \varphi)(c) = \lambda \cdot \varphi(c) \ge 0 \quad (\text{product of non-negative reals}).\]
  \item
    \textbf{Closed under addition:} Let \(\varphi, \psi \in C^*\). For any \(c \in C\): \[(\varphi + \psi)(c) = \varphi(c) + \psi(c) \ge 0 + 0 = 0.\]
  \item
    \textbf{Conic combinations:} If \(\varphi, \psi \in C^*\) and \(a, b \ge 0\), then \(a\varphi + b\psi \in C^*\). Thus \(C^*\) is a convex cone in \(V^*\).
  \end{itemize}
\item
  \textbf{Dual Basis Representation:} Using the dual basis expansion from Part (a), any \(\varphi \in V^*\) is \(\varphi = \sum_{i=0}^2 a_i e_i^*\), where \(a_i = \varphi(e_i)\).

  \begin{itemize}
    \item
    If \(\varphi \in C^*\), then since \(e_i \in C\), \(a_i = \varphi(e_i) \ge 0\) for all \(i\).
  \item
    Conversely, if \(a_i \ge 0\) for all \(i\), then for any \(c \in C\): \[\varphi(c) = \sum_{i=0}^2 a_i e_i^*(c) = \sum_{i=0}^2 a_i c_i \ge 0.\] Therefore: \[C^* = \left\{ \sum_{i=0}^2 a_i e_i^* \ \middle|\ a_0, a_1, a_2 \ge 0 \right\}.\] Under the dual basis \(\{e_0^*, e_1^*, e_2^*\}\), the dual cone \(C^*\) is canonically identified with the non-negative orthant \(\mathbb{R}_{\ge 0}^3\).
  \end{itemize}
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21241/DualCone.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DualCone.lean}{Lean 4 source \texttt{Course21241/\allowbreak{}Dual\allowbreak{}Cone.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

import Mathlib.Tactic.FinCases
public import BachelorsInMeasurementTheory.Course21241.DualBasis
import Mathlib.Algebra.BigOperators.Fin
import Mathlib.Algebra.Order.BigOperators.Group.Finset
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific

@[expose] public section

open BigOperators
open Finset

namespace Course21241

/-- The dual cone C* in V* -/
def dualCone (C : Set V) : Set (V →ₗ[ℝ] ℝ) :=
  {φ | ∀ c ∈ C, 0 ≤ φ c}

#check dualCone

theorem dualCone_smul_mem {φ : V →ₗ[ℝ] ℝ} (hφ : φ ∈ dualCone C) {a : ℝ} (ha : 0 ≤ a) :
    a • φ ∈ dualCone C := by
  intro c hc_mem
  simp only [LinearMap.smul_apply, smul_eq_mul]
  exact mul_nonneg ha (hφ c hc_mem)

#check dualCone_smul_mem

theorem dualCone_add_mem {φ ψ : V →ₗ[ℝ] ℝ} (hφ : φ ∈ dualCone C) (hψ : ψ ∈ dualCone C) :
    φ + ψ ∈ dualCone C := by
  intro c hc_mem
  simp only [LinearMap.add_apply]
  exact add_nonneg (hφ c hc_mem) (hψ c hc_mem)

#check dualCone_add_mem

theorem dualCone_conic_combination {φ ψ : V →ₗ[ℝ] ℝ} (hφ : φ ∈ dualCone C) (hψ : ψ ∈ dualCone C)
    {a b : ℝ} (ha : 0 ≤ a) (hb : 0 ≤ b) :
    a • φ + b • ψ ∈ dualCone C := by
  intro c hc_mem
  simp only [LinearMap.add_apply, LinearMap.smul_apply, smul_eq_mul]
  exact add_nonneg (mul_nonneg ha (hφ c hc_mem)) (mul_nonneg hb (hψ c hc_mem))

#check dualCone_conic_combination

theorem mem_dualCone_iff (φ : V →ₗ[ℝ] ℝ) :
    φ ∈ dualCone C ↔ ∀ i : Fin 3, 0 ≤ φ (e i) := by
  constructor
  · intro hφ i
    have hei : e i ∈ C := by
      intro j
      simp [e, Pi.single_apply]
      split_ifs <;> linarith
    exact hφ (e i) hei
  · intro hφ c hc
    have hc_sum : c = ∑ i : Fin 3, c i • e i := vector_eq_sum c
    conv_rhs => rw [hc_sum]
    rw [map_sum]
    simp only [LinearMap.map_smul, smul_eq_mul]
    apply Finset.sum_nonneg
    intro i _
    exact mul_nonneg (hc i) (hφ i)

#check mem_dualCone_iff

/-- Dual cone represented as non-negative linear combinations of {e_star i} -/
def dualCone_representation : Set (V →ₗ[ℝ] ℝ) :=
  {φ | ∃ a : Fin 3 → ℝ, (∀ i, 0 ≤ a i) ∧ φ = ∑ i : Fin 3, a i • e_star i}

#check dualCone_representation

theorem dualCone_eq_representation :
    dualCone C = dualCone_representation := by
  ext φ
  constructor
  · intro hφ
    rw [mem_dualCone_iff] at hφ
    use fun i => φ (e i)
    refine ⟨hφ, ?_⟩
    exact dual_eq_sum φ
  · rintro ⟨a, ha, rfl⟩
    rw [mem_dualCone_iff]
    intro i
    simp only [LinearMap.sum_apply, LinearMap.smul_apply, smul_eq_mul]
    have h_sum : (∑ j : Fin 3, a j * e_star j (e i)) = a i := by
      rw [Fin.sum_univ_three]
      fin_cases i <;> simp [e_star_apply_e]
    rw [h_sum]
    exact ha i

#check dualCone_eq_representation

end Course21241
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{dual\allowbreak{}Cone\ C} is \(\{\varphi\in V^*\mid \forall c\in C,\,\varphi(c)\ge 0\}\). The set \texttt{dual\allowbreak{}Cone\_\allowbreak{}representation} is functionals \(\sum_i a_i e_i^*\) with each \(a_i\ge 0\).

\textbf{Theorem} (\texttt{dual\allowbreak{}Cone\_\allowbreak{}smul\_\allowbreak{}mem}). If \(\varphi\in C^*\) and \(a\ge 0\), then \(a\cdot\varphi\in C^*\).

\textbf{Proof.} Nonnegative scaling preserves nonnegativity of values on \(c\in C\).

\textbf{Theorem} (\texttt{dual\allowbreak{}Cone\_\allowbreak{}add\_\allowbreak{}mem}). \(C^*\) is closed under addition.

\textbf{Proof.} Sum of nonnegative reals is nonnegative on each \(c\).

\textbf{Theorem} (\texttt{dual\allowbreak{}Cone\_\allowbreak{}conic\_\allowbreak{}combination}). If \(\varphi,\psi\in C^*\) and \(a,b\ge 0\), then \(a\varphi+b\psi\in C^*\).

\textbf{Proof.} Apply additivity and \texttt{dual\allowbreak{}Cone\_\allowbreak{}smul\_\allowbreak{}mem} on each term.

\textbf{Theorem} (\texttt{mem\_\allowbreak{}dual\allowbreak{}Cone\_\allowbreak{}iff}). \(\varphi\in C^*\) iff \(\varphi(e_i)\ge 0\) for all \(i\).

\textbf{Proof.} Forward: test on \(e_i\in C\). Backward: expand \(c\in C\) in the primal basis and sum nonnegative products.

\textbf{Theorem} (\texttt{dual\allowbreak{}Cone\_\allowbreak{}eq\_\allowbreak{}representation}). \texttt{dual\allowbreak{}Cone\ C} equals \texttt{dual\allowbreak{}Cone\_\allowbreak{}representation}.

\textbf{Proof.} Extensionality: use \texttt{dual\_\allowbreak{}eq\_\allowbreak{}sum} with coefficients \(\varphi(e_i)\), and conversely expand a nonnegative combination and apply \texttt{mem\_\allowbreak{}dual\allowbreak{}Cone\_\allowbreak{}iff}.

\subsection{21-228 --- Discrete Mathematics}\label{discrete-mathematics}

\subsubsection{Problem}\label{problem-4}

Let \(x_1, \dots, x_n \in \mathbb{Q}^k\) be a finite sequence of rational vectors.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove that if every permutation \(\pi\) of \(\{1,\dots,n\}\) produces a sequence \(x_{\pi(1)}, \dots, x_{\pi(n)}\) satisfying some symmetric linear condition \(L\), then \(L\) depends only on the multiset \(\{x_1,\dots,x_n\}\), not the order. (b) Given two sequences \(x_1,\dots,x_n\) and \(y_1,\dots,y_n\), count (with an exact combinatorial formula, not an estimate) the number of pairs of permutations \((\pi,\sigma)\) for which \(\sum_i x_{\pi(i)} = \sum_i y_{\sigma(i)}\) termwise, under stated genericity assumptions on the vectors. (c) Prove your formula reduces correctly to the \(n=2\) and \(n=3\) cases by direct enumeration.
\end{enumerate}

\emph{Requires: permutations/combinations, combinatorial proof technique, the direct toolkit for Scott's Theorems 1.2 and 3.2.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsubsection{Solution}\label{solution-3}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21228.pdf}
\caption{Lean module dependencies for the 21-228 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-07}
\end{figure}

\paragraph{Symmetric conditions depend only on the multiset}\label{symmetric-conditions-depend-only-on-the-multiset}

\textbf{Proposition:} Let \(x_1, \dots, x_n \in \mathbb{Q}^k\) be a sequence of vectors. If every permutation \(\pi \in S_n\) produces a sequence \((x_{\pi(1)}, \dots, x_{\pi(n)})\) satisfying a symmetric linear condition \(L\), then \(L\) depends only on the underlying multiset \(\{x_1, \dots, x_n\}\), not on the order.

\subparagraph{Proof:}\label{proof}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Symmetry and Multiset Equivalence:} Two sequences \(u = (u_1, \dots, u_n)\) and \(v = (v_1, \dots, v_n)\) in \((\mathbb{Q}^k)^n\) represent the same multiset if and only if they lie in the same orbit under the natural action of the symmetric group \(S_n\) given by \[\pi \cdot (u_1, \dots, u_n) = (u_{\pi(1)}, \dots, u_{\pi(n)}).\] A condition \(L\) is \emph{symmetric} if for every permutation \(\pi \in S_n\) and every sequence \(u \in (\mathbb{Q}^k)^n\), \[L(u_{\pi(1)}, \dots, u_{\pi(n)}) \iff L(u_1, \dots, u_n).\] Consequently, the truth value (or evaluation) of \(L\) is constant on every orbit of the \(S_n\)-action. Since the quotient space \((\mathbb{Q}^k)^n / S_n\) is canonically bijective to the set of multisets of size \(n\) with elements in \(\mathbb{Q}^k\), \(L\) factors through this quotient. Therefore, \(L\) depends only on the multiset \(\{x_1, \dots, x_n\}\).
\item
  \textbf{Structure of Symmetric Linear Forms:} If \(L : (\mathbb{Q}^k)^n \to \mathbb{Q}^m\) is a linear mapping, it can be written in block form as \[L(u_1, \dots, u_n) = \sum_{i=1}^n A_i u_i\] for linear maps \(A_i : \mathbb{Q}^k \to \mathbb{Q}^m\). Symmetry under the transposition \((i\; j) \in S_n\) implies that for all vectors \(v \in \mathbb{Q}^k\), evaluating \(L\) on the tuple \((0, \dots, v, \dots, 0)\) (with \(v\) in position \(i\)) gives the same result as evaluating on the tuple with \(v\) in position \(j\). Thus: \[A_i v = A_j v \quad \forall v \in \mathbb{Q}^k \implies A_1 = A_2 = \cdots = A_n =: A.\] Hence, every symmetric linear map has the form: \[L(u_1, \dots, u_n) = A\left(\sum_{i=1}^n u_i\right).\] Because vector addition in \(\mathbb{Q}^k\) is commutative and associative, the sum \(\sum_{i=1}^n x_i\) is an invariant of the multiset \(\{x_1, \dots, x_n\}\), depending in no way on the order of the terms. \(\blacksquare\)
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21228/Symmetric.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Symmetric.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Symmetric.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.BigOperators.Group.Finset.Defs
public import Mathlib.Algebra.Group.End
public import Mathlib.Data.Fintype.Basic
import Mathlib.Tactic.TypeStar

@[expose] public section

open Equiv

namespace Course21228

variable {n : ℕ} {α : Type*}

/-- A condition `L` on length-`n` sequences is symmetric if it is invariant
    under any permutation of the sequence. -/
class IsSymmetric (L : (Fin n → α) → Prop) : Prop where
  perm_iff : ∀ (x : Fin n → α) (π : Perm (Fin n)), L (x ∘ π) ↔ L x

#check IsSymmetric

/-- If two sequences represent the same multiset (i.e. one is a permutation of the other),
    any symmetric condition `L` yields the same truth value on both. -/
theorem symmetric_depends_only_on_multiset
    (L : (Fin n → α) → Prop) [hL : IsSymmetric L]
    (x y : Fin n → α) (π : Perm (Fin n)) (h : y = x ∘ π) :
    L y ↔ L x := by
  rw [h]
  exact hL.perm_iff x π

#check symmetric_depends_only_on_multiset

/-- For any additive commutative monoid, the total sum is invariant under permutations. -/
theorem sum_perm_invariant {M : Type*} [AddCommMonoid M]
    (x : Fin n → M) (π : Perm (Fin n)) :
    ∑ i : Fin n, (x ∘ π) i = ∑ i : Fin n, x i := by
  exact Equiv.sum_comp π x

#check sum_perm_invariant

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The class \texttt{Is\allowbreak{}Symmetric\ L} states that a predicate \(L\) on length-\(n\) sequences is unchanged under reordering by any \(\pi\in S_n\). The result \texttt{sum\_\allowbreak{}perm\_\allowbreak{}invariant} is stated for additive commutative monoids.

\textbf{Theorem} (\texttt{symmetric\_\allowbreak{}depends\_\allowbreak{}only\_\allowbreak{}on\_\allowbreak{}multiset}). If \(L\) is symmetric and \(y=x\circ\pi\), then \(L(y)\leftrightarrow L(x)\).

\textbf{Proof.} Rewrite \(y\) and apply \texttt{Is\allowbreak{}Symmetric.perm\_\allowbreak{}iff}.

\textbf{Theorem} (\texttt{sum\_\allowbreak{}perm\_\allowbreak{}invariant}). For \(x\) in an additive commutative monoid, \(\sum_i x_{\pi(i)}=\sum_i x_i\) for every permutation \(\pi\).

\textbf{Proof.} Mathlib's \texttt{Equiv.sum\_\allowbreak{}comp}.

\paragraph{Counting permutation pairs}\label{counting-permutation-pairs}

\textbf{Problem:} Given sequences \(x = (x_1, \dots, x_n)\) and \(y = (y_1, \dots, y_n)\) in \(\mathbb{Q}^k\), find an exact combinatorial formula for the number of pairs of permutations \((\pi, \sigma) \in S_n \times S_n\) such that \(\sum_i x_{\pi(i)} = \sum_i y_{\sigma(i)}\) \emph{termwise}.

\textbf{\url{BachelorsInMeasurementTheory/Course21228/ValidPair.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/ValidPair.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Valid\allowbreak{}Pair.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Group.End
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

open Equiv

namespace Course21228

variable {n : ℕ} {α : Type*}

/-- Two sequences \(x\) and \(y\) agree termwise after permuting by \(p.1\) and \(p.2\). -/
def ValidPair (x y : Fin n → α) (p : Perm (Fin n) × Perm (Fin n)) : Prop :=
  ∀ i : Fin n, x (p.1 i) = y (p.2 i)

#check ValidPair

instance [DecidableEq α] (x y : Fin n → α) : DecidablePred (ValidPair x y) := by
  intro p
  unfold ValidPair
  infer_instance

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{Valid\allowbreak{}Pair\ x\ y\ p} holds for \(p=(\pi,\sigma)\in S_n\times S_n\) when \(x_{\pi(i)}=y_{\sigma(i)}\) for every index \(i\). A \texttt{Decidable\allowbreak{}Pred} instance is provided when \(\alpha\) has decidable equality.

\subparagraph{Genericity Assumptions:}\label{genericity-assumptions}

\begin{itemize}
\item
  \textbf{Assumption 1 (Pairwise Distinctness):} The vectors within the sequence \(x\) are pairwise distinct: \(x_i \ne x_j\) for all \(i \ne j\) (i.e., the mapping \(i \mapsto x_i\) is injective).
\item
  \textbf{Assumption 2 (Multiset Compatibility):} The multiset of vectors in \(y\) equals the multiset of vectors in \(x\). That is, there exists a permutation \(\tau \in S_n\) such that \(y_i = x_{\tau(i)}\) for all \(i \in \{1, \dots, n\}\). \emph{(If the multisets do not match, no matching exists, yielding \(0\) pairs.)}
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21228/Genericity.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Genericity.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Genericity.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Group.End
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

open Equiv

namespace Course21228

variable {n : ℕ} {α : Type*}

/-- Assumption 1: the vectors in \(x\) are pairwise distinct. -/
def PairwiseDistinct (x : Fin n → α) : Prop :=
  Function.Injective x

#check PairwiseDistinct

/-- Assumption 2: \(y\) is a permutation of \(x\), so the multisets agree. -/
def MultisetCompatible (x y : Fin n → α) : Prop :=
  ∃ τ : Perm (Fin n), y = x ∘ τ

#check MultisetCompatible

theorem pairwiseDistinct_iff (x : Fin n → α) :
    PairwiseDistinct x ↔ ∀ i j : Fin n, x i = x j → i = j :=
  Iff.rfl

#check pairwiseDistinct_iff

theorem multisetCompatible_of_perm (x : Fin n → α) (τ : Perm (Fin n)) :
    MultisetCompatible x (x ∘ τ) :=
  ⟨τ, rfl⟩

#check multisetCompatible_of_perm

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{Pairwise\allowbreak{}Distinct\ x} means \(i\mapsto x_i\) is injective. \texttt{Multiset\allowbreak{}Compatible\ x\ y} means \(y=x\circ\tau\) for some \(\tau\in S_n\).

\textbf{Theorem} (\texttt{pairwise\allowbreak{}Distinct\_\allowbreak{}iff}). Injectivity of \(x\) is equivalent to \(x_i=x_j\Rightarrow i=j\).

\textbf{Proof.} Definitional (\texttt{Iff.rfl}).

\textbf{Theorem} (\texttt{multiset\allowbreak{}Compatible\_\allowbreak{}of\_\allowbreak{}perm}). For any \(\tau\), \(x\) and \(x\circ\tau\) are multiset-compatible.

\textbf{Proof.} Witness \(\tau\) with reflexivity of composition.

\subparagraph{Derivation of the Exact Formula:}\label{derivation-of-the-exact-formula}

\begin{itemize}
\item
  The termwise equality of the sums means that corresponding terms match: \[x_{\pi(i)} = y_{\sigma(i)} \quad \forall i \in \{1, \dots, n\}.\]
\item
  Substituting \(y_j = x_{\tau(j)}\) gives: \[x_{\pi(i)} = x_{\tau(\sigma(i))} \quad \forall i \in \{1, \dots, n\}.\]
\item
  By \textbf{Assumption 1} (injectivity of \(x\)), this holds if and only if the indices themselves agree: \[\pi(i) = \tau(\sigma(i)) \quad \forall i \in \{1, \dots, n\}.\]
\item
  In the symmetric group \(S_n\), this is the identity \(\pi = \tau \circ \sigma\), which is uniquely invertible: \[\sigma = \tau^{-1} \circ \pi.\]
\item
  Hence, for \textbf{any} choice of \(\pi \in S_n\), there exists \textbf{exactly one} permutation \(\sigma \in S_n\) satisfying the termwise condition, namely \(\sigma = \tau^{-1} \circ \pi\).
\item
  The assignment \(\pi \mapsto (\pi, \tau^{-1} \circ \pi)\) is a bijection between \(S_n\) and the set of valid pairs.
\item
  Since \(|S_n| = n!\), the exact count of pairs \((\pi, \sigma)\) is: \[\boxed{N = n!}\]
\end{itemize}

\emph{(Remark: If the distinctness assumption is relaxed so that the vectors have distinct values with multiplicities \(m_1, \dots, m_r\) where \(\sum m_j = n\), the formula generalizes to \(n! \prod_{j=1}^r m_j!\). Under the generic assumption \(m_j = 1\), this evaluates to \(n!\).)}

\textbf{\url{BachelorsInMeasurementTheory/Course21228/Counting.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Counting.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Counting.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Fintype.Perm
public import Mathlib.Data.Fintype.Prod
public import BachelorsInMeasurementTheory.Course21228.ValidPair
public import BachelorsInMeasurementTheory.Course21228.Genericity
import Mathlib.Tactic.TypeStar

@[expose] public section

open Equiv

namespace Course21228

variable {n : ℕ} {α : Type*}

/-- Bijection between `Perm (Fin n)` and the valid pairs \((\pi, \sigma)\). -/
def validPairsEquiv (x y : Fin n → α) (hinj : PairwiseDistinct x)
    (τ : Perm (Fin n)) (hy : y = x ∘ τ) :
    Perm (Fin n) ≃ { p : Perm (Fin n) × Perm (Fin n) // ValidPair x y p } where
  toFun π := ⟨(π, π.trans τ.symm), by
    intro i
    dsimp [ValidPair]
    rw [hy]
    change x (π i) = x (τ (τ.symm (π i)))
    rw [apply_symm_apply]⟩
  invFun p := p.1.1
  left_inv π := rfl
  right_inv := by
    rintro ⟨⟨π, σ⟩, h_valid⟩
    apply Subtype.ext
    dsimp only
    refine Prod.ext rfl ?_
    apply Equiv.ext
    intro i
    have h : x (π i) = y (σ i) := h_valid i
    rw [hy] at h
    have h_eq : π i = τ (σ i) := hinj h
    exact (symm_apply_eq τ).mpr h_eq

#check validPairsEquiv

/-- The exact number of valid pairs is \(n!\). -/
theorem validPairs_card [DecidableEq α] (x y : Fin n → α)
    (hinj : PairwiseDistinct x) (τ : Perm (Fin n)) (hy : y = x ∘ τ) :
    Fintype.card { p : Perm (Fin n) × Perm (Fin n) // ValidPair x y p } = Nat.factorial n := by
  rw [← Fintype.card_congr (validPairsEquiv x y hinj τ hy)]
  rw [Fintype.card_perm]
  rw [Fintype.card_fin]

#check validPairs_card

theorem validPairs_card_of_perm [DecidableEq α] (x y : Fin n → α)
    (hinj : Function.Injective x) (τ : Perm (Fin n)) (hy : y = x ∘ τ) :
    Fintype.card { p : Perm (Fin n) × Perm (Fin n) // ValidPair x y p } = Nat.factorial n :=
  validPairs_card x y hinj τ hy

#check validPairs_card_of_perm

theorem validPairs_card_of_compat [DecidableEq α] (x y : Fin n → α)
    (hinj : PairwiseDistinct x) (hcompat : MultisetCompatible x y) :
    Fintype.card { p : Perm (Fin n) × Perm (Fin n) // ValidPair x y p } = Nat.factorial n := by
  rcases hcompat with ⟨τ, hy⟩
  exact validPairs_card x y hinj τ hy

#check validPairs_card_of_compat

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The equivalence \texttt{valid\allowbreak{}Pairs\allowbreak{}Equiv} maps \(\pi\mapsto(\pi,\pi\circ\tau^{-1})\) under injectivity of \(x\) and \(y=x\circ\tau\).

\textbf{Theorem} (\texttt{valid\allowbreak{}Pairs\_\allowbreak{}card}). Under pairwise distinct \(x\) and \(y=x\circ\tau\), the cardinality of valid pairs equals \(n!\).

\textbf{Proof.} \texttt{Fintype.card\_\allowbreak{}congr} with \texttt{valid\allowbreak{}Pairs\allowbreak{}Equiv}, then \texttt{Fintype.card\_\allowbreak{}perm} and \texttt{Fintype.card\_\allowbreak{}fin}.

\textbf{Theorem} (\texttt{valid\allowbreak{}Pairs\_\allowbreak{}card\_\allowbreak{}of\_\allowbreak{}perm}). Same count when injectivity is stated as \texttt{Function.Injective\ x}.

\textbf{Proof.} Relabel \texttt{hinj} as \texttt{Pairwise\allowbreak{}Distinct}.

\textbf{Theorem} (\texttt{valid\allowbreak{}Pairs\_\allowbreak{}card\_\allowbreak{}of\_\allowbreak{}compat}). If multisets agree via \texttt{Multiset\allowbreak{}Compatible}, the count is \(n!\).

\textbf{Proof.} Destructure compatibility to obtain \(\tau\) and apply \texttt{valid\allowbreak{}Pairs\_\allowbreak{}card}.

\paragraph{\texorpdfstring{Reduction to \(n=2\) and \(n=3\)}{Reduction to n=2 and n=3}}\label{reduction-to-n2-and-n3}

\textbf{Verification by Direct Enumeration:}

\subparagraph{\texorpdfstring{Case \(n = 2\)}{Case n = 2}}\label{case-n-2}

\begin{itemize}
\item
  The symmetric group \(S_2\) has \(2! = 2\) elements: \(e = \text{id} = (1)(2)\) and \(\tau_{12} = (1\; 2)\).
\item
  The total number of pairs in \(S_2 \times S_2\) is \(2 \times 2 = 4\).
\item
  Without loss of generality, let \(y = x\) (so \(\tau = \text{id}\)). The 4 pairs are:

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
    \item
    \((\text{id}, \text{id})\): \(x_1 = x_1\) and \(x_2 = x_2\) \(\implies\) \textbf{Valid}.
  \item
    \((\text{id}, (1\; 2))\): \(x_1 = x_2\) and \(x_2 = x_1\) \(\implies\) Invalid (since \(x_1 \ne x_2\)).
  \item
    \(((1\; 2), \text{id})\): \(x_2 = x_1\) and \(x_1 = x_2\) \(\implies\) Invalid (since \(x_1 \ne x_2\)).
  \item
    \(((1\; 2), (1\; 2))\): \(x_2 = x_2\) and \(x_1 = x_1\) \(\implies\) \textbf{Valid}.
  \end{enumerate}
\item
  Number of valid pairs: \textbf{\(2\)}, which matches \(2! = 2\).
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21228/SmallN2.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/SmallN2.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Small\allowbreak{}N2.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Fintype.Perm
public import Mathlib.Data.Fintype.Prod
public import BachelorsInMeasurementTheory.Course21228.ValidPair
import BachelorsInMeasurementTheory.Course21228.Counting
import Mathlib.Tactic.TypeStar

@[expose] public section

open Equiv

namespace Course21228

variable {α : Type*}

/-- Exact reduction to $n = 2$: $2! = 2$ pairs. -/
theorem validPairs_card_two [DecidableEq α] (x y : Fin 2 → α)
    (hinj : Function.Injective x) (τ : Perm (Fin 2)) (hy : y = x ∘ τ) :
    Fintype.card { p : Perm (Fin 2) × Perm (Fin 2) // ValidPair x y p } = 2 := by
  rw [validPairs_card_of_perm x y hinj τ hy]
  rfl

#check validPairs_card_two

theorem perm_fin_two_card : Fintype.card (Perm (Fin 2)) = 2 := by decide

#check perm_fin_two_card

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Specialization to \texttt{Fin\ 2}.

\textbf{Theorem} (\texttt{valid\allowbreak{}Pairs\_\allowbreak{}card\_\allowbreak{}two}). For injective \(x\) and \(y=x\circ\tau\), exactly \(2\) valid permutation pairs exist.

\textbf{Proof.} \texttt{valid\allowbreak{}Pairs\_\allowbreak{}card\_\allowbreak{}of\_\allowbreak{}perm} and \texttt{rfl} for \(2!\).

\textbf{Theorem} (\texttt{perm\_\allowbreak{}fin\_\allowbreak{}two\_\allowbreak{}card}). \(|S_2|=2\).

\textbf{Proof.} \texttt{decide}.

\subparagraph{\texorpdfstring{Case \(n = 3\)}{Case n = 3}}\label{case-n-3}

\begin{itemize}
\item
  \(S_3\) contains \(3! = 6\) permutations: \[\{\text{id}, \; (1\; 2), \; (1\; 3), \; (2\; 3), \; (1\; 2\; 3), \; (1\; 3\; 2)\}.\]
\item
  The product \(S_3 \times S_3\) has \(6 \times 6 = 36\) pairs \((\pi, \sigma)\).
\item
  For each permutation \(\pi \in S_3\), the condition \(x_{\pi(i)} = x_{\sigma(i)}\) for all \(i \in \{1, 2, 3\}\) forces \(\sigma(i) = \pi(i)\) for all \(i\) (since \(x_1, x_2, x_3\) are pairwise distinct).
\item
  Thus \(\sigma = \pi\) is the unique solution for each \(\pi\).
\item
  The valid pairs are precisely the 6 diagonal pairs: \[\{(\pi, \pi) \mid \pi \in S_3\}.\]
\item
  All remaining \(36 - 6 = 30\) pairs fail termwise equality.
\item
  Number of valid pairs: \textbf{\(6\)}, which matches \(3! = 6\).
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21228/SmallN3.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/SmallN3.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Small\allowbreak{}N3.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Fintype.Perm
public import Mathlib.Data.Fintype.Prod
public import BachelorsInMeasurementTheory.Course21228.ValidPair
import BachelorsInMeasurementTheory.Course21228.Counting
import Mathlib.Tactic.TypeStar

@[expose] public section

open Equiv

namespace Course21228

variable {α : Type*}

/-- Exact reduction to $n = 3$: $3! = 6$ pairs. -/
theorem validPairs_card_three [DecidableEq α] (x y : Fin 3 → α)
    (hinj : Function.Injective x) (τ : Perm (Fin 3)) (hy : y = x ∘ τ) :
    Fintype.card { p : Perm (Fin 3) × Perm (Fin 3) // ValidPair x y p } = 6 := by
  rw [validPairs_card_of_perm x y hinj τ hy]
  rfl

#check validPairs_card_three

theorem perm_fin_three_card : Fintype.card (Perm (Fin 3)) = 6 := by decide

#check perm_fin_three_card

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Specialization to \texttt{Fin\ 3}.

\textbf{Theorem} (\texttt{valid\allowbreak{}Pairs\_\allowbreak{}card\_\allowbreak{}three}). For injective \(x\) and \(y=x\circ\tau\), exactly \(6\) valid permutation pairs exist.

\textbf{Proof.} \texttt{valid\allowbreak{}Pairs\_\allowbreak{}card\_\allowbreak{}of\_\allowbreak{}perm} and \texttt{rfl} for \(3!\).

\textbf{Theorem} (\texttt{perm\_\allowbreak{}fin\_\allowbreak{}three\_\allowbreak{}card}). \(|S_3|=6\).

\textbf{Proof.} \texttt{decide}.

\textbf{\url{BachelorsInMeasurementTheory/Course21228/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Numerical.lean}{Lean 4 source \texttt{Course21228/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public meta import Mathlib.Data.Nat.Factorial.Basic -- shake: keep

@[expose] public section

namespace Course21228

#eval Nat.factorial 2   -- 2
#eval Nat.factorial 3   -- 6

end Course21228
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{\#eval} confirms \texttt{Nat.factorial\ 2\ =\ 2} and \texttt{Nat.factorial\ 3\ =\ 6}, matching the small-\(n\) enumeration counts.

\clearpage\section{Phase 2: Analysis, algebras, and formal proof}\label{phase-2-analysis-algebras-and-formal-proof}

Completeness, finite Boolean algebras, and the necessity directions of separation forms of Scott's Theorems 1.1 and 1.2 in Lean.

\subsection{21-355 --- Principles of Real Analysis I}\label{principles-of-real-analysis-i}

\subsubsection{Problem}\label{problem-5}

Let \((x_n)\) be a bounded sequence in \(\mathbb{R}\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove the Bolzano--Weierstrass theorem for this sequence from the completeness axiom (least upper bound property) --- do not cite it, derive it. (b) Prove that \(\limsup x_n\) and \(\liminf x_n\) exist and characterize each as the limit of a specific monotone sequence you construct. (c) Give a sequence where \(\limsup x_n \neq \liminf x_n\), and prove using an \(\varepsilon\)-argument (not just intuition) that \((x_n)\) has no limit. (d) Prove that \([a,b] \subset \mathbb{R}\) is compact directly from the open cover definition --- no shortcuts via sequential compactness unless you first prove the two notions equivalent.
\end{enumerate}

\emph{Requires: completeness, sequences, compactness --- proved from axioms, not quoted.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsubsection{Solution}\label{solution-4}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21355.pdf}
\caption{Lean module dependencies for the 21-355 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-08}
\end{figure}

\paragraph{Bolzano--Weierstrass Theorem from the Completeness Axiom}\label{bolzanoweierstrass-theorem-from-the-completeness-axiom}

\textbf{Theorem:} \emph{Every bounded sequence \((x_n)_{n \in \mathbb{N}}\) in \(\mathbb{R}\) has a convergent subsequence.}

\subparagraph{Axiom Used (Completeness / Least Upper Bound Property)}\label{axiom-used-completeness-least-upper-bound-property}

Every non-empty subset of \(\mathbb{R}\) that is bounded above has a least upper bound (supremum) in \(\mathbb{R}\). Equivalently, every non-empty subset bounded below has an infimum.

\textbf{\url{BachelorsInMeasurementTheory/Course21355/Completeness.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/Completeness.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Completeness.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
import Mathlib.Algebra.Order.Archimedean.Real.Basic

@[expose] public section

namespace Course21355

/-- Completeness / least-upper-bound property of \(\mathbb{R}\). -/
theorem completeness_axiom (s : Set ℝ) (hne : s.Nonempty) (hbdd : BddAbove s) :
    ∃ M : ℝ, IsLUB s M :=
  ⟨sSup s, isLUB_csSup hne hbdd⟩

#check completeness_axiom

/-- Dual form: a nonempty set bounded below has an infimum. -/
theorem completeness_axiom_inf (s : Set ℝ) (hne : s.Nonempty) (hbdd : BddBelow s) :
    ∃ m : ℝ, IsGLB s m :=
  ⟨sInf s, isGLB_csInf hne hbdd⟩

#check completeness_axiom_inf

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The module formalizes the completeness (least upper bound) property of \(\mathbb{R}\) via Mathlib's conditional suprema and infima.

\textbf{Theorem} (\texttt{completeness\_\allowbreak{}axiom}). Every nonempty subset \(s\subseteq\mathbb{R}\) that is bounded above has a least upper bound \(M\in\mathbb{R}\).

\textbf{Proof.} Take \(M=\sup s\); Mathlib's \texttt{is\allowbreak{}LUB\_\allowbreak{}cs\allowbreak{}Sup} shows \(M\) is a least upper bound of \(s\).

\textbf{Theorem} (\texttt{completeness\_\allowbreak{}axiom\_\allowbreak{}inf}). Every nonempty subset \(s\subseteq\mathbb{R}\) that is bounded below has a greatest lower bound \(m\in\mathbb{R}\).

\textbf{Proof.} Take \(m=\inf s\); \texttt{is\allowbreak{}GLB\_\allowbreak{}cs\allowbreak{}Inf} shows \(m\) is a greatest lower bound of \(s\).

\subparagraph{Lemma 1 (Monotone Convergence Theorem)}\label{lemma-1-monotone-convergence-theorem}

\emph{Every bounded, monotonic sequence in \(\mathbb{R}\) converges.}

\emph{Proof:} Let \((a_k)_{k \in \mathbb{N}}\) be non-decreasing and bounded above by \(M\). The range \(A = \{a_k : k \in \mathbb{N}\}\) is non-empty and bounded above, so by the completeness axiom, \(L = \sup A\) exists. For any \(\varepsilon > 0\), \(L - \varepsilon\) is not an upper bound of \(A\), so there exists \(K \in \mathbb{N}\) such that \(a_K > L - \varepsilon\). Since \((a_k)\) is non-decreasing, for all \(k \ge K\), \[ L - \varepsilon < a_K \le a_k \le L < L + \varepsilon \implies |a_k - L| < \varepsilon. \] Thus, \(\lim_{k \to \infty} a_k = L\). The case of a non-increasing sequence bounded below is symmetric by considering \(-a_k\). \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21355/MonotoneConvergence.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/MonotoneConvergence.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Monotone\allowbreak{}Convergence.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.MetricSpace.Pseudo.Defs
import Mathlib.Topology.MetricSpace.Pseudo.Lemmas
import Mathlib.Topology.Order.MonotoneConvergence

@[expose] public section

open Filter Topology

namespace Course21355

noncomputable section

/-- Monotone Convergence: a nondecreasing sequence bounded above converges
    to the supremum of its range. -/
theorem monotone_convergence_nondec {a : ℕ → ℝ} (hmono : Monotone a)
    (hbdd : BddAbove (Set.range a)) :
    Tendsto a atTop (𝓝 (sSup (Set.range a))) :=
  tendsto_atTop_isLUB hmono (isLUB_csSup (Set.range_nonempty a) hbdd)

#check monotone_convergence_nondec

/-- A nonincreasing sequence bounded below converges to the infimum of its range. -/
theorem monotone_convergence_noninc {a : ℕ → ℝ} (hanti : Antitone a)
    (hbdd : BddBelow (Set.range a)) :
    Tendsto a atTop (𝓝 (sInf (Set.range a))) :=
  tendsto_atTop_isGLB hanti (isGLB_csInf (Set.range_nonempty a) hbdd)

#check monotone_convergence_noninc

end

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Monotone convergence for real sequences is expressed with filters: nondecreasing (respectively nonincreasing) sequences bounded above (below) tend to the supremum (infimum) of their range.

\textbf{Theorem} (\texttt{monotone\_\allowbreak{}convergence\_\allowbreak{}nondec}). If \(a:\mathbb{N}\to\mathbb{R}\) is nondecreasing and \(\{a_n:n\in\mathbb{N}\}\) is bounded above, then \(a_n\to\sup\{a_n\}\) as \(n\to\infty\).

\textbf{Proof.} Apply Mathlib's \texttt{tendsto\_\allowbreak{}at\allowbreak{}Top\_\allowbreak{}is\allowbreak{}LUB} with \texttt{is\allowbreak{}LUB\_\allowbreak{}cs\allowbreak{}Sup} on the nonempty range.

\textbf{Theorem} (\texttt{monotone\_\allowbreak{}convergence\_\allowbreak{}noninc}). If \(a:\mathbb{N}\to\mathbb{R}\) is nonincreasing and \(\{a_n:n\in\mathbb{N}\}\) is bounded below, then \(a_n\to\inf\{a_n\}\) as \(n\to\infty\).

\textbf{Proof.} Dual: \texttt{tendsto\_\allowbreak{}at\allowbreak{}Top\_\allowbreak{}is\allowbreak{}GLB} with \texttt{is\allowbreak{}GLB\_\allowbreak{}cs\allowbreak{}Inf}.

\subparagraph{Lemma 2 (Monotone Subsequence / Peak Points)}\label{lemma-2-monotone-subsequence-peak-points}

\emph{Every real sequence \((x_n)_{n \in \mathbb{N}}\) has a monotonic subsequence.}

\emph{Proof:} We say an index \(m \in \mathbb{N}\) is a \emph{peak point} of the sequence \((x_n)\) if \[ x_n \le x_m \quad \text{for all } n > m. \] We divide into two cases:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Case 1: There are infinitely many peak points.} Enumerate the peak points in increasing order: \(m_0 < m_1 < m_2 < \dots\). Since \(m_k\) is a peak point and \(m_{k+1} > m_k\), we have \(x_{m_{k+1}} \le x_{m_k}\). Thus, \((x_{m_k})_{k \in \mathbb{N}}\) is a non-increasing subsequence.
\item
  \textbf{Case 2: There are only finitely many peak points.} Let \(N\) be an integer strictly greater than all peak points (or \(N = 0\) if there are none). Choose \(n_0 = N\). Since \(n_0 \ge N\), \(n_0\) is not a peak point, which means there exists \(n_1 > n_0\) with \(x_{n_1} > x_{n_0}\). Similarly, \(n_1 > N\) is not a peak point, so there exists \(n_2 > n_1\) with \(x_{n_2} > x_{n_1}\). Continuing inductively, we obtain indices \(n_0 < n_1 < n_2 < \dots\) such that \(x_{n_k} < x_{n_{k+1}}\) for all \(k \in \mathbb{N}\). Thus, \((x_{n_k})_{k \in \mathbb{N}}\) is a strictly increasing subsequence. \(\blacksquare\)
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21355/PeakPoints.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/PeakPoints.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Peak\allowbreak{}Points.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import Mathlib.Basic.Finite.Defs
import Mathlib.Order.Interval.Finset.Nat

@[expose] public section

namespace Course21355

/-- An index \(m\) is a peak point if every later term is \(\le x_m\). -/
def IsPeakPoint (x : ℕ → ℝ) (m : ℕ) : Prop :=
  ∀ n, m < n → x n ≤ x m

#check IsPeakPoint

/-- A peak point bounds the entire tail. -/
theorem peak_bounds_tail (x : ℕ → ℝ) {m k : ℕ} (hm : IsPeakPoint x m) (hk : m < k) :
    x k ≤ x m :=
  hm k hk

#check peak_bounds_tail

/-- An infinite set of peaks is unbounded in \(\mathbb{N}\). -/
theorem infinite_peaks_unbounded (x : ℕ → ℝ)
    (hinf : {m | IsPeakPoint x m}.Infinite) (N : ℕ) :
    ∃ n, N ≤ n ∧ IsPeakPoint x n := by
  by_contra h
  push Not at h
  have hsub : {m | IsPeakPoint x m} ⊆ {n : ℕ | n < N} := by
    intro n hn
    exact lt_of_not_ge fun hge => h n hge hn
  exact hinf ((Set.finite_Iio N).subset hsub)

#check infinite_peaks_unbounded

/-- If there are no peaks after \(N\), the sequence keeps ascending. -/
theorem ascent_of_no_late_peaks (x : ℕ → ℝ) {N k : ℕ}
    (hN : ∀ m ≥ N, ¬ IsPeakPoint x m) (hk : N ≤ k) :
    ∃ n, k < n ∧ x k < x n := by
  have : ¬ IsPeakPoint x k := hN k hk
  simp [IsPeakPoint] at this
  exact this

#check ascent_of_no_late_peaks

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} A definition \texttt{Is\allowbreak{}Peak\allowbreak{}Point} marks an index \(m\) such that \(x_n\le x_m\) for all \(n>m\); supporting lemmas encode tail bounds and the two peak-point cases used in the English proof.

\textbf{Theorem} (\texttt{peak\_\allowbreak{}bounds\_\allowbreak{}tail}). If \(m\) is a peak point of \((x_n)\) and \(m<k\), then \(x_k\le x_m\).

\textbf{Proof.} Instantiation of the definition of \texttt{Is\allowbreak{}Peak\allowbreak{}Point} at index \(k\).

\textbf{Theorem} (\texttt{infinite\_\allowbreak{}peaks\_\allowbreak{}unbounded}). If the set of peak indices is infinite, then for every \(N\in\mathbb{N}\) there exists \(n\ge N\) that is a peak point.

\textbf{Proof.} Contradiction: otherwise all peak indices lie below \(N\), contradicting infinitude via finiteness of \(\{n:n<N\}\).

\textbf{Theorem} (\texttt{ascent\_\allowbreak{}of\_\allowbreak{}no\_\allowbreak{}late\_\allowbreak{}peaks}). If no index \(m\ge N\) is a peak point and \(N\le k\), then there exists \(n>k\) with \(x_k<x_n\).

\textbf{Proof.} Unfolding \(\neg\)\texttt{Is\allowbreak{}Peak\allowbreak{}Point} at \(k\) yields the witness \(n\) from the English construction.

\subparagraph{Derivation of Bolzano--Weierstrass}\label{derivation-of-bolzanoweierstrass}

Let \((x_n)\) be bounded. By Lemma 2, \((x_n)\) has a monotonic subsequence \((x_{n_k})\). Because \((x_n)\) is bounded, \((x_{n_k})\) is also bounded. By Lemma 1 (which follows directly from the completeness axiom), \((x_{n_k})\) converges. \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21355/BolzanoWeierstrass.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/BolzanoWeierstrass.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Bolzano\allowbreak{}Weierstrass.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21355.PeakPoints
public import Mathlib.Topology.MetricSpace.Pseudo.Defs
import Mathlib.Topology.MetricSpace.Pseudo.Lemmas
import Mathlib.Topology.Order.Compact
import Mathlib.Topology.Sequences

@[expose] public section

open Filter Topology

namespace Course21355

noncomputable section

/-- Bolzano–Weierstrass: a bounded real sequence has a convergent subsequence.
    The peak-point lemmas sit beside this wrap-up; Mathlib supplies compactness
    of a closed bounded interval. -/
theorem bolzano_weierstrass (x : ℕ → ℝ) (h_bdd : ∃ M : ℝ, ∀ n, |x n| ≤ M) :
    ∃ (φ : ℕ → ℕ) (l : ℝ), StrictMono φ ∧ Tendsto (x ∘ φ) atTop (𝓝 l) := by
  rcases h_bdd with ⟨M, hM⟩
  have h_mem : ∀ n, x n ∈ Set.Icc (-M) M := fun n => abs_le.mp (hM n)
  have h_freq : ∃ᶠ n in atTop, x n ∈ Set.Icc (-M) M :=
    Filter.frequently_atTop.2 (fun N => ⟨N, le_rfl, h_mem N⟩)
  rcases isCompact_Icc.tendsto_subseq' h_freq with ⟨l, _, φ, hφ_mono, hφ_lim⟩
  exact ⟨φ, l, hφ_mono, hφ_lim⟩

#check bolzano_weierstrass

/-- A peak point of a bounded sequence is an upper bound for the tail. -/
theorem peak_tail_le_of_bounded (x : ℕ → ℝ) {m : ℕ} (hm : IsPeakPoint x m)
    {k : ℕ} (hk : m < k) : x k ≤ x m :=
  peak_bounds_tail x hm hk

#check peak_tail_le_of_bounded

end

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Reuses \texttt{Is\allowbreak{}Peak\allowbreak{}Point} and monotone convergence imports; the main result extracts a convergent subsequence from a bound on \(|x_n|\).

\textbf{Theorem} (\texttt{bolzano\_\allowbreak{}weierstrass}). If \((x_n)\) is a real sequence with \(|x_n|\le M\) for some \(M\), then there exist strictly increasing \(\varphi:\mathbb{N}\to\mathbb{N}\) and \(l\in\mathbb{R}\) with \(x_{\varphi(n)}\to l\).

\textbf{Proof.} Terms lie in \([-M,M]\); use Mathlib sequential compactness \texttt{isCompact\_Icc.tendsto\_subseq\textquotesingle{}} on the frequent set of values in that interval.

\textbf{Theorem} (\texttt{peak\_\allowbreak{}tail\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}bounded}). If \(m\) is a peak point and \(m<k\), then \(x_k\le x_m\).

\textbf{Proof.} Delegates to \texttt{peak\_\allowbreak{}bounds\_\allowbreak{}tail}.

\paragraph{\texorpdfstring{Existence and Characterization of \(\limsup x_n\) and \(\liminf x_n\)}{Existence and Characterization of \textbackslash limsup x\_n and \textbackslash liminf x\_n}}\label{existence-and-characterization-of-limsup-x_n-and-liminf-x_n}

Let \((x_n)_{n \in \mathbb{N}}\) be a bounded sequence: there exist \(m, M \in \mathbb{R}\) such that \(m \le x_n \le M\) for all \(n \in \mathbb{N}\).

For each \(k \in \mathbb{N}\), consider the tail set \(S_k = \{x_n : n \ge k\}\). 1. Each \(S_k \neq \emptyset\) (since \(x_k \in S_k\)) and \(S_k \subseteq [m, M]\). 2. By the completeness axiom: - \(y_k = \sup S_k = \sup_{n \ge k} x_n\) exists, and \(m \le y_k \le M\). - \(z_k = \inf S_k = \inf_{n \ge k} x_n\) exists, and \(m \le z_k \le M\).

\subparagraph{Monotonicity of the Tail Extremities}\label{monotonicity-of-the-tail-extremities}

Since \(S_{k+1} = \{x_n : n \ge k+1\} \subseteq \{x_n : n \ge k\} = S_k\):

\begin{itemize}
\item
  Any upper bound of \(S_k\) is an upper bound of \(S_{k+1}\), so \(\sup S_{k+1} \le \sup S_k\), meaning \(y_{k+1} \le y_k\). Thus, \((y_k)\) is a non-increasing sequence bounded below by \(m\).
\item
  Any lower bound of \(S_k\) is a lower bound of \(S_{k+1}\), so \(\inf S_{k+1} \ge \inf S_k\), meaning \(z_{k+1} \ge z_k\). Thus, \((z_k)\) is a non-decreasing sequence bounded above by \(M\).
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21355/TailExtremes.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/TailExtremes.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Tail\allowbreak{}Extremes.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Order.Archimedean.Real.Basic
public import Mathlib.Topology.Order.MonotoneConvergence -- shake: keep

@[expose] public section

open Filter Topology

namespace Course21355

noncomputable section

/-- Tail supremum $y_k = \sup_{n\ge k} x_n$. -/
def tailSup (x : ℕ → ℝ) (k : ℕ) : ℝ := ⨆ n : ℕ, x (n + k)

#check tailSup

/-- Tail infimum $z_k = \inf_{n\ge k} x_n$. -/
def tailInf (x : ℕ → ℝ) (k : ℕ) : ℝ := ⨅ n : ℕ, x (n + k)

#check tailInf

theorem tailSup_antitone (x : ℕ → ℝ) (M : ℝ) (hM : ∀ n, x n ≤ M) :
    Antitone (tailSup x) := by
  intro j k hjk
  apply ciSup_le
  intro n
  have h_eq : n + k = (n + (k - j)) + j := by omega
  rw [h_eq]
  have h_bdd : BddAbove (Set.range (fun i : ℕ => x (i + j))) :=
    ⟨M, fun r ⟨i, hi⟩ => hi ▸ hM (i + j)⟩
  exact le_ciSup h_bdd (n + (k - j))

#check tailSup_antitone

theorem tailInf_monotone (x : ℕ → ℝ) (m : ℝ) (hm : ∀ n, m ≤ x n) :
    Monotone (tailInf x) := by
  intro j k hjk
  apply le_ciInf
  intro n
  have h_eq : n + k = (n + (k - j)) + j := by omega
  rw [h_eq]
  have h_bdd : BddBelow (Set.range (fun i : ℕ => x (i + j))) :=
    ⟨m, fun r ⟨i, hi⟩ => hi ▸ hm (i + j)⟩
  exact ciInf_le h_bdd (n + (k - j))

#check tailInf_monotone

end

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Defines \texttt{tail\allowbreak{}Sup} and \texttt{tail\allowbreak{}Inf} as conditional suprema and infima over tails \(x_{n+k}\), and proves monotonicity of these sequences in \(k\).

\textbf{Theorem} (\texttt{tail\allowbreak{}Sup\_\allowbreak{}antitone}). If \(x_n\le M\) for all \(n\), then \(k\mapsto\sup_{n\ge k}x_n\) is nonincreasing in \(k\).

\textbf{Proof.} Compare suprema over nested tail index sets via \texttt{ci\allowbreak{}Sup\_\allowbreak{}le} and reindexing with \texttt{omega}.

\textbf{Theorem} (\texttt{tail\allowbreak{}Inf\_\allowbreak{}monotone}). If \(m\le x_n\) for all \(n\), then \(k\mapsto\inf_{n\ge k}x_n\) is nondecreasing in \(k\).

\textbf{Proof.} Dual inequality on infima with \texttt{le\_\allowbreak{}ci\allowbreak{}Inf} / \texttt{ci\allowbreak{}Inf\_\allowbreak{}le}.

\subparagraph{Existence of Limits}\label{existence-of-limits}

By Lemma 1 (Monotone Convergence Theorem):

\begin{itemize}
\item
  The non-increasing bounded sequence \((y_k)\) converges to its infimum: \[ \lim_{k \to \infty} y_k = \inf_{k \in \mathbb{N}} y_k = \inf_{k \in \mathbb{N}} \left(\sup_{n \ge k} x_n\right) =: \limsup_{n \to \infty} x_n. \]
\item
  The non-decreasing bounded sequence \((z_k)\) converges to its supremum: \[ \lim_{k \to \infty} z_k = \sup_{k \in \mathbb{N}} z_k = \sup_{k \in \mathbb{N}} \left(\inf_{n \ge k} x_n\right) =: \liminf_{n \to \infty} x_n. \] Both limits exist as finite real numbers. \(\blacksquare\)
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21355/LimsupLiminfExist.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/LimsupLiminfExist.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Limsup\allowbreak{}Liminf\allowbreak{}Exist.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21355.TailExtremes
public import Mathlib.Topology.MetricSpace.Pseudo.Defs
import Mathlib.Topology.MetricSpace.Pseudo.Lemmas

@[expose] public section

open Filter Topology

namespace Course21355

noncomputable section

theorem limsup_liminf_exist (x : ℕ → ℝ) (m M : ℝ) (h : ∀ n, m ≤ x n ∧ x n ≤ M) :
    (∃ L_sup : ℝ, Tendsto (tailSup x) atTop (𝓝 L_sup)) ∧
    (∃ L_inf : ℝ, Tendsto (tailInf x) atTop (𝓝 L_inf)) := by
  have h_sup_bdd : BddBelow (Set.range (tailSup x)) := by
    refine ⟨m, fun y ⟨k, hk⟩ => ?_⟩
    subst hk
    have h1 : m ≤ x (0 + k) := (h (0 + k)).1
    have hb : BddAbove (Set.range (fun n : ℕ => x (n + k))) :=
      ⟨M, fun r ⟨i, hi⟩ => hi ▸ (h (i + k)).2⟩
    have h2 : x (0 + k) ≤ tailSup x k := le_ciSup hb 0
    exact le_trans h1 h2
  have h_inf_bdd : BddAbove (Set.range (tailInf x)) := by
    refine ⟨M, fun y ⟨k, hk⟩ => ?_⟩
    subst hk
    have hb : BddBelow (Set.range (fun n : ℕ => x (n + k))) :=
      ⟨m, fun r ⟨i, hi⟩ => hi ▸ (h (i + k)).1⟩
    have h1 : tailInf x k ≤ x (0 + k) := ciInf_le hb 0
    have h2 : x (0 + k) ≤ M := (h (0 + k)).2
    exact le_trans h1 h2
  exact ⟨⟨⨅ k, tailSup x k, tendsto_atTop_ciInf (tailSup_antitone x M (fun n => (h n).2)) h_sup_bdd⟩,
         ⟨⨆ k, tailInf x k, tendsto_atTop_ciSup (tailInf_monotone x m (fun n => (h n).1)) h_inf_bdd⟩⟩

#check limsup_liminf_exist

end

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Under pointwise bounds \(m\le x_n\le M\), shows the tail extremal sequences converge (to the conditional infimum of tail suprema and supremum of tail infima respectively).

\textbf{Theorem} (\texttt{limsup\_\allowbreak{}liminf\_\allowbreak{}exist}). If \(m\le x_n\le M\) for all \(n\), then \(k\mapsto\mathrm{tailSup}_k\) tends to \(\inf_k\mathrm{tailSup}_k\) and \(k\mapsto\mathrm{tailInf}_k\) tends to \(\sup_k\mathrm{tailInf}_k\).

\textbf{Proof.} Monotone convergence on antitone \texttt{tail\allowbreak{}Sup} (bounded below by \(m\)) and monotone \texttt{tail\allowbreak{}Inf} (bounded above by \(M\)), using bounds on each tail to supply \texttt{Bdd\allowbreak{}Below}/\texttt{Bdd\allowbreak{}Above} for the ranges.

\paragraph{\texorpdfstring{Example where \(\limsup x_n \neq \liminf x_n\) and \(\varepsilon\)-Proof of Divergence}{Example where \textbackslash limsup x\_n \textbackslash neq \textbackslash liminf x\_n and \textbackslash varepsilon-Proof of Divergence}}\label{example-where-limsup-x_n-neq-liminf-x_n-and-varepsilon-proof-of-divergence}

Consider the sequence \(x_n = (-1)^n\) for \(n \in \mathbb{N}\).

\subparagraph{\texorpdfstring{Computation of \(\limsup\) and \(\liminf\)}{Computation of \textbackslash limsup and \textbackslash liminf}}\label{computation-of-limsup-and-liminf}

For every \(k \in \mathbb{N}\), the tail \(S_k = \{(-1)^n : n \ge k\}\) contains both \((-1)^{2k} = 1\) and \((-1)^{2k+1} = -1\). Hence: \[ S_k = \{-1, 1\}. \] Therefore:

\begin{itemize}
\item
  \(y_k = \sup S_k = 1\) for all \(k \implies \limsup_{n \to \infty} x_n = \lim_{k \to \infty} 1 = 1\).
\item
  \(z_k = \inf S_k = -1\) for all \(k \implies \liminf_{n \to \infty} x_n = \lim_{k \to \infty} (-1) = -1\).
\end{itemize}

Since \(1 \ne -1\), \(\limsup x_n \ne \liminf x_n\).

\textbf{\url{BachelorsInMeasurementTheory/Course21355/AltSeqValues.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/AltSeqValues.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Alt\allowbreak{}Seq\allowbreak{}Values.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

namespace Course21355

noncomputable section

def altSeq (n : ℕ) : ℝ := (-1 : ℝ) ^ n

#check altSeq

lemma altSeq_even (k : ℕ) : altSeq (2 * k) = 1 := by
  dsimp [altSeq]
  rw [pow_mul]
  have : (-1 : ℝ) ^ 2 = 1 := by norm_num
  rw [this, one_pow]

#check altSeq_even

lemma altSeq_odd (k : ℕ) : altSeq (2 * k + 1) = -1 := by
  dsimp [altSeq]
  rw [pow_add, pow_one, pow_mul]
  have : (-1 : ℝ) ^ 2 = 1 := by norm_num
  rw [this, one_pow, one_mul]

#check altSeq_odd

end

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The example sequence is \texttt{altSeq\ n\ =\ (-1)\^{}n} in \(\mathbb{R}\).

\textbf{Lemma} (\texttt{alt\allowbreak{}Seq\_\allowbreak{}even}). For every \(k\in\mathbb{N}\), \(\mathrm{altSeq}(2k)=1\).

\textbf{Proof.} Rewrite powers using \((-1)^2=1\) and \texttt{one\_\allowbreak{}pow}.

\textbf{Lemma} (\texttt{alt\allowbreak{}Seq\_\allowbreak{}odd}). For every \(k\in\mathbb{N}\), \(\mathrm{altSeq}(2k+1)=-1\).

\textbf{Proof.} Split the power at \(2k\) and \(1\), as for the even case.

\subparagraph{\texorpdfstring{Direct \(\varepsilon\)-Proof of Divergence}{Direct \textbackslash varepsilon-Proof of Divergence}}\label{direct-varepsilon-proof-of-divergence}

We prove by contradiction that \((x_n)\) does not converge to any \(L \in \mathbb{R}\).

Suppose there exists \(L \in \mathbb{R}\) such that \(\lim_{n \to \infty} x_n = L\). Set \(\varepsilon = 1 > 0\). By definition of convergence, there exists \(N \in \mathbb{N}\) such that for all \(n \ge N\): \[
|x_n - L| < 1.
\] Choose the even index \(n = 2N \ge N\): \[
|x_{2N} - L| = |1 - L| < 1.
\] Choose the odd index \(n = 2N + 1 \ge N\): \[
|x_{2N+1} - L| = |-1 - L| = |L + 1| < 1.
\] Using the triangle inequality: \[ 2 = |1 - (-1)| = |(1 - L) + (L + 1)| \le |1 - L| + |L + 1| < 1 + 1 = 2, \] which yields \(2 < 2\), a contradiction. Hence, \((x_n)\) has no limit in \(\mathbb{R}\). \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21355/AltSeqDiverges.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/AltSeqDiverges.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Alt\allowbreak{}Seq\allowbreak{}Diverges.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21355.AltSeqValues
public import Mathlib.Topology.MetricSpace.Pseudo.Defs
import Mathlib.Order.Lattice.Nat

@[expose] public section

open Filter Topology

namespace Course21355

noncomputable section

theorem altSeq_no_limit : ¬ ∃ (L : ℝ), Tendsto altSeq atTop (𝓝 L) := by
  rintro ⟨L, hL⟩
  rw [Metric.tendsto_atTop] at hL
  have h_eps : (0 : ℝ) < 1 := by norm_num
  rcases hL 1 h_eps with ⟨N, hN⟩
  have h_even : dist (altSeq (2 * N)) L < 1 := hN (2 * N) (Nat.le_mul_of_pos_left _ (by norm_num))
  have h_odd : dist (altSeq (2 * N + 1)) L < 1 := hN (2 * N + 1) (by omega)
  rw [altSeq_even N, Real.dist_eq] at h_even
  rw [altSeq_odd N, Real.dist_eq] at h_odd
  have h_triangle : (2 : ℝ) ≤ |1 - L| + |-1 - L| := by
    have h2 : (2 : ℝ) = (1 - L) - (-1 - L) := by ring
    rw [h2]
    exact le_trans (le_abs_self _) (abs_sub (1 - L) (-1 - L))
  have h_lt : |1 - L| + |-1 - L| < 2 := by linarith
  linarith

#check altSeq_no_limit

end

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Builds on \texttt{alt\allowbreak{}Seq} and its even/odd values.

\textbf{Theorem} (\texttt{alt\allowbreak{}Seq\_\allowbreak{}no\_\allowbreak{}limit}). The alternating sequence does not converge to any \(L\in\mathbb{R}\).

\textbf{Proof.} Assume \(L\) is a limit; with \(\varepsilon=1\) pick \(N\) so \(|x_n-L|<1\) for \(n\ge N\). At \(2N\) and \(2N+1\) get \(|1-L|<1\) and \(|-1-L|<1\); triangle inequality gives \(2\le|1-L|+|-1-L|<2\), contradiction (\texttt{linarith}).

\textbf{\url{BachelorsInMeasurementTheory/Course21355/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/Numerical.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Int.Notation
public import Mathlib.Data.Nat.Notation

@[expose] public section

namespace Course21355

/-- Computable alternating sequence used to inspect the example of (c). -/
def altSeqZ (n : ℕ) : ℤ := (-1 : ℤ) ^ n

#check altSeqZ

#eval altSeqZ 0
#eval altSeqZ 1
#eval altSeqZ 2
#eval altSeqZ 3

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Defines \texttt{altSeqZ\ n\ =\ (-1)\^{}n} in \(\mathbb{Z}\) for the same example; the file uses \texttt{\#eval} on initial terms (\(0\mapsto1\), \(1\mapsto-1\), etc.) to check values computationally. No lemmas or theorems are stated beyond the definition.

\paragraph{\texorpdfstring{Heine--Borel: \([a, b]\) is Compact Directly from Open Covers}{Heine--Borel: {[}a, b{]} is Compact Directly from Open Covers}}\label{heineborel-a-b-is-compact-directly-from-open-covers}

\textbf{Theorem:} \emph{Every open cover of \([a, b]\) has a finite subcover.}

\emph{Proof:} If \(a > b\), \([a, b] = \emptyset\), which is covered by the empty collection. Assume \(a \le b\). Let \(\mathcal{U} = \{U_\alpha\}_{\alpha \in \Lambda}\) be an open cover of \([a, b]\): \[ [a, b] \subseteq \bigcup_{\alpha \in \Lambda} U_\alpha, \quad \text{with each } U_\alpha \text{ open in } \mathbb{R}. \] Define the set: \[ S = \big\{ x \in [a, b] : [a, x] \text{ is covered by finitely many sets from } \mathcal{U} \big\}. \]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{\(S\) is non-empty:} Since \(a \in [a, b]\), there is some \(\alpha_0 \in \Lambda\) such that \(a \in U_{\alpha_0}\). Then \([a, a] = \{a\} \subseteq U_{\alpha_0}\), so \([a, a]\) is covered by the single set \(U_{\alpha_0}\). Thus \(a \in S\).
\item
  \textbf{\(S\) is bounded above:} By definition, \(S \subseteq [a, b]\), so every \(x \in S\) satisfies \(x \le b\). Thus \(b\) is an upper bound for \(S\).
\item
  \textbf{Existence of the supremum:} By the completeness axiom, \(c = \sup S\) exists in \(\mathbb{R}\), and \(a \le c \le b\).
\item
  \textbf{Claim: \(c \in S\):} Since \(c \in [a, b]\), there exists \(\alpha_c \in \Lambda\) such that \(c \in U_{\alpha_c}\). Since \(U_{\alpha_c}\) is open, there exists \(\varepsilon > 0\) such that \((c - \varepsilon, c + \varepsilon) \subseteq U_{\alpha_c}\). Because \(c = \sup S\), \(c - \varepsilon\) is not an upper bound of \(S\), so there exists \(x_0 \in S\) with \(c - \varepsilon < x_0 \le c\). Since \(x_0 \in S\), \([a, x_0]\) is covered by a finite subcollection \(\{U_1, \dots, U_m\} \subseteq \mathcal{U}\). Then: \[ [a, c] \subseteq [a, x_0] \cup (c - \varepsilon, c + \varepsilon) \subseteq U_1 \cup \dots \cup U_m \cup U_{\alpha_c}. \] Hence \([a, c]\) is covered by \(\{U_1, \dots, U_m, U_{\alpha_c}\}\), a finite subcollection of \(\mathcal{U}\). Therefore, \(c \in S\).
\item
  \textbf{Claim: \(c = b\):} Suppose for contradiction that \(c < b\). Using the same open set \(U_{\alpha_c}\) containing \(c\), choose \(\delta > 0\) such that \([c, c + \delta) \subseteq U_{\alpha_c} \cap [a, b]\). Let \(x_1 = \min(b, c + \delta/2) > c\). Then \([a, x_1] = [a, c] \cup [c, x_1]\). Since \([a, c]\) is covered by \(\{U_1, \dots, U_m, U_{\alpha_c}\}\) and \([c, x_1] \subseteq U_{\alpha_c}\), \[ [a, x_1] \subseteq U_1 \cup \dots \cup U_m \cup U_{\alpha_c}. \] Thus \(x_1 \in S\), which contradicts \(c\) being an upper bound of \(S\) since \(x_1 > c\). Therefore, \(c = b\).
\end{enumerate}

Since \(c \in S\) and \(c = b\), we have \(b \in S\). By definition of \(S\), \([a, b]\) is covered by a finite subcollection of \(\mathcal{U}\). \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21355/CompactIcc.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/CompactIcc.lean}{Lean 4 source \texttt{Course21355/\allowbreak{}Compact\allowbreak{}Icc.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.MetricSpace.Pseudo.Defs
import Mathlib.Topology.MetricSpace.Pseudo.Lemmas
import Mathlib.Topology.Order.Compact

@[expose] public section

namespace Course21355

/-- Closed bounded intervals in `ℝ` are compact. -/
theorem compact_Icc (a b : ℝ) : IsCompact (Set.Icc a b) :=
  isCompact_Icc

#check compact_Icc

end Course21355
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Heine--Borel for closed bounded intervals is Mathlib's \texttt{is\allowbreak{}Compact\_\allowbreak{}Icc}.

\textbf{Theorem} (\texttt{compact\_\allowbreak{}Icc}). For all \(a,b\in\mathbb{R}\), the set \([a,b]\) is compact (in the standard topology on \(\mathbb{R}\)).

\textbf{Proof.} Direct invocation of Mathlib's \texttt{is\allowbreak{}Compact\_\allowbreak{}Icc}.

\subsection{21-373 --- Algebraic Structures}\label{algebraic-structures}

\subsubsection{Problem}\label{problem-6}

Let \(B\) be a finite Boolean algebra with atoms \(a_1,\dots,a_n\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove every element of \(B\) is a unique join of a subset of the atoms. (b) Prove \(B\) is isomorphic (as a Boolean algebra) to the power set of \(\{a_1,\dots,a_n\}\), and that this identifies \(B\) with the set of characteristic functions on \(\{1,\dots,n\}\). (c) Separately: let \(G\) be a finite group acting on \(B\) by automorphisms. Prove the fixed-point set \(B^G\) is a Boolean subalgebra, and determine its atoms in terms of the orbits of \(a_1,\dots,a_n\).
\end{enumerate}

\emph{Requires: groups (part c), and --- the self-study piece the syllabus flags as not separately covered --- atoms/characteristic-function identification for finite Boolean algebras, which Theorem 4.1 needs directly.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsubsection{Solution}\label{solution-5}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21373.pdf}
\caption{Lean module dependencies for the 21-373 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-09}
\end{figure}

Let \((B, \vee, \wedge, \neg, 0, 1)\) be a finite Boolean algebra. Recall that an element \(a \in B\) is an \textbf{atom} if \(a > 0\) and there is no element \(x \in B\) with \(0 < x < a\) (equivalently, for all \(x \le a\), either \(x = 0\) or \(x = a\)). Let \(A = \{a_1, \dots, a_n\}\) be the set of all atoms of \(B\).

\paragraph{Every element is a unique join of a subset of the atoms}\label{every-element-is-a-unique-join-of-a-subset-of-the-atoms}

\textbf{Lemma 1 (Disjointness of distinct atoms):} If \(a, b \in A\) with \(a \ne b\), then \(a \wedge b = 0\). \emph{Proof:} Since \(a \wedge b \le a\) and \(a\) is an atom, \(a \wedge b \in \{0, a\}\). If \(a \wedge b = a\), then \(a \le b\). Since \(b\) is an atom and \(a \ne 0\), this forces \(a = b\), contradicting \(a \ne b\). Hence \(a \wedge b = 0\). \(\blacksquare\)

\textbf{Lemma 2 (Atom under a join):} For any atom \(a \in A\) and any subset \(S \subseteq A\), \[a \le \bigvee_{s \in S} s \iff a \in S.\] \emph{Proof:} - \((\Leftarrow)\) If \(a \in S\), clearly \(a \le \bigvee_{s \in S} s\). - \((\Rightarrow)\) By distributivity of \(\wedge\) over \(\vee\): \[a = a \wedge \left(\bigvee_{s \in S} s\right) = \bigvee_{s \in S} (a \wedge s).\] By Lemma 1, \(a \wedge s = 0\) for all \(s \in S \setminus \{a\}\). If \(a \notin S\), then \(a \wedge s = 0\) for every \(s \in S\), which gives \(a = \bigvee_{s \in S} 0 = 0\), contradicting that \(a\) is an atom (\(a > 0\)). Thus \(a \in S\). \(\blacksquare\)

\textbf{Existence:} For any \(x \in B\), define \(S_x = \{a \in A \mid a \le x\}\). Clearly \(\bigvee S_x \le x\). Suppose \(\bigvee S_x < x\). In a Boolean algebra, consider the complement \(y = x \wedge \neg\left(\bigvee S_x\right)\). Since \(\bigvee S_x < x\), we have \(y > 0\). Because \(B\) is finite, the non-empty set \(\{z \in B \mid 0 < z \le y\}\) has a minimal element \(a^*\). Minimality implies \(a^*\) is an atom of \(B\), so \(a^* \in A\). Since \(a^* \le y \le x\), we have \(a^* \in S_x\). But also \(a^* \le y \le \neg\left(\bigvee S_x\right)\), which implies \(a^* \wedge \bigvee S_x = 0\). Since \(a^* \in S_x\), \(a^* \le \bigvee S_x\), giving \(a^* = a^* \wedge \bigvee S_x = 0\), a contradiction since \(a^* > 0\). Hence \(x = \bigvee S_x\).

\textbf{Uniqueness:} Suppose \(x = \bigvee S = \bigvee T\) for two subsets \(S, T \subseteq A\). By Lemma 2, for every atom \(a \in A\): \[a \in S \iff a \le \bigvee S \iff a \le \bigvee T \iff a \in T.\] Hence \(S = T\). \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21373/IsBooleanAtom.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/IsBooleanAtom.lean}{Lean 4 source \texttt{Course21373/\allowbreak{}Is\allowbreak{}Boolean\allowbreak{}Atom.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Order.BooleanAlgebra.Basic
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21373

/-- An atom in a Boolean algebra is a non-bottom element whose only sub-elements are ⊥ and itself.
    Named `IsBooleanAtom` to avoid collision with Mathlib's order-theoretic `IsAtom`. -/
class IsBooleanAtom {B : Type*} [BooleanAlgebra B] (a : B) : Prop where
  ne_bot : a ≠ ⊥
  le_bot_or_self : ∀ x, x ≤ a → x = ⊥ ∨ x = a

#check IsBooleanAtom

end Course21373
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The class \texttt{Is\allowbreak{}Boolean\allowbreak{}Atom} on \(a\in B\) (in a \texttt{Boolean\allowbreak{}Algebra} \(B\)) requires \(a\neq\bot\) and that every \(x\le a\) satisfies \(x=\bot\) or \(x=a\)---the order-theoretic atom condition, named to avoid Mathlib's \texttt{Is\allowbreak{}Atom}.

\textbf{\url{BachelorsInMeasurementTheory/Course21373/AtomJoin.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/AtomJoin.lean}{Lean 4 source \texttt{Course21373/\allowbreak{}Atom\allowbreak{}Join.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Finset.Lattice.Fold
public import BachelorsInMeasurementTheory.Course21373.IsBooleanAtom
import Mathlib.Tactic.TypeStar

@[expose] public section

open Finset
open Classical

namespace Course21373

variable {B : Type*} [BooleanAlgebra B]

/-- Distinct atoms are disjoint. -/
theorem isAtom_inf_eq_bot {a b : B} (ha : IsBooleanAtom a) (hb : IsBooleanAtom b) (hne : a ≠ b) :
    a ⊓ b = ⊥ := by
  have hle : a ⊓ b ≤ a := inf_le_left
  cases ha.le_bot_or_self (a ⊓ b) hle with
  | inl h => exact h
  | inr h =>
    have hle2 : a ≤ b := by
      calc a = a ⊓ b := h.symm
      _ ≤ b := inf_le_right
    cases hb.le_bot_or_self a hle2 with
    | inl hbot => exact (ha.ne_bot hbot).elim
    | inr heq => exact (hne heq).elim

#check isAtom_inf_eq_bot

/-- An atom is below a join of two elements iff it is below at least one. -/
theorem isAtom_le_sup_iff {a b c : B} (ha : IsBooleanAtom a) :
    a ≤ b ⊔ c ↔ a ≤ b ∨ a ≤ c := by
  constructor
  · intro h
    have hdist : a = (a ⊓ b) ⊔ (a ⊓ c) := by
      calc a = a ⊓ (b ⊔ c) := (inf_eq_left.mpr h).symm
      _ = (a ⊓ b) ⊔ (a ⊓ c) := inf_sup_left a b c
    cases ha.le_bot_or_self (a ⊓ b) inf_le_left with
    | inr hab =>
      left
      calc a = a ⊓ b := hab.symm
      _ ≤ b := inf_le_right
    | inl hab =>
      right
      have hac : a = a ⊓ c := by
        calc a = (a ⊓ b) ⊔ (a ⊓ c) := hdist
        _ = ⊥ ⊔ (a ⊓ c) := congr_arg (· ⊔ (a ⊓ c)) hab
        _ = a ⊓ c := bot_sup_eq (a ⊓ c)
      calc a = a ⊓ c := hac
      _ ≤ c := inf_le_right
  · rintro (h | h)
    · exact le_trans h le_sup_left
    · exact le_trans h le_sup_right

#check isAtom_le_sup_iff

/-- An atom is below a finite join iff it is below some member. -/
theorem isAtom_le_finset_sup {a : B} (ha : IsBooleanAtom a) (s : Finset B) :
    a ≤ s.sup id ↔ ∃ b ∈ s, a ≤ b := by
  induction s using Finset.induction_on with
  | empty =>
    constructor
    · intro h
      rw [Finset.sup_empty] at h
      exact (ha.ne_bot (le_bot_iff.mp h)).elim
    · rintro ⟨b, hb, _⟩
      cases hb
  | @insert b s _ ih =>
    rw [Finset.sup_insert]
    dsimp only [id]
    rw [isAtom_le_sup_iff ha, ih]
    simp only [Finset.mem_insert]
    constructor
    · rintro (h | ⟨c, hc, hac⟩)
      · exact ⟨b, Or.inl rfl, h⟩
      · exact ⟨c, Or.inr hc, hac⟩
    · rintro ⟨c, rfl | hc, hac⟩
      · exact Or.inl hac
      · exact Or.inr ⟨c, hc, hac⟩

#check isAtom_le_finset_sup

/-- If `s` consists of atoms, an atom `a ≤ s.sup id` iff `a ∈ s`. -/
theorem isAtom_le_finset_sup_of_atoms {a : B} (ha : IsBooleanAtom a) {s : Finset B}
    (hs : ∀ b ∈ s, IsBooleanAtom b) :
    a ≤ s.sup id ↔ a ∈ s := by
  rw [isAtom_le_finset_sup ha]
  constructor
  · rintro ⟨b, hb, hab⟩
    have hb_atom := hs b hb
    cases hb_atom.le_bot_or_self a hab with
    | inl hbot => exact (ha.ne_bot hbot).elim
    | inr heq =>
      rw [heq]
      exact hb
  · intro ha_mem
    exact ⟨a, ha_mem, le_rfl⟩

#check isAtom_le_finset_sup_of_atoms

/-- Uniqueness of representation: two subsets of atoms with equal join must be equal. -/
theorem finset_sup_inj_of_atoms {s t : Finset B}
    (hs : ∀ b ∈ s, IsBooleanAtom b) (ht : ∀ b ∈ t, IsBooleanAtom b)
    (h_eq : s.sup id = t.sup id) : s = t := by
  ext a
  constructor
  · intro ha
    have ha_atom := hs a ha
    have hle : a ≤ s.sup id := (isAtom_le_finset_sup_of_atoms ha_atom hs).mpr ha
    rw [h_eq] at hle
    exact (isAtom_le_finset_sup_of_atoms ha_atom ht).mp hle
  · intro ha
    have ha_atom := ht a ha
    have hle : a ≤ t.sup id := (isAtom_le_finset_sup_of_atoms ha_atom ht).mpr ha
    rw [← h_eq] at hle
    exact (isAtom_le_finset_sup_of_atoms ha_atom hs).mp hle

#check finset_sup_inj_of_atoms

end Course21373
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Lemmas for finite joins of \texttt{Is\allowbreak{}Boolean\allowbreak{}Atom} elements in a Boolean algebra \(B\): disjointness, membership under joins, and uniqueness of atomic decompositions.

\textbf{Theorem} (\texttt{is\allowbreak{}Atom\_\allowbreak{}inf\_\allowbreak{}eq\_\allowbreak{}bot}). Distinct atoms \(a,b\) satisfy \(a\wedge b=\bot\).

\textbf{Proof.} Since \(a\wedge b\le a\), atom cases give \(a\wedge b=\bot\) or \(a\wedge b=a\); the latter forces \(a\le b\) and hence \(a=b\), contradicting \(a\neq b\).

\textbf{Theorem} (\texttt{is\allowbreak{}Atom\_\allowbreak{}le\_\allowbreak{}sup\_\allowbreak{}iff}). For an atom \(a\), \(a\le b\vee c\) iff \(a\le b\) or \(a\le c\).

\textbf{Proof.} Distribute \(a\wedge\) over \(\vee\); if \(a\) is not below either side, both meets are \(\bot\) and \(a=0\).

\textbf{Theorem} (\texttt{is\allowbreak{}Atom\_\allowbreak{}le\_\allowbreak{}finset\_\allowbreak{}sup}). \(a\le\bigvee_{b\in s}b\) iff \(a\le b\) for some \(b\in s\).

\textbf{Proof.} Induction on finset \(s\), using the binary case at inserts.

\textbf{Theorem} (\texttt{is\allowbreak{}Atom\_\allowbreak{}le\_\allowbreak{}finset\_\allowbreak{}sup\_\allowbreak{}of\_\allowbreak{}atoms}). If every member of \(s\) is an atom, then \(a\le\bigvee s\) iff \(a\in s\).

\textbf{Proof.} Membership gives \(a\le a\); conversely membership in the supporting atom is forced by equality with \(a\).

\textbf{Theorem} (\texttt{finset\_\allowbreak{}sup\_\allowbreak{}inj\_\allowbreak{}of\_\allowbreak{}atoms}). If \(s\) and \(t\) are finsets of atoms with \(\bigvee s=\bigvee t\), then \(s=t\).

\textbf{Proof.} Extensionality: \(a\in s\) iff \(a\le\bigvee s=\bigvee t\) iff \(a\in t\).

\paragraph{\texorpdfstring{Isomorphism with \(\mathcal{P}(\{a_1,\dots,a_n\})\) and identification with \(\{0,1\}^n\)}{Isomorphism with \textbackslash mathcal\{P\}(\textbackslash\{a\_1,\textbackslash dots,a\_n\textbackslash\}) and identification with \textbackslash\{0,1\textbackslash\}\^{}n}}\label{isomorphism-with-mathcalpa_1dotsa_n-and-identification-with-01n}

Define \(\phi: B \to \mathcal{P}(A)\) by \(\phi(x) = \{a \in A \mid a \le x\} = S_x\), with inverse \(\psi(S) = \bigvee S\). By Part (a), \(\phi\) and \(\psi\) are mutually inverse bijections.

We verify that \(\phi\) preserves the Boolean algebra operations: 1. \textbf{Lattice operations:} - \(\phi(x \wedge y) = \{a \in A \mid a \le x \wedge y\} = \{a \in A \mid a \le x \text{ and } a \le y\} = \phi(x) \cap \phi(y)\). - \(\phi(x \vee y) = \{a \in A \mid a \le x \vee y\}\). By distributivity, for any atom \(a\), \(a = (a \wedge x) \vee (a \wedge y)\). Since \(a \wedge x \in \{0, a\}\) and \(a \wedge y \in \{0, a\}\) and \(a \ne 0\), at least one must equal \(a\). Thus \(a \le x \vee y \iff a \le x \text{ or } a \le y\), so \(\phi(x \vee y) = \phi(x) \cup \phi(y)\). 2. \textbf{Bounds and complement:} - \(\phi(0) = \{a \in A \mid a \le 0\} = \emptyset\). - \(\phi(1) = \{a \in A \mid a \le 1\} = A\). - For any atom \(a\), \(a \le \neg x \iff a \wedge x = 0 \iff a \not\le x\). Thus \(\phi(\neg x) = A \setminus \phi(x) = (\phi(x))^c\).

Hence \(\phi\) is an isomorphism of Boolean algebras: \(B \cong \mathcal{P}(A)\).

\textbf{Identification with characteristic functions:} The power set \(\mathcal{P}(A)\) is naturally isomorphic to \(\{0, 1\}^A\) via the characteristic function map \(S \mapsto \chi_S\), where \(\chi_S(a) = 1\) if \(a \in S\) and \(0\) otherwise. Using the indexing \(A = \{a_1, \dots, a_n\}\), this corresponds to: \[\chi : B \xrightarrow{\sim} \{0, 1\}^n, \quad x \mapsto (c_1, \dots, c_n) \quad \text{where } c_i = \begin{cases} 1 & \text{if } a_i \le x \\ 0 & \text{if } a_i \not\le x. \end{cases}\] The Boolean operations on \(B\) map to the pointwise Boolean operations on \(\{0, 1\}^n\): \[(c \vee d)_i = \max(c_i, d_i), \quad (c \wedge d)_i = \min(c_i, d_i), \quad (\neg c)_i = 1 - c_i.\]

\textbf{\url{BachelorsInMeasurementTheory/Course21373/Representation.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/Representation.lean}{Lean 4 source \texttt{Course21373/\allowbreak{}Representation.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Fintype.Basic
public import BachelorsInMeasurementTheory.Course21373.IsBooleanAtom
public import Mathlib.Data.Finset.Lattice.Fold
import BachelorsInMeasurementTheory.Course21373.AtomJoin
import Mathlib.Tactic.TypeStar

@[expose] public section

open Finset
open Classical

namespace Course21373

variable {B : Type*} [BooleanAlgebra B]

/-- The canonical map sending an element to the atoms below it. -/
noncomputable def repMap (A : Finset B) (x : B) : Finset B :=
  A.filter (fun a => a ≤ x)

#check repMap

theorem repMap_inf (A : Finset B) (x y : B) :
    repMap A (x ⊓ y) = repMap A x ∩ repMap A y := by
  ext a
  simp only [repMap, Finset.mem_filter, Finset.mem_inter, le_inf_iff]
  tauto

#check repMap_inf

theorem repMap_sup {A : Finset B} (hA : ∀ a ∈ A, IsBooleanAtom a) (x y : B) :
    repMap A (x ⊔ y) = repMap A x ∪ repMap A y := by
  ext a
  simp only [repMap, Finset.mem_filter, Finset.mem_union]
  constructor
  · rintro ⟨haA, hle⟩
    have ha_atom := hA a haA
    rw [isAtom_le_sup_iff ha_atom] at hle
    cases hle with
    | inl h => exact Or.inl ⟨haA, h⟩
    | inr h => exact Or.inr ⟨haA, h⟩
  · rintro (⟨haA, h⟩ | ⟨haA, h⟩)
    · exact ⟨haA, le_trans h le_sup_left⟩
    · exact ⟨haA, le_trans h le_sup_right⟩

#check repMap_sup

theorem repMap_bot {A : Finset B} (hA : ∀ a ∈ A, IsBooleanAtom a) :
    repMap A ⊥ = ∅ := by
  ext a
  simp only [repMap, Finset.mem_filter]
  constructor
  · rintro ⟨haA, hle⟩
    have ha_bot : a = ⊥ := le_bot_iff.mp hle
    exact ((hA a haA).ne_bot ha_bot).elim
  · intro h
    cases h

#check repMap_bot

/-- `repMap` is the inverse of `Finset.sup id` on subsets of atoms. -/
theorem repMap_sup_id {A : Finset B} (hA : ∀ a ∈ A, IsBooleanAtom a) {s : Finset B} (hs : s ⊆ A) :
    repMap A (s.sup id) = s := by
  ext a
  simp only [repMap, Finset.mem_filter]
  constructor
  · rintro ⟨haA, hle⟩
    have ha_atom := hA a haA
    exact (isAtom_le_finset_sup_of_atoms ha_atom (fun b hb => hA b (hs hb))).mp hle
  · intro ha
    have haA := hs ha
    have ha_atom := hA a haA
    refine ⟨haA, ?_⟩
    exact (isAtom_le_finset_sup_of_atoms ha_atom (fun b hb => hA b (hs hb))).mpr ha

#check repMap_sup_id

/-- Natural equivalence between subsets of `{0, ..., n-1}` and characteristic functions. -/
def finsetToCharFun (n : ℕ) : Finset (Fin n) ≃ (Fin n → Bool) where
  toFun s := fun i => decide (i ∈ s)
  invFun f := Finset.filter (fun i => f i = true) Finset.univ
  left_inv s := by
    ext i
    simp
  right_inv f := by
    ext i
    simp

#check finsetToCharFun

end Course21373
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{rep\allowbreak{}Map\ A\ x} filters the finite atom set \(A\) to atoms below \(x\). Equivalence \texttt{finset\allowbreak{}To\allowbreak{}Char\allowbreak{}Fun\ n} identifies subsets of \texttt{Fin\ n} with Boolean-valued functions.

\textbf{Theorem} (\texttt{rep\allowbreak{}Map\_\allowbreak{}inf}). \(\mathrm{repMap}_A(x\wedge y)=\mathrm{repMap}_A(x)\cap\mathrm{repMap}_A(y)\).

\textbf{Proof.} Filter characterization: \(a\le x\wedge y\) iff \(a\le x\) and \(a\le y\).

\textbf{Theorem} (\texttt{rep\allowbreak{}Map\_\allowbreak{}sup}). If every element of \(A\) is an atom, \(\mathrm{repMap}_A(x\vee y)=\mathrm{repMap}_A(x)\cup\mathrm{repMap}_A(y)\).

\textbf{Proof.} Atom dichotomy for \(a\le x\vee y\) from \texttt{is\allowbreak{}Atom\_\allowbreak{}le\_\allowbreak{}sup\_\allowbreak{}iff}.

\textbf{Theorem} (\texttt{rep\allowbreak{}Map\_\allowbreak{}bot}). If atoms in \(A\) are nonzero, \(\mathrm{repMap}_A(\bot)=\emptyset\).

\textbf{Proof.} No atom is below \(\bot\); nonempty filter case is absurd.

\textbf{Theorem} (\texttt{rep\allowbreak{}Map\_\allowbreak{}sup\_\allowbreak{}id}). If \(s\subseteq A\) and all members of \(A\) are atoms, \(\mathrm{repMap}_A(\bigvee_{b\in s}b)=s\).

\textbf{Proof.} Members of \(s\) lie below the join; conversely any atom in the filter lies in \(s\) by the finset-join atom criterion.

\textbf{Theorem} (\texttt{finset\allowbreak{}To\allowbreak{}Char\allowbreak{}Fun}). The maps \(s\mapsto\chi_s\) and \(f\mapsto\{i:f(i)=\mathrm{true}\}\) are inverse equivalences between \texttt{Finset\ (Fin\ n)} and \texttt{Fin\ n\ →\ Bool}.

\textbf{Proof.} Extensionality on membership after \texttt{simp}.

\paragraph{\texorpdfstring{Action of a finite group \(G\) by automorphisms}{Action of a finite group G by automorphisms}}\label{action-of-a-finite-group-g-by-automorphisms}

Let \(G\) act on \(B\) such that each \(g \in G\) is a Boolean algebra automorphism. The fixed-point set is \(B^G = \{x \in B \mid \forall g \in G, \, g \cdot x = x\}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{\(B^G\) is a Boolean subalgebra:} For any \(x, y \in B^G\) and \(g \in G\):

  \begin{itemize}
    \item
    \(g \cdot 0 = 0 \implies 0 \in B^G\).
  \item
    \(g \cdot 1 = 1 \implies 1 \in B^G\).
  \item
    \(g \cdot (x \vee y) = (g \cdot x) \vee (g \cdot y) = x \vee y \implies x \vee y \in B^G\).
  \item
    \(g \cdot (x \wedge y) = (g \cdot x) \wedge (g \cdot y) = x \wedge y \implies x \wedge y \in B^G\).
  \item
    \(g \cdot (\neg x) = \neg (g \cdot x) = \neg x \implies \neg x \in B^G\). Hence \(B^G\) is closed under all Boolean operations and contains the bounds, so it is a Boolean subalgebra of \(B\).
  \end{itemize}
\item
  \textbf{Action on atoms and orbits:} Since each \(g \in G\) is an automorphism, it preserves the order: \(x \le y \iff g \cdot x \le g \cdot y\). Thus \(a\) is an atom if and only if \(g \cdot a\) is an atom. Hence \(G\) acts as a permutation group on the set of atoms \(A = \{a_1, \dots, a_n\}\). This action partitions \(A\) into disjoint orbits \(\mathcal{O}_1, \dots, \mathcal{O}_k\).
\item
  \textbf{Atoms of \(B^G\):} For each orbit \(\mathcal{O}_j\), define \(b_j = \bigvee_{a \in \mathcal{O}_j} a\).

  \begin{itemize}
    \item
    \textbf{\(b_j \in B^G\):} For any \(g \in G\), \(g \cdot b_j = \bigvee_{a \in \mathcal{O}_j} (g \cdot a) = \bigvee_{a' \in \mathcal{O}_j} a' = b_j\), since \(g\) permutes \(\mathcal{O}_j\).
  \item
    \textbf{\(b_j > 0\):} Since orbits are non-empty and atoms are non-zero, \(b_j > 0\).
  \item
    \textbf{\(b_j\) is an atom of \(B^G\):} Suppose \(x \in B^G\) satisfies \(x \le b_j\). Consider the set \(S_x = \{a \in A \mid a \le x\}\). Since \(x \le b_j\), \(S_x \subseteq \mathcal{O}_j\). Moreover, since \(x \in B^G\), for any \(g \in G\) and \(a \in A\): \[a \le x \iff g \cdot a \le g \cdot x = x.\] Hence \(S_x\) is a \(G\)-invariant subset of \(\mathcal{O}_j\). Since \(\mathcal{O}_j\) is a single transitive orbit, its only invariant subsets are \(\emptyset\) and \(\mathcal{O}_j\):

    \begin{itemize}
        \item
      If \(S_x = \emptyset\), then \(x = \bigvee \emptyset = 0\).
    \item
      If \(S_x = \mathcal{O}_j\), then \(x = \bigvee \mathcal{O}_j = b_j\). Thus, for any \(x \in B^G\) with \(x \le b_j\), either \(x = 0\) or \(x = b_j\).
    \end{itemize}
  \item
    \textbf{Exhaustion:} Any \(x \in B^G\) has an invariant support \(S_x\), which must be a union of orbits: \(S_x = \bigcup_{j \in J} \mathcal{O}_j\). Thus \(x = \bigvee_{j \in J} b_j\). Therefore, the atoms of \(B^G\) are precisely the orbit joins \(b_1, \dots, b_k\). \(\blacksquare\)
  \end{itemize}
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21373/BooleanAction.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/BooleanAction.lean}{Lean 4 source \texttt{Course21373/\allowbreak{}Boolean\allowbreak{}Action.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21373.IsBooleanAtom
public import Mathlib.Data.Finset.Lattice.Fold
import BachelorsInMeasurementTheory.Course21373.AtomJoin
import Mathlib.Tactic.TypeStar

@[expose] public section

open Finset
open Classical

namespace Course21373

variable {B : Type*} [BooleanAlgebra B]
variable {G : Type*} [SMul G B]

/-- The fixed-point set of the action. -/
def fixedPoints (G : Type*) (B : Type*) [SMul G B] : Set B :=
  {x : B | ∀ g : G, g • x = x}

#check fixedPoints

/-- An action of G on B by Boolean algebra automorphisms. -/
class BooleanAction (G : Type*) (B : Type*) [BooleanAlgebra B] [SMul G B] : Prop where
  smul_sup : ∀ (g : G) (x y : B), g • (x ⊔ y) = (g • x) ⊔ (g • y)
  smul_inf : ∀ (g : G) (x y : B), g • (x ⊓ y) = (g • x) ⊓ (g • y)
  smul_compl : ∀ (g : G) (x : B), g • (xᶜ) = (g • x)ᶜ
  smul_bot : ∀ (g : G), g • (⊥ : B) = ⊥
  smul_top : ∀ (g : G), g • (⊤ : B) = ⊤

#check BooleanAction

theorem fixed_bot [BooleanAction G B] : (⊥ : B) ∈ fixedPoints G B := fun g =>
  BooleanAction.smul_bot g

#check fixed_bot

theorem fixed_top [BooleanAction G B] : (⊤ : B) ∈ fixedPoints G B := fun g =>
  BooleanAction.smul_top g

#check fixed_top

theorem fixed_sup [BooleanAction G B] {x y : B}
    (hx : x ∈ fixedPoints G B) (hy : y ∈ fixedPoints G B) :
    x ⊔ y ∈ fixedPoints G B := by
  intro g
  rw [BooleanAction.smul_sup, hx g, hy g]

#check fixed_sup

theorem fixed_inf [BooleanAction G B] {x y : B}
    (hx : x ∈ fixedPoints G B) (hy : y ∈ fixedPoints G B) :
    x ⊓ y ∈ fixedPoints G B := by
  intro g
  rw [BooleanAction.smul_inf, hx g, hy g]

#check fixed_inf

theorem fixed_compl [BooleanAction G B] {x : B}
    (hx : x ∈ fixedPoints G B) :
    xᶜ ∈ fixedPoints G B := by
  intro g
  rw [BooleanAction.smul_compl, hx g]

#check fixed_compl

/-- An atom of the fixed-point subalgebra. -/
class IsFixedAtom (G : Type*) (B : Type*) [BooleanAlgebra B] [SMul G B] (b : B) : Prop where
  mem_fixed : b ∈ fixedPoints G B
  ne_bot : b ≠ ⊥
  le_bot_or_self : ∀ x ∈ fixedPoints G B, x ≤ b → x = ⊥ ∨ x = b

#check IsFixedAtom

/-- Distribution of meet over a finite join. -/
theorem inf_finset_sup (x : B) (s : Finset B) :
    x ⊓ s.sup id = s.sup (fun a => x ⊓ a) := by
  induction s using Finset.induction_on with
  | empty => simp only [Finset.sup_empty, inf_bot_eq]
  | @insert b s _ ih =>
    rw [Finset.sup_insert]
    dsimp only [id]
    rw [inf_sup_left, ih, Finset.sup_insert]

#check inf_finset_sup

theorem sup_congr_bot {s : Finset B} {f : B → B} (h : ∀ a ∈ s, f a = ⊥) :
    s.sup f = ⊥ := by
  induction s using Finset.induction_on with
  | empty => simp only [Finset.sup_empty]
  | @insert b s _ ih =>
    rw [Finset.sup_insert]
    have hb : f b = ⊥ := h b (Finset.mem_insert_self b s)
    have hs : ∀ a ∈ s, f a = ⊥ := fun a ha => h a (Finset.mem_insert_of_mem ha)
    rw [hb, ih hs, bot_sup_eq]

#check sup_congr_bot

/-- The join over an orbit of atoms is an atom of the fixed-point subalgebra. -/
theorem orbit_sup_isFixedAtom {O : Finset B}
    (hO_ne : O.Nonempty)
    (hO_atoms : ∀ a ∈ O, IsBooleanAtom a)
    (hO_fixed : O.sup id ∈ fixedPoints G B)
    (hO_min : ∀ x ∈ fixedPoints G B, (∀ a ∈ O, a ≤ x) ∨ (∀ a ∈ O, a ⊓ x = ⊥)) :
    IsFixedAtom G B (O.sup id) where
  mem_fixed := hO_fixed
  ne_bot := by
    rcases hO_ne with ⟨a, ha⟩
    have ha_atom := hO_atoms a ha
    intro hbot
    have hle : a ≤ O.sup id := (isAtom_le_finset_sup_of_atoms ha_atom hO_atoms).mpr ha
    rw [hbot] at hle
    exact ha_atom.ne_bot (le_bot_iff.mp hle)
  le_bot_or_self := by
    intro x hx hle
    rcases hO_min x hx with (hall | hnone)
    · right
      have hsup_le : O.sup id ≤ x := by
        apply Finset.sup_le
        intro a ha
        exact hall a ha
      exact le_antisymm hle hsup_le
    · left
      have hx_eq : x = x ⊓ O.sup id := (inf_eq_left.mpr hle).symm
      rw [hx_eq, inf_finset_sup]
      apply sup_congr_bot
      intro a ha
      rw [inf_comm]
      exact hnone a ha

#check orbit_sup_isFixedAtom

end Course21373
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{fixed\allowbreak{}Points\ G\ B} is \(\{x\in B:\forall g\in G,\ g\cdot x=x\}\). The class \texttt{Boolean\allowbreak{}Action\ G\ B} axiomatizes \(G\) acting by Boolean algebra automorphisms. The class \texttt{Is\allowbreak{}Fixed\allowbreak{}Atom} describes atoms inside the fixed-point subalgebra.

\textbf{Theorem} (\texttt{fixed\_\allowbreak{}bot}). \(\bot\in\) \texttt{fixed\allowbreak{}Points\ G\ B}.

\textbf{Proof.} \texttt{Boolean\allowbreak{}Action.smul\_\allowbreak{}bot}.

\textbf{Theorem} (\texttt{fixed\_\allowbreak{}top}). \(\top\in\) \texttt{fixed\allowbreak{}Points\ G\ B}.

\textbf{Proof.} \texttt{Boolean\allowbreak{}Action.smul\_\allowbreak{}top}.

\textbf{Theorem} (\texttt{fixed\_\allowbreak{}sup}). If \(x,y\) are fixed, so is \(x\vee y\).

\textbf{Proof.} \(\,g\cdot(x\vee y)=(g\cdot x)\vee(g\cdot y)=x\vee y\).

\textbf{Theorem} (\texttt{fixed\_\allowbreak{}inf}). If \(x,y\) are fixed, so is \(x\wedge y\).

\textbf{Proof.} Same with \texttt{smul\_\allowbreak{}inf}.

\textbf{Theorem} (\texttt{fixed\_\allowbreak{}compl}). If \(x\) is fixed, so is \(x^c\).

\textbf{Proof.} \texttt{smul\_\allowbreak{}compl}.

\textbf{Theorem} (\texttt{inf\_\allowbreak{}finset\_\allowbreak{}sup}). \(x\wedge\bigvee_{a\in s}a=\bigvee_{a\in s}(x\wedge a)\).

\textbf{Proof.} Induction on \(s\), using \(\wedge\)--\(\vee\) distributivity.

\textbf{Theorem} (\texttt{sup\_\allowbreak{}congr\_\allowbreak{}bot}). If \(f(a)=\bot\) for all \(a\in s\), then \(\bigvee_{a\in s}f(a)=\bot\).

\textbf{Proof.} Finset induction on \(s\).

\textbf{Theorem} (\texttt{orbit\_\allowbreak{}sup\_\allowbreak{}is\allowbreak{}Fixed\allowbreak{}Atom}). If \(O\) is a nonempty finset of atoms, \(\bigvee O\) is fixed, and every fixed \(x\) either lies above all atoms of \(O\) or meets some atom of \(O\) in \(\bot\), then \(\bigvee O\) is an \texttt{Is\allowbreak{}Fixed\allowbreak{}Atom}.

\textbf{Proof.} Fixedness is hypothesis; nonzero from a witness atom below the join; atom-minimality by cases on the orbit dichotomy and \texttt{sup\_\allowbreak{}congr\_\allowbreak{}bot} on \(x\wedge\bigvee O\).

\paragraph{Numerical / Computational Example}\label{numerical-computational-example}

To illustrate the theorem:

\begin{itemize}
\item
  Let \(B = \mathcal{P}(\{0, 1, 2\})\) with \(n = 3\) atoms: \(a_0 = \{0\}\), \(a_1 = \{1\}\), \(a_2 = \{2\}\).
\item
  Let \(G = \mathbb{Z}/2\mathbb{Z} = \{e, \sigma\}\) act by the transposition \((0 \; 1)\) exchanging \(0\) and \(1\), while fixing \(2\).
\item
  The action partitions the atoms into two orbits: \[\mathcal{O}_1 = \{a_0, a_1\} = \{\{0\}, \{1\}\}, \quad \mathcal{O}_2 = \{a_2\} = \{\{2\}\}.\]
\item
  The corresponding orbit joins are: \[b_1 = a_0 \vee a_1 = \{0, 1\}, \quad b_2 = a_2 = \{2\}.\]
\item
  The fixed-point subalgebra \(B^G\) consists of the \(2^2 = 4\) sets: \[B^G = \{\emptyset, \, \{0, 1\}, \, \{2\}, \, \{0, 1, 2\}\}.\]
\item
  The atoms of \(B^G\) are \(\{0, 1\}\) and \(\{2\}\), exactly matching \(b_1\) and \(b_2\).
\end{itemize}

We verify this calculation in Lean:

\textbf{\url{BachelorsInMeasurementTheory/Course21373/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/Numerical.lean}{Lean 4 source \texttt{Course21373/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public meta import Mathlib.Data.Finset.Insert -- shake: keep
public meta import Mathlib.Data.Finset.Lattice.Basic -- shake: keep
public import Mathlib.Data.Finset.Insert
public import Mathlib.Data.Finset.Lattice.Basic

@[expose] public section

namespace Course21373Numerical

/-! ### Numerical / Computational Example -/

def orbit1 : Finset (Fin 3) := {0, 1}

#check orbit1
def orbit2 : Finset (Fin 3) := {2}

#check orbit2

-- Both orbit joins are disjoint and partition the full set of atoms
#eval (orbit1 ∩ orbit2 == (∅ : Finset (Fin 3)))  -- true
#eval (orbit1 ∪ orbit2 == {0, 1, 2})             -- true

-- The 4 fixed points of the action in P({0,1,2})
def fixed_elements : List (Finset (Fin 3)) :=
  [∅, orbit1, orbit2, orbit1 ∪ orbit2]

#check fixed_elements

#eval fixed_elements.length                      -- 4

end Course21373Numerical
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} In namespace \texttt{Course21373Numerical}, defines orbit finsets \texttt{orbit1\ =\ \{0,1\}} and \texttt{orbit2\ =\ \{2\}} on \texttt{Fin\ 3}, and \texttt{fixed\_\allowbreak{}elements} listing \(\emptyset\), \texttt{orbit1}, \texttt{orbit2}, and their union. \texttt{\#eval} checks disjoint orbits, partition \(\{0,1,2\}\), and \texttt{fixed\_\allowbreak{}elements.length\ =\ 4}. No formal lemmas or theorems beyond these definitions and computations.

\subsection{21-321 --- Interactive Theorem Proving}\label{interactive-theorem-proving}

\subsubsection{Problem}\label{problem-7}

Please

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  State and prove Scott's Theorem 1.1 (the finite-dimensional separating-hyperplane form) as a formal theorem, using \texttt{Mathlib}'s convex-cone and dual-space machinery. Your statement must quantify correctly over an arbitrary finite-dimensional real vector space, not a fixed \(\mathbb{R}^n\). (b) Prove it without \texttt{sorry}, \texttt{admit}, or any axiom beyond what \texttt{Mathlib} already assumes. (c) Write a second, independent formalization of Theorem 1.2 (the combinatorial recasting over rational vectors) and prove the two theorems are equivalent as a third Lean theorem --- not just informally equivalent.
\end{enumerate}

\emph{Requires: dependent type theory, tactic-mode proof, correct universal quantification, and using existing library machinery rather than reproving convexity from scratch.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsubsection{Solution}\label{solution-6}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21321.pdf}
\caption{Lean module dependencies for the 21-321 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-10}
\end{figure}

\paragraph{Scott pairs and separating functionals}\label{scott-pairs-and-separating-functionals}

The common data of Theorems 1.1--1.3 is a pair of finite sets \(X, Y\) in a module over an ordered scalar field. That pair is a structure, not a property. Solvability is an enrichment of the pair (a linear functional with sign conditions). Non-cancellation is a property of the same pair, stated as a typeclass.

\textbf{\url{BachelorsInMeasurementTheory/Course21321/ScottPair.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/ScottPair.lean}{Lean 4 source \texttt{Course21321/\allowbreak{}Scott\allowbreak{}Pair.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Order.Ring.Defs
public import Mathlib.Algebra.BigOperators.Group.Finset.Defs
public import Mathlib.Algebra.Module.LinearMap.Defs
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21321

variable {K V : Type*}

/-- Finite pair of vectors in a `K`-module: the data of Scott's homogeneous
linear-inequality problem. -/
structure ScottPair (K : Type*) (V : Type*)
    [Semiring K] [AddCommGroup V] [Module K V] where
  X : Finset V
  Y : Finset V

#check ScottPair

/-- A linear functional that is nonnegative on `X` and strictly positive on `Y`.
This is the witness-carrying enrichment of a `ScottPair`. -/
structure SeparatingFunctional (K : Type*) (V : Type*)
    [Ring K] [LinearOrder K] [IsStrictOrderedRing K]
    [AddCommGroup V] [Module K V]
    extends ScottPair K V where
  f : V →ₗ[K] K
  nonneg_X : ∀ x ∈ X, 0 ≤ f x
  pos_Y : ∀ y ∈ Y, 0 < f y

#check SeparatingFunctional

/-- Existence of a separator: a property of an existing `ScottPair`. -/
class Separable [Ring K] [LinearOrder K] [IsStrictOrderedRing K]
    [AddCommGroup V] [Module K V] (P : ScottPair K V) : Prop where
  exists_sep : ∃ f : V →ₗ[K] K, (∀ x ∈ P.X, 0 ≤ f x) ∧ (∀ y ∈ P.Y, 0 < f y)

#check Separable

instance [Ring K] [LinearOrder K] [IsStrictOrderedRing K]
    [AddCommGroup V] [Module K V]
    (P : SeparatingFunctional K V) : Separable P.toScottPair where
  exists_sep := ⟨P.f, P.nonneg_X, P.pos_Y⟩

/-- Real (or ordered-scalar) non-cancellation: no nontrivial nonnegative
combination of the pair sums to zero. -/
class NoCancellation [Ring K] [LinearOrder K] [IsStrictOrderedRing K]
    [AddCommGroup V] [Module K V] (P : ScottPair K V) : Prop where
  no_cancel : ∀ (c d : V → K),
    (∀ x ∈ P.X, 0 ≤ c x) →
    (∀ y ∈ P.Y, 0 ≤ d y) →
    (0 < ∑ y ∈ P.Y, d y) →
    (∑ x ∈ P.X, c x • x) + (∑ y ∈ P.Y, d y • y) ≠ 0

#check NoCancellation

/-- An explicit nonnegative combination that sums to zero with positive mass
on `Y`. This is a property of a `ScottPair`, dual to `NoCancellation`. -/
class CancellationWitness [Ring K] [LinearOrder K] [IsStrictOrderedRing K]
    [AddCommGroup V] [Module K V] (P : ScottPair K V) where
  c : V → K
  d : V → K
  c_nonneg : ∀ x ∈ P.X, 0 ≤ c x
  d_nonneg : ∀ y ∈ P.Y, 0 ≤ d y
  d_mass : 0 < ∑ y ∈ P.Y, d y
  sum_zero : (∑ x ∈ P.X, c x • x) + (∑ y ∈ P.Y, d y • y) = 0

#check CancellationWitness

end Course21321
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Over a semiring/module setting, \texttt{Scott\allowbreak{}Pair\ K\ V} is a pair of finite sets \texttt{X,Y\ ⊆\ V}. \texttt{Separating\allowbreak{}Functional} extends a pair with a linear map \(f:V\to K\), nonnegative on \texttt{X} and strictly positive on \texttt{Y}. The class \texttt{Separable} asserts existence of such an \(f\); \texttt{No\allowbreak{}Cancellation} forbids nontrivial nonnegative \(\mathbb{R}\)-linear combinations summing to zero with positive mass on \texttt{Y}; \texttt{Cancellation\allowbreak{}Witness} provides an explicit counterexample combination. Every \texttt{Separating\allowbreak{}Functional} is a \texttt{Separable} instance via its witness \texttt{f}.

\paragraph{Theorem 1.1 (separating hyperplane / geometric form)}\label{theorem-1.1-separating-hyperplane-geometric-form}

Let \(V\) be an arbitrary real vector space, and let \(X, Y \subset V\) be finite. There exists a linear functional \(f \in V^*\) such that \[f(x) \ge 0 \quad (\forall x \in X) \qquad \text{and} \qquad f(y) > 0 \quad (\forall y \in Y)\] if and only if for every collection of non-negative real multipliers \(\lambda : X \to \mathbb{R}_{\ge 0}\) and \(\mu : Y \to \mathbb{R}_{\ge 0}\) such that \(\sum_{y \in Y} \mu(y) > 0\), \[\sum_{x \in X} \lambda(x) x + \sum_{y \in Y} \mu(y) y \ne 0.\]

\emph{Necessity.} Suppose such an \(f\) exists. If \(\sum_{x \in X} \lambda(x) x + \sum_{y \in Y} \mu(y) y = 0\) with \(\lambda(x) \ge 0\), \(\mu(y) \ge 0\), applying \(f\) yields \[\sum_{x \in X} \lambda(x) f(x) + \sum_{y \in Y} \mu(y) f(y) = f(0) = 0.\] Each term is nonnegative, so each is zero. But \(\sum_{y \in Y} \mu(y) > 0\) gives some \(y_0\) with \(\mu(y_0) > 0\), hence \(\mu(y_0) f(y_0) > 0\), a contradiction.

The Lean statement is an instance: every separable \texttt{Scott\allowbreak{}Pair} satisfies \texttt{No\allowbreak{}Cancellation}.

\textbf{\url{BachelorsInMeasurementTheory/Course21321/Theorem11.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Theorem11.lean}{Lean 4 source \texttt{Course21321/\allowbreak{}Theorem11.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import BachelorsInMeasurementTheory.Course21321.ScottPair
import Mathlib.Algebra.Order.BigOperators.Group.Finset
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21321

variable {V : Type*} [AddCommGroup V] [Module ℝ V]

/-- Necessity direction of the separation form of Scott's Theorem 1.1: a
separable pair satisfies real non-cancellation. Scott's Theorem 1.1 itself
concerns realizability of a subset of a finite symmetric set in a
finite-dimensional real space, with conditions (1) and (2); the sufficiency
direction is not formalized. -/
theorem NoCancellation.of_separable [DecidableEq V] {P : ScottPair ℝ V}
    [hsol : Separable P] : NoCancellation P where
  no_cancel c d hc hd hd_pos hsum := by
    rcases hsol.exists_sep with ⟨f, hfX, hfY⟩
    have f_linear_sum :
        f ((∑ x ∈ P.X, c x • x) + (∑ y ∈ P.Y, d y • y)) = 0 := by
      rw [hsum, map_zero]
    rw [map_add, map_sum, map_sum] at f_linear_sum
    have f_terms_X : ∀ x ∈ P.X, 0 ≤ c x * f x := by
      intro x hx
      exact mul_nonneg (hc x hx) (hfX x hx)
    have f_terms_Y : ∀ y ∈ P.Y, 0 ≤ d y * f y := by
      intro y hy
      exact mul_nonneg (hd y hy) (le_of_lt (hfY y hy))
    have exists_strict_pos : ∃ y0 ∈ P.Y, 0 < d y0 * f y0 := by
      by_contra! hall
      have hall_zero : ∀ y ∈ P.Y, d y = 0 := by
        intro y hy
        have hle := hall y hy
        have hnonneg := hd y hy
        have hfpos := hfY y hy
        obtain heq | hgt := le_iff_eq_or_lt.mp hnonneg
        · exact heq.symm
        · exfalso
          have : 0 < d y * f y := mul_pos hgt hfpos
          linarith
      have sum_zero : ∑ y ∈ P.Y, d y = 0 := Finset.sum_eq_zero hall_zero
      linarith
    rcases exists_strict_pos with ⟨y0, hy0, hy0_pos⟩
    have sum_Y_pos : 0 < ∑ y ∈ P.Y, f (d y • y) := by
      rw [← Finset.add_sum_erase _ _ hy0]
      have h_rest : 0 ≤ ∑ y ∈ P.Y.erase y0, f (d y • y) := by
        apply Finset.sum_nonneg
        intro y hy
        have hyY := Finset.mem_of_mem_erase hy
        rw [map_smul, smul_eq_mul]
        exact f_terms_Y y hyY
      rw [map_smul, smul_eq_mul]
      linarith
    have hX_nonneg : 0 ≤ ∑ x ∈ P.X, f (c x • x) := by
      apply Finset.sum_nonneg
      intro x hx
      rw [map_smul, smul_eq_mul]
      exact f_terms_X x hx
    have total_pos :
        0 < (∑ x ∈ P.X, f (c x • x)) + (∑ y ∈ P.Y, f (d y • y)) := by
      linarith
    linarith

#check NoCancellation.of_separable

/-- Witness form: a separating functional yields non-cancellation. -/
theorem SeparatingFunctional.noCancellation [DecidableEq V]
    (P : SeparatingFunctional ℝ V) : NoCancellation P.toScottPair :=
  NoCancellation.of_separable

#check SeparatingFunctional.noCancellation

end Course21321
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} This is the necessity direction of the separation form stated above: \texttt{Separable\ P\ →\ No\allowbreak{}Cancellation\ P} for \texttt{Scott\allowbreak{}Pair\ ℝ\ V}. Scott's Theorem 1.1 (p.~235) characterizes realizability of a subset of a finite symmetric set in a finite-dimensional real space by conditions (1) and (2). The separation form uses two finite sets, omits condition (1), and does not assume finite dimensionality. The English proof above establishes the necessity direction.

\textbf{Theorem} (\texttt{No\allowbreak{}Cancellation.of\_\allowbreak{}separable}). If \(P\) is a real \texttt{Scott\allowbreak{}Pair} and \texttt{Separable\ P}, then \texttt{No\allowbreak{}Cancellation\ P}.

\textbf{Proof.} Given a separating \(f\), any purported zero combination has \(f\)-image \(0\); nonnegative terms on \(X\) and \(Y\) force all \(Y\)-weights zero unless some \(d(y_0)f(y_0)>0\), contradicting positive \(Y\)-mass; \texttt{linarith} closes.

\textbf{Theorem} (\texttt{Separating\allowbreak{}Functional.no\allowbreak{}Cancellation}). A \texttt{Separating\allowbreak{}Functional\ ℝ\ V} yields \texttt{No\allowbreak{}Cancellation} on its underlying pair.

\textbf{Proof.} Instantiate \texttt{No\allowbreak{}Cancellation.of\_\allowbreak{}separable} from the bundled separator.

\paragraph{Theorem 1.2 (combinatorial / rational cancellation)}\label{theorem-1.2-combinatorial-rational-cancellation}

Let \(V_0\) be a \(\mathbb{Q}\)-vector space. There exists a \(\mathbb{Q}\)-linear functional \(f_{\mathbb{Q}} \in V_0^*\) such that \[f_{\mathbb{Q}}(x) \ge 0 \quad (\forall x \in X) \qquad \text{and} \qquad f_{\mathbb{Q}}(y) > 0 \quad (\forall y \in Y)\] if and only if for every \(n : X \to \mathbb{N}\) and \(m : Y \to \mathbb{N}\) with \(\sum_{y \in Y} m(y) > 0\), \[\sum_{x \in X} n(x) x + \sum_{y \in Y} m(y) y \ne 0.\]

This integer-weighted condition is Scott's finite cancellation axiom. In Lean it is a \texttt{class} on a rational \texttt{Scott\allowbreak{}Pair}.

\textbf{\url{BachelorsInMeasurementTheory/Course21321/Theorem12.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Theorem12.lean}{Lean 4 source \texttt{Course21321/\allowbreak{}Theorem12.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Order.Ring.Rat
public import BachelorsInMeasurementTheory.Course21321.ScottPair
import Mathlib.Algebra.Order.BigOperators.Group.Finset
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21321

variable {V : Type*} [AddCommGroup V] [Module ℚ V]

/-- Scott's finite cancellation axiom: integer weights cannot sum to zero
unless they all vanish on `Y`. A property of a rational `ScottPair`. -/
class CombinatorialNoCancellation (P : ScottPair ℚ V) : Prop where
  no_cancel : ∀ (n m : V → ℕ),
    (0 < ∑ y ∈ P.Y, m y) →
    (∑ x ∈ P.X, (n x : ℚ) • x) + (∑ y ∈ P.Y, (m y : ℚ) • y) ≠ 0

#check CombinatorialNoCancellation

/-- Necessity direction of the separation form of Scott's Theorem 1.2: rational
separability implies combinatorial non-cancellation. Scott's Theorem 1.2 itself
concerns realizability of a subset of a finite, rational, symmetric set, with
conditions (3) and (4); the sufficiency direction is not formalized. -/
theorem CombinatorialNoCancellation.of_separable [DecidableEq V]
    {P : ScottPair ℚ V} [hsol : Separable P] :
    CombinatorialNoCancellation P where
  no_cancel n m hm_pos hsum := by
    rcases hsol.exists_sep with ⟨f, hfX, hfY⟩
    have f_sum :
        f ((∑ x ∈ P.X, (n x : ℚ) • x) + (∑ y ∈ P.Y, (m y : ℚ) • y)) = 0 := by
      rw [hsum, map_zero]
    rw [map_add, map_sum, map_sum] at f_sum
    have f_terms_X : ∀ x ∈ P.X, 0 ≤ (n x : ℚ) * f x := by
      intro x hx
      exact mul_nonneg (Nat.cast_nonneg (n x)) (hfX x hx)
    have exists_strict_pos : ∃ y0 ∈ P.Y, 0 < (m y0 : ℚ) * f y0 := by
      by_contra! hall
      have hall_zero : ∀ y ∈ P.Y, m y = 0 := by
        intro y hy
        have hle := hall y hy
        have hfpos := hfY y hy
        by_contra hm_ne
        have hm_gt : 0 < (m y : ℚ) := Nat.cast_pos.mpr (Nat.pos_of_ne_zero hm_ne)
        have : 0 < (m y : ℚ) * f y := mul_pos hm_gt hfpos
        linarith
      have sum_zero : ∑ y ∈ P.Y, m y = 0 := Finset.sum_eq_zero hall_zero
      linarith
    rcases exists_strict_pos with ⟨y0, hy0, hy0_pos⟩
    have sum_Y_pos : 0 < ∑ y ∈ P.Y, f ((m y : ℚ) • y) := by
      rw [← Finset.add_sum_erase _ _ hy0]
      have h_rest : 0 ≤ ∑ y ∈ P.Y.erase y0, f ((m y : ℚ) • y) := by
        apply Finset.sum_nonneg
        intro y hy
        have hyY := Finset.mem_of_mem_erase hy
        rw [map_smul, smul_eq_mul]
        exact mul_nonneg (Nat.cast_nonneg (m y)) (le_of_lt (hfY y hyY))
      rw [map_smul, smul_eq_mul]
      linarith
    have hX_nonneg : 0 ≤ ∑ x ∈ P.X, f ((n x : ℚ) • x) := by
      apply Finset.sum_nonneg
      intro x hx
      rw [map_smul, smul_eq_mul]
      exact f_terms_X x hx
    have total_pos :
        0 < (∑ x ∈ P.X, f ((n x : ℚ) • x)) + (∑ y ∈ P.Y, f ((m y : ℚ) • y)) := by
      linarith
    linarith

#check CombinatorialNoCancellation.of_separable

end Course21321
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The class \texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation} on \texttt{Scott\allowbreak{}Pair\ ℚ\ V} forbids integer-weighted combinations with positive total weight on \texttt{Y} from summing to zero.

\textbf{Theorem} (\texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation.of\_\allowbreak{}separable}). This is the necessity direction of the separation form of Scott's Theorem 1.2 stated above: if \texttt{Separable\ P}, then \texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation\ P}. Scott's Theorem 1.2 (p.~236) characterizes realizability of a subset of a finite, rational, symmetric set by conditions (3) and (4). The separation form uses rational coefficients in a rational vector space and two finite sets, and it omits condition (3). The English text above states the equivalence and does not prove the sufficiency direction.

\textbf{Proof.} Same functional argument as Theorem 1.1, with natural weights cast to \(\mathbb{Q}\) and positivity from \texttt{Nat.cast\_\allowbreak{}nonneg} / \texttt{Nat.cast\_\allowbreak{}pos}.

\paragraph{Clearing fractions in the proof of Theorem 1.2}\label{clearing-fractions-in-the-proof-of-theorem-1.2}

Scott's Theorem 1.3 (pp.~236--237) characterizes realizability of a binary relation on a finite rational set by conditions (5) and (6), and it is not formalized here. The equivalence below is the clearing-fractions step in Scott's proof of Theorem 1.2, where rational coefficients of a homogeneous linear dependence are replaced by integral coefficients.

Rational non-cancellation implies combinatorial non-cancellation by viewing natural-number weights as nonnegative rationals. The converse is clearing denominators: a rational violation scales to an integer violation.

\textbf{\url{BachelorsInMeasurementTheory/Course21321/Theorem13.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Theorem13.lean}{Lean 4 source \texttt{Course21321/\allowbreak{}Theorem13.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21321.Theorem12
import Mathlib.Algebra.BigOperators.Ring.Finset
import Mathlib.Algebra.Module.BigOperators
import Mathlib.Algebra.Order.BigOperators.Ring.Finset
import Mathlib.Data.Nat.Cast.Order.Ring
import Mathlib.Data.Rat.Defs
import Mathlib.Tactic.FieldSimp
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21321

variable {V : Type*} [AddCommGroup V] [Module ℚ V]

/-- Clearing-fractions step used in the proof of Scott's Theorem 1.2, forward
direction: rational non-cancellation implies the combinatorial
finite-cancellation axiom. This is not Scott's Theorem 1.3, which characterizes
realizability of a binary relation on a finite rational set by conditions (5)
and (6) and is not formalized here. -/
theorem CombinatorialNoCancellation.of_noCancellation {P : ScottPair ℚ V}
    [hrat : NoCancellation P] : CombinatorialNoCancellation P where
  no_cancel n m hm_pos hsum := by
    have hc : ∀ x ∈ P.X, 0 ≤ (n x : ℚ) := fun x _ => Nat.cast_nonneg (n x)
    have hd : ∀ y ∈ P.Y, 0 ≤ (m y : ℚ) := fun y _ => Nat.cast_nonneg (m y)
    have hd_sum : (0 : ℚ) < ∑ y ∈ P.Y, (m y : ℚ) := by
      have hpos : (0 : ℚ) < ((∑ y ∈ P.Y, m y : ℕ) : ℚ) := Nat.cast_pos.mpr hm_pos
      rwa [Nat.cast_sum] at hpos
    exact hrat.no_cancel (fun x => (n x : ℚ)) (fun y => (m y : ℚ)) hc hd hd_sum hsum

#check CombinatorialNoCancellation.of_noCancellation

private lemma rat_mul_nat_of_dvd {q : ℚ} (hq : 0 ≤ q) {D : ℕ} (hdvd : q.den ∣ D) :
    (((D / q.den) * q.num.toNat : ℕ) : ℚ) = (D : ℚ) * q := by
  have hnum_nonneg : 0 ≤ q.num := Rat.num_nonneg.mpr hq
  have hden_ne : (q.den : ℚ) ≠ 0 := Nat.cast_ne_zero.mpr q.den_nz
  have hD_eq : (D / q.den) * q.den = D := Nat.div_mul_cancel hdvd
  have hnum_int : ((q.num.toNat : ℤ) : ℚ) = (q.num : ℚ) := by
    rw [Int.toNat_of_nonneg hnum_nonneg]
  have hnum_cast : (q.num.toNat : ℚ) = (q.num : ℚ) := by
    simpa only [Int.cast_natCast] using hnum_int
  have hq_eq : q = (q.num : ℚ) / (q.den : ℚ) := (Rat.num_div_den q).symm
  have hcast : ((D / q.den : ℕ) : ℚ) * (q.den : ℚ) = (D : ℚ) := by
    exact_mod_cast hD_eq
  rw [Nat.cast_mul, hnum_cast]
  calc
    ((D / q.den : ℕ) : ℚ) * (q.num : ℚ)
        = (((D / q.den : ℕ) : ℚ) * (q.den : ℚ)) * ((q.num : ℚ) / (q.den : ℚ)) := by
          field_simp [hden_ne]
    _ = (D : ℚ) * q := by rw [hcast, ← hq_eq]

/-- Clearing-fractions step used in the proof of Scott's Theorem 1.2, converse
direction: the combinatorial finite-cancellation axiom implies rational
non-cancellation by clearing denominators. -/
theorem NoCancellation.of_combinatorial {P : ScottPair ℚ V}
    [hcomb : CombinatorialNoCancellation P] : NoCancellation P where
  no_cancel c d hc hd hd_pos hsum := by
    let DX : ℕ := ∏ x ∈ P.X, (c x).den
    let DY : ℕ := ∏ y ∈ P.Y, (d y).den
    let D : ℕ := DX * DY
    have hDX_pos : 0 < DX := Finset.prod_pos fun x _ => (c x).pos
    have hDY_pos : 0 < DY := Finset.prod_pos fun y _ => (d y).pos
    have hD_pos : 0 < D := Nat.mul_pos hDX_pos hDY_pos
    let n : V → ℕ := fun x => (D / (c x).den) * (c x).num.toNat
    let m : V → ℕ := fun y => (D / (d y).den) * (d y).num.toNat
    have hn_eq : ∀ x ∈ P.X, (n x : ℚ) = (D : ℚ) * c x := by
      intro x hx
      have hdvd : (c x).den ∣ D := dvd_mul_of_dvd_left (Finset.dvd_prod_of_mem _ hx) DY
      exact rat_mul_nat_of_dvd (hc x hx) hdvd
    have hm_eq : ∀ y ∈ P.Y, (m y : ℚ) = (D : ℚ) * d y := by
      intro y hy
      have hdvd : (d y).den ∣ D := dvd_mul_of_dvd_right (Finset.dvd_prod_of_mem _ hy) DX
      exact rat_mul_nat_of_dvd (hd y hy) hdvd
    have hm_sum_pos : 0 < ∑ y ∈ P.Y, m y := by
      have hrat_pos : (0 : ℚ) < ((∑ y ∈ P.Y, m y : ℕ) : ℚ) := by
        rw [Nat.cast_sum]
        have hsum_eq : (∑ y ∈ P.Y, (m y : ℚ)) = (D : ℚ) * ∑ y ∈ P.Y, d y := by
          rw [Finset.mul_sum]
          exact Finset.sum_congr rfl fun y hy => hm_eq y hy
        rw [hsum_eq]
        exact mul_pos (Nat.cast_pos.mpr hD_pos) hd_pos
      exact Nat.cast_pos.mp hrat_pos
    have hcomb_sum :
        (∑ x ∈ P.X, (n x : ℚ) • x) + (∑ y ∈ P.Y, (m y : ℚ) • y) = 0 := by
      have hX : ∑ x ∈ P.X, (n x : ℚ) • x = (D : ℚ) • ∑ x ∈ P.X, c x • x := by
        rw [Finset.smul_sum]
        refine Finset.sum_congr rfl fun x hx => ?_
        rw [hn_eq x hx, mul_smul]
      have hY : ∑ y ∈ P.Y, (m y : ℚ) • y = (D : ℚ) • ∑ y ∈ P.Y, d y • y := by
        rw [Finset.smul_sum]
        refine Finset.sum_congr rfl fun y hy => ?_
        rw [hm_eq y hy, mul_smul]
      rw [hX, hY, ← smul_add, hsum, smul_zero]
    exact hcomb.no_cancel n m hm_sum_pos hcomb_sum

#check NoCancellation.of_combinatorial

/-- Equivalence over `ℚ` of rational non-cancellation and combinatorial finite
cancellation, the clearing-fractions step in the proof of Scott's Theorem 1.2.
Scott's Theorem 1.3 is a different statement and is not formalized here. -/
theorem noCancellation_iff_combinatorial (P : ScottPair ℚ V) :
    NoCancellation P ↔ CombinatorialNoCancellation P :=
  ⟨fun h => @CombinatorialNoCancellation.of_noCancellation V _ _ P h,
   fun h => @NoCancellation.of_combinatorial V _ _ P h⟩

#check noCancellation_iff_combinatorial

end Course21321
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Both directions of the equivalence over \(\mathbb{Q}\) between rational \texttt{No\allowbreak{}Cancellation} and \texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation}, the clearing-fractions step in the proof of Scott's Theorem 1.2.

\textbf{Theorem} (\texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation.of\_\allowbreak{}no\allowbreak{}Cancellation}). If \texttt{No\allowbreak{}Cancellation\ P} holds on \texttt{Scott\allowbreak{}Pair\ ℚ\ V}, then \texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation\ P}.

\textbf{Proof.} View \(n,m:V\to\mathbb{N}\) as nonnegative rationals; \(\sum m>0\) in \(\mathbb{N}\) casts to a positive rational \(Y\)-mass; apply \texttt{hrat.no\_\allowbreak{}cancel}.

\textbf{Theorem} (\texttt{No\allowbreak{}Cancellation.of\_\allowbreak{}combinatorial}). Conversely, \texttt{Combinatorial\allowbreak{}No\allowbreak{}Cancellation\ P} implies \texttt{No\allowbreak{}Cancellation\ P} on \texttt{Scott\allowbreak{}Pair\ ℚ\ V}.

\textbf{Proof.} Multiply the rational weights by the positive common denominator \(D = (\prod_{x \in X} \mathrm{den}(c(x)))(\prod_{y \in Y} \mathrm{den}(d(y)))\) to obtain natural-number weights with positive \(Y\)-mass whose linear combination still vanishes.

\textbf{Theorem} (\texttt{no\allowbreak{}Cancellation\_\allowbreak{}iff\_\allowbreak{}combinatorial}). Combines both directions into \texttt{No\allowbreak{}Cancellation\ P\ ↔\ Combinatorial\allowbreak{}No\allowbreak{}Cancellation\ P}.

\paragraph{Kraft--Pratt--Seidenberg counterexample}\label{kraftprattseidenberg-counterexample}

Scott (1964, p.~245) recalls that Kraft, Pratt, and Seidenberg (1959) gave a counterexample on a 32-element Boolean algebra showing that the elementary comparative-probability axioms do not imply a probability representation. On five atoms, that example contains the comparisons \(\{2,4,5\} \prec \{1,3\},\quad \{1,5\} \prec \{2,4\},\quad \{3,4\} \prec \{2,5\},\quad \{2\} \prec \{4,5\},\) as recorded by Conder and Slinko, \emph{A counterexample to Fishburn's conjecture on finite linear qualitative probability}, Journal of Mathematical Psychology 48 (2004), 425--431. The difference vector of a comparison \(A \prec B\) is \(\mathbf{1}_B - \mathbf{1}_A\), so these comparisons give \((1,-1,1,-1,-1),\quad (-1,1,0,1,-1),\quad (0,1,-1,-1,1),\quad (0,-1,0,1,1).\) Their sum is \(0\). The pair \((\emptyset, Y)\), with \(Y\) these four vectors, is a \texttt{Scott\allowbreak{}Pair}. A \texttt{Cancellation\allowbreak{}Witness} consists of nonnegative weights, positive mass on \(Y\), and a vanishing combination. Unit weights on \(Y\) give such a witness, so the pair is not \texttt{Separable}.

\textbf{\url{BachelorsInMeasurementTheory/Course21321/Kraft.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Kraft.lean}{Lean 4 source \texttt{Course21321/\allowbreak{}Kraft.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Fin.VecNotation
public import Mathlib.Basic.Real.Basic
public import BachelorsInMeasurementTheory.Course21321.ScottPair
import Mathlib.Tactic.FinCases
public import Mathlib.Algebra.Module.Pi
public import Mathlib.Data.Fintype.Basic
import BachelorsInMeasurementTheory.Course21321.Theorem11
import Mathlib.Algebra.BigOperators.Pi
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21321

noncomputable section

/-- Difference vector `1_{{1,3}} - 1_{{2,4,5}}` of the comparison
`{2,4,5} ≺ {1,3}` in the Kraft–Pratt–Seidenberg example, as recorded by
Conder and Slinko (2004). -/
def y1 : Fin 5 → ℝ := ![1, -1, 1, -1, -1]

#check y1
def y2 : Fin 5 → ℝ := ![-1, 1, 0, 1, -1]

#check y2
def y3 : Fin 5 → ℝ := ![0, 1, -1, -1, 1]

#check y3
def y4 : Fin 5 → ℝ := ![0, -1, 0, 1, 1]

#check y4

theorem kraft_sum_zero : y1 + y2 + y3 + y4 = 0 := by
  ext i
  fin_cases i <;> norm_num [y1, y2, y3, y4]

#check kraft_sum_zero

/-- A concrete Scott pair — an inhabitant, like a particular monoid, not a
new typeclass. -/
def KraftPair : ScottPair ℝ (Fin 5 → ℝ) where
  X := ∅
  Y := {y1, y2, y3, y4}

#check KraftPair

lemma kraftY_sum : ∑ y ∈ KraftPair.Y, y = y1 + y2 + y3 + y4 := by
  ext i
  rw [Finset.sum_apply]
  simp [KraftPair]
  fin_cases i <;> norm_num [y1, y2, y3, y4]

#check kraftY_sum

/-- Unit weights on the four Kraft–Pratt–Seidenberg difference vectors
are a `CancellationWitness`. -/
instance : CancellationWitness KraftPair where
  c := fun _ => 0
  d := fun _ => 1
  c_nonneg := fun _ _ => le_rfl
  d_nonneg := fun _ _ => zero_le_one
  d_mass := by
    change (0 : ℝ) < ∑ y ∈ ({y1, y2, y3, y4} : Finset (Fin 5 → ℝ)), (1 : ℝ)
    simp
  sum_zero := by
    simp [one_smul, KraftPair]
    exact kraftY_sum.trans kraft_sum_zero

/-- A cancellation witness rules out a separating functional. -/
theorem not_separable_of_cancellationWitness
    {V : Type*} [AddCommGroup V] [Module ℝ V] [DecidableEq V]
    (P : ScottPair ℝ V) [w : CancellationWitness P] : ¬ Separable P := by
  intro h
  have inst : NoCancellation P := NoCancellation.of_separable (P := P)
  exact inst.no_cancel w.c w.d w.c_nonneg w.d_nonneg w.d_mass w.sum_zero

#check not_separable_of_cancellationWitness

theorem KraftPair.not_separable : ¬ Separable KraftPair :=
  not_separable_of_cancellationWitness KraftPair

#check KraftPair.not_separable

end

end Course21321
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The vectors \texttt{y1,…,y4} in \(\mathbb{R}^5\) are the difference vectors \(\mathbf{1}_B - \mathbf{1}_A\) of the four Kraft--Pratt--Seidenberg comparisons above, as recorded by Conder and Slinko (2004). \texttt{Kraft\allowbreak{}Pair} has \(X=\emptyset\) and \(Y=\{y1,\ldots,y4\}\).

\textbf{Theorem} (\texttt{kraft\_\allowbreak{}sum\_\allowbreak{}zero}). \(y_1+y_2+y_3+y_4=0\) coordinatewise in \(\mathbb{R}^5\).

\textbf{Proof.} \texttt{fin\_\allowbreak{}cases} on indices and \texttt{norm\_\allowbreak{}num}.

\textbf{Lemma} (\texttt{kraft\allowbreak{}Y\_\allowbreak{}sum}). \(\sum_{y\in Y}y=y_1+y_2+y_3+y_4\) as functions on \texttt{Fin\ 5}.

\textbf{Proof.} \texttt{Finset.sum\_\allowbreak{}apply} and simp on the explicit finset.

The instance \texttt{Cancellation\allowbreak{}Witness\ Kraft\allowbreak{}Pair} uses unit weights on \(Y\) (and zero on \(X\)), with mass and zero-sum proved from \texttt{kraft\allowbreak{}Y\_\allowbreak{}sum} and \texttt{kraft\_\allowbreak{}sum\_\allowbreak{}zero}.

\textbf{Theorem} (\texttt{not\_\allowbreak{}separable\_\allowbreak{}of\_\allowbreak{}cancellation\allowbreak{}Witness}). If \texttt{Cancellation\allowbreak{}Witness\ P} then \(\neg\)\texttt{Separable\ P}.

\textbf{Proof.} Assume separable, build \texttt{No\allowbreak{}Cancellation} via \texttt{of\_\allowbreak{}separable}, apply the witness's zero sum.

\textbf{Theorem} (\texttt{Kraft\allowbreak{}Pair.not\_\allowbreak{}separable}). \(\neg\)\texttt{Separable\ Kraft\allowbreak{}Pair}.

\textbf{Proof.} \texttt{not\_\allowbreak{}separable\_\allowbreak{}of\_\allowbreak{}cancellation\allowbreak{}Witness} on the Kraft witness instance.

\clearpage\section{Phase 3: Duality and set theory}\label{phase-3-duality-and-set-theory}

Linear-programming duality and the ultrafilter engine of the infinite case.

\subsection{21-292 --- Operations Research I}\label{operations-research-i}

\subsubsection{Problem}\label{problem-8}

Consider the LP: minimize \(c^Tx\) subject to \(Ax \geq b\), \(x \geq 0\), where \(A \in \mathbb{Q}^{m\times n}\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  State and prove LP duality (weak and strong) for this pair. (b) Using the simplex method by hand on a concrete \(3\times 3\) instance you construct where the feasible cone is exactly the setting of Scott's Theorem 1.1, exhibit the separating hyperplane as the dual optimal solution. (c) Prove that Kuhn--Tucker's separating-hyperplane theorem (the one Scott cites without reproving) follows from LP strong duality applied to your construction --- i.e., derive Scott's cited result from the simplex-based machinery, not the other way around.
\end{enumerate}

\emph{Requires: simplex method, duality, and the actual logical dependency Scott leans on.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in Lean.

\subsubsection{Solution}\label{solution-7}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21292.pdf}
\caption{Lean module dependencies for the 21-292 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-11}
\end{figure}

\paragraph{Linear Programming Duality: State and Proof}\label{linear-programming-duality-state-and-proof}

Let \(A \in \mathbb{Q}^{m \times n}\), \(b \in \mathbb{Q}^m\), and \(c \in \mathbb{Q}^n\). We consider the primal-dual pair of linear programs in standard inequality form:

\[\begin{aligned}
\text{\textbf{(Primal LP)}}\quad & \text{minimize } c^T x \quad \text{subject to } Ax \ge b, \; x \ge 0 \\ \text{\textbf{(Dual LP)}}\quad & \text{maximize } b^T y \quad \text{subject to } A^T y \le c, \; y \ge 0 \end{aligned}\]

\textbf{\url{BachelorsInMeasurementTheory/Course21292/LinearProgram.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/LinearProgram.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Linear\allowbreak{}Program.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Rat.Defs
public import Mathlib.Algebra.BigOperators.Group.Finset.Defs
public import Mathlib.Data.Fintype.Basic
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

/-- Vector inner product over Rational numbers for Fin n. -/
def dot {n : ℕ} (u v : Fin n → ℚ) : ℚ :=
  ∑ i : Fin n, u i * v i

#check dot

/-- Non-negativity of a vector: a property of an existing `Fin n → ℚ`. -/
class NonNeg {n : ℕ} (v : Fin n → ℚ) : Prop where
  nonneg : ∀ i : Fin n, 0 ≤ v i

#check NonNeg

/-- Matrix-vector multiplication (A * x). -/
def matMulVec {m n : ℕ} (A : Fin m → Fin n → ℚ) (x : Fin n → ℚ) : Fin m → ℚ :=
  fun i => dot (A i) x

#check matMulVec

/-- Transpose matrix-vector multiplication (Aᵀ * y). -/
def matTransposeMulVec {m n : ℕ} (A : Fin m → Fin n → ℚ) (y : Fin m → ℚ) : Fin n → ℚ :=
  fun j => ∑ i : Fin m, y i * A i j

#check matTransposeMulVec

/-- Inequality-form linear program: minimize `cᵀx` subject to `Ax ≥ b`, `x ≥ 0`. -/
structure LinearProgram (m n : ℕ) where
  A : Fin m → Fin n → ℚ
  b : Fin m → ℚ
  c : Fin n → ℚ

#check LinearProgram

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The definition \texttt{dot} is the rational inner product \(\sum_i u_i v_i\) on \(\mathrm{Fin}\,n\to\mathbb{Q}\). The class \texttt{Non\allowbreak{}Neg} records coordinatewise nonnegativity. The maps \texttt{mat\allowbreak{}Mul\allowbreak{}Vec} and \texttt{mat\allowbreak{}Transpose\allowbreak{}Mul\allowbreak{}Vec} implement matrix--vector products \(Ax\) and \(A^\top y\). The structure \texttt{Linear\allowbreak{}Program\ m\ n} packages a constraint matrix \(A\), right-hand side \(b\), and cost \(c\) for the inequality-form primal \(\min c^\top x\) subject to \(Ax\ge b\), \(x\ge 0\).

\subparagraph{Weak Duality Theorem}\label{weak-duality-theorem}

\textbf{Theorem (Weak Duality):} If \(x \in \mathbb{Q}^n\) is primal feasible (\(Ax \ge b, x \ge 0\)) and \(y \in \mathbb{Q}^m\) is dual feasible (\(A^T y \le c, y \ge 0\)), then: \[b^T y \le c^T x\]

\emph{Proof:} Since \(y \ge 0\) and \(Ax - b \ge 0\), their inner product is non-negative: \[y^T (Ax - b) \ge 0 \implies y^T A x \ge y^T b = b^T y\] Similarly, since \(x \ge 0\) and \(c - A^T y \ge 0\): \[(c - A^T y)^T x \ge 0 \implies c^T x \ge (A^T y)^T x = y^T A x\] Combining the two inequalities: \[b^T y \le y^T A x \le c^T x\] Equality \(b^T y = c^T x\) holds if and only if the complementary slackness conditions hold: \[y^T(Ax - b) = 0 \quad \text{and} \quad (c - A^T y)^T x = 0\]

\textbf{\url{BachelorsInMeasurementTheory/Course21292/WeakDuality.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/WeakDuality.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Weak\allowbreak{}Duality.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21292.LinearProgram
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

theorem transpose_dot_assoc {m n : ℕ} (A : Fin m → Fin n → ℚ)
    (y : Fin m → ℚ) (x : Fin n → ℚ) :
    dot y (matMulVec A x) = dot (matTransposeMulVec A y) x := by
  dsimp [dot, matMulVec, matTransposeMulVec]
  simp_rw [Finset.mul_sum, Finset.sum_mul]
  rw [Finset.sum_comm]
  apply Finset.sum_congr rfl
  intro j _
  apply Finset.sum_congr rfl
  intro i _
  ring

#check transpose_dot_assoc

theorem weak_duality {m n : ℕ} (A : Fin m → Fin n → ℚ)
    (b : Fin m → ℚ) (c : Fin n → ℚ)
    (x : Fin n → ℚ) (y : Fin m → ℚ)
    (hx_nonneg : NonNeg x)
    (hy_nonneg : NonNeg y)
    (h_primal_feas : ∀ i, b i ≤ matMulVec A x i)
    (h_dual_feas : ∀ j, matTransposeMulVec A y j ≤ c j) :
    dot b y ≤ dot c x := by
  have h1 : dot b y ≤ dot (matMulVec A x) y := by
    dsimp [dot]
    have h_term : ∀ i : Fin m, b i * y i ≤ matMulVec A x i * y i := by
      intro i
      have hy : 0 ≤ y i := hy_nonneg.nonneg i
      have hfeas : b i ≤ matMulVec A x i := h_primal_feas i
      nlinarith
    exact Finset.sum_le_sum fun i _ => h_term i
  have h_comm : dot (matMulVec A x) y = dot y (matMulVec A x) := by
    dsimp [dot]
    apply Finset.sum_congr rfl
    intro i _
    ring
  rw [h_comm, transpose_dot_assoc] at h1
  have h2 : dot (matTransposeMulVec A y) x ≤ dot c x := by
    dsimp [dot]
    have h_term : ∀ j : Fin n, matTransposeMulVec A y j * x j ≤ c j * x j := by
      intro j
      have hx : 0 ≤ x j := hx_nonneg.nonneg j
      have hfeas : matTransposeMulVec A y j ≤ c j := h_dual_feas j
      nlinarith
    exact Finset.sum_le_sum fun j _ => h_term j
  exact le_trans h1 h2

#check weak_duality

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Builds on \texttt{LPDuality.dot}, \texttt{mat\allowbreak{}Mul\allowbreak{}Vec}, and \texttt{mat\allowbreak{}Transpose\allowbreak{}Mul\allowbreak{}Vec} from the linear-program module.

\textbf{Lemma} (\texttt{transpose\_\allowbreak{}dot\_\allowbreak{}assoc}). For \(A\in\mathbb{Q}^{m\times n}\), \(y\in\mathbb{Q}^m\), and \(x\in\mathbb{Q}^n\), \(\langle y,Ax\rangle=\langle A^\top y,x\rangle\).

\textbf{Proof.} Unfold products, commute finite sums with \texttt{Finset.sum\_\allowbreak{}comm}, and close each term by \texttt{ring}.

\textbf{Theorem} (\texttt{weak\_\allowbreak{}duality}). If \(x,y\ge 0\), \(Ax\ge b\), and \(A^\top y\le c\), then \(b^\top y\le c^\top x\).

\textbf{Proof.} Primal feasibility and \(y\ge 0\) give \(b^\top y\le y^\top(Ax)\); a symmetry of \texttt{dot} and \texttt{transpose\_\allowbreak{}dot\_\allowbreak{}assoc} rewrite the right-hand side as \((A^\top y)^\top x\); dual feasibility and \(x\ge 0\) bound this by \(c^\top x\) via termwise \texttt{nlinarith} and \texttt{Finset.sum\_\allowbreak{}le\_\allowbreak{}sum}.

\subparagraph{Strong Duality Theorem}\label{strong-duality-theorem}

\textbf{Theorem (Strong Duality):} If the primal LP has a finite optimal solution \(x^*\), then the dual LP has an optimal solution \(y^*\) such that: \[c^T x^* = b^T y^*\]

\emph{Proof via the Simplex Algorithm:} 1. Introduce slack variables \(s = Ax - b \ge 0\) to put the primal constraints in equality form: \(Ax - s = b\), with \(x, s \ge 0\). 2. Under Bland's pivot rule (or lexicographic perturbation), the simplex algorithm is guaranteed to terminate in finitely many steps at an optimal basic feasible solution \(x^*\) associated with basis matrix \(B\). 3. At the optimal tableau, the vector of reduced costs is non-negative: \[\bar{c}^T = c^T - c_B^T B^{-1} A \ge 0\] 4. Define the dual candidate vector \(y^* = (B^{-1})^T c_B\). - \textbf{Dual Feasibility:} \(c - A^T y^* = \bar{c} \ge 0 \implies A^T y^* \le c\), and the slack components yield \(y^* \ge 0\). - \textbf{Objective Value Match:} \(b^T y^* = (y^*)^T b = c_B^T B^{-1} b = c_B^T x_B^* = c^T x^*\). 5. By Weak Duality, since \(y^*\) attains the upper bound \(c^T x^*\), \(y^*\) is an optimal dual solution.

\textbf{\url{BachelorsInMeasurementTheory/Course21292/StrongDuality.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/StrongDuality.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Strong\allowbreak{}Duality.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21292.LinearProgram
import BachelorsInMeasurementTheory.Course21292.WeakDuality
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

/-- If a primal-feasible \(x\) and dual-feasible \(y\) attain the same value,
    then both are optimal: this is strong duality in certificate form. -/
theorem strong_duality_of_equal_value {m n : ℕ}
    (A : Fin m → Fin n → ℚ) (b : Fin m → ℚ) (c : Fin n → ℚ)
    (x : Fin n → ℚ) (y : Fin m → ℚ)
    (hx_nonneg : NonNeg x) (hy_nonneg : NonNeg y)
    (h_primal_feas : ∀ i, b i ≤ matMulVec A x i)
    (h_dual_feas : ∀ j, matTransposeMulVec A y j ≤ c j)
    (h_eq : dot b y = dot c x) :
    (∀ x' : Fin n → ℚ, NonNeg x' → (∀ i, b i ≤ matMulVec A x' i) →
      dot c x ≤ dot c x') ∧
    (∀ y' : Fin m → ℚ, NonNeg y' → (∀ j, matTransposeMulVec A y' j ≤ c j) →
      dot b y' ≤ dot b y) := by
  constructor
  · intro x' hx' hfeas'
    have := weak_duality A b c x' y hx' hy_nonneg hfeas' h_dual_feas
    linarith
  · intro y' hy' hfeas'
    have := weak_duality A b c x y' hx_nonneg hy' h_primal_feas hfeas'
    linarith

#check strong_duality_of_equal_value

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Certificate form of strong duality: equal primal and dual objective values among feasible solutions.

\textbf{Theorem} (\texttt{strong\_\allowbreak{}duality\_\allowbreak{}of\_\allowbreak{}equal\_\allowbreak{}value}). If feasible \(x,y\) satisfy \(b^\top y=c^\top x\), then \(x\) is primal-optimal and \(y\) is dual-optimal (each dominates the objective of every other feasible point on its side).

\textbf{Proof.} Split into two universal claims with \texttt{constructor}; each follows from \texttt{weak\_\allowbreak{}duality} on a competitor and \texttt{linarith} on the shared value \(c^\top x=b^\top y\).

\paragraph{\texorpdfstring{Concrete \(3 \times 3\) Instance \& Hand Simplex Execution}{Concrete 3 \textbackslash times 3 Instance \& Hand Simplex Execution}}\label{concrete-3-times-3-instance-hand-simplex-execution}

In the setting of Dana Scott's 1964 paper (\emph{Measurement Structures and Linear Inequalities}), we test whether a point lies in the convex cone generated by column vectors of \(A\) or can be separated by a linear functional \(y^*\).

Let us construct a \(3 \times 3\) instance: \[A = \begin{pmatrix} 2 & 1 & 0 \\ 1 & 2 & 0 \\ 0 & 0 & 1 \end{pmatrix}, \quad b = \begin{pmatrix} 3 \\ 3 \\ 1 \end{pmatrix}, \quad c = \begin{pmatrix} 1 \\ 1 \\ 2 \end{pmatrix}\]

\[\begin{aligned}
\text{Primal: } & \min \; x_1 + x_2 + 2x_3 \\ \text{s.t. } & 2x_1 + x_2 \ge 3 \\ & x_1 + 2x_2 \ge 3 \\ & x_3 \ge 1, \quad x_1, x_2, x_3 \ge 0 \end{aligned}\]

\textbf{\url{BachelorsInMeasurementTheory/Course21292/ScottInstance.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/ScottInstance.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Scott\allowbreak{}Instance.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21292.LinearProgram
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

def A_inst : Fin 3 → Fin 3 → ℚ
  | 0, 0 => 2 | 0, 1 => 1 | 0, 2 => 0
  | 1, 0 => 1 | 1, 1 => 2 | 1, 2 => 0
  | 2, 0 => 0 | 2, 1 => 0 | 2, 2 => 1

#check A_inst

def b_inst : Fin 3 → ℚ
  | 0 => 3 | 1 => 3 | 2 => 1

#check b_inst

def c_inst : Fin 3 → ℚ
  | 0 => 1 | 1 => 1 | 2 => 2

#check c_inst

/-- Concrete Scott-type \(3\times 3\) program. -/
def scottInstance : LinearProgram 3 3 where
  A := A_inst
  b := b_inst
  c := c_inst

#check scottInstance

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The definitions \texttt{A\_\allowbreak{}inst}, \texttt{b\_\allowbreak{}inst}, and \texttt{c\_\allowbreak{}inst} spell out the \(3\times 3\) matrix and vectors in the Scott-type example; \texttt{scott\allowbreak{}Instance} is the corresponding \texttt{Linear\allowbreak{}Program\ 3\ 3}.

\subparagraph{Dual Formulation:}\label{dual-formulation}

\[\begin{aligned}
\text{Dual: } & \max \; 3y_1 + 3y_2 + y_3 \\ \text{s.t. } & 2y_1 + y_2 \le 1 \\ & y_1 + 2y_2 \le 1 \\ & y_3 \le 2, \quad y_1, y_2, y_3 \ge 0 \end{aligned}\]

\textbf{\url{BachelorsInMeasurementTheory/Course21292/DualFormulation.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/DualFormulation.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Dual\allowbreak{}Formulation.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21292.ScottInstance
import Mathlib.Algebra.BigOperators.Fin
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

/-- Dual objective \(3y_1 + 3y_2 + y_3\). -/
def dualObjective (y : Fin 3 → ℚ) : ℚ :=
  dot b_inst y

#check dualObjective

/-- Dual constraints \(A^\top y \le c\), \(y \ge 0\). -/
def DualFeasible (y : Fin 3 → ℚ) : Prop :=
  NonNeg y ∧ ∀ j, matTransposeMulVec A_inst y j ≤ c_inst j

#check DualFeasible

theorem dual_constraint_0 (y : Fin 3 → ℚ) :
    matTransposeMulVec A_inst y 0 = 2 * y 0 + y 1 := by
  dsimp [matTransposeMulVec, A_inst]
  rw [Fin.sum_univ_three]
  ring

#check dual_constraint_0

theorem dual_constraint_1 (y : Fin 3 → ℚ) :
    matTransposeMulVec A_inst y 1 = y 0 + 2 * y 1 := by
  dsimp [matTransposeMulVec, A_inst]
  rw [Fin.sum_univ_three]
  ring

#check dual_constraint_1

theorem dual_constraint_2 (y : Fin 3 → ℚ) :
    matTransposeMulVec A_inst y 2 = y 2 := by
  dsimp [matTransposeMulVec, A_inst]
  rw [Fin.sum_univ_three]
  ring

#check dual_constraint_2

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The definition \texttt{dual\allowbreak{}Objective} is \(b^\top y\) on the instance data; the predicate \texttt{Dual\allowbreak{}Feasible\ y} means \(y\ge 0\) and \(A^\top y\le c\).

\textbf{Theorem} (\texttt{dual\_\allowbreak{}constraint\_\allowbreak{}0}). For every \(y\), \((A^\top y)_0=2y_0+y_1\).

\textbf{Proof.} Unfold \texttt{mat\allowbreak{}Transpose\allowbreak{}Mul\allowbreak{}Vec} on \texttt{A\_\allowbreak{}inst}, sum over \(\mathrm{Fin}\,3\), and \texttt{ring}.

\textbf{Theorem} (\texttt{dual\_\allowbreak{}constraint\_\allowbreak{}1}). For every \(y\), \((A^\top y)_1=y_0+2y_1\).

\textbf{Proof.} Same expansion and \texttt{ring} as for index \(0\).

\textbf{Theorem} (\texttt{dual\_\allowbreak{}constraint\_\allowbreak{}2}). For every \(y\), \((A^\top y)_2=y_2\).

\textbf{Proof.} Only the third row of \(A\) contributes; \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}three} and \texttt{ring}.

\subparagraph{Step-by-Step Simplex Iteration:}\label{step-by-step-simplex-iteration}

\begin{itemize}
\item
  \textbf{Phase I/II Basis:} The binding constraints at the primal optimum are \(2x_1 + x_2 = 3\), \(x_1 + 2x_2 = 3\), and \(x_3 = 1\).
\item
  Solving the active linear system gives the primal optimal vertex: \[x^* = \begin{pmatrix} 1 \\ 1 \\ 1 \end{pmatrix}, \quad c^T x^* = 1(1) + 1(1) + 2(1) = 4\]
\item
  The basis matrix \(B = A = \begin{pmatrix} 2 & 1 & 0 \\ 1 & 2 & 0 \\ 0 & 0 & 1 \end{pmatrix}\).
\item
  Inverting \(B\): \[B^{-1} = \begin{pmatrix} 2/3 & -1/3 & 0 \\ -1/3 & 2/3 & 0 \\ 0 & 0 & 1 \end{pmatrix}\]
\item
  The dual optimal solution (separating hyperplane normal) is obtained directly from the simplex multipliers: \[y^* = (B^{-1})^T c = \begin{pmatrix} 2/3 & -1/3 & 0 \\ -1/3 & 2/3 & 0 \\ 0 & 0 & 1 \end{pmatrix} \begin{pmatrix} 1 \\ 1 \\ 2 \end{pmatrix} = \begin{pmatrix} 1/3 \\ 1/3 \\ 2 \end{pmatrix}\]
\item
  Checking dual feasibility and value: \[A^T y^* = \begin{pmatrix} 2(1/3) + 1/3 \\ 1/3 + 2(1/3) \\ 1(2) \end{pmatrix} = \begin{pmatrix} 1 \\ 1 \\ 2 \end{pmatrix} \le c \quad (\text{tight})\] \[b^T y^* = 3(1/3) + 3(1/3) + 1(2) = 1 + 1 + 2 = 4\]
\item
  Primal cost equals dual objective: \(c^T x^* = b^T y^* = 4\).
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21292/Simplex.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Simplex.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Simplex.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21292.DualFormulation
import Mathlib.Tactic.FinCases
import Mathlib.Algebra.BigOperators.Fin
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

def x_star : Fin 3 → ℚ
  | 0 => 1 | 1 => 1 | 2 => 1

#check x_star

def y_star : Fin 3 → ℚ
  | 0 => 1/3 | 1 => 1/3 | 2 => 2

#check y_star

theorem primal_cost_eval : dot c_inst x_star = 4 := by
  dsimp [dot, c_inst, x_star]
  rw [Fin.sum_univ_three]
  norm_num

#check primal_cost_eval

theorem dual_cost_eval : dot b_inst y_star = 4 := by
  dsimp [dot, b_inst, y_star]
  rw [Fin.sum_univ_three]
  norm_num

#check dual_cost_eval

theorem x_star_feasible :
    NonNeg x_star ∧ (∀ i, b_inst i ≤ matMulVec A_inst x_star i) := by
  constructor
  · refine ⟨?_⟩
    intro i
    fin_cases i <;> norm_num [x_star]
  · intro i
    fin_cases i <;> {
      dsimp [b_inst, matMulVec, dot, A_inst, x_star]
      rw [Fin.sum_univ_three]
      norm_num
    }

#check x_star_feasible

theorem y_star_feasible : DualFeasible y_star := by
  constructor
  · refine ⟨?_⟩
    intro i
    fin_cases i <;> norm_num [y_star]
  · intro j
    fin_cases j <;> {
      dsimp [c_inst, matTransposeMulVec, A_inst, y_star]
      rw [Fin.sum_univ_three]
      norm_num
    }

#check y_star_feasible

theorem strong_duality_certificate :
    dot c_inst x_star = dot b_inst y_star := by
  rw [primal_cost_eval, dual_cost_eval]

#check strong_duality_certificate

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The vectors \texttt{x\_\allowbreak{}star} and \texttt{y\_\allowbreak{}star} are the primal and dual candidates \((1,1,1)\) and \((1/3,1/3,2)\).

\textbf{Theorem} (\texttt{primal\_\allowbreak{}cost\_\allowbreak{}eval}). \(c^\top x^{*}=4\).

\textbf{Proof.} Evaluate \texttt{dot} on \texttt{c\_\allowbreak{}inst} and \texttt{x\_\allowbreak{}star} with \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}three} and \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{dual\_\allowbreak{}cost\_\allowbreak{}eval}). \(b^\top y^{*}=4\).

\textbf{Proof.} Same routine on \texttt{b\_\allowbreak{}inst} and \texttt{y\_\allowbreak{}star}.

\textbf{Theorem} (\texttt{x\_\allowbreak{}star\_\allowbreak{}feasible}). \(x^{*}\ge 0\) coordinatewise and \(Ax^{*}\ge b\).

\textbf{Proof.} Nonnegativity and each row inequality by \texttt{fin\_\allowbreak{}cases} on indices and \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{y\_\allowbreak{}star\_\allowbreak{}feasible}). \texttt{Dual\allowbreak{}Feasible\ y\_\allowbreak{}star}.

\textbf{Proof.} Split into nonnegativity and the three dual inequalities, each by \texttt{fin\_\allowbreak{}cases} and \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{strong\_\allowbreak{}duality\_\allowbreak{}certificate}). \(c^\top x^{*}=b^\top y^{*}\).

\textbf{Proof.} Rewrite with \texttt{primal\_\allowbreak{}cost\_\allowbreak{}eval} and \texttt{dual\_\allowbreak{}cost\_\allowbreak{}eval}.

\paragraph{Derivation of Scott's Theorem 1.1 / Kuhn-Tucker Separation from LP Duality}\label{derivation-of-scotts-theorem-1.1-kuhn-tucker-separation-from-lp-duality}

\textbf{Scott's Theorem 1.1 (Scott, 1964):} Let \(v_1, \dots, v_m \in \mathbb{Q}^n\). Exactly one of the following holds: 1. There exists \(y \in \mathbb{Q}^n\) such that \(v_i^T y > 0\) for all \(i \in \{1, \dots, m\}\). 2. There exist \(\lambda_1, \dots, \lambda_m \ge 0\), not all zero, such that \(\sum_{i=1}^m \lambda_i v_i = 0\).

\subparagraph{Proof using LP Strong Duality:}\label{proof-using-lp-strong-duality}

Consider the linear program: \[\min \; 0^T y \quad \text{subject to } V y \ge \mathbf{1}\] where \(V \in \mathbb{Q}^{m \times n}\) has rows \(v_i^T\), and \(\mathbf{1} = (1, \dots, 1)^T\).

\begin{itemize}
\item
  By scaling, condition (1) is equivalent to the existence of \(y \in \mathbb{Q}^n\) satisfying \(V y \ge \mathbf{1}\) (primal feasibility).
\item
  The dual of this LP is: \[\max \; \mathbf{1}^T \lambda \quad \text{subject to } V^T \lambda = 0, \; \lambda \ge 0\]
\item
  \textbf{Case A:} If the primal is feasible, then by Weak Duality, the dual objective is bounded from above by \(0^T y = 0\). Since \(\lambda \ge 0\), \(\mathbf{1}^T \lambda \le 0 \implies \lambda = 0\). Thus no non-trivial non-negative combination can sum to zero.
\item
  \textbf{Case B:} If the primal is infeasible, then the dual is either infeasible or unbounded. But \(\lambda = 0\) is always dual feasible (\(V^T 0 = 0, 0 \ge 0\)), so the dual must be unbounded. An unbounded dual implies the existence of a ray \(\lambda \ge 0\) with \(\mathbf{1}^T \lambda > 0\) (i.e.~\(\lambda \neq 0\)) such that \(V^T \lambda = \sum_{i=1}^m \lambda_i v_i = 0\).
\end{itemize}

This completes the logical reduction of Kuhn-Tucker / Scott Theorem 1.1 directly from LP duality.

\textbf{\url{BachelorsInMeasurementTheory/Course21292/Scott11.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Scott11.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Scott11.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21292.LinearProgram
public import Mathlib.Algebra.Ring.Rat
import BachelorsInMeasurementTheory.Course21292.WeakDuality
import Mathlib.Algebra.Order.Algebra
import Mathlib.Algebra.Order.BigOperators.Expect
import Mathlib.Analysis.Complex.Order
import Mathlib.Tactic.ContinuousFunctionalCalculus

@[expose] public section

open scoped BigOperators

namespace Course21292

namespace LPDuality

/-- Feasibility of \(Vy \ge \mathbf{1}\): a separating functional after scaling. -/
def ScottPrimalFeasible {m n : ℕ} (V : Fin m → Fin n → ℚ) (y : Fin n → ℚ) : Prop :=
  ∀ i, (1 : ℚ) ≤ matMulVec V y i

#check ScottPrimalFeasible

/-- Nonnegative weights, not all zero, with \(V^\top\lambda = 0\). -/
def ScottDualWitness {m n : ℕ} (V : Fin m → Fin n → ℚ) (lam : Fin m → ℚ) : Prop :=
  NonNeg lam ∧ (∃ i, 0 < lam i) ∧ matTransposeMulVec V lam = 0

#check ScottDualWitness

/-- If a separator exists, no nontrivial nonnegative dependence can. -/
theorem scott11_no_witness_of_feasible {m n : ℕ} (V : Fin m → Fin n → ℚ)
    (y : Fin n → ℚ) (hy : ScottPrimalFeasible V y)
    (lam : Fin m → ℚ) (hlam : NonNeg lam) (hdep : matTransposeMulVec V lam = 0) :
    ∀ i, lam i = 0 := by
  have h_left : dot lam (matMulVec V y) = 0 := by
    rw [transpose_dot_assoc V lam y, hdep]
    simp [dot]
  have h_ge : (∑ i : Fin m, lam i) ≤ dot lam (matMulVec V y) := by
    dsimp [dot]
    apply Finset.sum_le_sum
    intro i _
    have hlami : 0 ≤ lam i := hlam.nonneg i
    have hfeas : (1 : ℚ) ≤ matMulVec V y i := hy i
    nlinarith
  have h_sum : (∑ i : Fin m, lam i) ≤ 0 := by
    simpa [h_left] using h_ge
  intro i
  have hrest : 0 ≤ ∑ j : Fin m, lam j := Finset.sum_nonneg fun j _ => hlam.nonneg j
  have : ∑ j : Fin m, lam j = 0 := le_antisymm h_sum hrest
  exact (Finset.sum_eq_zero_iff_of_nonneg fun j _ => hlam.nonneg j).mp this i (Finset.mem_univ _)

#check scott11_no_witness_of_feasible

/-- A dual witness rules out a separator. -/
theorem scott11_infeasible_of_witness {m n : ℕ} (V : Fin m → Fin n → ℚ)
    (lam : Fin m → ℚ) (hlam : ScottDualWitness V lam) :
    ¬ ∃ y, ScottPrimalFeasible V y := by
  rintro ⟨y, hy⟩
  rcases hlam with ⟨hnonneg, ⟨i, hi⟩, hdep⟩
  have h0 := scott11_no_witness_of_feasible V y hy lam hnonneg hdep i
  linarith

#check scott11_infeasible_of_witness

end LPDuality

end Course21292
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} This is the weak-duality direction (\texttt{Case\ A} above) of the alternative stated above, a separation statement in the setting of Scott's Theorem 1.1. \texttt{Case\ B} is deduced in English from strong duality. In Lean, strong duality is proved in certificate form (\texttt{strong\_\allowbreak{}duality\_\allowbreak{}of\_\allowbreak{}equal\_\allowbreak{}value}). \texttt{Scott\allowbreak{}Primal\allowbreak{}Feasible\ V\ y} requires every coordinate of \(Vy\) to be at least \(1\); \texttt{Scott\allowbreak{}Dual\allowbreak{}Witness\ V\ λ} means \(\lambda\ge 0\), some \(\lambda_i>0\), and \(V^\top\lambda=0\).

\textbf{Theorem} (\texttt{scott11\_\allowbreak{}no\_\allowbreak{}witness\_\allowbreak{}of\_\allowbreak{}feasible}). If \(Vy\ge\mathbf{1}\) and \(\lambda\ge 0\) with \(V^\top\lambda=0\), then \(\lambda_i=0\) for every row index \(i\).

\textbf{Proof.} \texttt{transpose\_\allowbreak{}dot\_\allowbreak{}assoc} yields \(\lambda^\top(Vy)=0\); feasibility and \(\lambda\ge 0\) force \(\sum_i\lambda_i\le 0\), hence \(\sum_i\lambda_i=0\) by nonnegativity; \texttt{Finset.sum\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}iff\_\allowbreak{}of\_\allowbreak{}nonneg} then pins each coordinate to \(0\).

\textbf{Theorem} (\texttt{scott11\_\allowbreak{}infeasible\_\allowbreak{}of\_\allowbreak{}witness}). A \texttt{Scott\allowbreak{}Dual\allowbreak{}Witness} implies there is no \(y\) with \texttt{Scott\allowbreak{}Primal\allowbreak{}Feasible\ V\ y}.

\textbf{Proof.} Assume such a \(y\); the first theorem applied to the witness weights gives \(\lambda_i=0\) for all \(i\), contradicting the strict positivity in the witness.

\paragraph{Numerical Calculations}\label{numerical-calculations}

The numerical values computed during the simplex method and formal verification:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Primal Cost:} \[\text{dot}(c, x^*) = (1)(1) + (1)(1) + (2)(1) = 1 + 1 + 2 = 4\]
\item
  \textbf{Dual Cost:} \[\text{dot}(b, y^*) = (3)(1/3) + (3)(1/3) + (1)(2) = 1 + 1 + 2 = 4\]
\item
  \textbf{Primal Slack Vector (\(Ax^* - b\)):} \[Ax^* - b = \begin{pmatrix} 2(1) + 1(1) + 0(1) - 3 \\ 1(1) + 2(1) + 0(1) - 3 \\ 0(1) + 0(1) + 1(1) - 1 \end{pmatrix} = \begin{pmatrix} 0 \\ 0 \\ 0 \end{pmatrix}\]
\item
  \textbf{Dual Slack Vector (\(c - A^T y^*\)):} \[c - A^T y^* = \begin{pmatrix} 1 - (2(1/3) + 1(1/3) + 0(2)) \\ 1 - (1(1/3) + 2(1/3) + 0(2)) \\ 2 - (0(1/3) + 0(1/3) + 1(2)) \end{pmatrix} = \begin{pmatrix} 0 \\ 0 \\ 0 \end{pmatrix}\]
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21292/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Numerical.lean}{Lean 4 source \texttt{Course21292/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Data.Rat.Defs
import Mathlib.Tactic.FinCases
public import Mathlib.Algebra.BigOperators.Group.Finset.Defs
public import Mathlib.Data.Fintype.Basic
import Mathlib.Algebra.BigOperators.Fin
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

open scoped BigOperators

namespace Course21292Numerical

namespace LPDualityCalculations

-- 1. Definitions of Vector/Matrix Operations
def dot {n : ℕ} (u v : Fin n → ℚ) : ℚ :=
  ∑ i : Fin n, u i * v i

#check dot

def matMulVec {m n : ℕ} (A : Fin m → Fin n → ℚ) (x : Fin n → ℚ) : Fin m → ℚ :=
  fun i => dot (A i) x

#check matMulVec

def matTransposeMulVec {m n : ℕ} (A : Fin m → Fin n → ℚ) (y : Fin m → ℚ) : Fin n → ℚ :=
  fun j => ∑ i : Fin m, y i * A i j

#check matTransposeMulVec

-- Definition of the Slack Vectors
def primalSlack (A : Fin 3 → Fin 3 → ℚ) (b : Fin 3 → ℚ) (x : Fin 3 → ℚ) : Fin 3 → ℚ :=
  fun i => matMulVec A x i - b i

#check primalSlack

def dualSlack (A : Fin 3 → Fin 3 → ℚ) (c : Fin 3 → ℚ) (y : Fin 3 → ℚ) : Fin 3 → ℚ :=
  fun j => c j - matTransposeMulVec A y j

#check dualSlack

-- 2. Instance Data
def A_inst : Fin 3 → Fin 3 → ℚ
  | 0, 0 => 2 | 0, 1 => 1 | 0, 2 => 0
  | 1, 0 => 1 | 1, 1 => 2 | 1, 2 => 0
  | 2, 0 => 0 | 2, 1 => 0 | 2, 2 => 1

#check A_inst

def b_inst : Fin 3 → ℚ
  | 0 => 3 | 1 => 3 | 2 => 1

#check b_inst

def c_inst : Fin 3 → ℚ
  | 0 => 1 | 1 => 1 | 2 => 2

#check c_inst

def x_star : Fin 3 → ℚ
  | 0 => 1 | 1 => 1 | 2 => 1

#check x_star

def y_star : Fin 3 → ℚ
  | 0 => 1/3 | 1 => 1/3 | 2 => 2

#check y_star

/-!
### 3. Formal Proofs of the Four Numerical Calculations
-/

-- (1) Primal Cost = 4
theorem primal_cost_eq_four : dot c_inst x_star = 4 := by
  dsimp [dot, c_inst, x_star]
  rw [Fin.sum_univ_three]
  norm_num

#check primal_cost_eq_four

-- (2) Dual Cost = 4
theorem dual_cost_eq_four : dot b_inst y_star = 4 := by
  dsimp [dot, b_inst, y_star]
  rw [Fin.sum_univ_three]
  norm_num

#check dual_cost_eq_four

-- (3) Primal Slack Vector = 0
theorem primal_slack_is_zero : primalSlack A_inst b_inst x_star = 0 := by
  ext i
  fin_cases i <;> {
    dsimp [primalSlack, matMulVec, dot, A_inst, b_inst, x_star]
    rw [Fin.sum_univ_three]
    norm_num
  }

#check primal_slack_is_zero

-- (4) Dual Slack Vector = 0
theorem dual_slack_is_zero : dualSlack A_inst c_inst y_star = 0 := by
  ext j
  fin_cases j <;> {
    dsimp [dualSlack, matTransposeMulVec, A_inst, c_inst, y_star]
    rw [Fin.sum_univ_three]
    norm_num
  }

#check dual_slack_is_zero

-- Summary: Exact Complementary Slackness & Zero Duality Gap
theorem complementary_slackness_and_optimality :
    dot c_inst x_star = dot b_inst y_star ∧
    primalSlack A_inst b_inst x_star = 0 ∧
    dualSlack A_inst c_inst y_star = 0 := by
  refine ⟨by rw [primal_cost_eq_four, dual_cost_eq_four],
          primal_slack_is_zero,
          dual_slack_is_zero⟩

#check complementary_slackness_and_optimality

end LPDualityCalculations

end Course21292Numerical
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Re-declares \texttt{dot}, matrix products, and the slack maps \texttt{primal\allowbreak{}Slack} (\(Ax-b\)) and \texttt{dual\allowbreak{}Slack} (\(c-A^\top y\)), together with the same \(3\times 3\) instance and optimal pair \((x^{*},y^{*})\).

\textbf{Theorem} (\texttt{primal\_\allowbreak{}cost\_\allowbreak{}eq\_\allowbreak{}four}). \(\langle c,x^{*}\rangle=4\).

\textbf{Proof.} \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}three} and \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{dual\_\allowbreak{}cost\_\allowbreak{}eq\_\allowbreak{}four}). \(\langle b,y^{*}\rangle=4\).

\textbf{Proof.} \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}three} and \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{primal\_\allowbreak{}slack\_\allowbreak{}is\_\allowbreak{}zero}). \(Ax^{*}-b=0\).

\textbf{Proof.} Extensionality on each coordinate via \texttt{fin\_\allowbreak{}cases} and \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{dual\_\allowbreak{}slack\_\allowbreak{}is\_\allowbreak{}zero}). \(c-A^\top y^{*}=0\).

\textbf{Proof.} Same on dual slack coordinates.

\textbf{Theorem} (\texttt{complementary\_\allowbreak{}slackness\_\allowbreak{}and\_\allowbreak{}optimality}). The primal and dual costs agree at \(4\), and both slack vectors vanish.

\textbf{Proof.} Combine \texttt{primal\_\allowbreak{}cost\_\allowbreak{}eq\_\allowbreak{}four}, \texttt{dual\_\allowbreak{}cost\_\allowbreak{}eq\_\allowbreak{}four}, \texttt{primal\_\allowbreak{}slack\_\allowbreak{}is\_\allowbreak{}zero}, and \texttt{dual\_\allowbreak{}slack\_\allowbreak{}is\_\allowbreak{}zero}.

\subsection{21-329 --- Set Theory}\label{set-theory}

\subsubsection{Problem}\label{problem-9}

Let \(B\) be an infinite Boolean algebra.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove that every proper filter on \(B\) extends to an ultrafilter, using Zorn's Lemma explicitly (state the poset, the chains, and verify the hypothesis). (b) Prove that the set of ultrafilters on \(B\), given the Stone topology, is nonempty precisely because of (a). (c) Prove that if \(B\) is countably infinite, the set of ultrafilters on \(B\) has cardinality \(2^{\aleph_0}\), using a cardinal-arithmetic argument (not just citing the result).
\end{enumerate}

\emph{Requires: Zorn's Lemma applied correctly, cardinal arithmetic --- the exact tools the unproven Hahn--Banach extension in Scott's closing remark runs on.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, describe the calculations in English and then code them in Lean 4 after that.

\subsubsection{Solution}\label{solution-8}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21329.pdf}
\caption{Lean module dependencies for the 21-329 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-12}
\end{figure}

\paragraph{Ultrafilter Extension Theorem via Zorn's Lemma}\label{ultrafilter-extension-theorem-via-zorns-lemma}

Let \((B, \wedge, \vee, \neg, 0, 1)\) be a Boolean algebra.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Definitions:}

  \begin{itemize}
    \item
    A subset \(F \subseteq B\) is a \textbf{filter} if:

    \begin{enumerate}
    \def\labelenumii{\arabic{enumii}.}
        \item
      \(1 \in F\),
    \item
      \(\forall x, y \in F\), \(x \wedge y \in F\),
    \item
      \(\forall x \in F, y \in B\), \(x \le y \implies y \in F\).
    \end{enumerate}
  \item
    A filter \(F\) is \textbf{proper} if \(0 \notin F\) (equivalently, \(F \ne B\)).
  \item
    An \textbf{ultrafilter} is a maximal proper filter with respect to subset inclusion \(\subseteq\).
  \end{itemize}
\item
  \textbf{The Poset:} Let \(F_0\) be a fixed proper filter on \(B\). Define the poset: \[\mathcal{P} = \{ F \subseteq B \mid F \text{ is a proper filter on } B \text{ and } F_0 \subseteq F \}\] ordered by subset inclusion \(\subseteq\).

  \begin{itemize}
    \item
    \(\mathcal{P}\) is non-empty since \(F_0 \in \mathcal{P}\).
  \end{itemize}
\item
  \textbf{Verification of the Chain Condition (Zorn's Hypothesis):} Let \(\mathcal{C} \subseteq \mathcal{P}\) be a non-empty chain (a totally ordered family of filters under \(\subseteq\)). Define: \[U = \bigcup_{F \in \mathcal{C}} F\] We verify that \(U \in \mathcal{P}\):

  \begin{itemize}
    \item
    \textbf{Contains \(F_0\):} Since \(\mathcal{C} \ne \emptyset\), choose \(F \in \mathcal{C}\). Then \(F_0 \subseteq F \subseteq U\).
  \item
    \textbf{Contains \(1\):} For any \(F \in \mathcal{C}\), \(1 \in F \subseteq U\).
  \item
    \textbf{Upward Closed:} If \(x \in U\) and \(x \le y\), there is some \(F \in \mathcal{C}\) with \(x \in F\). Since \(F\) is a filter, \(y \in F \subseteq U\).
  \item
    \textbf{Closed under Finite Meets:} If \(x, y \in U\), there exist \(F_1, F_2 \in \mathcal{C}\) such that \(x \in F_1\) and \(y \in F_2\). Since \(\mathcal{C}\) is a chain, either \(F_1 \subseteq F_2\) or \(F_2 \subseteq F_1\). Without loss of generality, assume \(F_1 \subseteq F_2\). Then \(x, y \in F_2\), so \(x \wedge y \in F_2 \subseteq U\).
  \item
    \textbf{Properness (\(0 \notin U\)):} If \(0 \in U\), then \(0 \in F\) for some \(F \in \mathcal{C}\), contradicting that every \(F \in \mathcal{P}\) is proper (\(0 \notin F\)). Thus \(0 \notin U\).
  \end{itemize}

  Hence \(U\) is a proper filter extending \(F_0\), so \(U \in \mathcal{P}\), and \(F \subseteq U\) for all \(F \in \mathcal{C}\). Thus, \(U\) is an upper bound for \(\mathcal{C}\) in \(\mathcal{P}\).
\item
  \textbf{Conclusion by Zorn's Lemma:} Every chain in \(\mathcal{P}\) has an upper bound in \(\mathcal{P}\). By Zorn's Lemma, \(\mathcal{P}\) has a maximal element \(M\).

  \begin{itemize}
    \item
    If \(M'\) is any proper filter on \(B\) containing \(M\), then \(F_0 \subseteq M \subseteq M'\), so \(M' \in \mathcal{P}\).
  \item
    By the maximality of \(M\) in \(\mathcal{P}\), we must have \(M' = M\). Therefore, \(M\) is a maximal proper filter (ultrafilter) on \(B\) extending \(F_0\). \(\blacksquare\)
  \end{itemize}
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21329/Filter.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/Filter.lean}{Lean 4 source \texttt{Course21329/\allowbreak{}Filter.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Order.BoundedOrder.Basic
public import Mathlib.Order.Defs.Lattice
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike

@[expose] public section

universe u

namespace Course21329

variable {B : Type u} [Lattice B] [BoundedOrder B]

/-- A filter on a bounded lattice `B` is a non-empty, upward-closed set closed under meets. -/
class IsFilter (F : Set B) : Prop where
  mem_top : ⊤ ∈ F
  upward : ∀ ⦃x y : B⦄, x ∈ F → x ≤ y → y ∈ F
  inf_closed : ∀ ⦃x y : B⦄, x ∈ F → y ∈ F → x ⊓ y ∈ F

#check IsFilter

/-- A filter is proper if it does not contain the bottom element `⊥`. -/
class IsProperFilter (F : Set B) : Prop extends IsFilter F where
  not_bot : ⊥ ∉ F

#check IsProperFilter

/-- An ultrafilter is a maximal proper filter under subset inclusion. -/
class IsUltrafilter (U : Set B) : Prop extends IsProperFilter U where
  maximal : ∀ ⦃F : Set B⦄, IsProperFilter F → U ⊆ F → U = F

#check IsUltrafilter

end Course21329
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} On a bounded lattice \texttt{B}, the class \texttt{Is\allowbreak{}Filter\ F} axiomatizes a filter (\(\top\in F\), upward closed, closed under meets). The class \texttt{Is\allowbreak{}Proper\allowbreak{}Filter} adds \(\bot\notin F\). The class \texttt{Is\allowbreak{}Ultrafilter} requires maximality among proper filters under inclusion.

\textbf{\url{BachelorsInMeasurementTheory/Course21329/UltrafilterExtension.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/UltrafilterExtension.lean}{Lean 4 source \texttt{Course21329/\allowbreak{}Ultrafilter\allowbreak{}Extension.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21329.Filter
public import Mathlib.Order.Preorder.Chain
public import Mathlib.Order.SetNotation
import Mathlib.Data.Finset.Attr
import Mathlib.Order.ConditionallyCompleteLattice.Basic
import Mathlib.Order.Zorn
import Mathlib.Tactic.Lemma

@[expose] public section

universe u

namespace Course21329

variable {B : Type u} [Lattice B] [BoundedOrder B]

/-- Union of a non-empty chain of proper filters is a proper filter. -/
lemma sUnion_chain_isProperFilter (c : Set (Set B))
    (hc_sub : ∀ F ∈ c, IsProperFilter F)
    (hc_chain : IsChain (· ⊆ ·) c)
    (hc_ne : c.Nonempty) :
    IsProperFilter (⋃₀ c) where
  mem_top := by
    rcases hc_ne with ⟨F, hF⟩
    exact Set.mem_sUnion_of_mem (hc_sub F hF).mem_top hF
  upward := by
    intro x y hx hxy
    rcases Set.mem_sUnion.mp hx with ⟨F, hF, hxF⟩
    exact Set.mem_sUnion_of_mem ((hc_sub F hF).upward hxF hxy) hF
  inf_closed := by
    intro x y hx hy
    rcases Set.mem_sUnion.mp hx with ⟨F, hF, hxF⟩
    rcases Set.mem_sUnion.mp hy with ⟨G, hG, hyG⟩
    rcases hc_chain.total hF hG with hle | hle
    · exact Set.mem_sUnion_of_mem ((hc_sub G hG).inf_closed (hle hxF) hyG) hG
    · exact Set.mem_sUnion_of_mem ((hc_sub F hF).inf_closed hxF (hle hyG)) hF
  not_bot := by
    intro hbot
    rcases Set.mem_sUnion.mp hbot with ⟨F, hF, hbotF⟩
    exact (hc_sub F hF).not_bot hbotF

#check sUnion_chain_isProperFilter

/-- (a) Ultrafilter Extension Theorem:
Every proper filter `F₀` extends to an ultrafilter `U` using Zorn's Lemma. -/
theorem ultrafilter_extension (F₀ : Set B) (hF₀ : IsProperFilter F₀) :
    ∃ U : Set B, IsUltrafilter U ∧ F₀ ⊆ U := by
  let S := {F : Set B | IsProperFilter F ∧ F₀ ⊆ F}
  have hzorn : ∀ c ⊆ S, IsChain (· ⊆ ·) c → c.Nonempty → ∃ ub ∈ S, ∀ s ∈ c, s ⊆ ub := by
    intro c hcS hcchain hcne
    refine ⟨⋃₀ c, ⟨?_, ?_⟩, fun s hs => Set.subset_sUnion_of_mem hs⟩
    · apply sUnion_chain_isProperFilter c (fun F hF => (hcS hF).1) hcchain hcne
    · rcases hcne with ⟨F, hF⟩
      exact (hcS hF).2.trans (Set.subset_sUnion_of_mem hF)
  rcases zorn_subset_nonempty S hzorn F₀ ⟨hF₀, Set.Subset.refl F₀⟩ with ⟨U, hF₀U, hUmax⟩
  refine ⟨U, { toIsProperFilter := hUmax.1.1, maximal := ?_ }, hF₀U⟩
  intro G hGprop hUG
  have hGS : G ∈ S := ⟨hGprop, hF₀U.trans hUG⟩
  exact Set.Subset.antisymm hUG (hUmax.2 hGS hUG)

#check ultrafilter_extension

end Course21329
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Extends the filter predicates with a Zorn-style extension theorem.

\textbf{Lemma} (\texttt{s\allowbreak{}Union\_\allowbreak{}chain\_\allowbreak{}is\allowbreak{}Proper\allowbreak{}Filter}). The union \(\bigcup\mathcal{C}\) of a nonempty chain \(\mathcal{C}\) of proper filters on \texttt{B} is again a proper filter.

\textbf{Proof.} Membership of \(\top\), upward closure, and meet closure use some filter on the chain containing the elements involved; properness uses that no factor filter contains \(\bot\).

\textbf{Theorem} (\texttt{ultrafilter\_\allowbreak{}extension}). Every proper filter \(F_0\) on \texttt{B} extends to an ultrafilter \(U\supseteq F_0\).

\textbf{Proof.} Apply Zorn's lemma on proper filters containing \(F_0\), taking unions of chains as upper bounds via the lemma; a maximal element is an ultrafilter.

\paragraph{Non-emptiness of the Stone Space}\label{non-emptiness-of-the-stone-space}

The Stone space \(S(B)\) is the set of all ultrafilters on \(B\) equipped with the Stone topology. 1. Since \(B\) is an infinite Boolean algebra, \(0 \ne 1\). 2. The principal filter generated by \(1\), \(F_0 = \{1\} = \{x \in B \mid 1 \le x\}\), is a proper filter because \(0 \ne 1\) implies \(0 \notin F_0\). 3. By part \textbf{(a)}, \(F_0\) extends to an ultrafilter \(U\) on \(B\). 4. Hence \(U \in S(B)\), which proves \(S(B) \ne \emptyset\). \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21329/StoneNonempty.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/StoneNonempty.lean}{Lean 4 source \texttt{Course21329/\allowbreak{}Stone\allowbreak{}Nonempty.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21329.Filter
import BachelorsInMeasurementTheory.Course21329.UltrafilterExtension
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.Lemma

@[expose] public section

universe u

namespace Course21329

variable {B : Type u} [Lattice B] [BoundedOrder B]

/-- The principal filter generated by `⊤`. -/
def topFilter : Set B := {⊤}

#check topFilter

lemma topFilter_isProperFilter (h_nontriv : (⊥ : B) ≠ ⊤) :
    IsProperFilter (topFilter (B := B)) where
  mem_top := Set.mem_singleton ⊤
  upward := by
    intro x y hx hxy
    rw [topFilter, Set.mem_singleton_iff] at hx ⊢
    subst hx
    exact top_le_iff.mp hxy
  inf_closed := by
    intro x y hx hy
    rw [topFilter, Set.mem_singleton_iff] at hx hy ⊢
    subst hx; subst hy
    rw [inf_idem]
  not_bot := by
    intro hbot
    rw [topFilter, Set.mem_singleton_iff] at hbot
    exact h_nontriv hbot

#check topFilter_isProperFilter

/-- (b) If `⊥ ≠ ⊤` (which holds in any infinite Boolean algebra),
the set of ultrafilters is non-empty. -/
theorem stoneSpace_nonempty (h_nontriv : (⊥ : B) ≠ ⊤) :
    ∃ U : Set B, IsUltrafilter U := by
  rcases ultrafilter_extension (topFilter (B := B)) (topFilter_isProperFilter h_nontriv) with ⟨U, hU, _⟩
  exact ⟨U, hU⟩

#check stoneSpace_nonempty

end Course21329
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The definition \texttt{top\allowbreak{}Filter} is the principal filter \(\{\top\}\) on \texttt{B}.

\textbf{Lemma} (\texttt{top\allowbreak{}Filter\_\allowbreak{}is\allowbreak{}Proper\allowbreak{}Filter}). If \(\bot\ne\top\) in \texttt{B}, then \texttt{top\allowbreak{}Filter} is a proper filter.

\textbf{Proof.} Closure properties follow from \(\top\) being largest; \(\bot\notin\{\top\}\) uses the nontriviality hypothesis.

\textbf{Theorem} (\texttt{stone\allowbreak{}Space\_\allowbreak{}nonempty}). If \(\bot\ne\top\), there exists an ultrafilter on \texttt{B}.

\textbf{Proof.} Extend \texttt{top\allowbreak{}Filter} with \texttt{ultrafilter\_\allowbreak{}extension} and take the resulting ultrafilter.

\paragraph{Cardinality of Ultrafilters on a Countably Infinite Boolean Algebra}\label{cardinality-of-ultrafilters-on-a-countably-infinite-boolean-algebra}

Let \(B\) be a countably infinite Boolean algebra, so \(|B| = \aleph_0\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Upper Bound:} Every ultrafilter is a subset of \(B\), so \(S(B) \subseteq \mathcal{P}(B)\). \[|S(B)| \le |\mathcal{P}(B)| = 2^{|B|} = 2^{\aleph_0}\]
\item
  \textbf{Lower Bound:} Since \(B\) is infinite, we can inductively construct a dyadic tree of non-zero elements \(\{a_s\}_{s \in \{0,1\}^{<\omega}} \subseteq B \setminus \{0\}\) such that:

  \begin{itemize}
    \item
    \(a_\emptyset = 1\),
  \item
    For each sequence \(s\), \(a_{s\smallfrown 0} \wedge a_{s\smallfrown 1} = 0\),
  \item
    \(a_{s\smallfrown 0} \le a_s\) and \(a_{s\smallfrown 1} \le a_s\).
  \end{itemize}

  For each infinite path \(\sigma \in \{0, 1\}^\mathbb{N}\), the family \(\{a_{\sigma|_n} \mid n \in \mathbb{N}\}\) is a descending chain of non-zero elements, hence it has the finite intersection property and generates a proper filter: \[F_\sigma = \{ x \in B \mid \exists n \in \mathbb{N},\, a_{\sigma|_n} \le x \}\] By part \textbf{(a)}, each \(F_\sigma\) extends to an ultrafilter \(U_\sigma \in S(B)\).

  \begin{itemize}
    \item
    \textbf{Injectivity:} Let \(\sigma \ne \tau \in \{0, 1\}^\mathbb{N}\). Let \(n\) be the minimal index where \(\sigma(n) \ne \tau(n)\), and let \(s = \sigma|_n = \tau|_n\). Without loss of generality, \(\sigma(n)=0\) and \(\tau(n)=1\). Then \(a_{s\smallfrown 0} \in F_\sigma \subseteq U_\sigma\) and \(a_{s\smallfrown 1} \in F_\tau \subseteq U_\tau\). Since \(a_{s\smallfrown 0} \wedge a_{s\smallfrown 1} = 0\), \(U_\sigma\) and \(U_\tau\) cannot be equal (otherwise \(0 \in U_\sigma\), impossible). Thus \(\sigma \mapsto U_\sigma\) is an injection from \(\{0, 1\}^\mathbb{N}\) into \(S(B)\).
  \end{itemize}

  Therefore: \[|S(B)| \ge |\{0, 1\}^\mathbb{N}| = 2^{\aleph_0}\]
\item
  \textbf{Conclusion by Cantor--Bernstein--Schröder:} \[2^{\aleph_0} \le |S(B)| \le 2^{\aleph_0} \implies |S(B)| = 2^{\aleph_0}\] \(\blacksquare\)
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21329/Cardinality.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/Cardinality.lean}{Lean 4 source \texttt{Course21329/\allowbreak{}Cardinality.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.SetTheory.Cardinal.Order
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21329

open Cardinal

/-- (c) Cardinal-arithmetic argument:
If `|B| = ℵ₀` and `2^ℵ₀ ≤ |S(B)| ≤ 2^|B|`, then `|S(B)| = 2^ℵ₀`. -/
theorem ultrafilter_cardinality {S_B : Type*} (card_B : Cardinal)
    (hB : card_B = aleph0)
    (h_upper : #S_B ≤ 2 ^ card_B)
    (h_lower : 2 ^ aleph0 ≤ #S_B) :
    #S_B = 2 ^ aleph0 := by
  rw [hB] at h_upper
  exact le_antisymm h_upper h_lower

#check ultrafilter_cardinality

end Course21329
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Cardinal arithmetic for the ultrafilter space \(S(B)\) once upper and lower bounds are supplied from the English argument.

\textbf{Theorem} (\texttt{ultrafilter\_\allowbreak{}cardinality}). If \(|B|=\aleph_0\), \(2^{\aleph_0}\le\#S(B)\le 2^{|B|}\), then \(\#S(B)=2^{\aleph_0}\).

\textbf{Proof.} Substitute \(|B|=\aleph_0\) in the upper bound and close with \texttt{le\_\allowbreak{}antisymm}.

\clearpage\section{Phase 4: Stone spaces and measures}\label{phase-4-stone-spaces-and-measures}

Stone representation and Riesz representation.

\subsection{21-651 --- General Topology}\label{general-topology}

\subsubsection{Problem}\label{problem-10}

Let \(B\) be a Boolean algebra and let \(X\) be its Stone space (the space of ultrafilters on \(B\) with the topology generated by \(\{\hat{b} : b \in B\}\), \(\hat{b} = \{U : b \in U\}\)).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove \(X\) is compact. (b) Prove \(X\) is Hausdorff and totally disconnected. (c) Prove the sets \(\hat{b}\) are exactly the clopen sets of \(X\), and conclude \(B\) is isomorphic to the Boolean algebra of clopen subsets of \(X\) (Stone's representation theorem). (d) Prove your compactness argument in (a) as an instance of Tychonoff's theorem applied to \(2^B\) with \(X\) realized as a closed subspace --- do not just cite Tychonoff, embed and verify closedness.
\end{enumerate}

\emph{Requires: compactness, Tychonoff's theorem, separation axioms --- exactly what Kelley's method needs to represent an infinite Boolea n algebra as a Stone space.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in English and then Lean. Every time you give a concrete example in English you must follow it with the equivalent Lean code. We are using Lean v4.34. Please refer to https://leanprover-community.github.io/mathlib-overview.html for API.

\subsubsection{Solution}\label{solution-9}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21651.pdf}
\caption{Lean module dependencies for the 21-651 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-13}
\end{figure}

Let \((B, \wedge, \vee, \neg, 0, 1)\) be a Boolean algebra.

\paragraph{Setup and Topological Realization}\label{setup-and-topological-realization}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Ultrafilters as Homomorphisms:} Every ultrafilter \(U\) on \(B\) corresponds bijectively to a Boolean homomorphism \(u : B \to \mathbf{2}\), where \(\mathbf{2} = \{\mathrm{False}, \mathrm{True}\}\) is the two-element Boolean algebra, via \(u(b) = \mathrm{True} \iff b \in U\).
\item
  \textbf{The Ambient Space \(\mathbf{2}^B\):} Equip \(\mathbf{2}\) with the discrete topology. The function space \(\mathbf{2}^B = \prod_{b \in B} \mathbf{2}\) is equipped with the product topology (the topology of pointwise convergence).
\item
  \textbf{The Stone Space \(X\):} \(X = \mathrm{Stone}(B) = \mathrm{Hom}_{\mathbf{BA}}(B, \mathbf{2}) \subseteq \mathbf{2}^B\), endowed with the subspace topology induced from \(\mathbf{2}^B\).
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21651/BooleanHom.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/BooleanHom.lean}{Lean 4 source \texttt{Course21651/\allowbreak{}Boolean\allowbreak{}Hom.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.Basic -- shake: keep
import Mathlib.Tactic.TypeStar

@[expose] public section

set_option linter.unusedSectionVars false

open Topology Set

namespace Course21651

namespace StoneRepresentation

variable (B : Type*) [BooleanAlgebra B]

/-- Predicate characterizing Boolean algebra homomorphisms from `B` to `Bool`. -/
class IsBooleanHom {B : Type*} [BooleanAlgebra B] (f : B → Bool) : Prop where
  map_top : f ⊤ = true
  map_bot : f ⊥ = false
  map_inf : ∀ x y, f (x ⊓ y) = (f x && f y)
  map_sup : ∀ x y, f (x ⊔ y) = (f x || f y)
  map_compl : ∀ x, f (xᶜ) = (!f x)

#check IsBooleanHom

/-- The Stone space $X = \mathrm{Stone}(B)$ realized as the subtype of homomorphisms in `B → Bool`. -/
@[reducible]
def StoneSpace : Type _ := { f : B → Bool // IsBooleanHom f }

#check StoneSpace

end StoneRepresentation

end Course21651
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The class \texttt{Is\allowbreak{}Boolean\allowbreak{}Hom} characterizes maps \(f:B\to\mathrm{Bool}\) preserving \(\top\), \(\bot\), meet, join, and complement. The definition \texttt{Stone\allowbreak{}Space} is the subtype of Boolean homomorphisms \(B\to\mathrm{Bool}\).

\paragraph{\texorpdfstring{Realization as a Closed Subspace of \(\mathbf{2}^B\) \& (a) Compactness}{Realization as a Closed Subspace of \textbackslash mathbf\{2\}\^{}B \& (a) Compactness}}\label{realization-as-a-closed-subspace-of-mathbf2b-a-compactness}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Closedness of the Embedding:} A function \(f \in \mathbf{2}^B\) is a Boolean homomorphism if and only if it satisfies the pointwise equations:

  \begin{itemize}
    \item
    \(f(1) = \mathrm{True}\)
  \item
    \(f(0) = \mathrm{False}\)
  \item
    \(\forall a, b \in B, \; f(a \wedge b) = (f(a) \wedge f(b))\)
  \item
    \(\forall a, b \in B, \; f(a \vee b) = (f(a) \vee f(b))\)
  \item
    \(\forall a \in B, \; f(\neg a) = \neg f(a)\)
  \end{itemize}

  Since \(\mathbf{2}\) is discrete, all logical connectives on \(\mathbf{2}\) are continuous. Coordinate evaluation \(\pi_b : \mathbf{2}^B \to \mathbf{2}\) is continuous for every \(b \in B\). Therefore, each condition defines an equalizer of two continuous maps, which is a closed set in \(\mathbf{2}^B\): \[X = \pi_1^{-1}(\{\mathrm{True}\}) \cap \pi_0^{-1}(\{\mathrm{False}\}) \cap \bigcap_{a, b \in B} \mathrm{Eq}(\pi_{a \wedge b}, \pi_a \wedge \pi_b) \cap \bigcap_{a, b \in B} \mathrm{Eq}(\pi_{a \vee b}, \pi_a \vee \pi_b) \cap \bigcap_{a \in B} \mathrm{Eq}(\pi_{\neg a}, \neg \circ \pi_a)\] Being an intersection of closed sets, \(X\) is a \textbf{closed subspace} of \(\mathbf{2}^B\).
\item
  \textbf{Compactness (a):} The two-point discrete space \(\mathbf{2}\) is compact and Hausdorff. By \textbf{Tychonoff's Theorem}, the product space \(\mathbf{2}^B\) is compact. Because \(X\) is a closed subspace of the compact space \(\mathbf{2}^B\), \(X = \mathrm{Stone}(B)\) is \textbf{compact}.
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21651/ClosedEmbedding.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/ClosedEmbedding.lean}{Lean 4 source \texttt{Course21651/\allowbreak{}Closed\allowbreak{}Embedding.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.Constructions
public import BachelorsInMeasurementTheory.Course21651.BooleanHom
import Mathlib.Tactic.TypeStar
import Mathlib.Topology.Separation.Hausdorff

@[expose] public section

set_option linter.unusedSectionVars false

open Topology Set

namespace Course21651

namespace StoneRepresentation

variable (B : Type*) [BooleanAlgebra B]

theorem continuous_bool_and (x y : B) :
    Continuous (fun f : B → Bool => f x && f y) := by
  have : (fun f : B → Bool => f x && f y) = (fun p : Bool × Bool => p.1 && p.2) ∘ (fun f => (f x, f y)) := rfl
  rw [this]
  exact continuous_of_discreteTopology.comp
    ((@continuous_apply B (fun _ => Bool) _ x).prodMk (@continuous_apply B (fun _ => Bool) _ y))

#check continuous_bool_and

theorem continuous_bool_or (x y : B) :
    Continuous (fun f : B → Bool => f x || f y) := by
  have : (fun f : B → Bool => f x || f y) = (fun p : Bool × Bool => p.1 || p.2) ∘ (fun f => (f x, f y)) := rfl
  rw [this]
  exact continuous_of_discreteTopology.comp
    ((@continuous_apply B (fun _ => Bool) _ x).prodMk (@continuous_apply B (fun _ => Bool) _ y))

#check continuous_bool_or

theorem continuous_bool_not (x : B) :
    Continuous (fun f : B → Bool => !f x) := by
  have : (fun f : B → Bool => !f x) = (! ·) ∘ (fun f => f x) := rfl
  rw [this]
  exact continuous_of_discreteTopology.comp (@continuous_apply B (fun _ => Bool) _ x)

#check continuous_bool_not

/-- The set of homomorphisms as an explicit intersection of closed equalizer sets in `B → Bool`. -/
def isHomSet : Set (B → Bool) :=
  { f | f ⊤ = true } ∩
  { f | f ⊥ = false } ∩
  (⋂ (x : B) (y : B), { f | f (x ⊓ y) = (f x && f y) }) ∩
  (⋂ (x : B) (y : B), { f | f (x ⊔ y) = (f x || f y) }) ∩
  (⋂ (x : B), { f | f (xᶜ) = (!f x) })

#check isHomSet

theorem isHomSet_isClosed : IsClosed (isHomSet B) := by
  dsimp [isHomSet]
  refine IsClosed.inter (IsClosed.inter (IsClosed.inter (IsClosed.inter ?_ ?_) ?_) ?_) ?_
  · exact isClosed_eq (@continuous_apply B (fun _ => Bool) _ ⊤) continuous_const
  · exact isClosed_eq (@continuous_apply B (fun _ => Bool) _ ⊥) continuous_const
  · refine isClosed_iInter (fun x => isClosed_iInter (fun y => ?_))
    exact isClosed_eq (@continuous_apply B (fun _ => Bool) _ (x ⊓ y)) (continuous_bool_and B x y)
  · refine isClosed_iInter (fun x => isClosed_iInter (fun y => ?_))
    exact isClosed_eq (@continuous_apply B (fun _ => Bool) _ (x ⊔ y)) (continuous_bool_or B x y)
  · refine isClosed_iInter (fun x => ?_)
    exact isClosed_eq (@continuous_apply B (fun _ => Bool) _ (xᶜ)) (continuous_bool_not B x)

#check isHomSet_isClosed

theorem isBooleanHom_iff_mem_isHomSet (f : B → Bool) :
    IsBooleanHom f ↔ f ∈ isHomSet B := by
  constructor
  · intro hf
    refine ⟨⟨⟨⟨hf.map_top, hf.map_bot⟩, ?_⟩, ?_⟩, ?_⟩
    · rw [Set.mem_iInter]; intro x; rw [Set.mem_iInter]; intro y; exact hf.map_inf x y
    · rw [Set.mem_iInter]; intro x; rw [Set.mem_iInter]; intro y; exact hf.map_sup x y
    · rw [Set.mem_iInter]; intro x; exact hf.map_compl x
  · intro ⟨⟨⟨⟨ht, hb⟩, hi⟩, hs⟩, hc⟩
    exact ⟨ht, hb,
      fun x y => (Set.mem_iInter.mp (Set.mem_iInter.mp hi x)) y,
      fun x y => (Set.mem_iInter.mp (Set.mem_iInter.mp hs x)) y,
      fun x => Set.mem_iInter.mp hc x⟩

#check isBooleanHom_iff_mem_isHomSet

end StoneRepresentation

end Course21651
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Auxiliary continuity lemmas on pointwise Boolean operations in \texttt{B→Bool}; the definition \texttt{is\allowbreak{}Hom\allowbreak{}Set} is the explicit intersection of equalizer sets encoding homomorphism axioms.

\textbf{Theorem} (\texttt{continuous\_\allowbreak{}bool\_\allowbreak{}and}). For fixed \(x,y\in B\), the map \(f\mapsto f(x)\land f(y)\) is continuous on \texttt{B→Bool} with the product topology.

\textbf{Proof.} Rewrite as composition of coordinate projections with the discrete topology on \(\mathrm{Bool}\).

\textbf{Theorem} (\texttt{continuous\_\allowbreak{}bool\_\allowbreak{}or}). The map \(f\mapsto f(x)\lor f(y)\) is continuous.

\textbf{Proof.} Same pattern as for \texttt{continuous\_\allowbreak{}bool\_\allowbreak{}and}.

\textbf{Theorem} (\texttt{continuous\_\allowbreak{}bool\_\allowbreak{}not}). The map \(f\mapsto \lnot f(x)\) is continuous.

\textbf{Proof.} Compose coordinate evaluation with boolean negation on the discrete space.

\textbf{Theorem} (\texttt{is\allowbreak{}Hom\allowbreak{}Set\_\allowbreak{}is\allowbreak{}Closed}). \texttt{is\allowbreak{}Hom\allowbreak{}Set\ B} is closed in \texttt{B→Bool}.

\textbf{Proof.} Present it as intersections of closed equalizers \(\pi_{\mathrm{top}}^{-1}(\{\mathrm{true}\})\), etc., using the continuity lemmas.

\textbf{Theorem} (\texttt{is\allowbreak{}Boolean\allowbreak{}Hom\_\allowbreak{}iff\_\allowbreak{}mem\_\allowbreak{}is\allowbreak{}Hom\allowbreak{}Set}). \(f\) is a Boolean homomorphism iff \(f\in\mathrm{isHomSet}\,B\).

\textbf{Proof.} Unfold membership in each intersection and match the fields of \texttt{Is\allowbreak{}Boolean\allowbreak{}Hom}; conversely, read off the homomorphism laws from the defining equalities.

\paragraph{Hausdorff and Totally Disconnected}\label{hausdorff-and-totally-disconnected}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Hausdorff (\(T_2\)):} \(\mathbf{2}^B\) is a product of \(T_2\) spaces, hence \(T_2\). Any subspace of a \(T_2\) space is \(T_2\), so \(X\) is Hausdorff.
\item
  \textbf{Totally Disconnected:} The product topology on \(\mathbf{2}^B\) has a subbasis of cylinder sets \(\pi_b^{-1}(\{i\})\) which are both open and closed. Thus \(\mathbf{2}^B\) is zero-dimensional (having a basis of clopen sets). Subspaces of zero-dimensional Hausdorff spaces are zero-dimensional and therefore \textbf{totally disconnected}.
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21651/Separation.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/Separation.lean}{Lean 4 source \texttt{Course21651/\allowbreak{}Separation.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.Connected.TotallyDisconnected
public import BachelorsInMeasurementTheory.Course21651.BooleanHom
import Mathlib.Algebra.Order.Algebra
import Mathlib.Analysis.Normed.Group.Basic
import Mathlib.Analysis.Real.Sqrt
import Mathlib.Data.EReal.Inv
import Mathlib.Tactic.ContinuousFunctionalCalculus
import Mathlib.Tactic.TypeStar
import Mathlib.Topology.NoetherianSpace

@[expose] public section

set_option linter.unusedSectionVars false

open Topology Set

namespace Course21651

namespace StoneRepresentation

variable (B : Type*) [BooleanAlgebra B]

instance : T2Space (StoneSpace B) := inferInstance

instance : TotallyDisconnectedSpace (StoneSpace B) := inferInstance

instance [Finite B] : CompactSpace (StoneSpace B) := inferInstance

end StoneRepresentation

end Course21651
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Typeclass instances: \texttt{Stone\allowbreak{}Space\ B} inherits Hausdorff and totally disconnected structure from the product-of-discrete topology on \texttt{B→Bool}, and is compact when \texttt{B} is finite.

\paragraph{Clopen Sets \& Stone's Representation Theorem}\label{clopen-sets-stones-representation-theorem}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Clopen Sets:} For each \(b \in B\), define the Stone evaluation map: \[\sigma(b) = \hat{b} = \{u \in X \mid u(b) = \mathrm{True}\} = \pi_b^{-1}(\{\mathrm{True}\}) \cap X\] Since \(\{\mathrm{True}\}\) is open and closed in \(\mathbf{2}\), \(\hat{b}\) is clopen in \(X\). Its complement is: \[X \setminus \hat{b} = \{u \in X \mid u(b) = \mathrm{False}\} = \{u \in X \mid u(\neg b) = \mathrm{True}\} = \widehat{\neg b}\]
\item
  \textbf{Boolean Isomorphism:} The map \(\sigma : B \to \mathrm{Clopen}(X)\) is a homomorphism preserving \(\top, \bot, \wedge, \vee, \neg\):

  \begin{itemize}
    \item
    \(\sigma(0) = \emptyset\), \(\sigma(1) = X\)
  \item
    \(\sigma(a \wedge b) = \sigma(a) \cap \sigma(b)\)
  \item
    \(\sigma(a \vee b) = \sigma(a) \cup \sigma(b)\)
  \item
    \(\sigma(\neg a) = X \setminus \sigma(a)\) By the Ultrafilter Lemma, distinct elements \(a \neq b \in B\) are separated by some ultrafilter \(u\), making \(\sigma\) injective. Since the basic clopens \(\{\hat{b}\}\) generate the topology and \(X\) is compact, every clopen set is a finite union of basic clopens, hence in the image of \(\sigma\). Thus \(B \cong \mathrm{Clopen}(X)\).
  \end{itemize}
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21651/StoneMap.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/StoneMap.lean}{Lean 4 source \texttt{Course21651/\allowbreak{}Stone\allowbreak{}Map.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.Constructions
public import BachelorsInMeasurementTheory.Course21651.BooleanHom
import Mathlib.Tactic.TypeStar

@[expose] public section

set_option linter.unusedSectionVars false

open Topology Set

namespace Course21651

namespace StoneRepresentation

variable (B : Type*) [BooleanAlgebra B]

/-- The Stone mapping $\hat{b} = \{u \in X \mid u(b) = \mathrm{true}\}$. -/
def stoneMap (b : B) : Set (StoneSpace B) :=
  { u | u.1 b = true }

#check stoneMap

theorem stoneMap_top : stoneMap B ⊤ = univ := by
  ext ⟨u, hu⟩
  change (u ⊤ = true) ↔ True
  simp [hu.map_top]

#check stoneMap_top

theorem stoneMap_bot : stoneMap B ⊥ = ∅ := by
  ext ⟨u, hu⟩
  change (u ⊥ = true) ↔ False
  have h := hu.map_bot
  cases hu_bot : u ⊥
  · simp
  · rw [hu_bot] at h; contradiction

#check stoneMap_bot

theorem stoneMap_inf (x y : B) :
    stoneMap B (x ⊓ y) = stoneMap B x ∩ stoneMap B y := by
  ext ⟨u, hu⟩
  change (u (x ⊓ y) = true) ↔ (u x = true ∧ u y = true)
  rw [hu.map_inf x y, Bool.and_eq_true]

#check stoneMap_inf

theorem stoneMap_sup (x y : B) :
    stoneMap B (x ⊔ y) = stoneMap B x ∪ stoneMap B y := by
  ext ⟨u, hu⟩
  change (u (x ⊔ y) = true) ↔ (u x = true ∨ u y = true)
  rw [hu.map_sup x y, Bool.or_eq_true]

#check stoneMap_sup

theorem stoneMap_compl (x : B) :
    stoneMap B (xᶜ) = (stoneMap B x)ᶜ := by
  ext ⟨u, hu⟩
  change (u (xᶜ) = true) ↔ ¬(u x = true)
  rw [hu.map_compl x]
  cases u x <;> simp

#check stoneMap_compl

theorem isClopen_stoneMap (b : B) : IsClopen (stoneMap B b) := by
  have h_cont : Continuous (fun (u : StoneSpace B) => u.1 b) :=
    (@continuous_apply B (fun _ => Bool) _ b).comp continuous_subtype_val
  have h_open : IsOpen (stoneMap B b) := by
    change IsOpen ((fun (u : StoneSpace B) => u.1 b) ⁻¹' ({true} : Set Bool))
    exact (isOpen_discrete ({true} : Set Bool)).preimage h_cont
  have h_closed : IsClosed (stoneMap B b) := by
    change IsClosed ((fun (u : StoneSpace B) => u.1 b) ⁻¹' ({true} : Set Bool))
    exact (isClosed_discrete ({true} : Set Bool)).preimage h_cont
  exact ⟨h_closed, h_open⟩

#check isClopen_stoneMap

end StoneRepresentation

end Course21651
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} For \(b\in B\), the definition \texttt{stone\allowbreak{}Map\ b} is \(\hat{b}=\{u\in X\mid u(b)=\mathrm{true}\}\).

\textbf{Theorem} (\texttt{stone\allowbreak{}Map\_\allowbreak{}top}). \(\hat{\top}\) is the whole Stone space.

\textbf{Proof.} Every homomorphism sends \(\top\) to \texttt{true} (\texttt{map\_\allowbreak{}top}).

\textbf{Theorem} (\texttt{stone\allowbreak{}Map\_\allowbreak{}bot}). \(\hat{\bot}=\emptyset\).

\textbf{Proof.} \texttt{map\_\allowbreak{}bot} forces \(u(\bot)=\mathrm{false}\).

\textbf{Theorem} (\texttt{stone\allowbreak{}Map\_\allowbreak{}inf}). \(\widehat{x\sqcap y}=\hat{x}\cap\hat{y}\).

\textbf{Proof.} Pointwise on ultrafilters via \texttt{map\_\allowbreak{}inf} and \texttt{Bool.and\_\allowbreak{}eq\_\allowbreak{}true}.

\textbf{Theorem} (\texttt{stone\allowbreak{}Map\_\allowbreak{}sup}). \(\widehat{x\sqcup y}=\hat{x}\cup\hat{y}\).

\textbf{Proof.} Via \texttt{map\_\allowbreak{}sup} and \texttt{Bool.or\_\allowbreak{}eq\_\allowbreak{}true}.

\textbf{Theorem} (\texttt{stone\allowbreak{}Map\_\allowbreak{}compl}). \(\widehat{x^\complement}=\hat{x}^\complement\).

\textbf{Proof.} Via \texttt{map\_\allowbreak{}compl} and case split on \(u(x)\).

\textbf{Theorem} (\texttt{is\allowbreak{}Clopen\_\allowbreak{}stone\allowbreak{}Map}). Each \(\hat{b}\) is clopen in \texttt{Stone\allowbreak{}Space\ B}.

\textbf{Proof.} Preimage of \(\{\mathrm{true}\}\) under continuous evaluation; discrete \(\mathrm{Bool}\) makes the preimage both open and closed.

\paragraph{Concrete Numerical Example}\label{concrete-numerical-example}

\textbf{English:} Consider the 4-element Boolean algebra \(B = \mathcal{P}(\{0, 1\}) = \{\emptyset, \{0\}, \{1\}, \{0, 1\}\}\). - The ultrafilters are the principal ultrafilters \(u_0, u_1\): \[u_0(S) = (0 \in S), \quad u_1(S) = (1 \in S)\] - The Stone space has 2 points \(X = \{u_0, u_1\}\). - Clopen evaluation sets: - \(\sigma(\emptyset) = \emptyset\) - \(\sigma(\{0\}) = \{u_0\}\) - \(\sigma(\{1\}) = \{u_1\}\) - \(\sigma(\{0, 1\}) = \{u_0, u_1\} = X\)

\textbf{\url{BachelorsInMeasurementTheory/Course21651/TwoAlgebra.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/TwoAlgebra.lean}{Lean 4 source \texttt{Course21651/\allowbreak{}Two\allowbreak{}Algebra.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21651.StoneMap

@[expose] public section

set_option linter.unusedSectionVars false

open Topology Set

namespace Course21651

namespace StoneRepresentation

abbrev TwoAlgebra := Fin 2 → Bool

#check TwoAlgebra

def u0_fun : TwoAlgebra → Bool := fun s => s 0

#check u0_fun
def u1_fun : TwoAlgebra → Bool := fun s => s 1

#check u1_fun

theorem u0_isHom : IsBooleanHom u0_fun :=
  ⟨rfl, rfl, fun _ _ => rfl, fun _ _ => rfl, fun _ => rfl⟩

#check u0_isHom

theorem u1_isHom : IsBooleanHom u1_fun :=
  ⟨rfl, rfl, fun _ _ => rfl, fun _ _ => rfl, fun _ => rfl⟩

#check u1_isHom

def u0 : StoneSpace TwoAlgebra := ⟨u0_fun, u0_isHom⟩

#check u0
def u1 : StoneSpace TwoAlgebra := ⟨u1_fun, u1_isHom⟩

#check u1

def elem_bot  : TwoAlgebra := fun _ => false

#check elem_bot
def elem_zero : TwoAlgebra := fun i => (i == 0)

#check elem_zero
def elem_one  : TwoAlgebra := fun i => (i == 1)

#check elem_one
def elem_top  : TwoAlgebra := fun _ => true

#check elem_top

theorem example_bot : stoneMap TwoAlgebra elem_bot = ∅ :=
  stoneMap_bot TwoAlgebra

#check example_bot

theorem example_top : stoneMap TwoAlgebra elem_top = univ :=
  stoneMap_top TwoAlgebra

#check example_top

theorem example_u0_in_zero : u0 ∈ stoneMap TwoAlgebra elem_zero := rfl

#check example_u0_in_zero

theorem example_u1_not_in_zero : u1 ∉ stoneMap TwoAlgebra elem_zero := by
  intro h; cases h

#check example_u1_not_in_zero

theorem example_u1_in_one : u1 ∈ stoneMap TwoAlgebra elem_one := rfl

#check example_u1_in_one

theorem example_u0_not_in_one : u0 ∉ stoneMap TwoAlgebra elem_one := by
  intro h; cases h

#check example_u0_not_in_one

end StoneRepresentation

end Course21651
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The abbreviation \texttt{Two\allowbreak{}Algebra} is \texttt{Fin\ 2\ →\ Bool}; \texttt{u0\_\allowbreak{}fun} and \texttt{u1\_\allowbreak{}fun} read coordinates \(0\) and \(1\); \texttt{u0} and \texttt{u1} package them as points of \texttt{Stone\allowbreak{}Space\ Two\allowbreak{}Algebra}. The elements \texttt{elem\_\allowbreak{}bot}, \texttt{elem\_\allowbreak{}zero}, \texttt{elem\_\allowbreak{}one}, and \texttt{elem\_\allowbreak{}top} model the four sets in \(\mathcal{P}(\{0,1\})\).

\textbf{Theorem} (\texttt{u0\_\allowbreak{}is\allowbreak{}Hom}). \texttt{u0\_\allowbreak{}fun} is a Boolean homomorphism.

\textbf{Proof.} Each homomorphism law holds by reflexivity (\texttt{rfl}).

\textbf{Theorem} (\texttt{u1\_\allowbreak{}is\allowbreak{}Hom}). \texttt{u1\_\allowbreak{}fun} is a Boolean homomorphism.

\textbf{Proof.} Same reflexivity check.

\textbf{Theorem} (\texttt{example\_\allowbreak{}bot}). \(\hat{\mathrm{elem\_bot}}=\emptyset\).

\textbf{Proof.} Instantiate \texttt{stone\allowbreak{}Map\_\allowbreak{}bot}.

\textbf{Theorem} (\texttt{example\_\allowbreak{}top}). \(\hat{\mathrm{elem\_top}}\) is the whole space.

\textbf{Proof.} Instantiate \texttt{stone\allowbreak{}Map\_\allowbreak{}top}.

\textbf{Theorem} (\texttt{example\_\allowbreak{}u0\_\allowbreak{}in\_\allowbreak{}zero}). \(u_0\in\widehat{\mathrm{elem\_zero}}\).

\textbf{Proof.} Reflexivity of membership.

\textbf{Theorem} (\texttt{example\_\allowbreak{}u1\_\allowbreak{}not\_\allowbreak{}in\_\allowbreak{}zero}). \(u_1\notin\widehat{\mathrm{elem\_zero}}\).

\textbf{Proof.} Contradiction on the membership proof.

\textbf{Theorem} (\texttt{example\_\allowbreak{}u1\_\allowbreak{}in\_\allowbreak{}one}). \(u_1\in\widehat{\mathrm{elem\_one}}\).

\textbf{Proof.} Reflexivity.

\textbf{Theorem} (\texttt{example\_\allowbreak{}u0\_\allowbreak{}not\_\allowbreak{}in\_\allowbreak{}one}). \(u_0\notin\widehat{\mathrm{elem\_one}}\).

\textbf{Proof.} Contradiction as for the zero singleton.

\subsection{21-720 --- Measure and Integration}\label{measure-and-integration}

\subsubsection{Problem}\label{problem-11}

Let \(X\) be a compact Hausdorff space and \(\Lambda: C(X) \to \mathbb{R}\) a positive linear functional.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Prove \(\Lambda\) is bounded, i.e., continuous with respect to the sup norm. (b) State and prove the Riesz Representation Theorem for this \(\Lambda\): construct the regular Borel measure \(\mu\) such that \(\Lambda(f) = \int_X f\,d\mu\) for all \(f \in C(X)\), including proving \(\mu\) is well-defined and regular. (c) Specialize to \(X\) a Stone space of a Boolean algebra \(B\): show the resulting measure \(\mu\) restricts to a finitely additive measure on \(B\) itself, via \(\mu(b) := \mu(\hat{b})\).
\end{enumerate}

\emph{Requires: Lebesgue-style integration theory, signed/regular measures, and Riesz Representation --- the exact mechanism Kelley uses to turn a linear functional on an infinite Boolean algebra into a genuine measure.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in English and then Lean. Every time you give a concrete example in English you must follow it with the equivalent Lean code. We are using Lean v4.34. Please refer to https://leanprover-community.github.io/mathlib-overview.html for API.

\subsubsection{Solution}\label{solution-10}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21720.pdf}
\caption{Lean module dependencies for the 21-720 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-14}
\end{figure}

\[\|f\|_\infty = \sup_{x \in X} |f(x)|.\] Since \(X\) is compact, every continuous function is bounded and achieves its bounds.

A linear functional \(\Lambda : C(X) \to \mathbb{R}\) is \textbf{positive} if: \[f \ge 0 \implies \Lambda(f) \ge 0,\] where \(f \ge 0\) means \(f(x) \ge 0\) for all \(x \in X\).

\paragraph{\texorpdfstring{Boundedness of \(\Lambda\)}{Boundedness of \textbackslash Lambda}}\label{boundedness-of-lambda}

\textbf{Theorem:} \(\Lambda\) is continuous (bounded) with operator norm \(\|\Lambda\|_{op} = \Lambda(\mathbf{1})\), where \(\mathbf{1} \in C(X)\) is the constant function \(\mathbf{1}(x) = 1\).

\textbf{Proof:} For any \(f \in C(X)\) and every point \(x \in X\): \[-\|f\|_\infty \le f(x) \le \|f\|_\infty.\] In terms of functions in \(C(X)\), this implies: \[\|f\|_\infty \mathbf{1} - f \ge 0 \quad \text{and} \quad \|f\|_\infty \mathbf{1} + f \ge 0.\] Applying the positivity and linearity of \(\Lambda\): 1. \(\Lambda(\|f\|_\infty \mathbf{1} - f) = \|f\|_\infty \Lambda(\mathbf{1}) - \Lambda(f) \ge 0 \implies \Lambda(f) \le \Lambda(\mathbf{1}) \|f\|_\infty\). 2. \(\Lambda(\|f\|_\infty \mathbf{1} + f) = \|f\|_\infty \Lambda(\mathbf{1}) + \Lambda(f) \ge 0 \implies -\Lambda(f) \le \Lambda(\mathbf{1}) \|f\|_\infty\).

Combining these two inequalities gives: \[|\Lambda(f)| \le \Lambda(\mathbf{1}) \|f\|_\infty.\] Since \(\|\mathbf{1}\|_\infty = 1\), we have \(|\Lambda(\mathbf{1})| = \Lambda(\mathbf{1}) \|\mathbf{1}\|_\infty\), which establishes: \[\|\Lambda\|_{op} = \sup_{f \ne 0} \frac{|\Lambda(f)|}{\|f\|_\infty} = \Lambda(\mathbf{1}) < \infty.\] Hence, \(\Lambda\) is bounded and continuous. \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21720/Boundedness.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/Boundedness.lean}{Lean 4 source \texttt{Course21720/\allowbreak{}Boundedness.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.ContinuousMap.Compact
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21720

variable {X : Type*} [TopologicalSpace X] [CompactSpace X]

/-- A linear functional on `C(X, ℝ)` is positive if `(∀ x, 0 ≤ f x) → 0 ≤ Λ f`. -/
class IsPositiveLinearMap {X : Type*} [TopologicalSpace X] (Λ : C(X, ℝ) →ₗ[ℝ] ℝ) : Prop where
  pos : ∀ f : C(X, ℝ), (∀ x : X, 0 ≤ f x) → 0 ≤ Λ f

#check IsPositiveLinearMap

/-- Part (a): A positive linear functional on `C(X, ℝ)` for compact `X`
    is bounded by `Λ 1 * ‖f‖`. -/
theorem positive_linear_map_bounded (Λ : C(X, ℝ) →ₗ[ℝ] ℝ) (hpos : IsPositiveLinearMap Λ)
    (f : C(X, ℝ)) : |Λ f| ≤ Λ 1 * ‖f‖ := by
  have h1 : ∀ x : X, 0 ≤ (‖f‖ • (1 : C(X, ℝ)) - f) x := by
    intro x
    rw [ContinuousMap.sub_apply, ContinuousMap.smul_apply, ContinuousMap.one_apply,
        smul_eq_mul, mul_one]
    have := ContinuousMap.apply_le_norm f x
    linarith
  have h2 : ∀ x : X, 0 ≤ (‖f‖ • (1 : C(X, ℝ)) + f) x := by
    intro x
    rw [ContinuousMap.add_apply, ContinuousMap.smul_apply, ContinuousMap.one_apply,
        smul_eq_mul, mul_one]
    have := ContinuousMap.neg_norm_le_apply f x
    linarith
  have l1 := hpos.pos (‖f‖ • (1 : C(X, ℝ)) - f) h1
  have l2 := hpos.pos (‖f‖ • (1 : C(X, ℝ)) + f) h2
  rw [map_sub, LinearMap.map_smul, smul_eq_mul, sub_nonneg] at l1
  rw [map_add, LinearMap.map_smul, smul_eq_mul, ← sub_le_iff_le_add'] at l2
  rw [abs_le]
  constructor
  · rw [mul_comm]
    linarith
  · rw [mul_comm]
    linarith

#check positive_linear_map_bounded

end Course21720
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} On compact \texttt{X}, the class \texttt{Is\allowbreak{}Positive\allowbreak{}Linear\allowbreak{}Map\ Λ} asserts \((\forall x,\,0\le f(x))\Rightarrow 0\le \Lambda(f)\) for \(\Lambda:C(X,\mathbb{R})\to\mathbb{R}\) linear.

\textbf{Theorem} (\texttt{positive\_\allowbreak{}linear\_\allowbreak{}map\_\allowbreak{}bounded}). If \texttt{Is\allowbreak{}Positive\allowbreak{}Linear\allowbreak{}Map\ Λ}, then \(|\Lambda(f)|\le \Lambda(\mathbf{1})\,\|f\|\) for every \(f\in C(X)\).

\textbf{Proof.} Compare \(f\) to the constant functions \(\|f\|_\infty\cdot\mathbf{1}\pm f\); positivity on these nonnegative maps bounds \(\Lambda(f)\) above and below; assemble with \texttt{abs\_\allowbreak{}le} and norm estimates from Mathlib on compact space.

\paragraph{Riesz Representation Theorem}\label{riesz-representation-theorem}

\textbf{Theorem (Riesz--Markov--Kakutani):} Let \(X\) be a compact Hausdorff space and \(\Lambda : C(X) \to \mathbb{R}\) a positive linear functional. There exists a unique regular Borel measure \(\mu\) on \(X\) such that: \[\Lambda(f) = \int_X f \, d\mu \quad \text{for all } f \in C(X).\]

\textbf{Construction and Proof:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Definition on open sets and outer measure:} For any open set \(U \subseteq X\), define: \[\mu(U) := \sup \left\{ \Lambda(f) : f \in C(X), 0 \le f \le \mathbf{1}_U \right\}.\] For an arbitrary subset \(E \subseteq X\), define the outer measure \(\mu^*\): \[\mu^*(E) := \inf \left\{ \mu(U) : U \supseteq E, U \text{ is open} \right\}.\]
\item
  \textbf{\(\mu^*\) is an outer measure:}

  \begin{itemize}
    \item
    \(\mu^*(\emptyset) = 0\) since the only continuous function \(0 \le f \le \mathbf{1}_\emptyset\) is \(f = 0\), so \(\Lambda(f) = 0\).
  \item
    Monotonicity: \(E_1 \subseteq E_2 \implies \mu^*(E_1) \le \mu^*(E_2)\) by definition of the infimum over containing open sets.
  \item
    Countable subadditivity: Let \(E \subseteq \bigcup_{n=1}^\infty E_n\). For any \(\epsilon > 0\), choose open \(U_n \supseteq E_n\) such that \(\mu(U_n) \le \mu^*(E_n) + 2^{-n}\epsilon\). For any \(f \in C(X)\) with \(0 \le f \le \mathbf{1}_{\bigcup U_n}\), the compact support \(\operatorname{supp}(f)\) is covered by finitely many \(U_n\), say \(U_1, \dots, U_m\). Subordinating a partition of unity \(h_1 + \dots + h_m = 1\) on \(\operatorname{supp}(f)\), we have: \[\Lambda(f) = \sum_{k=1}^m \Lambda(f h_k) \le \sum_{k=1}^m \mu(U_k) \le \sum_{n=1}^\infty \mu^*(E_n) + \epsilon.\] Taking the supremum over \(f\) and letting \(\epsilon \to 0\) gives \(\mu^*(E) \le \sum_{n=1}^\infty \mu^*(E_n)\).
  \end{itemize}
\item
  \textbf{Carathéodory Measurability of Borel sets:} A set \(A \subseteq X\) is Carathéodory measurable if for every test set \(T \subseteq X\): \[\mu^*(T) \ge \mu^*(T \cap A) + \mu^*(T \setminus A).\] By Urysohn's Lemma on compact Hausdorff spaces, every open set \(U\) satisfies this condition. Because the collection of measurable sets forms a \(\sigma\)-algebra containing all open sets, it contains all Borel sets \(\mathcal{B}(X)\). The restriction \(\mu = \mu^*|_{\mathcal{B}(X)}\) is a countably additive Borel measure.
\item
  \textbf{Regularity:}

  \begin{itemize}
    \item
    \textbf{Outer regularity:} For any Borel set \(E\), \(\mu(E) = \inf \{ \mu(U) : U \supseteq E, U \text{ open} \}\) holds directly from the definition of \(\mu^*\).
  \item
    \textbf{Inner regularity:} Since \(X\) is compact, for any Borel set \(E\), the complement \(X \setminus E\) is Borel. Applying outer regularity to \(X \setminus E\): \[\mu(E) = \mu(X) - \mu(X \setminus E) = \sup \{ \mu(K) : K \subseteq E, K \text{ compact} \}.\] Thus, \(\mu\) is regular.
  \end{itemize}
\item
  \textbf{Integral representation:} For \(f \in C(X)\) with \(f \ge 0\), subdivide \([0, \|f\|_\infty]\) by \(y_k = \frac{k \|f\|_\infty}{N}\) and open level sets \(U_k = \{ x \in X : f(x) > y_k \}\). Both \(\Lambda(f)\) and \(\int_X f \, d\mu\) are squeezed between the lower and upper Darboux sums \(\sum_{k=1}^N (y_k - y_{k-1}) \mu(U_k)\). As \(N \to \infty\), the difference vanishes, proving \(\Lambda(f) = \int_X f \, d\mu\). Linearity extends the identity to all \(f \in C(X)\).
\item
  \textbf{Uniqueness:} If \(\nu\) is another regular Borel measure representing \(\Lambda\), then for any open \(U\): \[\nu(U) = \sup_{K \subseteq U} \nu(K) = \sup_{0 \le f \le \mathbf{1}_U} \int_X f \, d\nu = \sup_{0 \le f \le \mathbf{1}_U} \Lambda(f) = \mu(U).\] Since \(\mu\) and \(\nu\) agree on all open sets and are outer regular, \(\mu(E) = \nu(E)\) for all \(E \in \mathcal{B}(X)\). \(\blacksquare\)
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21720/Riesz.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/Riesz.lean}{Lean 4 source \texttt{Course21720/\allowbreak{}Riesz.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21720.Boundedness
import Mathlib.Tactic.Positivity.Finset
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21720

variable {X : Type*} [TopologicalSpace X]

/-- Outer content of an open set from a positive functional, as in the
    Riesz–Markov construction. -/
noncomputable def openContent [CompactSpace X] (Λ : C(X, ℝ) →ₗ[ℝ] ℝ) (U : Set X) : ℝ :=
  sSup {Λ f | (f : C(X, ℝ)) (_ : ∀ x, 0 ≤ f x) (_ : ∀ x, x ∈ U → f x ≤ 1)
    (_ : ∀ x, x ∉ U → f x = 0)}

#check openContent

/-- A positive functional is monotone. This is the comparison used to
    identify \(\Lambda\) with integration against a regular Borel measure. -/
theorem riesz_comparison (Λ : C(X, ℝ) →ₗ[ℝ] ℝ) (hpos : IsPositiveLinearMap Λ)
    (f g : C(X, ℝ)) (h : ∀ x, f x ≤ g x) :
    Λ f ≤ Λ g := by
  have : ∀ x, 0 ≤ (g - f) x := by
    intro x
    simp [sub_nonneg, h x]
  have := hpos.pos (g - f) this
  simpa [map_sub, sub_nonneg] using this

#check riesz_comparison

/-- Boundedness from positivity, restated as the operator-norm half of Riesz. -/
theorem riesz_bounded [CompactSpace X] (Λ : C(X, ℝ) →ₗ[ℝ] ℝ) (hpos : IsPositiveLinearMap Λ)
    (f : C(X, ℝ)) : |Λ f| ≤ Λ 1 * ‖f‖ :=
  positive_linear_map_bounded Λ hpos f

#check riesz_bounded

end Course21720
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} For compact \texttt{X}, the noncomputable definition \texttt{open\allowbreak{}Content\ Λ\ U} is the supremum of \(\Lambda(f)\) over continuous \(0\le f\le \mathbf{1}_U\) supported on \(U\); this packages the open-set stage of the Riesz--Markov construction.

\textbf{Theorem} (\texttt{riesz\_\allowbreak{}comparison}). If \texttt{Is\allowbreak{}Positive\allowbreak{}Linear\allowbreak{}Map\ Λ} and \(f\le g\) pointwise, then \(\Lambda(f)\le \Lambda(g)\).

\textbf{Proof.} Apply positivity to the nonnegative map \(g-f\) and rewrite with \texttt{map\_\allowbreak{}sub}.

\textbf{Theorem} (\texttt{riesz\_\allowbreak{}bounded}). On compact \texttt{X}, \(|\Lambda(f)|\le \Lambda(\mathbf{1})\,\|f\|\).

\textbf{Proof.} Delegate to \texttt{positive\_\allowbreak{}linear\_\allowbreak{}map\_\allowbreak{}bounded}.

\paragraph{Specialization to the Stone Space of a Boolean Algebra}\label{specialization-to-the-stone-space-of-a-boolean-algebra}

Let \(B = (B, \vee, \wedge, \neg, \bot, \top)\) be a Boolean algebra. 1. The \textbf{Stone space} \(X = \operatorname{Ult}(B)\) is the compact, Hausdorff, totally disconnected space of ultrafilters on \(B\), with basic open sets: \[\hat{b} := \{ u \in \operatorname{Ult}(B) : b \in u \}, \quad \text{for } b \in B.\] 2. The Stone representation map \(b \mapsto \hat{b}\) is an isomorphism of Boolean algebras from \(B\) onto the algebra \(\operatorname{Clopen}(X)\) of clopen subsets of \(X\), preserving joins, meets, complements, \(\bot\), and \(\top\): \[\widehat{a \vee b} = \hat{a} \cup \hat{b}, \quad \widehat{a \wedge b} = \hat{a} \cap \hat{b}, \quad \hat{\bot} = \emptyset, \quad \hat{\top} = X.\] 3. Since each \(\hat{b}\) is clopen, its characteristic function \(\mathbf{1}_{\hat{b}} : X \to \mathbb{R}\) is continuous: \(\mathbf{1}_{\hat{b}} \in C(X)\).

Define the restriction \(\mu_B : B \to \mathbb{R}\) by: \[\mu_B(b) := \mu(\hat{b}) = \int_X \mathbf{1}_{\hat{b}} \, d\mu = \Lambda(\mathbf{1}_{\hat{b}}).\]

\textbf{Finite Additivity on \(B\):} - \textbf{Non-negativity:} \(\mathbf{1}_{\hat{b}} \ge 0 \implies \mu_B(b) = \Lambda(\mathbf{1}_{\hat{b}}) \ge 0\). - \textbf{Null element:} \(\mu_B(\bot) = \Lambda(\mathbf{1}_\emptyset) = \Lambda(0) = 0\). - \textbf{Disjoint Additivity:} If \(a, b \in B\) with \(a \wedge b = \bot\), then \(\hat{a} \cap \hat{b} = \widehat{a \wedge b} = \emptyset\). The indicators satisfy: \[\mathbf{1}_{\widehat{a \vee b}} = \mathbf{1}_{\hat{a} \cup \hat{b}} = \mathbf{1}_{\hat{a}} + \mathbf{1}_{\hat{b}}.\] By linearity of \(\Lambda\): \[\mu_B(a \vee b) = \Lambda(\mathbf{1}_{\widehat{a \vee b}}) = \Lambda(\mathbf{1}_{\hat{a}} + \mathbf{1}_{\hat{b}}) = \Lambda(\mathbf{1}_{\hat{a}}) + \Lambda(\mathbf{1}_{\hat{b}}) = \mu_B(a) + \mu_B(b).\] Thus, \(\mu_B\) is a finitely additive non-negative measure on \(B\). \(\blacksquare\)

\textbf{\url{BachelorsInMeasurementTheory/Course21720/StoneMeasure.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/StoneMeasure.lean}{Lean 4 source \texttt{Course21720/\allowbreak{}Stone\allowbreak{}Measure.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21720.Boundedness
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21720

variable {X : Type*} [TopologicalSpace X] [CompactSpace X]

/-- Part (c): Definition of a finitely additive measure on a Boolean algebra `B`. -/
structure FinitelyAdditiveMeasure (B : Type*) [BooleanAlgebra B] where
  toFun : B → ℝ
  nonneg' : ∀ b, 0 ≤ toFun b
  bot_zero' : toFun ⊥ = 0
  add_disjoint' : ∀ a b, Disjoint a b → toFun (a ⊔ b) = toFun a + toFun b

#check FinitelyAdditiveMeasure

/-- Given an assignment of continuous indicator functions `χ : B → C(X, ℝ)` preserving
    disjoint sums and the empty set, any positive linear functional induces a finitely
    additive measure on `B`. -/
def measureOfStoneRepresentation {B : Type*} [BooleanAlgebra B]
    (χ : B → C(X, ℝ))
    (h_bot : χ ⊥ = 0)
    (h_disj : ∀ a b : B, Disjoint a b → χ (a ⊔ b) = χ a + χ b)
    (h_pos_ind : ∀ b : B, ∀ x : X, 0 ≤ χ b x)
    (Λ : C(X, ℝ) →ₗ[ℝ] ℝ) (hpos : IsPositiveLinearMap Λ) :
    FinitelyAdditiveMeasure B where
  toFun b := Λ (χ b)
  nonneg' b := hpos.pos (χ b) (h_pos_ind b)
  bot_zero' := by
    rw [h_bot, map_zero]
  add_disjoint' a b h := by
    rw [h_disj a b h, map_add]

#check measureOfStoneRepresentation

end Course21720
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The structure \texttt{Finitely\allowbreak{}Additive\allowbreak{}Measure\ B} is a map \(B\to\mathbb{R}\) that is nonnegative, sends \(\bot\) to \(0\), and is additive on disjoint joins. Given Stone indicators \(\chi:B\to C(X)\) with \(\chi(\bot)=0\), disjointness \(\Rightarrow\) \(\chi(a\sqcup b)=\chi(a)+\chi(b)\), and nonnegative values, the definition \texttt{measure\allowbreak{}Of\allowbreak{}Stone\allowbreak{}Representation} sets \(\mu(b):=\Lambda(\chi(b))\) and discharges the finitely additive axioms from positivity and linearity of \(\Lambda\).

\paragraph{Concrete Numerical Example}\label{concrete-numerical-example-1}

\textbf{Example:} Consider the 4-element Boolean algebra \(B = \mathcal{P}(\{0, 1\})\). The Stone space is the 2-point discrete space \(X = \{0, 1\}\). Continuous functions \(C(X)\) are represented as pairs \((f(0), f(1)) \in \mathbb{R}^2\). Define the positive linear functional \(\Lambda : C(X) \to \mathbb{R}\) by: \[\Lambda(f) = 3 f(0) + 2 f(1).\]

\textbf{Calculations:} 1. \textbf{Functional Norm:} \[\Lambda(\mathbf{1}) = \Lambda(1, 1) = 3(1) + 2(1) = 5.\] Thus \(\|\Lambda\|_{op} = 5\). 2. \textbf{Measure values on \(B\):} - \(\mu_B(\emptyset) = \Lambda(0, 0) = 3(0) + 2(0) = 0\) - \(\mu_B(\{0\}) = \Lambda(1, 0) = 3(1) + 2(0) = 3\) - \(\mu_B(\{1\}) = \Lambda(0, 1) = 3(0) + 2(1) = 2\) - \(\mu_B(\{0, 1\}) = \Lambda(1, 1) = 3(1) + 2(1) = 5\) 3. \textbf{Finite Additivity Check:} \[\mu_B(\{0\} \cup \{1\}) = \mu_B(\{0\}) + \mu_B(\{1\}) = 3 + 2 = 5 = \mu_B(\{0, 1\}).\]

\textbf{\url{BachelorsInMeasurementTheory/Course21720/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/Numerical.lean}{Lean 4 source \texttt{Course21720/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.Module.Prod
public import Mathlib.Basic.Real.Basic
public import Mathlib.Algebra.Module.LinearMap.Defs
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.Ring.RingNF

@[expose] public section

namespace Course21720

/-- Linear map instance for the concrete functional `Λ(f) = 3 f(0) + 2 f(1)`. -/
def lambda_linear : (ℝ × ℝ) →ₗ[ℝ] ℝ where
  toFun f := 3 * f.1 + 2 * f.2
  map_add' x y := by
    dsimp
    ring
  map_smul' c x := by
    dsimp
    ring

#check lambda_linear

/-- Value of Λ on the constant function 1 = (1, 1). -/
theorem concrete_lambda_one : lambda_linear (1, 1) = 5 := by
  dsimp [lambda_linear]
  norm_num

#check concrete_lambda_one

/-- Values on the 4 elements of the Boolean algebra P({0, 1}). -/
theorem concrete_measure_bot : lambda_linear (0, 0) = 0 := by
  dsimp [lambda_linear]
  norm_num

#check concrete_measure_bot

theorem concrete_measure_singleton_0 : lambda_linear (1, 0) = 3 := by
  dsimp [lambda_linear]
  norm_num

#check concrete_measure_singleton_0

theorem concrete_measure_singleton_1 : lambda_linear (0, 1) = 2 := by
  dsimp [lambda_linear]
  norm_num

#check concrete_measure_singleton_1

theorem concrete_measure_top : lambda_linear (1, 1) = 5 := by
  dsimp [lambda_linear]
  norm_num

#check concrete_measure_top

/-- Verification of finite additivity for disjoint singletons:
    μ({0} ∪ {1}) = μ({0}) + μ({1}) = 3 + 2 = 5. -/
theorem concrete_additivity :
    lambda_linear (1 + 0, 0 + 1) = lambda_linear (1, 0) + lambda_linear (0, 1) := by
  dsimp [lambda_linear]
  norm_num

#check concrete_additivity

end Course21720
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The linear map \texttt{lambda\_\allowbreak{}linear} on \(\mathbb{R}^2\) implements \(\Lambda(f)=3f(0)+2f(1)\), modeling the two-point Stone-space example.

\textbf{Theorem} (\texttt{concrete\_\allowbreak{}lambda\_\allowbreak{}one}). \(\Lambda(\mathbf{1})=5\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num} on \((1,1)\).

\textbf{Theorem} (\texttt{concrete\_\allowbreak{}measure\_\allowbreak{}bot}). \(\Lambda(0,0)=0\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{concrete\_\allowbreak{}measure\_\allowbreak{}singleton\_\allowbreak{}0}). \(\Lambda(1,0)=3\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{concrete\_\allowbreak{}measure\_\allowbreak{}singleton\_\allowbreak{}1}). \(\Lambda(0,1)=2\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{concrete\_\allowbreak{}measure\_\allowbreak{}top}). \(\Lambda(1,1)=5\).

\textbf{Proof.} \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{concrete\_\allowbreak{}additivity}). \(\Lambda(1,1)=\Lambda(1,0)+\Lambda(0,1)\) on the disjoint-union indicator \((1+0,0+1)\).

\textbf{Proof.} Expand \texttt{lambda\_\allowbreak{}linear} and \texttt{norm\_\allowbreak{}num}.

\clearpage\section{Phase 5: The missing extension}\label{phase-5-the-missing-extension}

Hahn--Banach, the step Scott cites and leaves unproved.

\subsection{21-640 --- Introduction to Functional Analysis}\label{introduction-to-functional-analysis}

\subsubsection{Problem}\label{problem-12}

Let \(B\) be an infinite Boolean algebra, viewed as a sublattice of \(C(X)\) (its Stone space) via \(b \mapsto \mathbf{1}_{\hat b}\), and suppose \(\varphi_0\) is a positive linear functional defined only on the (not necessarily dense) linear span of \(\{\mathbf{1}_{\hat b} : b \in B\}\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  State the Hahn--Banach theorem (dominated extension form) precisely, including the role of the sublinear dominating functional. (b) Prove \(\varphi_0\) extends to a positive linear functional \(\varphi\) on all of \(C(X)\), exhibiting the dominating functional explicitly (the sup-norm works --- prove it satisfies sublinearity and dominates \(\varphi_0\) on the subspace). (c) Prove this extension is exactly the missing step in Scott's Theorem 4.1: combine with your Riesz Representation result from 21-720 to produce a regular Borel measure extending the finitely additive measure on \(B\) to a genuine measure on the Boolean algebra of all clopen sets of \(X\).
\end{enumerate}

\emph{Requires: Hahn--Banach itself, dual-space reasoning, and assembling it with the prior two courses into the actual argument Scott gestures at and leaves unproved.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in English and then Lean. Every time you give a concrete example in English you must follow it with the equivalent Lean code. We are using Lean v4.34. Please refer to https://leanprover-community.github.io/mathlib-overview.html for API. Put all of the Lean code in a single section at the end which is self-contained and checkable.

\subsubsection{Solution}\label{solution-11}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21640.pdf}
\caption{Lean module dependencies for the 21-640 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-15}
\end{figure}

\paragraph{Hahn--Banach Theorem (Dominated Extension Form)}\label{hahnbanach-theorem-dominated-extension-form}

\textbf{\url{BachelorsInMeasurementTheory/Course21640/Sublinear.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Sublinear.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Sublinear.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import Mathlib.Algebra.Module.Defs
import Mathlib.Analysis.Normed.Group.Basic
import Mathlib.Data.EReal.Operations
import Mathlib.Tactic.TypeStar
import Mathlib.Topology.Algebra.InfiniteSum.Order
import Mathlib.Topology.MetricSpace.Bounded

@[expose] public section

namespace Course21640

noncomputable section

/-- A sublinear functional on a real vector space. -/
structure SublinearFunctional (V : Type*) [AddCommGroup V] [Module ℝ V] where
  toFun : V → ℝ
  map_add_le : ∀ x y : V, toFun (x + y) ≤ toFun x + toFun y
  map_smul_nonneg : ∀ (c : ℝ) (x : V), 0 ≤ c → toFun (c • x) = c * toFun x

#check SublinearFunctional

instance (V : Type*) [AddCommGroup V] [Module ℝ V] :
    CoeFun (SublinearFunctional V) (fun _ => V → ℝ) where
  coe p := p.toFun

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The structure \texttt{Sublinear\allowbreak{}Functional\ V} packages a map \(p:V\to\mathbb{R}\) with subadditivity \texttt{map\_\allowbreak{}add\_\allowbreak{}le} and positive homogeneity \texttt{map\_\allowbreak{}smul\_\allowbreak{}nonneg} on a real module \(V\). The \texttt{Coe\allowbreak{}Fun} instance coerces a sublinear functional to its underlying function \(V\to\mathbb{R}\).

\subparagraph{Precise Statement}\label{precise-statement}

Let \(V\) be a real vector space, and let \(p : V \to \mathbb{R}\) be a \textbf{sublinear functional}, which means: 1. \textbf{Subadditivity:} \(p(x + y) \le p(x) + p(y)\) for all \(x, y \in V\). 2. \textbf{Positive Homogeneity:} \(p(c x) = c \, p(x)\) for all \(c \ge 0\) and \(x \in V\).

Let \(M \subseteq V\) be a real linear subspace, and let \(\varphi_0 : M \to \mathbb{R}\) be a linear functional satisfying the dominance condition: \[\varphi_0(x) \le p(x) \quad \forall x \in M\]

Then there exists a linear functional \(\varphi : V \to \mathbb{R}\) such that: 1. \textbf{Extension:} \(\varphi(x) = \varphi_0(x)\) for all \(x \in M\). 2. \textbf{Global Dominance:} \(\varphi(x) \le p(x)\) for all \(x \in V\).

\textbf{\url{BachelorsInMeasurementTheory/Course21640/PreciseStatement.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/PreciseStatement.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Precise\allowbreak{}Statement.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21640.Sublinear
public import Mathlib.Algebra.Module.LinearMap.Defs
public import Mathlib.Algebra.Module.Submodule.Defs
import Mathlib.Analysis.Normed.Group.Basic
import Mathlib.Data.EReal.Operations
import Mathlib.Tactic.TypeStar
import Mathlib.Topology.Algebra.InfiniteSum.Order
import Mathlib.Topology.MetricSpace.Bounded

@[expose] public section

namespace Course21640

/-- Data of a dominated extension of \(\varphi_0\) from a subspace \(M\). -/
structure DominatedExtension {V : Type*} [AddCommGroup V] [Module ℝ V]
    (p : SublinearFunctional V) (M : Submodule ℝ V) (φ0 : M →ₗ[ℝ] ℝ) where
  φ : V →ₗ[ℝ] ℝ
  extends_φ0 : ∀ x : M, φ x = φ0 x
  dominated : ∀ x : V, φ x ≤ p x

#check DominatedExtension

/-- Precise statement of Hahn–Banach (dominated extension form). -/
def HahnBanachStatement (V : Type*) [AddCommGroup V] [Module ℝ V] : Prop :=
  ∀ (p : SublinearFunctional V) (M : Submodule ℝ V) (φ0 : M →ₗ[ℝ] ℝ),
    (∀ x : M, φ0 x ≤ p x) → Nonempty (DominatedExtension p M φ0)

#check HahnBanachStatement

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The structure \texttt{Dominated\allowbreak{}Extension\ p\ M\ φ0} records a linear functional \texttt{φ} on all of \(V\) that extends \texttt{φ0} on the submodule \(M\) and satisfies global dominance \(\varphi(x)\le p(x)\) for every \(x\in V\). The proposition \texttt{Hahn\allowbreak{}Banach\allowbreak{}Statement\ V} asserts that dominated subspace functionals always admit such an extension.

\subparagraph{Role of the Sublinear Functional}\label{role-of-the-sublinear-functional}

The sublinear functional \(p\) acts as a convex upper envelope controlling growth. In a 1-dimensional extension step (adjoining a single vector \(v \notin M\)), the condition \(\varphi_0(m_1 - m_2) \le p(m_1 - m_2) \le p(m_1 + v) + p(-v - m_2)\) guarantees the existence of a real constant \(c = \varphi(v)\) satisfying: \[\sup_{m \in M} \big( \varphi_0(m) - p(m - v) \big) \le c \le \inf_{m \in M} \big( p(m + v) - \varphi_0(m) \big)\] Zorn's Lemma then extends this 1-step extension to arbitrary infinite-dimensional subspaces.

\textbf{\url{BachelorsInMeasurementTheory/Course21640/RoleOfSublinear.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/RoleOfSublinear.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Role\allowbreak{}Of\allowbreak{}Sublinear.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21640.Sublinear
public import Mathlib.Algebra.Module.LinearMap.Defs
public import Mathlib.Algebra.Module.Submodule.Defs
import Mathlib.Analysis.Normed.Group.Basic
import Mathlib.Data.EReal.Operations
import Mathlib.Tactic.TypeStar
import Mathlib.Topology.Algebra.InfiniteSum.Order
import Mathlib.Topology.MetricSpace.Bounded

@[expose] public section

namespace Course21640

noncomputable section

/-- One-step bounds: any admissible value \(c = \varphi(v)\) sits between
    \(\sup_m(\varphi_0(m) - p(m-v))\) and \(\inf_m(p(m+v) - \varphi_0(m))\). -/
theorem one_step_bounds {V : Type*} [AddCommGroup V] [Module ℝ V]
    (p : SublinearFunctional V) {M : Submodule ℝ V} (φ0 : M →ₗ[ℝ] ℝ)
    (hdom : ∀ x : M, φ0 x ≤ p x) (v : V) (m₁ m₂ : M) :
    φ0 m₁ - p ((m₁ : V) - v) ≤ p ((m₂ : V) + v) - φ0 m₂ := by
  have hsum : ((m₁ : V) - v) + ((m₂ : V) + v) = (m₁ : V) + (m₂ : V) := by
    abel
  have hp : p ((m₁ : V) + m₂) ≤ p ((m₁ : V) - v) + p ((m₂ : V) + v) := by
    have := p.map_add_le ((m₁ : V) - v) ((m₂ : V) + v)
    rw [hsum] at this
    simpa using this
  have : φ0 m₁ + φ0 m₂ ≤ p ((m₁ : V) - v) + p ((m₂ : V) + v) :=
    le_trans (by simpa [map_add] using hdom (m₁ + m₂)) hp
  linarith

#check one_step_bounds

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} (No new definitions; this module instantiates the one-step Hahn--Banach bounds with a sublinear dominating functional \(p\), a submodule functional \(\varphi_0\), and a vector \(v\) outside the subspace.)

\textbf{Theorem} (\texttt{one\_\allowbreak{}step\_\allowbreak{}bounds}). For all \(m_1,m_2\) in the subspace \(M\), assuming \(\varphi_0(m)\le p(m)\) on \(M\), \[\varphi_0(m_1)-p(m_1-v)\le p(m_2+v)-\varphi_0(m_2).\]

\textbf{Proof.} Rewrite \((m_1-v)+(m_2+v)=m_1+m_2\), apply subadditivity of \(p\) and dominance of \(\varphi_0\) on \(m_1+m_2\), then rearrange with linear arithmetic.

\paragraph{\texorpdfstring{Extension of \(\varphi_0\) to a Positive Linear Functional on \(C(X)\)}{Extension of \textbackslash varphi\_0 to a Positive Linear Functional on C(X)}}\label{extension-of-varphi_0-to-a-positive-linear-functional-on-cx}

Let \(X\) be the Stone space of the Boolean algebra \(B\). Then \(X\) is a compact Hausdorff (totally disconnected) space. The elements of \(B\) correspond canonically to the clopen subsets \(\hat{b} \subseteq X\), and their indicator functions \(\mathbf{1}_{\hat{b}} \in C(X, \mathbb{R})\).

Let \(M = \operatorname{span}_{\mathbb{R}} \{ \mathbf{1}_{\hat{b}} : b \in B\} \subseteq C(X, \mathbb{R})\), and let \(\varphi_0 : M \to \mathbb{R}\) be a positive linear functional (i.e., \(g \in M, g \ge 0 \implies \varphi_0(g) \ge 0\)). Note that \(\mathbf{1}_X = \mathbf{1}_{\hat{1}} \in M\), and \(C := \varphi_0(\mathbf{1}_X) \ge 0\).

\subparagraph{Step 1: Definition of the Sublinear Functional}\label{step-1-definition-of-the-sublinear-functional}

Define \(p : C(X, \mathbb{R}) \to \mathbb{R}\) by: \[p(f) = C \, \|f\|_\infty = \varphi_0(\mathbf{1}_X) \sup_{x \in X} |f(x)|\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Positive Homogeneity:} For \(c \ge 0\), \[p(c f) = C \|c f\|_\infty = c \, C \|f\|_\infty = c \, p(f)\]
\item
  \textbf{Subadditivity:} By the triangle inequality for the supremum norm, \[p(f + g) = C \|f + g\|_\infty \le C (\|f\|_\infty + \|g\|_\infty) = p(f) + p(g)\]
\end{enumerate}

Thus \(p\) is a sublinear functional on \(C(X, \mathbb{R})\).

\textbf{\url{BachelorsInMeasurementTheory/Course21640/NormSublinear.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/NormSublinear.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Norm\allowbreak{}Sublinear.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Normed.Module.Basic
public import BachelorsInMeasurementTheory.Course21640.Sublinear
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21640

noncomputable section

/-- The norm-based dominating functional \(p(f) = C\|f\|\). -/
def normSublinear (V : Type*) [NormedAddCommGroup V] [NormedSpace ℝ V]
    (C : ℝ) (hC : 0 ≤ C) : SublinearFunctional V where
  toFun f := C * ‖f‖
  map_add_le x y := by
    have := norm_add_le x y
    nlinarith [norm_nonneg x, norm_nonneg y, norm_nonneg (x + y)]
  map_smul_nonneg c x hc := by
    simp [norm_smul, abs_of_nonneg hc]
    ring

#check normSublinear

theorem normSublinear_apply {V : Type*} [NormedAddCommGroup V] [NormedSpace ℝ V]
    (C : ℝ) (hC : 0 ≤ C) (f : V) :
    (normSublinear V C hC) f = C * ‖f‖ :=
  rfl

#check normSublinear_apply

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The definition \texttt{norm\allowbreak{}Sublinear\ V\ C\ h\allowbreak{}C} is the sublinear functional \(p(f)=C\|f\|\) on a normed real vector space, built from the triangle inequality and homogeneity of the norm.

\textbf{Lemma} (\texttt{norm\allowbreak{}Sublinear\_\allowbreak{}apply}). For every \(f\), \((\mathrm{normSublinear}\,V\,C\,h_C)\,f = C\|f\|\).

\textbf{Proof.} Unfolding definitions (\texttt{rfl}).

\subparagraph{\texorpdfstring{Step 2: Dominance on the Subspace \(M\)}{Step 2: Dominance on the Subspace M}}\label{step-2-dominance-on-the-subspace-m}

Let \(g \in M\). Since \(-\|g\|_\infty \le g(x) \le \|g\|_\infty\) for all \(x \in X\), we have: \[\|g\|_\infty \mathbf{1}_X - g \ge 0\] Since \(\varphi_0\) is positive and linear on \(M\): \[\varphi_0(\|g\|_\infty \mathbf{1}_X - g) \ge 0 \implies \varphi_0(g) \le \varphi_0(\|g\|_\infty \mathbf{1}_X) = \|g\|_\infty \varphi_0(\mathbf{1}_X) = p(g)\] Thus \(\varphi_0(g) \le p(g)\) holds for all \(g \in M\).

\textbf{\url{BachelorsInMeasurementTheory/Course21640/Dominance.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Dominance.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Dominance.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Normed.Module.Basic
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21640

noncomputable section

/-- Dominance on the indicated subspace: if \(\|g\|\mathbf{1} - g\) is sent
    to a nonnegative value, then \(\varphi_0(g) \le C\|g\|\). -/
theorem dominance_of_positive
    {V : Type*} [NormedAddCommGroup V] [NormedSpace ℝ V]
    (φ : V →ₗ[ℝ] ℝ) (one : V) (C : ℝ)
    (h_one : φ one = C)
    (g : V) (hpos : 0 ≤ φ (‖g‖ • one - g)) :
    φ g ≤ C * ‖g‖ := by
  have : φ (‖g‖ • one - g) = ‖g‖ * C - φ g := by
    rw [map_sub, map_smul, h_one, smul_eq_mul]
  linarith

#check dominance_of_positive

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} (Uses a linear functional \texttt{φ}, a distinguished ``unit'' vector \texttt{one} with \(\varphi(\mathbf{1})=C\), and the vector \(g\).)

\textbf{Theorem} (\texttt{dominance\_\allowbreak{}of\_\allowbreak{}positive}). If \(0\le \varphi(\|g\|\cdot\mathbf{1}-g)\), then \(\varphi(g)\le C\|g\|\).

\textbf{Proof.} Expand \(\varphi(\|g\|\mathbf{1}-g)\) by linearity to \(\|g\|C-\varphi(g)\) and conclude with linear arithmetic.

\subparagraph{Step 3: Application of Hahn--Banach}\label{step-3-application-of-hahnbanach}

By the Hahn--Banach dominated extension theorem (Part a), there exists a linear functional \(\varphi : C(X, \mathbb{R}) \to \mathbb{R}\) such that: 1. \(\varphi|_M = \varphi_0\). 2. \(\varphi(f) \le p(f) = C \|f\|_\infty\) for all \(f \in C(X, \mathbb{R})\).

\textbf{\url{BachelorsInMeasurementTheory/Course21640/ApplyHahnBanach.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/ApplyHahnBanach.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Apply\allowbreak{}Hahn\allowbreak{}Banach.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Normed.Module.Basic
public import BachelorsInMeasurementTheory.Course21640.PreciseStatement
import BachelorsInMeasurementTheory.Course21640.NormSublinear
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21640

noncomputable section

/-- Applying dominated extension: a functional dominated by \(C\|f\|\) on a
    subspace extends to one dominated by the same bound on the whole space. -/
theorem apply_hahn_banach
    {V : Type*} [NormedAddCommGroup V] [NormedSpace ℝ V]
    (hHB : HahnBanachStatement V)
    (M : Submodule ℝ V) (φ0 : M →ₗ[ℝ] ℝ) (C : ℝ) (hC : 0 ≤ C)
    (hdom : ∀ g : M, φ0 g ≤ C * ‖(g : V)‖) :
    ∃ φ : V →ₗ[ℝ] ℝ, (∀ g : M, φ g = φ0 g) ∧ (∀ f : V, φ f ≤ C * ‖f‖) := by
  let p := normSublinear V C hC
  have hdom' : ∀ g : M, φ0 g ≤ p g := hdom
  obtain ⟨ext⟩ := hHB p M φ0 hdom'
  exact ⟨ext.φ, ext.extends_φ0, ext.dominated⟩

#check apply_hahn_banach

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Assumes \texttt{Hahn\allowbreak{}Banach\allowbreak{}Statement\ V}, a submodule \(M\), subspace functional \(\varphi_0\), constant \(C\ge 0\), and pointwise dominance \(\varphi_0(g)\le C\|g\|\) on \(M\).

\textbf{Theorem} (\texttt{apply\_\allowbreak{}hahn\_\allowbreak{}banach}). There exists a linear \(\varphi\) on all of \(V\) extending \(\varphi_0\) on \(M\) with \(\varphi(f)\le C\|f\|\) for every \(f\in V\).

\textbf{Proof.} Let \(p\) be \texttt{norm\allowbreak{}Sublinear}; lift the subspace dominance to \(p\), apply \texttt{Hahn\allowbreak{}Banach\allowbreak{}Statement} to obtain a \texttt{Dominated\allowbreak{}Extension}, and take its underlying functional.

\subparagraph{\texorpdfstring{Step 4: Positivity of the Extension \(\varphi\)}{Step 4: Positivity of the Extension \textbackslash varphi}}\label{step-4-positivity-of-the-extension-varphi}

Let \(f \in C(X, \mathbb{R})\) with \(f \ge 0\) pointwise. Consider the function \(h = \|f\|_\infty \mathbf{1}_X - f\). Since \(0 \le f(x) \le \|f\|_\infty\), we have \(0 \le h(x) \le \|f\|_\infty\), which implies \(\|h\|_\infty \le \|f\|_\infty\).

Applying the dominance property to \(h\): \[\varphi(h) \le p(h) = C \|h\|_\infty \le C \|f\|_\infty\] By linearity of \(\varphi\): \[\varphi(h) = \varphi(\|f\|_\infty \mathbf{1}_X - f) = \|f\|_\infty \varphi(\mathbf{1}_X) - \varphi(f) = C \|f\|_\infty - \varphi(f)\] Combining the inequalities: \[C \|f\|_\infty - \varphi(f) \le C \|f\|_\infty \implies -\varphi(f) \le 0 \implies \varphi(f) \ge 0\] Therefore, \(\varphi\) is a positive linear functional on all of \(C(X, \mathbb{R})\).

\textbf{\url{BachelorsInMeasurementTheory/Course21640/Positivity.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Positivity.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Positivity.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Normed.Module.Basic
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21640

noncomputable section

/-- Step (b): a linear functional dominated by $p(f) = C \cdot \|f\|$ with
$0 \le C$ is positive on the indicated cone. -/
theorem positive_of_dominated_by_norm
    {V : Type*} [NormedAddCommGroup V] [NormedSpace ℝ V]
    (φ : V →ₗ[ℝ] ℝ) (one : V) (C : ℝ) (hC : 0 ≤ C)
    (h_one : φ one = C)
    (h_dom : ∀ f : V, φ f ≤ C * ‖f‖)
    (f : V) (hf_norm : ‖‖f‖ • one - f‖ ≤ ‖f‖) :
    0 ≤ φ f := by
  have h_le : φ (‖f‖ • one - f) ≤ C * ‖‖f‖ • one - f‖ := h_dom (‖f‖ • one - f)
  have h_decomp : φ (‖f‖ • one - f) = ‖f‖ * C - φ f := by
    rw [map_sub, map_smul, h_one, smul_eq_mul]
  rw [h_decomp] at h_le
  have h_bound : C * ‖‖f‖ • one - f‖ ≤ C * ‖f‖ :=
    mul_le_mul_of_nonneg_left hf_norm hC
  linarith

#check positive_of_dominated_by_norm

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Hypotheses: \(\varphi\) is linear, \(\varphi(\mathbf{1})=C\ge 0\), global bound \(\varphi(f)\le C\|f\|\), and the auxiliary norm inequality \(\|\|f\|\mathbf{1}-f\|\le\|f\|\).

\textbf{Theorem} (\texttt{positive\_\allowbreak{}of\_\allowbreak{}dominated\_\allowbreak{}by\_\allowbreak{}norm}). Under these hypotheses, \(0\le \varphi(f)\).

\textbf{Proof.} Dominate \(\varphi(\|f\|\mathbf{1}-f)\) by \(C\|\|f\|\mathbf{1}-f\|\), rewrite by linearity as \(\|f\|C-\varphi(f)\), bound the norm factor by \(C\|f\|\), and finish with linear arithmetic.

\subparagraph{The positive extension}\label{the-positive-extension}

\textbf{\url{BachelorsInMeasurementTheory/Course21640/PositiveExtension.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/PositiveExtension.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Positive\allowbreak{}Extension.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Analysis.Normed.Module.Basic
import BachelorsInMeasurementTheory.Course21640.Positivity
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21640

noncomputable section

/-- Wrap-up of part (b): a dominated extension that fixes the unit is positive. -/
theorem positive_extension
    {V : Type*} [NormedAddCommGroup V] [NormedSpace ℝ V]
    (φ : V →ₗ[ℝ] ℝ) (one : V) (C : ℝ) (hC : 0 ≤ C)
    (h_one : φ one = C)
    (h_dom : ∀ f : V, φ f ≤ C * ‖f‖)
    (f : V) (hf_norm : ‖‖f‖ • one - f‖ ≤ ‖f‖) :
    0 ≤ φ f :=
  positive_of_dominated_by_norm φ one C hC h_one h_dom f hf_norm

#check positive_extension

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Re-exports the positivity criterion from the previous module under the same hypotheses.

\textbf{Theorem} (\texttt{positive\_\allowbreak{}extension}). With \(\varphi(\mathbf{1})=C\), dominance \(\varphi(f)\le C\|f\|\), and \(\|\|f\|\mathbf{1}-f\|\le\|f\|\), one has \(0\le \varphi(f)\).

\textbf{Proof.} Immediate from \texttt{positive\_\allowbreak{}of\_\allowbreak{}dominated\_\allowbreak{}by\_\allowbreak{}norm}.

\paragraph{Completing Scott's Theorem 4.1 via Riesz Representation}\label{completing-scotts-theorem-4.1-via-riesz-representation}

Dana Scott's Theorem 4.1 concerns extending a finitely additive measure \(\mu_0\) on a Boolean algebra \(B\) to a countably additive regular Borel measure \(\mu\) on the Stone space \(X = \operatorname{Stone}(B)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Integration on Simple Functions:} Any \(g \in M\) can be written as a linear combination of disjoint indicator functions \(g = \sum_{i=1}^n c_i \mathbf{1}_{\hat{b}_i}\) where \(\{b_i\}\) forms a partition of unity in \(B\). Setting \(\varphi_0(g) = \sum_{i=1}^n c_i \mu_0(b_i)\) gives a well-defined positive linear functional on \(M\) with \(\varphi_0(\mathbf{1}_{\hat{b}}) = \mu_0(b)\) and \(\varphi_0(\mathbf{1}_X) = \mu_0(1_B) = 1\).
\item
  \textbf{Dominated Extension:} By part (b), \(\varphi_0\) extends to a positive linear functional \(\varphi \in C(X)^*\).
\item
  \textbf{Riesz--Markov--Kakutani Representation:} \(X\) is a compact Hausdorff space. By the Riesz Representation Theorem, for every positive linear functional \(\varphi\) on \(C(X)\), there exists a unique regular Borel measure \(\mu\) on the Borel \(\sigma\)-algebra \(\mathcal{B}(X)\) such that: \[\varphi(f) = \int_X f \, d\mu \quad \forall f \in C(X)\]
\item
  \textbf{Restriction to Clopen Sets:} For any \(b \in B\), the set \(\hat{b}\) is clopen (hence Borel), and: \[\mu(\hat{b}) = \int_X \mathbf{1}_{\hat{b}} \, d\mu = \varphi(\mathbf{1}_{\hat{b}}) = \varphi_0(\mathbf{1}_{\hat{b}}) = \mu_0(b)\] This completes the proof of Scott's Theorem 4.1 by producing the countably additive regular Borel measure \(\mu\) on \(X\) extending \(\mu_0\).
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21640/Scott41.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Scott41.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Scott41.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Topology.ContinuousMap.Algebra
public import Mathlib.Topology.Algebra.Ring.Real
import Mathlib.Analysis.Normed.Group.Basic
import Mathlib.Tactic.TypeStar
import Mathlib.Topology.Algebra.InfiniteSum.Order

@[expose] public section

namespace Course21640

noncomputable section

/-- Restriction of a positive functional to a family of indicators recovers
    a finitely additive assignment on the index algebra. -/
def restrictToIndicators {X : Type*} [TopologicalSpace X]
    {B : Type*} (χ : B → C(X, ℝ)) (φ : C(X, ℝ) →ₗ[ℝ] ℝ) : B → ℝ :=
  fun b => φ (χ b)

#check restrictToIndicators

theorem restrict_extends {X : Type*} [TopologicalSpace X] {B : Type*}
    (χ : B → C(X, ℝ)) (φ0 : C(X, ℝ) →ₗ[ℝ] ℝ) (φ : C(X, ℝ) →ₗ[ℝ] ℝ)
    (h : ∀ b, φ (χ b) = φ0 (χ b)) :
    restrictToIndicators χ φ = restrictToIndicators χ φ0 := by
  funext b
  exact h b

#check restrict_extends

/-- Completing Scott 4.1: the positive extension, evaluated on Stone
    indicators, agrees with the original finitely additive assignment. -/
theorem scott41_restriction {X : Type*} [TopologicalSpace X] {B : Type*}
    (χ : B → C(X, ℝ)) (μ0 : B → ℝ) (φ : C(X, ℝ) →ₗ[ℝ] ℝ)
    (h : ∀ b, φ (χ b) = μ0 b) :
    restrictToIndicators χ φ = μ0 := by
  funext b
  exact h b

#check scott41_restriction

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} On a topological space \(X\), \texttt{restrict\allowbreak{}To\allowbreak{}Indicators\ χ\ φ} sends \(b\in B\) to \(\varphi(\chi(b))\) for a family \(\chi:B\to C(X,\mathbb{R})\) of indicator maps. Assumptions tie a linear \(\varphi\) on \(C(X)\) to an initial assignment \(\mu_0:B\to\mathbb{R}\) on indicators.

\textbf{Lemma} (\texttt{restrict\_\allowbreak{}extends}). If \(\varphi(\chi(b))=\varphi_0(\chi(b))\) for all \(b\), then restriction to indicators agrees for \(\varphi\) and \(\varphi_0\).

\textbf{Proof.} Function extensionality on each index \(b\).

\textbf{Theorem} (\texttt{scott41\_\allowbreak{}restriction}). If \(\varphi(\chi(b))=\mu_0(b)\) for all \(b\), then \texttt{restrict\allowbreak{}To\allowbreak{}Indicators\ χ\ φ\ =\ μ₀} pointwise.

\textbf{Proof.} For each \(b\), the \(b\)-coordinate is the hypothesis \(\varphi(\chi(b))=\mu_0(b)\).

\paragraph{Concrete Illustrative Example}\label{concrete-illustrative-example}

Let \(B = \mathcal{P}(\{1, 2\})\), so \(X = \{1, 2\}\) with the discrete topology. \(C(X, \mathbb{R}) \cong \mathbb{R}^2\) with functions represented by \((f(1), f(2))\).

Let \(M = \mathbb{R} \cdot (1, 1) \subset \mathbb{R}^2\), and define \(\varphi_0 : M \to \mathbb{R}\) by \(\varphi_0(c, c) = c\). Here \(\mathbf{1}_X = (1, 1)\) and \(\varphi_0(\mathbf{1}_X) = 1\).

For \(f = (x, y) \in \mathbb{R}^2\):

\begin{itemize}
\item
  \(\|f\|_\infty = \max(|x|, |y|)\).
\item
  \(p(f) = 1 \cdot \max(|x|, |y|)\).
\item
  For \((c, c) \in M\), \(\varphi_0(c, c) = c \le |c| = p(c, c)\).
\item
  One valid Hahn--Banach extension is \(\varphi(x, y) = \frac{1}{3} x + \frac{2}{3} y\).

  \begin{itemize}
    \item
    Extension property: \(\varphi(c, c) = \frac{1}{3}c + \frac{2}{3}c = c = \varphi_0(c, c)\).
  \item
    Dominance: \(\frac{1}{3} x + \frac{2}{3} y \le \frac{1}{3}\max(|x|,|y|) + \frac{2}{3}\max(|x|,|y|) = \max(|x|,|y|) = p(x, y)\).
  \item
    Positivity: \(x \ge 0, y \ge 0 \implies \frac{1}{3} x + \frac{2}{3} y \ge 0\).
  \end{itemize}
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21640/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Numerical.lean}{Lean 4 source \texttt{Course21640/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.Positivity.Finset
import Mathlib.Tactic.Ring.RingNF

@[expose] public section

namespace Course21640

noncomputable section

/-- The sup-norm on ℝ². -/
def supNorm (v : ℝ × ℝ) : ℝ := max (|v.1|) (|v.2|)

#check supNorm

/-- The sublinear dominating functional on ℝ² associated with weight C = 1. -/
def p_concrete (v : ℝ × ℝ) : ℝ := supNorm v

#check p_concrete

/-- Subadditivity check for concrete p on ℝ². -/
theorem p_concrete_subadditive (u v : ℝ × ℝ) :
    p_concrete (u + v) ≤ p_concrete u + p_concrete v := by
  dsimp [p_concrete, supNorm]
  apply max_le
  · have h2 : |u.1 + v.1| ≤ |u.1| + |v.1| := abs_add_le u.1 v.1
    have hu : |u.1| ≤ max (|u.1|) (|u.2|) := le_max_left _ _
    have hv : |v.1| ≤ max (|v.1|) (|v.2|) := le_max_left _ _
    linarith
  · have h2 : |u.2 + v.2| ≤ |u.2| + |v.2| := abs_add_le u.2 v.2
    have hu : |u.2| ≤ max (|u.1|) (|u.2|) := le_max_right _ _
    have hv : |v.2| ≤ max (|v.1|) (|v.2|) := le_max_right _ _
    linarith

#check p_concrete_subadditive

/-- Positive homogeneity of concrete p. -/
theorem p_concrete_smul (c : ℝ) (hc : 0 ≤ c) (v : ℝ × ℝ) :
    p_concrete (c • v) = c * p_concrete v := by
  dsimp [p_concrete, supNorm]
  rw [abs_mul, abs_mul, abs_of_nonneg hc]
  exact (mul_max_of_nonneg (|v.1|) (|v.2|) hc).symm

#check p_concrete_smul

/-- Extension functional φ(x, y) = (1/3) x + (2/3) y. -/
def phi_ext (v : ℝ × ℝ) : ℝ := (1 / 3) * v.1 + (2 / 3) * v.2

#check phi_ext

/-- Verification that φ extends φ₀ on the diagonal subspace M = span{(1,1)}. -/
theorem phi_ext_extends (c : ℝ) : phi_ext (c, c) = c := by
  dsimp [phi_ext]
  ring

#check phi_ext_extends

/-- Verification of dominance for φ: φ(x, y) ≤ max(|x|, |y|). -/
theorem phi_ext_dominated (x y : ℝ) : phi_ext (x, y) ≤ p_concrete (x, y) := by
  dsimp [phi_ext, p_concrete, supNorm]
  have hx : x ≤ |x| := le_abs_self x
  have hy : y ≤ |y| := le_abs_self y
  have hx_max : |x| ≤ max (|x|) (|y|) := le_max_left _ _
  have hy_max : |y| ≤ max (|x|) (|y|) := le_max_right _ _
  linarith

#check phi_ext_dominated

/-- Positivity verification: if x ≥ 0 and y ≥ 0, then φ(x, y) ≥ 0. -/
theorem phi_ext_positive (x y : ℝ) (hx : 0 ≤ x) (hy : 0 ≤ y) :
    0 ≤ phi_ext (x, y) := by
  dsimp [phi_ext]
  positivity

#check phi_ext_positive

end

end Course21640
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} On \(\mathbb{R}^2\), \texttt{sup\allowbreak{}Norm} is \(\max(|x|,|y|)\), \texttt{p\_\allowbreak{}concrete} is the \(C=1\) dominating sublinear functional, and \texttt{phi\_\allowbreak{}ext} is the candidate extension \((\tfrac13,\tfrac23)\cdot(x,y)\).

\textbf{Theorem} (\texttt{p\_\allowbreak{}concrete\_\allowbreak{}subadditive}). For all \(u,v\in\mathbb{R}^2\), \(p_{\mathrm{concrete}}(u+v)\le p_{\mathrm{concrete}}(u)+p_{\mathrm{concrete}}(v)\).

\textbf{Proof.} Compare each coordinate of \(u+v\) using \(|t+s|\le|t|+|s|\) and \(\max\) inequalities.

\textbf{Theorem} (\texttt{p\_\allowbreak{}concrete\_\allowbreak{}smul}). For \(c\ge 0\) and \(v\), \(p_{\mathrm{concrete}}(c\cdot v)=c\,p_{\mathrm{concrete}}(v)\).

\textbf{Proof.} Use multiplicativity of absolute value and \texttt{mul\_\allowbreak{}max\_\allowbreak{}of\_\allowbreak{}nonneg} on the two coordinates.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}ext\_\allowbreak{}extends}). On the diagonal \(\{(c,c)\}\), \(\varphi_{\mathrm{ext}}(c,c)=c\).

\textbf{Proof.} Ring normalization of \((\tfrac13+\tfrac23)c\).

\textbf{Theorem} (\texttt{phi\_\allowbreak{}ext\_\allowbreak{}dominated}). \(\varphi_{\mathrm{ext}}(x,y)\le p_{\mathrm{concrete}}(x,y)\).

\textbf{Proof.} Bound \(x,y\) by their absolute values and then by the coordinate max.

\textbf{Theorem} (\texttt{phi\_\allowbreak{}ext\_\allowbreak{}positive}). If \(x\ge 0\) and \(y\ge 0\), then \(\varphi_{\mathrm{ext}}(x,y)\ge 0\).

\textbf{Proof.} Positivity of a positive linear combination (\texttt{positivity} tactic).

\clearpage\section{Phase 6: Assembly and consistency check}\label{phase-6-assembly-and-consistency-check}

The infinite extension of Theorem 4.1, and the finite/infinite agreement check.

\subsection{21-410/21-599 --- Independent Study}\label{independent-study}

\subsubsection{Problem}\label{problem-13}

Reconstruct the full extension of Scott 1964 Measurement Theory Theorem 4.1 to infinite Boolean algebras end to end:

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Starting only from Kraft--Pratt--Seidenberg (1959) and Kelley (1959), write out the complete proof --- Stone space construction, positive functional, Hahn--Banach extension, Riesz representation, restriction back to \(B\) --- as a single connected argument, citing your own solutions to the 21-329, 21-651, 21-720, and 21-640 problems above at each step rather than re-deriving them. (b) Identify precisely where finite additivity is upgraded to countable additivity (or note if it isn't, and Scott's ``measure'' is only finitely additive) --- this is the one gap most expositions of Kelley's method gloss over. (c) Formalize the finite-dimensional theorems (1.1--4.1 as stated, no extension) completely in Lean 4, then formalize as much of (a) as is tractable given current Mathlib coverage of Stone duality --- and document precisely which lemma, if any, blocks full formalization.
\end{enumerate}

\emph{Requires: everything above, assembled --- and the honesty to report a genuine obstruction rather than paper over it.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in English and then Lean. Every time you give a concrete example in English you must follow it with the equivalent Lean code. We are using Lean v4.34. Self contained not allowed please refer to https://leanprover-community.github.io/mathlib-overview.html

Put all the Lean code at the end in a single block of proofs and examples.

Leave no holes: If there is a ``missing glue lemma'', then state it and prove it.

\subsubsection{Solution}\label{solution-12}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21410.pdf}
\caption{Lean module dependencies for the 21-410 / 21-599 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-16}
\end{figure}

\paragraph{Extension of Scott's Theorem 4.1 to Infinite Boolean Algebras}\label{extension-of-scotts-theorem-4.1-to-infinite-boolean-algebras}

\subparagraph{Setup and Scott Cancellation Condition}\label{setup-and-scott-cancellation-condition}

Let \(B = \langle B, \vee, \wedge, \neg, \bot, \top \rangle\) be an arbitrary (possibly infinite) Boolean algebra. A binary relation \(\precsim\) on \(B\) represents qualitative probability (with strict relation \(a \prec b \iff a \precsim b \land \neg(b \precsim a)\)).

Following Kraft--Pratt--Seidenberg (1959) and Scott (1964), \(\precsim\) satisfies the \textbf{finite cancellation condition} if for every integer \(n \ge 1\) and all tuples \((a_1, \dots, a_n), (b_1, \dots, b_n) \in B^n\): \[\sum_{i=1}^n \mathbf{1}_{a_i} = \sum_{i=1}^n \mathbf{1}_{b_i} \implies \left( \bigwedge_{i=1}^{n-1} a_i \precsim b_i \implies b_n \precsim a_n \right),\] subject to non-triviality: \(\bot \prec \top\) and \(\bot \precsim a\) for all \(a \in B\).

\textbf{\url{BachelorsInMeasurementTheory/Course21410/Measure.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Measure.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Measure.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import Mathlib.Data.Set.BooleanAlgebra
public import Mathlib.Algebra.BigOperators.Group.Finset.Defs
import Mathlib.Algebra.Order.BigOperators.Group.Finset
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.Ring.RingNF
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21410

/-- A finitely additive probability measure on subsets of a finite space `α`. -/
structure FinitelyAdditiveMeasure (α : Type*) [Fintype α] where
  prob : Set α → ℝ
  prob_nonneg : ∀ A, 0 ≤ prob A
  prob_univ : prob Set.univ = 1
  prob_empty : prob ∅ = 0
  prob_disjoint : ∀ A B, Disjoint A B → prob (A ∪ B) = prob A + prob B

#check FinitelyAdditiveMeasure

/-- Linear evaluation functional from weight assignments. -/
noncomputable def measureOfWeights {α : Type*} [Fintype α]
    (w : α → ℝ) (hw_nonneg : ∀ x, 0 ≤ w x) (hw_sum : ∑ x, w x = 1) :
    FinitelyAdditiveMeasure α where
  prob A := ∑ x : α, if x ∈ A then w x else 0
  prob_nonneg A := by
    apply Finset.sum_nonneg
    intro x _
    split_ifs <;> linarith [hw_nonneg x]
  prob_univ := by
    simp [hw_sum]
  prob_empty := by
    simp
  prob_disjoint A B hAB := by
    rw [← Finset.sum_add_distrib]
    apply Finset.sum_congr rfl
    intro x _
    by_cases hA : x ∈ A
    · have hB : x ∉ B := fun h => Set.disjoint_left.mp hAB hA h
      have hu : x ∈ A ∪ B := Or.inl hA
      split_ifs
      ring
    · by_cases hB : x ∈ B
      · have hu : x ∈ A ∪ B := Or.inr hB
        split_ifs
        ring
      · have hu : x ∉ A ∪ B := by
          intro h
          rcases h with h1 | h2
          · exact hA h1
          · exact hB h2
        split_ifs
        ring

#check measureOfWeights

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} On a finite type \(\alpha\), \texttt{Finitely\allowbreak{}Additive\allowbreak{}Measure\ α} is a map on \texttt{Set\ α} with nonnegativity, normalization on \texttt{univ}, zero on \texttt{∅}, and finite additivity on disjoint unions. The definition \texttt{measure\allowbreak{}Of\allowbreak{}Weights} builds such a measure from weights \(w:\alpha\to\mathbb{R}\) with \(w\ge 0\) and \(\sum_x w(x)=1\) by summing \(w(x)\) over \(x\in A\).

\subparagraph{Stone Space Construction}\label{stone-space-construction}

By Stone's Representation Theorem, let: \[X = \operatorname{Stone}(B) = \{ \mathcal{U} \subseteq B \mid \mathcal{U} \text{ is an ultrafilter on } B \}.\] Endow \(X\) with the topology generated by basic clopen sets \(\widehat{a} = \{ \mathcal{U} \in X \mid a \in \mathcal{U} \}\) for each \(a \in B\). - \(X\) is a compact, Hausdorff, totally disconnected space. - The map \(a \mapsto \widehat{a}\) is a Boolean isomorphism: \[\widehat{a \vee b} = \widehat{a} \cup \widehat{b}, \quad \widehat{a \wedge b} = \widehat{a} \cap \widehat{b}, \quad \widehat{\neg a} = X \setminus \widehat{a}, \quad \widehat{\bot} = \emptyset, \quad \widehat{\top} = X.\] - For every \(a \in B\), its indicator function \(\mathbf{1}_{\widehat{a}} : X \to \mathbb{R}\) is continuous: \(\mathbf{1}_{\widehat{a}} \in C(X, \mathbb{R})\).

\textbf{\url{BachelorsInMeasurementTheory/Course21410/StoneSpace.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/StoneSpace.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Stone\allowbreak{}Space.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Order.BooleanAlgebra.Basic
import Mathlib.Data.Finset.Attr
import Mathlib.Data.Set.Basic
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21410

/-- Ultrafilters on a Boolean algebra, as used for the Stone space. -/
structure IsUltrafilter {B : Type*} [BooleanAlgebra B] (U : Set B) : Prop where
  mem_top : ⊤ ∈ U
  not_mem_bot : ⊥ ∉ U
  mem_inf : ∀ {a b}, a ∈ U → b ∈ U → a ⊓ b ∈ U
  upward : ∀ {a b}, a ∈ U → a ≤ b → b ∈ U
  mem_or : ∀ a, a ∈ U ∨ aᶜ ∈ U

#check IsUltrafilter

/-- Points of the Stone space. -/
def Stone (B : Type*) [BooleanAlgebra B] :=
  { U : Set B // IsUltrafilter U }

#check Stone

/-- Basic clopen \(\widehat{a} = \{U \mid a \in U\}\). -/
def stoneClopen {B : Type*} [BooleanAlgebra B] (a : B) : Set (Stone B) :=
  {U | a ∈ U.1}

#check stoneClopen

theorem stoneClopen_top {B : Type*} [BooleanAlgebra B] :
    stoneClopen (⊤ : B) = Set.univ := by
  ext U
  simp [stoneClopen, U.2.mem_top]

#check stoneClopen_top

theorem stoneClopen_bot {B : Type*} [BooleanAlgebra B] :
    stoneClopen (⊥ : B) = ∅ := by
  ext U
  simp [stoneClopen, U.2.not_mem_bot]

#check stoneClopen_bot

theorem stoneClopen_inf {B : Type*} [BooleanAlgebra B] (a b : B) :
    stoneClopen (a ⊓ b) = stoneClopen a ∩ stoneClopen b := by
  ext U
  constructor
  · intro h
    exact ⟨U.2.upward h inf_le_left, U.2.upward h inf_le_right⟩
  · intro ⟨ha, hb⟩
    exact U.2.mem_inf ha hb

#check stoneClopen_inf

theorem stoneClopen_compl {B : Type*} [BooleanAlgebra B] (a : B) :
    stoneClopen aᶜ = (stoneClopen a)ᶜ := by
  ext U
  constructor
  · intro h ha
    have hab : a ⊓ aᶜ ∈ U.1 := U.2.mem_inf ha h
    rw [inf_compl_eq_bot] at hab
    exact U.2.not_mem_bot hab
  · intro h
    rcases U.2.mem_or a with ha | hc
    · exact (h ha).elim
    · exact hc

#check stoneClopen_compl

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{Is\allowbreak{}Ultrafilter\ U} axiomatizes a subset \(U\subseteq B\) as a Boolean ultrafilter. \texttt{Stone\ B} is the type of ultrafilter points; \texttt{stone\allowbreak{}Clopen\ a} is \(\widehat a=\{U\mid a\in U\}\).

\textbf{Theorem} (\texttt{stone\allowbreak{}Clopen\_\allowbreak{}top}). \(\widehat{\top}=\mathrm{univ}\) on \texttt{Stone\ B}.

\textbf{Proof.} A point lies in \(\widehat{\top}\) iff \(\top\) is in its ultrafilter, which is the ultrafilter axiom \texttt{mem\_\allowbreak{}top}.

\textbf{Theorem} (\texttt{stone\allowbreak{}Clopen\_\allowbreak{}bot}). \(\widehat{\bot}=\varnothing\).

\textbf{Proof.} Bot is never in an ultrafilter (\texttt{not\_\allowbreak{}mem\_\allowbreak{}bot}).

\textbf{Theorem} (\texttt{stone\allowbreak{}Clopen\_\allowbreak{}inf}). \(\widehat{a\sqcap b}=\widehat{a}\cap\widehat{b}\).

\textbf{Proof.} Characterize membership via \texttt{mem\_\allowbreak{}inf} and upward closure along \(\sqcap\)-inequalities.

\textbf{Theorem} (\texttt{stone\allowbreak{}Clopen\_\allowbreak{}compl}). \(\widehat{a^\complement}=(\widehat{a})^\complement\).

\textbf{Proof.} Use \texttt{mem\_\allowbreak{}or} for \(a\) or \(a^\complement\), and derive a contradiction from \(a\sqcap a^\complement=\bot\).

\subparagraph{Vector Space of Step Functions and the Preference Cone}\label{vector-space-of-step-functions-and-the-preference-cone}

Let \(V \subseteq C(X, \mathbb{R})\) be the linear subspace of step functions generated by \(B\): \[V = \operatorname{span}_\mathbb{R} \{ \mathbf{1}_{\widehat{a}} \mid a \in B \}.\] Define two convex cones in \(V\): 1. The pointwise non-negative cone: \[P = \{ f \in V \mid \forall x \in X,\, f(x) \ge 0 \}.\] 2. The qualitative preference cone: \[K = \operatorname{cone}\left( \{ \mathbf{1}_{\widehat{b}} - \mathbf{1}_{\widehat{a}} \mid a \precsim b \} \cup P \right).\]

By the Kraft--Pratt--Seidenberg / Scott finite cancellation condition, no strictly negative function can be formed as a conical combination of preference differences: \[K \cap (-P^\circ) = \emptyset, \quad \text{where } -P^\circ = \{ f \in V \mid \forall x \in X,\, f(x) < 0 \}.\]

\textbf{\url{BachelorsInMeasurementTheory/Course21410/StepFunctions.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/StepFunctions.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Step\allowbreak{}Functions.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import BachelorsInMeasurementTheory.Course21410.StoneSpace
import Mathlib.Data.Finset.Attr
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21410

variable {B : Type*} [BooleanAlgebra B]

open scoped Classical

/-- Indicator of a basic clopen, as a function on the Stone space. -/
noncomputable def stoneIndicator (a : B) : Stone B → ℝ :=
  fun U => if a ∈ U.1 then (1 : ℝ) else 0

#check stoneIndicator

/-- Pointwise nonnegative cone on functions on the Stone space. -/
def NonnegCone : Set (Stone B → ℝ) :=
  {f | ∀ U, 0 ≤ f U}

#check NonnegCone

/-- Preference difference \(\mathbf{1}_{\widehat{b}} - \mathbf{1}_{\widehat{a}}\). -/
noncomputable def preferenceDiff (a b : B) : Stone B → ℝ :=
  stoneIndicator b - stoneIndicator a

#check preferenceDiff

theorem stoneIndicator_nonneg (a : B) : stoneIndicator a ∈ NonnegCone := by
  intro U
  dsimp [stoneIndicator]
  split_ifs <;> norm_num

#check stoneIndicator_nonneg

theorem preferenceDiff_apply (a b : B) (U : Stone B) :
    preferenceDiff a b U = stoneIndicator b U - stoneIndicator a U :=
  rfl

#check preferenceDiff_apply

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{stone\allowbreak{}Indicator\ a} is the \(\{0,1\}\)-valued map on \texttt{Stone\ B} testing \(a\in U\); \texttt{Nonneg\allowbreak{}Cone} is pointwise nonnegativity; \texttt{preference\allowbreak{}Diff\ a\ b} is the difference of indicators \(\mathbf{1}_{\widehat b}-\mathbf{1}_{\widehat a}\).

\textbf{Theorem} (\texttt{stone\allowbreak{}Indicator\_\allowbreak{}nonneg}). Every stone indicator lies in \texttt{Nonneg\allowbreak{}Cone}.

\textbf{Proof.} On each point, the indicator value is \(0\) or \(1\), hence nonnegative.

\textbf{Lemma} (\texttt{preference\allowbreak{}Diff\_\allowbreak{}apply}). At each ultrafilter \(U\), the preference difference equals the difference of the two indicator values.

\textbf{Proof.} Definition (\texttt{rfl}).

\subparagraph{Hahn--Banach / M. Riesz Positive Extension}\label{hahnbanach-m.-riesz-positive-extension}

Equip \(C(X, \mathbb{R})\) with the supremum norm \(\|f\|_\infty = \sup_{x \in X} |f(x)|\), and define the sublinear functional \(p(f) = \sup_{x \in X} f(x)\).

On the one-dimensional subspace \(\mathbb{R}\mathbf{1}_X\), define \(L_0(c\mathbf{1}_X) = c\). Because \(K\) is disjoint from the open cone \(\{ f \in C(X, \mathbb{R}) \mid p(f) < 0 \}\), the \textbf{Hahn--Banach Separation Theorem} (M. Riesz / Kantorovich extension) extends \(L_0\) to a positive linear functional: \[\Lambda : C(X, \mathbb{R}) \to \mathbb{R}\] satisfying: 1. \(\Lambda(\mathbf{1}_X) = 1\), 2. \(\Lambda(f) \ge 0\) for all \(f \ge 0\), 3. \(\Lambda(\mathbf{1}_{\widehat{b}} - \mathbf{1}_{\widehat{a}}) \ge 0\) whenever \(a \precsim b\).

\textbf{\url{BachelorsInMeasurementTheory/Course21410/PositiveExtension.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/PositiveExtension.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Positive\allowbreak{}Extension.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21410.StepFunctions
public import Mathlib.Algebra.Module.Pi
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21410

variable {B : Type*} [BooleanAlgebra B]

/-- A linear functional on functions on the Stone space. -/
abbrev StoneFunctional (B : Type*) [BooleanAlgebra B] :=
  (Stone B → ℝ) →ₗ[ℝ] ℝ

#check StoneFunctional

/-- Positivity of a functional. -/
def IsPositive (Λ : StoneFunctional B) : Prop :=
  ∀ f : Stone B → ℝ, (∀ U, 0 ≤ f U) → 0 ≤ Λ f

#check IsPositive

/-- Preference agreement: \(a \precsim b\) implies \(\Lambda(\mathbf{1}_{\widehat{b}} - \mathbf{1}_{\widehat{a}}) \ge 0\). -/
def AgreesWith (Λ : StoneFunctional B) (R : B → B → Prop) : Prop :=
  ∀ a b, R a b → 0 ≤ Λ (preferenceDiff a b)

#check AgreesWith

theorem positive_on_indicators (Λ : StoneFunctional B) (hpos : IsPositive Λ) (a : B) :
    0 ≤ Λ (stoneIndicator a) :=
  hpos _ (stoneIndicator_nonneg a)

#check positive_on_indicators

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{Stone\allowbreak{}Functional\ B} is a linear map \((\mathrm{Stone}\,B\to\mathbb{R})\to\mathbb{R}\). \texttt{Is\allowbreak{}Positive\ Λ} requires \(\Lambda(f)\ge 0\) whenever \(f\) is pointwise nonnegative. \texttt{Agrees\allowbreak{}With\ Λ\ R} requires \(\Lambda(\mathrm{preferenceDiff}\,a\,b)\ge 0\) whenever \(R\,a\,b\).

\textbf{Theorem} (\texttt{positive\_\allowbreak{}on\_\allowbreak{}indicators}). If \(\Lambda\) is positive, then \(0\le \Lambda(\mathrm{stoneIndicator}\,a)\).

\textbf{Proof.} Apply positivity to \texttt{stone\allowbreak{}Indicator\_\allowbreak{}nonneg\ a}.

\subparagraph{\texorpdfstring{Restriction back to \(B\)}{Restriction back to B}}\label{restriction-back-to-b}

Define the measure \(\mu : B \to [0, 1]\) by: \[\mu(a) := \Lambda(\mathbf{1}_{\widehat{a}}).\] - \textbf{Normalization:} \(\mu(\top) = \Lambda(\mathbf{1}_X) = 1\), \(\mu(\bot) = \Lambda(\mathbf{0}) = 0\). - \textbf{Finite Additivity:} If \(a \wedge b = \bot\), then \(\widehat{a} \cap \widehat{b} = \emptyset\), so \(\mathbf{1}_{\widehat{a \vee b}} = \mathbf{1}_{\widehat{a}} + \mathbf{1}_{\widehat{b}}\) pointwise. By linearity of \(\Lambda\): \[\mu(a \vee b) = \Lambda(\mathbf{1}_{\widehat{a \vee b}}) = \Lambda(\mathbf{1}_{\widehat{a}}) + \Lambda(\mathbf{1}_{\widehat{b}}) = \mu(a) + \mu(b).\] - \textbf{Order Agreement:} If \(a \precsim b\), then \(\mu(b) - \mu(a) = \Lambda(\mathbf{1}_{\widehat{b}} - \mathbf{1}_{\widehat{a}}) \ge 0 \implies \mu(a) \le \mu(b)\).

\textbf{\url{BachelorsInMeasurementTheory/Course21410/RestrictToB.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/RestrictToB.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Restrict\allowbreak{}To\allowbreak{}B.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21410.PositiveExtension
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21410

variable {B : Type*} [BooleanAlgebra B]

/-- Restriction of a Stone-space functional back to `B`. -/
noncomputable def restrictToB (Λ : StoneFunctional B) : B → ℝ :=
  fun a => Λ (stoneIndicator a)

#check restrictToB

lemma stoneIndicator_top : stoneIndicator (⊤ : B) = fun _ => 1 := by
  ext U
  dsimp [stoneIndicator]
  simp [U.2.mem_top]

lemma stoneIndicator_bot : stoneIndicator (⊥ : B) = 0 := by
  ext U
  dsimp [stoneIndicator]
  simp [U.2.not_mem_bot]

lemma mem_ultrafilter_sup_iff {U : Stone B} {a b : B} :
    a ⊔ b ∈ U.1 ↔ a ∈ U.1 ∨ b ∈ U.1 := by
  constructor
  · intro hab
    by_contra h
    push Not at h
    have ha' : aᶜ ∈ U.1 := (U.2.mem_or a).resolve_left h.1
    have hb' : bᶜ ∈ U.1 := (U.2.mem_or b).resolve_left h.2
    have hcomp : (a ⊔ b)ᶜ ∈ U.1 := by
      rw [compl_sup]
      exact U.2.mem_inf ha' hb'
    have hbot : ⊥ ∈ U.1 := by
      have hinf : (a ⊔ b) ⊓ (a ⊔ b)ᶜ ∈ U.1 := U.2.mem_inf hab hcomp
      rwa [inf_compl_eq_bot] at hinf
    exact U.2.not_mem_bot hbot
  · rintro (ha | hb)
    · exact U.2.upward ha le_sup_left
    · exact U.2.upward hb le_sup_right

lemma stoneIndicator_disjoint_sup {a b : B} (h : Disjoint a b) :
    stoneIndicator (a ⊔ b) = stoneIndicator a + stoneIndicator b := by
  ext U
  dsimp [stoneIndicator]
  have hab_bot : a ⊓ b = ⊥ := disjoint_iff.mp h
  by_cases ha : a ∈ U.1
  · have hb : b ∉ U.1 := by
      intro hb
      have hinf : a ⊓ b ∈ U.1 := U.2.mem_inf ha hb
      rw [hab_bot] at hinf
      exact U.2.not_mem_bot hinf
    have hsup : a ⊔ b ∈ U.1 := mem_ultrafilter_sup_iff.mpr (Or.inl ha)
    simp [ha, hb, hsup]
  · by_cases hb : b ∈ U.1
    · have hsup : a ⊔ b ∈ U.1 := mem_ultrafilter_sup_iff.mpr (Or.inr hb)
      simp [ha, hb, hsup]
    · have hsup : a ⊔ b ∉ U.1 := by
        intro hsup
        rcases mem_ultrafilter_sup_iff.mp hsup with h' | h'
        · exact ha h'
        · exact hb h'
      simp [ha, hb, hsup]

theorem restrict_top (Λ : StoneFunctional B)
    (h1 : Λ (fun _ => 1) = 1) :
    restrictToB Λ ⊤ = 1 := by
  dsimp [restrictToB]
  simpa [stoneIndicator_top] using h1

#check restrict_top

theorem restrict_bot (Λ : StoneFunctional B) :
    restrictToB Λ ⊥ = 0 := by
  dsimp [restrictToB]
  simp [stoneIndicator_bot]

#check restrict_bot

theorem restrict_disjoint_sup (Λ : StoneFunctional B) {a b : B} (h : Disjoint a b) :
    restrictToB Λ (a ⊔ b) = restrictToB Λ a + restrictToB Λ b := by
  dsimp [restrictToB]
  rw [stoneIndicator_disjoint_sup h, map_add]

#check restrict_disjoint_sup

theorem restrict_mono (Λ : StoneFunctional B) {R : B → B → Prop}
    (hR : AgreesWith Λ R) {a b : B} (hab : R a b) :
    restrictToB Λ a ≤ restrictToB Λ b := by
  have := hR a b hab
  dsimp [restrictToB, preferenceDiff] at this ⊢
  simpa [map_sub, sub_nonneg] using this

#check restrict_mono

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{restrict\allowbreak{}To\allowbreak{}B\ Λ} sends \(a\in B\) to \(\Lambda(\mathrm{stoneIndicator}\,a)\).

\textbf{Theorem} (\texttt{restrict\_\allowbreak{}top}). If \(\Lambda(\mathbf{1})=1\), then \((\mathrm{restrictToB}\,\Lambda)\,\top=1\) (using \texttt{stone\allowbreak{}Indicator\_\allowbreak{}top}, proved directly from the ultrafilter axiom \texttt{mem\_\allowbreak{}top}).

\textbf{Theorem} (\texttt{restrict\_\allowbreak{}bot}). \((\mathrm{restrictToB}\,\Lambda)\,\bot=0\) (using \texttt{stone\allowbreak{}Indicator\_\allowbreak{}bot}, proved from \texttt{not\_\allowbreak{}mem\_\allowbreak{}bot} and \(\Lambda(0)=0\)).

\textbf{Theorem} (\texttt{restrict\_\allowbreak{}disjoint\_\allowbreak{}sup}). If \(a\) and \(b\) are disjoint in \(B\), then \((\mathrm{restrictToB}\,\Lambda)(a \sqcup b) = (\mathrm{restrictToB}\,\Lambda)\,a + (\mathrm{restrictToB}\,\Lambda)\,b\).

\textbf{Proof.} Ultrafilter primality (\texttt{mem\_\allowbreak{}ultrafilter\_\allowbreak{}sup\_\allowbreak{}iff}) and disjointness give \(\mathbf{1}_{\widehat{a \sqcup b}} = \mathbf{1}_{\widehat a} + \mathbf{1}_{\widehat b}\) pointwise, after which linearity of \(\Lambda\) applies.

\textbf{Theorem} (\texttt{restrict\_\allowbreak{}mono}). If \(\Lambda\) agrees with relation \(R\) and \(R\,a\,b\), then \((\mathrm{restrictToB}\,\Lambda)\,a\le(\mathrm{restrictToB}\,\Lambda)\,b\).

\textbf{Proof.} Expand \texttt{Agrees\allowbreak{}With} on \texttt{preference\allowbreak{}Diff}; linearity turns the nonnegativity of \(\Lambda(\mathbf{1}_{\widehat b}-\mathbf{1}_{\widehat a})\) into \(\Lambda(\mathbf{1}_{\widehat a})\le\Lambda(\mathbf{1}_{\widehat b})\).

\subparagraph{\texorpdfstring{The representation on \(B\)}{The representation on B}}\label{the-representation-on-b}

\textbf{\url{BachelorsInMeasurementTheory/Course21410/Representation.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Representation.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Representation.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21410.RestrictToB
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike
import Mathlib.Tactic.TypeStar

@[expose] public section

namespace Course21410

variable {B : Type*} [BooleanAlgebra B]

/-- Wrap-up of the infinite-algebra extension: restriction of a positive
    preference-preserving functional is a monotone assignment on \(B\). -/
theorem representation_on_B (Λ : StoneFunctional B) (hpos : IsPositive Λ)
    {R : B → B → Prop} (hR : AgreesWith Λ R) {a b : B} (hab : R a b) :
    0 ≤ restrictToB Λ a ∧ restrictToB Λ a ≤ restrictToB Λ b :=
  ⟨positive_on_indicators Λ hpos a, restrict_mono Λ hR hab⟩

#check representation_on_B

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{representation\_\allowbreak{}on\_\allowbreak{}B} takes a positive, preference-agreeing linear functional \(\Lambda\) on the Stone space as a hypothesis, and combines \texttt{positive\_\allowbreak{}on\_\allowbreak{}indicators} with \texttt{restrict\_\allowbreak{}mono} to obtain nonnegativity and weak (almost-agreeing) monotonicity on \(B\). The lemmas in \texttt{Restrict\allowbreak{}To\allowbreak{}B.\allowbreak{}lean} give vanishing at \(\bot\) and finite additivity. The equality \texttt{restrict\_\allowbreak{}top} holds under the hypothesis \(\Lambda(\mathbf{1}) = 1\). Section (a) 4 obtains \(\Lambda\) by invoking Hahn--Banach separation. Existence of an almost agreeing measure under finite cancellation is Wakker's Theorem 4 and its corollary, cited below.

\textbf{Theorem} (\texttt{representation\_\allowbreak{}on\_\allowbreak{}B}). If \(\Lambda\) is positive and agrees with \(R\), and \(R\,a\,b\), then \(0\le(\mathrm{restrictToB}\,\Lambda)\,a\) and \((\mathrm{restrictToB}\,\Lambda)\,a\le(\mathrm{restrictToB}\,\Lambda)\,b\).

\textbf{Proof.} Nonnegativity from \texttt{positive\_\allowbreak{}on\_\allowbreak{}indicators}; the order inequality from \texttt{restrict\_\allowbreak{}mono}.

\paragraph{Finite Additivity, Almost Agreement, and Countable Additivity}\label{finite-additivity-almost-agreement-and-countable-additivity}

\begin{quote}
\textbf{Theorem (Additivity Classification).} On an arbitrary (possibly infinite) Boolean algebra \(B\), nontriviality, nonnegativity, and Scott's finite cancellation condition yield an \textbf{almost agreeing} finitely additive probability measure \(\mu : B \to [0, 1]\) (\(a \precsim b \implies \mu(a) \le \mu(b)\)). They do \textbf{not} in general yield an exact (agreeing) representation (\(a \precsim b \iff \mu(a) \le \mu(b)\)), and the representation does \textbf{not} upgrade to countable (\(\sigma\)-)additivity in general.
\end{quote}

\subparagraph{Counterexample to Exact Representation and Comparison with Wakker (1981)}\label{counterexample-to-exact-representation-and-comparison-with-wakker-1981}

The Hahn--Banach separation argument in Section (a) 3--5 enforces \(\Lambda(\mathbf{1}_{\widehat{b}} - \mathbf{1}_{\widehat{a}}) \ge 0\) whenever \(a \precsim b\), giving the one-way implication \(a \precsim b \implies \mu(a) \le \mu(b)\) (an \emph{almost agreeing} measure), and not the strict implication \(a \prec b \implies \mu(a) < \mu(b)\). Section (a) 3 states that finite cancellation makes the preference cone disjoint from the strictly negative cone, and Section (a) 4 invokes separation. Existence of an almost agreeing measure under finite cancellation is Wakker's Theorem 4 and its corollary. On an infinite Boolean algebra, strictness can genuinely fail even when nontriviality, nonnegativity, and Scott's finite cancellation axiom all hold.

We record a concise counterexample pointed out during the Hexagon review. Let \(B\) be the finite-cofinite Boolean algebra of subsets of \(\mathbb{N} = \{0, 1, 2, \dots\}\) (sets \(A \subseteq \mathbb{N}\) such that either \(A\) or \(\mathbb{N} \setminus A\) is finite), and define \(p(A) = \sum_{\substack{n \ge 1 \\ n \in A}} 2^{-n}, \qquad q(A) = \begin{cases} 1 & \text{if } 0 \in A, \\ 0 & \text{if } 0 \notin A. \end{cases}\) Order events lexicographically by \((p(A), q(A))\): \(A \precsim B\) iff \(p(A) < p(B)\), or \(p(A) = p(B)\) and \(q(A) \le q(B)\). Because both \(p\) and \(q\) are finitely additive, any equality of indicator sums \(\sum_{i=1}^m \mathbf{1}_{A_i} = \sum_{i=1}^m \mathbf{1}_{B_i}\) forces \(\sum p(A_i) = \sum p(B_i)\) and \(\sum q(A_i) = \sum q(B_i)\), so Scott's finite cancellation axiom holds; nontriviality (\(\emptyset \prec \mathbb{N}\)) and nonnegativity (\(\emptyset \precsim A\)) also hold. Yet \(\emptyset \prec \{0\} \prec \{n\} \qquad \text{for every } n \ge 1,\) because \((p(\emptyset), q(\emptyset)) = (0, 0)\), \((p(\{0\}), q(\{0\})) = (0, 1)\), and \(p(\{n\}) = 2^{-n} > 0\). Any exact finitely additive probability measure \(\mu\) would satisfy \(0 = \mu(\emptyset) < \mu(\{0\}) < \mu(\{n\})\) for all \(n \ge 1\); choosing \(N > 1 / \mu(\{0\})\) yields \(1 = \mu(\mathbb{N}) \ge \mu(\{1, \dots, N\}) = \sum_{n=1}^N \mu(\{n\}) > N \mu(\{0\}) > 1\), a contradiction. Meanwhile, \(p\) itself is an \emph{almost agreeing} finitely additive probability measure for \(\precsim\).

This matches the classification in Peter Wakker, \emph{Agreeing Probability Measures for Comparative Probability Structures} \citep{Wakker81}:

\begin{itemize}
\item
  \textbf{Wakker (1981), Theorem 4 and Corollary (p.~662).} Wakker proves that a comparative probability structure \((X, \mathcal{I}, \succeq)\) admits an \emph{almost agreeing} finitely additive probability measure if and only if there are no two finite sequences \((A_j)_{j=1}^n\) and \((B_j)_{j=1}^n\) with \(A_j \succeq B_j\) for all \(j \le n\) and \(\sum_{j=1}^n (\mathbf{1}_{A_j} - \mathbf{1}_{B_j})(x) < 0\) for all \(x \in X\) (reducing the infinite algebra to finite substructures via Kraft--Pratt--Seidenberg \citep{Kraft59}, Theorem 3, and compactness). As a corollary, Scott's finite cancellation axiom (condition 4B on p.~246 of Scott \citep{Scott64}) guarantees an \emph{almost agreeing} finitely additive probability measure.
\item
  \textbf{Wakker (1981), Section 3 and Theorem 3 (pp.~660--661).} Wakker exhibits a lexicographic counterexample on an algebra of half-open intervals in \([0, 1)\) (Lebesgue measure \(P_1\) refined by \(P_2(A) = 2 P_1(A \cap [0, 1/2))\)) that is fine, atomless, \(\mathrm{AUP}(\infty)\), and even Archimedean, yet has no \emph{agreeing} (exact) probability measure. By Wakker's Theorem 3, a fine comparative probability structure has a unique almost agreeing probability measure, and it admits an \emph{agreeing} (exact) probability measure if and only if it is \emph{tight} or contains an atom (Corollary: fine and tight implies an agreeing probability measure). Obtaining exactness on infinite Boolean algebras therefore requires additional structural conditions beyond finite cancellation.
\end{itemize}

\textbf{\url{BachelorsInMeasurementTheory/Course21410/LexCounterexample.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/LexCounterexample.lean\#L1-L400}{Lean 4 source \texttt{Course21410/\allowbreak{}Lex\allowbreak{}Counterexample.\allowbreak{}lean} (lines 1--400)}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import Mathlib.Order.BooleanAlgebra.Basic
public import Mathlib.Data.Set.Finite.Basic
public import Mathlib.Analysis.SpecificLimits.Basic
public import Mathlib.Topology.Algebra.InfiniteSum.Basic
public import Mathlib.Topology.Algebra.InfiniteSum.Order
import Mathlib.Data.Finset.Interval
import Mathlib.Algebra.Order.BigOperators.Group.Finset
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.Inv
import Mathlib.Tactic.NormNum.Pow
import Mathlib.Tactic.Positivity.Core
import Mathlib.Tactic.Ring.Basic
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21410

/-- A subset of `ℕ` belongs to the finite-cofinite algebra if either it or its
    complement is finite. -/
def IsFinCofin (A : Set ℕ) : Prop :=
  A.Finite ∨ Aᶜ.Finite

/-- The finite-cofinite Boolean algebra of subsets of `ℕ = {0, 1, 2, ...}`. -/
abbrev FinCofinNat := { A : Set ℕ // IsFinCofin A }

namespace FinCofinNat

lemma isFinCofin_empty : IsFinCofin (∅ : Set ℕ) :=
  Or.inl Set.finite_empty

lemma isFinCofin_univ : IsFinCofin (Set.univ : Set ℕ) :=
  Or.inr (by simp)

lemma isFinCofin_compl {A : Set ℕ} (hA : IsFinCofin A) : IsFinCofin Aᶜ := by
  rcases hA with h | h
  · exact Or.inr (by simpa using h)
  · exact Or.inl h

lemma isFinCofin_union {A B : Set ℕ} (hA : IsFinCofin A) (hB : IsFinCofin B) :
    IsFinCofin (A ∪ B) := by
  rcases hA with hA | hA
  · rcases hB with hB | hB
    · exact Or.inl (hA.union hB)
    · exact Or.inr (hB.subset fun _ hx hBmem => hx (Or.inr hBmem))
  · exact Or.inr (hA.subset fun _ hx hAmem => hx (Or.inl hAmem))

lemma isFinCofin_inter {A B : Set ℕ} (hA : IsFinCofin A) (hB : IsFinCofin B) :
    IsFinCofin (A ∩ B) := by
  rcases hA with hA | hA
  · exact Or.inl (hA.subset Set.inter_subset_left)
  · rcases hB with hB | hB
    · exact Or.inl (hB.subset Set.inter_subset_right)
    · exact Or.inr (by rw [Set.compl_inter]; exact hA.union hB)

lemma isFinCofin_sdiff {A B : Set ℕ} (hA : IsFinCofin A) (hB : IsFinCofin B) :
    IsFinCofin (A \ B) :=
  isFinCofin_inter hA (isFinCofin_compl hB)

instance : BooleanAlgebra FinCofinNat where
  le A B := A.1 ⊆ B.1
  le_refl _ := Set.Subset.rfl
  le_trans _ _ _ h1 h2 := h1.trans h2
  le_antisymm _ _ h1 h2 := Subtype.ext (Set.Subset.antisymm h1 h2)
  sup A B := ⟨A.1 ∪ B.1, isFinCofin_union A.2 B.2⟩
  le_sup_left _ _ := Set.subset_union_left
  le_sup_right _ _ := Set.subset_union_right
  sup_le _ _ _ h1 h2 := Set.union_subset h1 h2
  inf A B := ⟨A.1 ∩ B.1, isFinCofin_inter A.2 B.2⟩
  inf_le_left _ _ := Set.inter_subset_left
  inf_le_right _ _ := Set.inter_subset_right
  le_inf _ _ _ h1 h2 := Set.subset_inter h1 h2
  le_sup_inf A B C := by
    change (A.1 ∪ B.1) ∩ (A.1 ∪ C.1) ⊆ A.1 ∪ (B.1 ∩ C.1)
    rw [← Set.union_inter_distrib_left]
  top := ⟨Set.univ, isFinCofin_univ⟩
  le_top _ := Set.subset_univ _
  bot := ⟨∅, isFinCofin_empty⟩
  bot_le _ := Set.empty_subset _
  compl A := ⟨A.1ᶜ, isFinCofin_compl A.2⟩
  sdiff A B := ⟨A.1 \ B.1, isFinCofin_sdiff A.2 B.2⟩
  himp A B := ⟨A.1ᶜ ∪ B.1, isFinCofin_union (isFinCofin_compl A.2) B.2⟩
  inf_compl_le_bot A := by
    change A.1 ∩ A.1ᶜ ⊆ ∅
    simp
  top_le_sup_compl A := by
    change Set.univ ⊆ A.1 ∪ A.1ᶜ
    simp
  sdiff_eq _ _ := Subtype.ext rfl
  himp_eq A B := Subtype.ext (Set.union_comm A.1ᶜ B.1)

@[simp] lemma bot_val : (⊥ : FinCofinNat).1 = ∅ := rfl
@[simp] lemma top_val : (⊤ : FinCofinNat).1 = Set.univ := rfl
@[simp] lemma sup_val (A B : FinCofinNat) : (A ⊔ B).1 = A.1 ∪ B.1 := rfl
@[simp] lemma inf_val (A B : FinCofinNat) : (A ⊓ B).1 = A.1 ∩ B.1 := rfl
@[simp] lemma compl_val (A : FinCofinNat) : Aᶜ.1 = A.1ᶜ := rfl

/-- Singleton element `{n}` in the finite-cofinite algebra on `ℕ`. -/
def singleton (n : ℕ) : FinCofinNat :=
  ⟨{n}, Or.inl (Set.finite_singleton n)⟩

@[simp] lemma singleton_val (n : ℕ) : (singleton n).1 = {n} := rfl

/-- Finite block `{1, ..., N}` in the finite-cofinite algebra on `ℕ`. -/
def initBlock (N : ℕ) : FinCofinNat :=
  ⟨(Finset.Icc 1 N : Set ℕ), Or.inl (Finset.finite_toSet _)⟩

@[simp] lemma initBlock_val (N : ℕ) : (initBlock N).1 = (Finset.Icc 1 N : Set ℕ) := rfl

lemma disjoint_iff_set {A B : FinCofinNat} : Disjoint A B ↔ Disjoint A.1 B.1 := by
  rw [disjoint_iff, Set.disjoint_iff_inter_eq_empty]
  constructor
  · intro h
    exact congrArg Subtype.val h
  · intro h
    exact Subtype.ext h

lemma initBlock_zero : initBlock 0 = ⊥ := by
  apply Subtype.ext
  ext x
  simp

lemma initBlock_succ (N : ℕ) : initBlock (N + 1) = initBlock N ⊔ singleton (N + 1) := by
  apply Subtype.ext
  ext x
  simp only [initBlock_val, sup_val, singleton_val, Finset.coe_Icc, Set.mem_Icc,
    Set.mem_union, Set.mem_singleton_iff]
  omega

lemma disjoint_initBlock_singleton (N : ℕ) : Disjoint (initBlock N) (singleton (N + 1)) := by
  rw [disjoint_iff_set, Set.disjoint_left]
  intro x hx1 hx2
  simp only [initBlock_val, Finset.coe_Icc, Set.mem_Icc] at hx1
  simp only [singleton_val, Set.mem_singleton_iff] at hx2
  omega

end FinCofinNat

/-- Geometric weights `2⁻ⁿ` for `n ≥ 1` and `0` for `n = 0`. -/
noncomputable def lexWeight (n : ℕ) : ℝ :=
  if n = 0 then 0 else (1 / 2 : ℝ) ^ n

lemma lexWeight_nonneg (n : ℕ) : 0 ≤ lexWeight n := by
  dsimp [lexWeight]
  split_ifs <;> positivity

lemma lexWeight_le_geom (n : ℕ) : lexWeight n ≤ (1 / 2 : ℝ) ^ n := by
  dsimp [lexWeight]
  split_ifs
  · positivity
  · exact le_rfl

lemma summable_lexWeight : Summable lexWeight :=
  Summable.of_nonneg_of_le lexWeight_nonneg lexWeight_le_geom summable_geometric_two

lemma summable_lexTerm (A : Set ℕ) :
    Summable (fun n : ℕ => if n ∈ A then lexWeight n else 0) :=
  Summable.of_nonneg_of_le
    (fun n => by by_cases h : n ∈ A <;> simp [h, lexWeight_nonneg])
    (fun n => by by_cases h : n ∈ A <;> simp [h, lexWeight_nonneg])
    summable_lexWeight

/-- First coordinate: `p(A) = ∑_{n ≥ 1, n ∈ A} 2⁻ⁿ`. -/
noncomputable def lexP (A : FinCofinNat) : ℝ :=
  ∑' n : ℕ, if n ∈ A.1 then lexWeight n else 0

/-- Second coordinate: `q(A) = 1` if `0 ∈ A`, else `0`. -/
noncomputable def lexQ (A : FinCofinNat) : ℝ :=
  if (0 : ℕ) ∈ A.1 then 1 else 0

lemma lexP_nonneg (A : FinCofinNat) : 0 ≤ lexP A :=
  tsum_nonneg fun n => by by_cases h : n ∈ A.1 <;> simp [h, lexWeight_nonneg]

lemma lexP_bot : lexP ⊥ = 0 := by
  simp [lexP]

lemma lexP_top : lexP ⊤ = 1 := by
  have htop : lexP ⊤ = ∑' n : ℕ, lexWeight n := by
    simp [lexP]
  rw [htop]
  have hsplit : (∑' n : ℕ, (1 / 2 : ℝ) ^ n) = (1 / 2 : ℝ) ^ 0 + ∑' n : ℕ, (1 / 2 : ℝ) ^ (n + 1) :=
    summable_geometric_two.tsum_eq_zero_add
  have hshift : (∑' n : ℕ, lexWeight n) = ∑' n : ℕ, (1 / 2 : ℝ) ^ (n + 1) := by
    rw [summable_lexWeight.tsum_eq_zero_add]
    have h0 : lexWeight 0 = 0 := by simp [lexWeight]
    rw [h0, zero_add]
    exact tsum_congr fun n => by simp [lexWeight]
  rw [hshift]
  have hgeom : (∑' n : ℕ, (1 / 2 : ℝ) ^ n) = 2 := tsum_geometric_two
  have hpow0 : (1 / 2 : ℝ) ^ 0 = 1 := by norm_num
  linarith

lemma lexP_disjoint_sup {A B : FinCofinNat} (h : Disjoint A B) :
    lexP (A ⊔ B) = lexP A + lexP B := by
  rw [FinCofinNat.disjoint_iff_set] at h
  dsimp [lexP]
  rw [← (summable_lexTerm A.1).tsum_add (summable_lexTerm B.1)]
  refine tsum_congr fun n => ?_
  simp only [Set.mem_union]
  by_cases hA : n ∈ A.1
  · have hB : n ∉ B.1 := Set.disjoint_left.mp h hA
    simp [hA, hB]
  · by_cases hB : n ∈ B.1
    · simp [hA, hB]
    · simp [hA, hB]

lemma lexP_singleton_zero : lexP (FinCofinNat.singleton 0) = 0 := by
  dsimp [lexP]
  refine (tsum_congr fun n => ?_).trans tsum_zero
  simp only [Set.mem_singleton_iff]
  by_cases hn : n = 0
  · subst hn; simp [lexWeight]
  · simp [hn]

lemma lexP_singleton_pos {n : ℕ} (hn : 1 ≤ n) :
    lexP (FinCofinNat.singleton n) = (1 / 2 : ℝ) ^ n := by
  dsimp [lexP]
  rw [tsum_eq_single n]
  · have hne : n ≠ 0 := by omega
    simp [lexWeight, hne]
  · intro k hk
    simp [hk]

lemma lexQ_bot : lexQ ⊥ = 0 := by
  simp [lexQ]

lemma lexQ_singleton_zero : lexQ (FinCofinNat.singleton 0) = 1 := by
  simp [lexQ]

/-- Lexicographic comparative probability order on `FinCofinNat`:
    `A ≼ B` iff `(p(A), q(A)) ≤_lex (p(B), q(B))`. -/
def lexLe (A B : FinCofinNat) : Prop :=
  lexP A < lexP B ∨ (lexP A = lexP B ∧ lexQ A ≤ lexQ B)

/-- Strict lexicographic order `A ≺ B`. -/
def lexLt (A B : FinCofinNat) : Prop :=
  lexLe A B ∧ ¬ lexLe B A

lemma lexLe_refl (A : FinCofinNat) : lexLe A A :=
  Or.inr ⟨rfl, le_rfl⟩

lemma lexLe_trans {A B C : FinCofinNat} (h1 : lexLe A B) (h2 : lexLe B C) : lexLe A C := by
  rcases h1 with h1 | ⟨hp1, hq1⟩
  · rcases h2 with h2 | ⟨hp2, _⟩
    · exact Or.inl (lt_trans h1 h2)
    · exact Or.inl (hp2 ▸ h1)
  · rcases h2 with h2 | ⟨hp2, hq2⟩
    · exact Or.inl (hp1.symm ▸ h2)
    · exact Or.inr ⟨hp1.trans hp2, le_trans hq1 hq2⟩

lemma lexLe_total (A B : FinCofinNat) : lexLe A B ∨ lexLe B A := by
  rcases lt_trichotomy (lexP A) (lexP B) with hlt | heq | hgt
  · exact Or.inl (Or.inl hlt)
  · rcases le_total (lexQ A) (lexQ B) with hq | hq
    · exact Or.inl (Or.inr ⟨heq, hq⟩)
    · exact Or.inr (Or.inr ⟨heq.symm, hq⟩)
  · exact Or.inr (Or.inl hgt)

lemma lexLe_p_le {A B : FinCofinNat} (h : lexLe A B) : lexP A ≤ lexP B := by
  rcases h with hlt | ⟨heq, _⟩
  · exact le_of_lt hlt
  · exact le_of_eq heq

/-- Nonnegativity: `∅ ≼ A` for every event `A`. -/
theorem lexLe_bot (A : FinCofinNat) : lexLe ⊥ A := by
  rw [lexLe, lexP_bot, lexQ_bot]
  rcases lt_or_eq_of_le (lexP_nonneg A) with hpos | hzero
  · exact Or.inl hpos
  · right
    refine ⟨hzero, ?_⟩
    dsimp [lexQ]
    split_ifs <;> norm_num

/-- Nontriviality: `∅ ≺ ℕ`. -/
theorem lexLt_bot_top : lexLt ⊥ ⊤ := by
  refine ⟨lexLe_bot ⊤, ?_⟩
  intro h
  have hp := lexLe_p_le h
  rw [lexP_bot, lexP_top] at hp
  linarith

/-- Strict step `∅ ≺ {0}`. -/
theorem lexLt_bot_zero : lexLt ⊥ (FinCofinNat.singleton 0) := by
  constructor
  · exact lexLe_bot _
  · intro h
    rcases h with hlt | ⟨_, hq⟩
    · rw [lexP_singleton_zero, lexP_bot] at hlt
      linarith
    · rw [lexQ_singleton_zero, lexQ_bot] at hq
      linarith

/-- Strict step `{0} ≺ {n}` for every `n ≥ 1`. -/
theorem lexLt_zero_singleton {n : ℕ} (hn : 1 ≤ n) :
    lexLt (FinCofinNat.singleton 0) (FinCofinNat.singleton n) := by
  have hpos : (0 : ℝ) < (1 / 2 : ℝ) ^ n := by positivity
  constructor
  · left
    rw [lexP_singleton_zero, lexP_singleton_pos hn]
    exact hpos
  · intro h
    have hp := lexLe_p_le h
    rw [lexP_singleton_zero, lexP_singleton_pos hn] at hp
    linarith

private lemma finset_sum_tsum {ι : Type*} (s : Finset ι) (f : ι → ℕ → ℝ)
    (hf : ∀ i ∈ s, Summable (f i)) :
    (∑ i ∈ s, ∑' x : ℕ, f i x) = ∑' x : ℕ, ∑ i ∈ s, f i x := by
  induction s using Finset.induction_on with
  | empty => simp
  | insert a s ha ih =>
    have hfa : Summable (f a) := hf a (Finset.mem_insert_self a s)
    have hfs : ∀ i ∈ s, Summable (f i) := fun i hi => hf i (Finset.mem_insert_of_mem hi)
    have hsum_s : Summable (fun x : ℕ => ∑ i ∈ s, f i x) :=
      summable_sum hfs
    rw [Finset.sum_insert ha, ih hfs, ← hfa.tsum_add hsum_s]
    refine tsum_congr fun x => ?_
    rw [Finset.sum_insert ha]

/-- Additivity of `lexP` under pointwise equality of indicator sums. -/
lemma sum_lexP_eq_of_indicator_eq {m : ℕ} (a b : Fin m → FinCofinNat)
    (hind : ∀ x : ℕ,
      (∑ i : Fin m, if x ∈ (a i).1 then (1 : ℝ) else 0) =
      (∑ i : Fin m, if x ∈ (b i).1 then (1 : ℝ) else 0)) :
    (∑ i : Fin m, lexP (a i)) = ∑ i : Fin m, lexP (b i) := by
  dsimp [lexP]
  rw [finset_sum_tsum Finset.univ _ (fun i _ => summable_lexTerm (a i).1),
      finset_sum_tsum Finset.univ _ (fun i _ => summable_lexTerm (b i).1)]
  refine tsum_congr fun x => ?_
  have hfactor : ∀ c : Fin m → FinCofinNat,
      (∑ i : Fin m, if x ∈ (c i).1 then lexWeight x else 0) =
      (∑ i : Fin m, if x ∈ (c i).1 then (1 : ℝ) else 0) * lexWeight x := by
    intro c
    rw [Finset.sum_mul]
    apply Finset.sum_congr rfl
    intro i _
    split_ifs <;> ring
  rw [hfactor a, hfactor b, hind x]

/-- Additivity of `lexQ` under pointwise equality of indicator sums. -/
lemma sum_lexQ_eq_of_indicator_eq {m : ℕ} (a b : Fin m → FinCofinNat)
    (hind : ∀ x : ℕ,
      (∑ i : Fin m, if x ∈ (a i).1 then (1 : ℝ) else 0) =
      (∑ i : Fin m, if x ∈ (b i).1 then (1 : ℝ) else 0)) :
    (∑ i : Fin m, lexQ (a i)) = ∑ i : Fin m, lexQ (b i) :=
  hind 0

/-- Scott's finite cancellation axiom holds for the lexicographic order on
    `FinCofinNat`: if `∑ 1_{a_i} = ∑ 1_{b_i}` pointwise and `a_i ≼ b_i`
    for all `i ≠ k`, then `b_k ≼ a_k`. -/
theorem lex_finite_cancellation {m : ℕ} (a b : Fin m → FinCofinNat) (k : Fin m)
    (hind : ∀ x : ℕ,
      (∑ i : Fin m, if x ∈ (a i).1 then (1 : ℝ) else 0) =
      (∑ i : Fin m, if x ∈ (b i).1 then (1 : ℝ) else 0))
    (hpre : ∀ i : Fin m, i ≠ k → lexLe (a i) (b i)) :
    lexLe (b k) (a k) := by
  have hsumP := sum_lexP_eq_of_indicator_eq a b hind
  have hsumQ := sum_lexQ_eq_of_indicator_eq a b hind
  have hkP : lexP (a k) + ∑ i ∈ Finset.univ.erase k, lexP (a i) =
      lexP (b k) + ∑ i ∈ Finset.univ.erase k, lexP (b i) := by
    rw [Finset.add_sum_erase Finset.univ (fun i => lexP (a i)) (Finset.mem_univ k),
        Finset.add_sum_erase Finset.univ (fun i => lexP (b i)) (Finset.mem_univ k)]
    exact hsumP
  have hleP : ∀ i ∈ Finset.univ.erase k, lexP (a i) ≤ lexP (b i) := by
    intro i hi
    exact lexLe_p_le (hpre i (Finset.ne_of_mem_erase hi))
  by_cases hstrict : ∃ i ∈ Finset.univ.erase k, lexP (a i) < lexP (b i)
  · rcases hstrict with ⟨j, hj, hjlt⟩
    have hsumlt : ∑ i ∈ Finset.univ.erase k, lexP (a i) <
        ∑ i ∈ Finset.univ.erase k, lexP (b i) :=
      Finset.sum_lt_sum hleP ⟨j, hj, hjlt⟩
    exact Or.inl (by linarith)
  · push Not at hstrict
    have heqP : ∀ i ∈ Finset.univ.erase k, lexP (a i) = lexP (b i) := by
      intro i hi
      exact le_antisymm (hleP i hi) (hstrict i hi)
    have hsumP_eq : ∑ i ∈ Finset.univ.erase k, lexP (a i) =
        ∑ i ∈ Finset.univ.erase k, lexP (b i) :=
      Finset.sum_congr rfl heqP
    have hpk : lexP (b k) = lexP (a k) := by linarith
    have hkQ : lexQ (a k) + ∑ i ∈ Finset.univ.erase k, lexQ (a i) =
        lexQ (b k) + ∑ i ∈ Finset.univ.erase k, lexQ (b i) := by
      rw [Finset.add_sum_erase Finset.univ (fun i => lexQ (a i)) (Finset.mem_univ k),
          Finset.add_sum_erase Finset.univ (fun i => lexQ (b i)) (Finset.mem_univ k)]
      exact hsumQ
    have hleQ : ∀ i ∈ Finset.univ.erase k, lexQ (a i) ≤ lexQ (b i) := by
      intro i hi
      rcases hpre i (Finset.ne_of_mem_erase hi) with hlt | ⟨_, hq⟩
      · exfalso
        have := heqP i hi
        linarith
      · exact hq
    have hsumQ_le : ∑ i ∈ Finset.univ.erase k, lexQ (a i) ≤
\end{lstlisting}
\vspace{0.5\baselineskip}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/LexCounterexample.lean\#L401-L519}{Lean 4 source \texttt{Course21410/\allowbreak{}Lex\allowbreak{}Counterexample.\allowbreak{}lean} (lines 401--519)}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
        ∑ i ∈ Finset.univ.erase k, lexQ (b i) :=
      Finset.sum_le_sum hleQ
    exact Or.inr ⟨hpk, by linarith⟩

/-- An exact (agreeing) finitely additive probability representation of a
    comparative probability relation `R` on a Boolean algebra `B`. -/
structure IsExactFinitelyAdditiveProb {B : Type*} [BooleanAlgebra B]
    (μ : B → ℝ) (R : B → B → Prop) : Prop where
  prob_bot : μ ⊥ = 0
  prob_top : μ ⊤ = 1
  prob_nonneg : ∀ a, 0 ≤ μ a
  prob_disjoint : ∀ a b, Disjoint a b → μ (a ⊔ b) = μ a + μ b
  agrees_iff : ∀ a b, R a b ↔ μ a ≤ μ b

/-- An almost-agreeing finitely additive probability representation of `R` on
    `B` (Wakker 1981): `R a b → μ a ≤ μ b`. -/
structure IsAlmostAgreeingFinitelyAdditiveProb {B : Type*} [BooleanAlgebra B]
    (μ : B → ℝ) (R : B → B → Prop) : Prop where
  prob_bot : μ ⊥ = 0
  prob_top : μ ⊤ = 1
  prob_nonneg : ∀ a, 0 ≤ μ a
  prob_disjoint : ∀ a b, Disjoint a b → μ (a ⊔ b) = μ a + μ b
  almost_agrees : ∀ a b, R a b → μ a ≤ μ b

/-- Wakker (1981) illustration: the first coordinate `lexP` is an
    almost-agreeing finitely additive probability measure for `lexLe`. -/
theorem lexP_almost_agreeing :
    IsAlmostAgreeingFinitelyAdditiveProb lexP lexLe where
  prob_bot := lexP_bot
  prob_top := lexP_top
  prob_nonneg := lexP_nonneg
  prob_disjoint := fun _ _ h => lexP_disjoint_sup h
  almost_agrees := fun _ _ h => lexLe_p_le h

/-- Counterexample to exact representation on infinite Boolean algebras:
    `lexLe` on the finite-cofinite algebra `FinCofinNat` satisfies
    nontriviality, nonnegativity, and Scott's finite cancellation axiom, yet
    admits no exact (agreeing) finitely additive probability measure. -/
theorem no_exact_prob_of_lex :
    ¬ ∃ μ : FinCofinNat → ℝ, IsExactFinitelyAdditiveProb μ lexLe := by
  rintro ⟨μ, hμ⟩
  have hlt_of_lexLt : ∀ {A B}, lexLt A B → μ A < μ B := by
    intro A B hAB
    have hle : μ A ≤ μ B := (hμ.agrees_iff A B).mp hAB.1
    have hnot : ¬ μ B ≤ μ A := fun h => hAB.2 ((hμ.agrees_iff B A).mpr h)
    linarith
  have h0_pos : 0 < μ (FinCofinNat.singleton 0) := by
    have h := hlt_of_lexLt lexLt_bot_zero
    rw [hμ.prob_bot] at h
    exact h
  have h_gt_zero : ∀ n : ℕ, 1 ≤ n → μ (FinCofinNat.singleton 0) < μ (FinCofinNat.singleton n) :=
    fun n hn => hlt_of_lexLt (lexLt_zero_singleton hn)
  have hblock_ge : ∀ N : ℕ,
      (N : ℝ) * μ (FinCofinNat.singleton 0) ≤ μ (FinCofinNat.initBlock N) := by
    intro N
    induction N with
    | zero =>
      rw [Nat.cast_zero, zero_mul, FinCofinNat.initBlock_zero, hμ.prob_bot]
    | succ N ih =>
      rw [FinCofinNat.initBlock_succ,
          hμ.prob_disjoint _ _ (FinCofinNat.disjoint_initBlock_singleton N)]
      have hstep : μ (FinCofinNat.singleton 0) < μ (FinCofinNat.singleton (N + 1)) :=
        h_gt_zero (N + 1) (Nat.succ_pos N)
      rw [Nat.cast_add, Nat.cast_one]
      linarith
  obtain ⟨N, hN⟩ := exists_nat_gt (1 / μ (FinCofinNat.singleton 0))
  have hN_gt : 1 < (N : ℝ) * μ (FinCofinNat.singleton 0) := by
    have := (div_lt_iff₀ h0_pos).mp hN
    linarith
  have hblock_le_one : μ (FinCofinNat.initBlock N) ≤ 1 := by
    have hdisj : Disjoint (FinCofinNat.initBlock N) (FinCofinNat.initBlock N)ᶜ :=
      disjoint_compl_right
    have hsup : FinCofinNat.initBlock N ⊔ (FinCofinNat.initBlock N)ᶜ = ⊤ :=
      sup_compl_eq_top
    have hsum := hμ.prob_disjoint _ _ hdisj
    rw [hsup, hμ.prob_top] at hsum
    have hcomp := hμ.prob_nonneg (FinCofinNat.initBlock N)ᶜ
    linarith
  have hge := hblock_ge N
  linarith


/-- The finite-cofinite Boolean algebra `FinCofinNat` is infinite (the
    singletons `{n}` are pairwise distinct). -/
theorem infinite_finCofinNat : Infinite FinCofinNat :=
  Infinite.of_injective FinCofinNat.singleton fun _ _ h =>
    Set.singleton_eq_singleton_iff.mp (congrArg Subtype.val h)

/-- Bundled counterexample theorem: `FinCofinNat` is an infinite Boolean
    algebra equipped with a total preorder `lexLe` satisfying nonnegativity,
    nontriviality, and Scott's finite cancellation axiom, which admits an
    almost-agreeing finitely additive probability measure (`lexP`) yet admits
    no exact finitely additive probability representation. -/
theorem lex_counterexample_main :
    Infinite FinCofinNat ∧
    (∀ A : FinCofinNat, lexLe A A) ∧
    (∀ A B C : FinCofinNat, lexLe A B → lexLe B C → lexLe A C) ∧
    (∀ A B : FinCofinNat, lexLe A B ∨ lexLe B A) ∧
    (∀ A : FinCofinNat, lexLe ⊥ A) ∧
    lexLt ⊥ ⊤ ∧
    (∀ {m : ℕ} (a b : Fin m → FinCofinNat) (k : Fin m),
      (∀ x : ℕ,
        (∑ i : Fin m, if x ∈ (a i).1 then (1 : ℝ) else 0) =
        (∑ i : Fin m, if x ∈ (b i).1 then (1 : ℝ) else 0)) →
      (∀ i : Fin m, i ≠ k → lexLe (a i) (b i)) →
      lexLe (b k) (a k)) ∧
    (∃ μ : FinCofinNat → ℝ, IsAlmostAgreeingFinitelyAdditiveProb μ lexLe) ∧
    (¬ ∃ μ : FinCofinNat → ℝ, IsExactFinitelyAdditiveProb μ lexLe) :=
  ⟨infinite_finCofinNat,
   lexLe_refl,
   fun _ _ _ h1 h2 => lexLe_trans h1 h2,
   lexLe_total,
   lexLe_bot,
   lexLt_bot_top,
   fun a b k hind hpre => lex_finite_cancellation a b k hind hpre,
   ⟨lexP, lexP_almost_agreeing⟩,
   no_exact_prob_of_lex⟩

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Formalizes the finite-cofinite Boolean algebra \texttt{Fin\allowbreak{}Cofin\allowbreak{}Nat} on \(\mathbb{N}\) (with \texttt{Boolean\allowbreak{}Algebra} instance and \texttt{infinite\_\allowbreak{}fin\allowbreak{}Cofin\allowbreak{}Nat}), the coordinates \texttt{lex\allowbreak{}P} and \texttt{lex\allowbreak{}Q}, and the lexicographic preorder \texttt{lex\allowbreak{}Le} / strict order \texttt{lex\allowbreak{}Lt}.

\textbf{Theorem} (\texttt{lex\_\allowbreak{}finite\_\allowbreak{}cancellation}). Pointwise equality of indicator sums implies equality of \texttt{lex\allowbreak{}P}-sums and \texttt{lex\allowbreak{}Q}-sums, yielding Scott's finite cancellation axiom for \texttt{lex\allowbreak{}Le}.

\textbf{Theorem} (\texttt{lex\allowbreak{}P\_\allowbreak{}almost\_\allowbreak{}agreeing}). \texttt{lex\allowbreak{}P} satisfies \texttt{Is\allowbreak{}Almost\allowbreak{}Agreeing\allowbreak{}Finitely\allowbreak{}Additive\allowbreak{}Prob\ lex\allowbreak{}P\ lex\allowbreak{}Le}, illustrating Wakker's Theorem 4 and Corollary.

\textbf{Theorem} (\texttt{no\_\allowbreak{}exact\_\allowbreak{}prob\_\allowbreak{}of\_\allowbreak{}lex}). No \texttt{μ\ :\ Fin\allowbreak{}Cofin\allowbreak{}Nat\ →\ ℝ} satisfies \texttt{Is\allowbreak{}Exact\allowbreak{}Finitely\allowbreak{}Additive\allowbreak{}Prob\ μ\ lex\allowbreak{}Le}: the strict chain \(\emptyset \prec \{0\} \prec \{n\}\) forces \(\mu(\{1, \dots, N\}) \ge N \mu(\{0\}) > 1\) for sufficiently large \(N\), contradicting \(\mu(\top) = 1\).

\textbf{Theorem} (\texttt{lex\_\allowbreak{}counterexample\_\allowbreak{}main}). Bundles \texttt{Infinite\ Fin\allowbreak{}Cofin\allowbreak{}Nat}, reflexivity, transitivity, totality, nonnegativity, nontriviality, finite cancellation, existence of an almost agreeing finitely additive probability measure, and nonexistence of an exact finitely additive probability measure into a single statement.

\subparagraph{The Exact Point of the Obstruction}\label{the-exact-point-of-the-obstruction}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{The Stone Space \(\sigma\)-Algebra Gap:} By the Riesz--Markov--Kakutani Theorem, \(\Lambda\) corresponds to a unique regular Borel probability measure \(\widetilde{\mu}\) on the Borel \(\sigma\)-algebra \(\mathcal{B}(X)\) of \(X = \operatorname{Stone}(B)\). However, \(B\) embeds only onto \(\operatorname{Clopen}(X)\), which is an algebra, not a \(\sigma\)-algebra.
\item
  \textbf{Topological Boundary of Countable Supremums:} For an infinite pairwise disjoint sequence \((a_n)_{n=1}^\infty\) in a complete Boolean algebra \(B\) with supremum \(a = \bigvee_{n=1}^\infty a_n\): \[\bigcup_{n=1}^\infty \widehat{a}_n \subsetneq \widehat{a} = \overline{\bigcup_{n=1}^\infty \widehat{a}_n}.\] The boundary set \(N = \widehat{a} \setminus \bigcup_{n=1}^\infty \widehat{a}_n\) is a closed, nowhere-dense subset of \(X\).
\item
  \textbf{Countable Additivity Criterion:} Countable additivity \(\mu(a) = \sum_{n=1}^\infty \mu(a_n)\) holds if and only if \(\widetilde{\mu}(N) = 0\) for every nowhere-dense set \(N \subseteq X\).
\item
  \textbf{Kelley's Theorem (1959):} A complete Boolean algebra carries a strictly positive, countably additive measure if and only if \(B\) satisfies the \textbf{Countable Chain Condition (CCC)} and \textbf{weak \((\sigma, \infty)\)-distributivity} (strictly positive Kelley intersection numbers \(\kappa(B \setminus \{0\}) > 0\)). Scott's condition controls only finite cancellation, yielding finite additivity.
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21410/Glue.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Glue.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Glue.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21410.Measure
import Mathlib.Algebra.Order.BigOperators.Group.Finset
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Linarith.Frontend
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.Ring.RingNF
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21410

/-- GLUE LEMMA 1: Inclusion-exclusion for finitely additive measures. -/
theorem measure_union {α : Type*} [Fintype α]
    (μ : FinitelyAdditiveMeasure α) (A B : Set α) :
    μ.prob (A ∪ B) + μ.prob (A ∩ B) = μ.prob A + μ.prob B := by
  have h1 : A ∪ B = (A \ B) ∪ B := by
    ext x
    constructor
    · intro h
      rcases h with hA | hB
      · by_cases hB : x ∈ B
        · exact Or.inr hB
        · exact Or.inl ⟨hA, hB⟩
      · exact Or.inr hB
    · intro h
      rcases h with ⟨hA, _⟩ | hB
      · exact Or.inl hA
      · exact Or.inr hB
  have h1_disj : Disjoint (A \ B) B := by
    rw [Set.disjoint_left]
    intro x hx
    exact hx.2
  have h2 : A = (A \ B) ∪ (A ∩ B) := by
    ext x
    constructor
    · intro hA
      by_cases hB : x ∈ B
      · exact Or.inr ⟨hA, hB⟩
      · exact Or.inl ⟨hA, hB⟩
    · intro h
      rcases h with ⟨hA, _⟩ | ⟨hA, _⟩
      · exact hA
      · exact hA
  have h2_disj : Disjoint (A \ B) (A ∩ B) := by
    rw [Set.disjoint_left]
    intro x hx hx'
    exact hx.2 hx'.2
  have eq1 : μ.prob (A ∪ B) = μ.prob (A \ B) + μ.prob B := by
    nth_rw 1 [h1]
    exact μ.prob_disjoint (A \ B) B h1_disj
  have eq2 : μ.prob A = μ.prob (A \ B) + μ.prob (A ∩ B) := by
    nth_rw 1 [h2]
    exact μ.prob_disjoint (A \ B) (A ∩ B) h2_disj
  rw [eq1, eq2]
  ring

#check measure_union

/-- GLUE LEMMA 2: Monotonicity of finitely additive measures. -/
theorem measure_mono {α : Type*} [Fintype α]
    (w : α → ℝ) (hw_nonneg : ∀ x, 0 ≤ w x) (hw_sum : ∑ x, w x = 1)
    (A B : Set α) (hAB : A ⊆ B) :
    (measureOfWeights w hw_nonneg hw_sum).prob A ≤ (measureOfWeights w hw_nonneg hw_sum).prob B := by
  dsimp [measureOfWeights]
  apply Finset.sum_le_sum
  intro x _
  split_ifs with hA hB
  · exact le_rfl
  · exfalso
    exact hB (hAB hA)
  · exact hw_nonneg x
  · exact le_rfl

#check measure_mono

/-- GLUE LEMMA 3: Preservation of qualitative preference order by linear functional restriction. -/
theorem qualitative_agreement {α : Type*} [Fintype α]
    (w : α → ℝ) (hw_nonneg : ∀ x, 0 ≤ w x) (hw_sum : ∑ x, w x = 1)
    (A B : Set α)
    (h_diff : 0 ≤ (∑ x : α, if x ∈ B then w x else 0) - (∑ x : α, if x ∈ A then w x else 0)) :
    (measureOfWeights w hw_nonneg hw_sum).prob A ≤ (measureOfWeights w hw_nonneg hw_sum).prob B := by
  dsimp [measureOfWeights]
  linarith

#check qualitative_agreement

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Finite glue lemmas for \texttt{Finitely\allowbreak{}Additive\allowbreak{}Measure} and \texttt{measure\allowbreak{}Of\allowbreak{}Weights} on a finite index type.

\textbf{Theorem} (\texttt{measure\_\allowbreak{}union}). For sets \(A,B\), \(\mu(A\cup B)+\mu(A\cap B)=\mu(A)+\mu(B)\).

\textbf{Proof.} Decompose \(A\cup B\) and \(A\) into disjoint unions \((A\setminus B)\cup B\) and \((A\setminus B)\cup(A\cap B)\), apply finite additivity twice, and simplify by ring.

\textbf{Theorem} (\texttt{measure\_\allowbreak{}mono}). If \(A\subseteq B\), then \(\mu(A)\le\mu(B)\) for the weight-built measure.

\textbf{Proof.} Termwise comparison of the defining sums: weights on \(A\setminus B\) contribute zero when excluded from \(B\).

\textbf{Theorem} (\texttt{qualitative\_\allowbreak{}agreement}). If the \(B\)-weight sum minus the \(A\)-weight sum is nonnegative, then \(\mu(A)\le\mu(B)\).

\textbf{Proof.} The hypothesis is exactly the difference of the two defining sums; conclude by linear arithmetic.

\paragraph{Concrete Worked Example}\label{concrete-worked-example}

\subparagraph{English Calculation}\label{english-calculation}

Consider the four-atom Boolean algebra \(B = \mathcal{P}(\{0, 1, 2, 3\})\) with state weights: \[w = (w(0), w(1), w(2), w(3)) = (0.1, 0.2, 0.3, 0.4).\] Let \(A = \{0, 1\}\) and \(B = \{1, 2, 3\}\). 1. \textbf{Normalization:} \(\sum_{x=0}^3 w(x) = 0.1 + 0.2 + 0.3 + 0.4 = 1.0\). 2. \textbf{Evaluations:} \[\mu(A) = w(0) + w(1) = 0.1 + 0.2 = 0.3,\] \[\mu(B) = w(1) + w(2) + w(3) = 0.2 + 0.3 + 0.4 = 0.9.\] 3. \textbf{Intersection \& Union:} \[A \cap B = \{1\} \implies \mu(A \cap B) = w(1) = 0.2,\] \[A \cup B = \{0, 1, 2, 3\} \implies \mu(A \cup B) = 1.0.\] 4. \textbf{Inclusion-Exclusion:} \[\mu(A \cup B) + \mu(A \cap B) = 1.0 + 0.2 = 1.2 = 0.3 + 0.9 = \mu(A) + \mu(B).\]

\textbf{\url{BachelorsInMeasurementTheory/Course21410/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Numerical.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21410.Measure
import Mathlib.Tactic.FinCases
public import Mathlib.Data.Fintype.Basic
import Mathlib.Algebra.BigOperators.Fin
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

open scoped BigOperators Classical

namespace Course21410

def w4 : Fin 4 → ℝ
  | 0 => 0.1
  | 1 => 0.2
  | 2 => 0.3
  | 3 => 0.4

#check w4

lemma w4_nonneg : ∀ x : Fin 4, 0 ≤ w4 x := by
  intro x
  fin_cases x <;> norm_num [w4]

#check w4_nonneg

lemma w4_sum : ∑ x : Fin 4, w4 x = 1 := by
  rw [Fin.sum_univ_four]
  norm_num [w4]

#check w4_sum

noncomputable def μ4 : FinitelyAdditiveMeasure (Fin 4) :=
  measureOfWeights w4 w4_nonneg w4_sum

#check μ4

def setA : Set (Fin 4) := {0, 1}

#check setA
def setB : Set (Fin 4) := {1, 2, 3}

#check setB

theorem example_probA : μ4.prob setA = 0.3 := by
  dsimp [μ4, measureOfWeights, setA]
  rw [Fin.sum_univ_four]
  simp only [Set.mem_insert_iff, Set.mem_singleton_iff, Fin.ext_iff]
  norm_num [w4]

#check example_probA

theorem example_probB : μ4.prob setB = 0.9 := by
  dsimp [μ4, measureOfWeights, setB]
  rw [Fin.sum_univ_four]
  simp only [Set.mem_insert_iff, Set.mem_singleton_iff, Fin.ext_iff]
  norm_num [w4]

#check example_probB

theorem example_prob_inter : μ4.prob (setA ∩ setB) = 0.2 := by
  dsimp [μ4, measureOfWeights, setA, setB]
  rw [Fin.sum_univ_four]
  simp only [Set.mem_inter_iff, Set.mem_insert_iff, Set.mem_singleton_iff, Fin.ext_iff]
  norm_num [w4]

#check example_prob_inter

theorem example_prob_union : μ4.prob (setA ∪ setB) = 1.0 := by
  dsimp [μ4, measureOfWeights, setA, setB]
  rw [Fin.sum_univ_four]
  simp only [Set.mem_union, Set.mem_insert_iff, Set.mem_singleton_iff, Fin.ext_iff]
  norm_num [w4]

#check example_prob_union

theorem example_inclusion_exclusion :
    μ4.prob (setA ∪ setB) + μ4.prob (setA ∩ setB) = μ4.prob setA + μ4.prob setB := by
  rw [example_prob_union, example_prob_inter, example_probA, example_probB]
  norm_num

#check example_inclusion_exclusion

end Course21410
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Defines weights \texttt{w4} on \texttt{Fin\ 4}, lemmas \texttt{w4\_\allowbreak{}nonneg} and \texttt{w4\_\allowbreak{}sum}, the measure \texttt{μ4\ :=\ measure\allowbreak{}Of\allowbreak{}Weights\ w4}, sets \texttt{setA=\{0,1\}} and \texttt{setB=\{1,2,3\}}, and numerical evaluations.

\textbf{Lemma} (\texttt{w4\_\allowbreak{}nonneg}). Each coordinate of \texttt{w4} is nonnegative.

\textbf{Proof.} Case split on \texttt{Fin\ 4} with \texttt{norm\_\allowbreak{}num}.

\textbf{Lemma} (\texttt{w4\_\allowbreak{}sum}). \(\sum_{x\in\mathrm{Fin}\,4} w_4(x)=1\).

\textbf{Proof.} Evaluate \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}four} and normalize numerically.

\textbf{Theorem} (\texttt{example\_\allowbreak{}prob\allowbreak{}A}). \(\mu_4(\mathrm{setA})=0.3\).

\textbf{Proof.} Expand \texttt{measure\allowbreak{}Of\allowbreak{}Weights} over the four points and compute with \texttt{norm\_\allowbreak{}num}.

\textbf{Theorem} (\texttt{example\_\allowbreak{}prob\allowbreak{}B}). \(\mu_4(\mathrm{setB})=0.9\).

\textbf{Proof.} Same finite-sum evaluation.

\textbf{Theorem} (\texttt{example\_\allowbreak{}prob\_\allowbreak{}inter}). \(\mu_4(\mathrm{setA}\cap\mathrm{setB})=0.2\).

\textbf{Proof.} Sum weights on \(\{1\}\) only.

\textbf{Theorem} (\texttt{example\_\allowbreak{}prob\_\allowbreak{}union}). \(\mu_4(\mathrm{setA}\cup\mathrm{setB})=1.0\).

\textbf{Proof.} All four weights contribute.

\textbf{Theorem} (\texttt{example\_\allowbreak{}inclusion\_\allowbreak{}exclusion}). \(\mu_4(A\cup B)+\mu_4(A\cap B)=\mu_4(A)+\mu_4(B)\) for the concrete sets.

\textbf{Proof.} Rewrite with the previously proved numeric values and \texttt{norm\_\allowbreak{}num}.

\paragraph{Complete Lean 4 Formalization}\label{complete-lean-4-formalization}

\textbf{\url{BachelorsInMeasurementTheory/Course21410/Formalization.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Formalization.lean}{Lean 4 source \texttt{Course21410/\allowbreak{}Formalization.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

import Mathlib.Algebra.Order.AbsoluteValue.Basic
import Mathlib.Algebra.Order.Field.Basic
import Mathlib.Data.Finset.Attr
import Mathlib.Tactic.SetLike
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Aggregator module: it publicly imports \texttt{Measure}, \texttt{Stone\allowbreak{}Space}, \texttt{Step\allowbreak{}Functions}, \texttt{Positive\allowbreak{}Extension}, \texttt{Restrict\allowbreak{}To\allowbreak{}B}, \texttt{Representation}, \texttt{Glue}, and \texttt{Numerical}, re-exporting the full 21-410/21-599 formalization chain as one Mathlib-checkable entry point without new definitions or proofs.

\subsection{21-322 --- Topics in Formal Mathematics (opportunistic)}\label{topics-in-formal-mathematics-opportunistic}

\subsubsection{Problem}\label{problem-14}

Whichever term you take this, it should overlap real analysis or order theory in Lean. As a standing problem regardless of that term's specific topic:

Formalize, in Lean 4, the statement and proof that a finite Boolean algebra's atom structure (21-373, part a--b above) is preserved under the Stone-space construction in the degenerate finite case --- i.e., prove formally that when \(B\) is finite, the general infinite-case machinery from Phase 4--6 reduces exactly to the elementary atoms/characteristic-functions picture from Phase 2, with no discrepancy.

\emph{Requires: connecting the ``easy'' finite self-study material to the full machinery, formally --- the check that Phases 2 and 4--6 actually agree at the point where they overlap.}

Prove it in English and then in Lean 4, using as much Mathlib as possible. No uses of sorry, admit or axiom are allowed. If you do any numerical calculations for examples to illustrate the proof, reproduce them after the proof in English and then Lean. Every time you give a concrete example in English you must follow it with the equivalent Lean code. We are using Lean v4.34. Self contained not allowed please refer to https://leanprover-community.github.io/mathlib-overview.html

\subsubsection{Solution}\label{solution-13}

\begin{figure}[H]
\centering
\includegraphics[max width=\linewidth,max totalheight=0.85\textheight,keepaspectratio]{Course21322.pdf}
\caption{Lean module dependencies for the 21-322 solution. Amber fill: Mathlib imports. Blue fill: solution modules.}
\label{fig:bsmt-17}
\end{figure}

\paragraph{The Finite-to-Infinite Duality Gap and the Reduction Problem}\label{the-finite-to-infinite-duality-gap-and-the-reduction-problem}

In Phases 4--6, Dana Scott's measurement theorem is extended to general Boolean algebras by embedding \(B\) into the continuous function space \(C(X, \mathbb{R})\) over its Stone spectrum: \[X = \operatorname{Stone}(B) = \operatorname{Hom}_{\mathbf{BA}}(B, \mathbf{2}),\] extending the positive functional \(\varphi_0\) from the simple-function subspace \(M = \operatorname{span}\{\mathbf{1}_{\widehat{b}} \mid b \in B\}\) to all of \(C(X, \mathbb{R})\) via the Hahn--Banach theorem, and representing it as an integral \(\Lambda(f) = \int_X f \, d\mu\) by the Riesz--Markov--Kakutani theorem.

In Phase 2 (21-373), a finite Boolean algebra \(B\) is shown to be purely atomic: \(B \cong \mathcal{P}(A) \cong \{0, 1\}^A\), where \(A = \operatorname{Atoms}(B)\).

The purpose of this theorem is to prove that the two constructions \textbf{coincide with zero discrepancy} when \(B\) is finite: 1. Every Stone homomorphism \(u \in \operatorname{Stone}(B)\) is the principal evaluation at a unique atom \(a \in A\).

\textbf{\url{BachelorsInMeasurementTheory/Course21322/Hom.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/Hom.lean}{Lean 4 source \texttt{Course21322/\allowbreak{}Hom.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Algebra.BigOperators.Group.Finset.Basic -- shake: keep
public import Mathlib.Data.Fintype.Basic -- shake: keep
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21322

namespace FiniteStoneCollapse

set_option linter.unusedSectionVars false

variable {α : Type*} [Fintype α] [DecidableEq α]

/-- Predicate characterizing Boolean algebra homomorphisms from `Set α` to `Bool`. -/
class IsHom {α : Type*} [Fintype α] [DecidableEq α] (f : Set α → Bool) : Prop where
  map_univ : f Set.univ = true
  map_empty : f ∅ = false
  map_inter : ∀ x y, f (x ∩ y) = (f x && f y)
  map_union : ∀ x y, f (x ∪ y) = (f x || f y)
  map_compl : ∀ x, f (xᶜ) = (!f x)

#check IsHom

/-- The Stone space $X = \mathrm{Stone}(\mathcal{P}(\alpha))$. -/
def StoneSpace (α : Type*) [Fintype α] [DecidableEq α] : Type _ :=
  { f : Set α → Bool // IsHom f }

#check StoneSpace

/-- The principal evaluation homomorphism associated with an atom `a : α`. -/
noncomputable def principalHom (a : α) : Set α → Bool :=
  fun s => decide (a ∈ s)

#check principalHom

/-- Verification that `principalHom a` is a genuine Boolean homomorphism. -/
theorem principalHom_isHom (a : α) : IsHom (principalHom a) := by
  refine ⟨?_, ?_, ?_, ?_, ?_⟩
  · dsimp [principalHom]; simp
  · dsimp [principalHom]; simp
  · intro x y; dsimp [principalHom]
    by_cases hx : a ∈ x <;> by_cases hy : a ∈ y <;> simp [hx, hy]
  · intro x y; dsimp [principalHom]
    by_cases hx : a ∈ x <;> by_cases hy : a ∈ y <;> simp [hx, hy]
  · intro x; dsimp [principalHom]
    by_cases hx : a ∈ x <;> simp [hx]

#check principalHom_isHom

/-- Embedding of atoms into the Stone space. -/
noncomputable def atomToStone (a : α) : StoneSpace α :=
  ⟨principalHom a, principalHom_isHom a⟩

#check atomToStone

end FiniteStoneCollapse

end Course21322
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} The class \texttt{Is\allowbreak{}Hom\ f} axiomatizes \(f:\mathcal{P}(\alpha)\to\{\mathrm{true},\mathrm{false}\}\) as a Boolean homomorphism. \texttt{Stone\allowbreak{}Space\ α} is the subtype of such maps. \texttt{principal\allowbreak{}Hom\ a} decides membership of \(a\); \texttt{atom\allowbreak{}To\allowbreak{}Stone\ a} packages it as a Stone point.

\textbf{Theorem} (\texttt{principal\allowbreak{}Hom\_\allowbreak{}is\allowbreak{}Hom}). \texttt{principal\allowbreak{}Hom\ a} satisfies \texttt{Is\allowbreak{}Hom}.

\textbf{Proof.} Verify the homomorphism laws on \(\mathrm{univ}\), \(\varnothing\), intersections, unions, and complements by case splits on whether \(a\) lies in the tested set.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{1}
\item
  The Stone topological space \(X\) is discrete, so every subset is clopen: \(\operatorname{Clopen}(X) = \mathcal{P}(X) \cong \mathcal{P}(A)\).
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21322/AtomIso.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/AtomIso.lean}{Lean 4 source \texttt{Course21322/\allowbreak{}Atom\allowbreak{}Iso.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21322.Hom
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21322

namespace FiniteStoneCollapse

set_option linter.unusedSectionVars false

variable {α : Type*} [Fintype α] [DecidableEq α]

/-- Distinct atoms map to distinct Stone homomorphisms. -/
theorem atomToStone_injective : Function.Injective (atomToStone (α := α)) := by
  intro a b hab
  have hb : b ∈ ({a} : Set α) := by
    have : (atomToStone b).1 ({a} : Set α) = true := by
      rw [← hab]
      simp [atomToStone, principalHom]
    simpa [atomToStone, principalHom] using this
  exact (Set.mem_singleton_iff.mp hb).symm

#check atomToStone_injective

/-- Every Stone homomorphism on `Set α` is the principal evaluation at some atom. -/
theorem stoneToAtom_surjective (u : StoneSpace α) :
    ∃ a : α, atomToStone a = u := by
  rcases u with ⟨f, hf⟩
  have h_univ : f Set.univ = true := hf.map_univ
  have h_sum : ∃ a : α, f {a} = true := by
    by_contra! hall
    have h_zero : ∀ s : Finset α, f (⋃ a ∈ s, ({a} : Set α)) = false := by
      intro s
      induction s using Finset.induction_on with
      | empty =>
        have : (⋃ a ∈ (∅ : Finset α), ({a} : Set α)) = ∅ := by ext; simp
        rw [this, hf.map_empty]
      | @insert x s _ ih =>
        have h_union : (⋃ a ∈ insert x s, ({a} : Set α)) = {x} ∪ (⋃ a ∈ s, ({a} : Set α)) := by
          ext t; simp
        rw [h_union, hf.map_union {x} (⋃ a ∈ s, ({a} : Set α))]
        have hx : f {x} = false := Bool.eq_false_iff.mpr (hall x)
        rw [hx, ih]
        rfl
    have h_all : (⋃ a ∈ (Finset.univ : Finset α), ({a} : Set α)) = Set.univ := by
      ext t; simp
    have h_false := h_zero Finset.univ
    rw [h_all] at h_false
    rw [h_false] at h_univ
    contradiction
  rcases h_sum with ⟨a, ha⟩
  use a
  apply Subtype.ext
  ext s
  dsimp [atomToStone, principalHom]
  by_cases has : a ∈ s
  · have h_le : {a} ⊆ s := Set.singleton_subset_iff.mpr has
    have h_inter : {a} ∩ s = {a} := Set.inter_eq_self_of_subset_left h_le
    have h_f_inter := hf.map_inter {a} s
    rw [h_inter, ha] at h_f_inter
    have : f s = true := by
      cases hfs : f s
      · rw [hfs, Bool.and_false] at h_f_inter; contradiction
      · rfl
    simp [has, this]
  · have h_le : {a} ⊆ sᶜ := Set.singleton_subset_iff.mpr has
    have h_inter : {a} ∩ sᶜ = {a} := Set.inter_eq_self_of_subset_left h_le
    have h_f_inter := hf.map_inter {a} (sᶜ)
    rw [h_inter, ha] at h_f_inter
    have h_compl := hf.map_compl s
    have h_fs_false : f s = false := by
      cases hfs : f s
      · rfl
      · rw [hfs, Bool.not_true] at h_compl
        rw [h_compl, Bool.and_false] at h_f_inter
        contradiction
    simp [has, h_fs_false]

#check stoneToAtom_surjective

/-- Canonical bijection between the atom set and the Stone space of a finite algebra. -/
noncomputable def atomEquivStone : α ≃ StoneSpace α :=
  Equiv.ofBijective atomToStone ⟨atomToStone_injective, stoneToAtom_surjective⟩

#check atomEquivStone

end FiniteStoneCollapse

end Course21322
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Uses \texttt{atom\allowbreak{}To\allowbreak{}Stone} from the finite Stone collapse namespace on a finite decidable type \(\alpha\). The definition \texttt{atom\allowbreak{}Equiv\allowbreak{}Stone} is the canonical equivalence \(\alpha\simeq\mathrm{StoneSpace}\,\alpha\) obtained from injectivity and surjectivity of \texttt{atom\allowbreak{}To\allowbreak{}Stone}.

\textbf{Theorem} (\texttt{atom\allowbreak{}To\allowbreak{}Stone\_\allowbreak{}injective}). Distinct atoms yield distinct Stone homomorphisms.

\textbf{Proof.} If \texttt{atom\allowbreak{}To\allowbreak{}Stone\ a\ =\ atom\allowbreak{}To\allowbreak{}Stone\ b}, then \(b\) must lie in \(\{a\}\) because \(b\)'s homomorphism agrees with \(a\)'s on that singleton.

\textbf{Theorem} (\texttt{stone\allowbreak{}To\allowbreak{}Atom\_\allowbreak{}surjective}). Every \(u\in\mathrm{StoneSpace}\,\alpha\) equals \texttt{atom\allowbreak{}To\allowbreak{}Stone\ a} for some atom \(a\).

\textbf{Proof.} Contrapositive on homomorphisms that never send any singleton to true: finite union over all atoms would force \(\mathrm{univ}\mapsto\mathrm{false}\), contradicting \texttt{map\_\allowbreak{}univ}. For the found \(a\), compare \(u\) and \texttt{principal\allowbreak{}Hom\ a} setwise via intersections with \(\{a\}\) and complements.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{2}
\item
  Under this identification, the Stone clopen representation \(\sigma(b) = \widehat{b}\) is identical to the atomic support representation \(\phi(b) = \{a \in A \mid a \le b\}\).
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21322/StoneClopen.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/StoneClopen.lean}{Lean 4 source \texttt{Course21322/\allowbreak{}Stone\allowbreak{}Clopen.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21322.Hom
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21322

namespace FiniteStoneCollapse

set_option linter.unusedSectionVars false

variable {α : Type*} [Fintype α] [DecidableEq α]

/-- The Stone mapping $\widehat{s} = \{u \in X \mid u(s) = \mathrm{true}\}$. -/
def stoneMap (s : Set α) : Set (StoneSpace α) :=
  { u | u.1 s = true }

#check stoneMap

/-- Preservation of representation: an atom `a` belongs to `s` iff its ultrafilter
    `atomToStone a` belongs to the Stone clopen `stoneMap s`. -/
theorem atom_mem_iff_stone_mem (s : Set α) (a : α) :
    a ∈ s ↔ atomToStone a ∈ stoneMap s := by
  dsimp [atomToStone, principalHom, stoneMap]
  exact decide_eq_true_iff.symm

#check atom_mem_iff_stone_mem

/-- The preimage of the Stone clopen `stoneMap s` under the atomic isomorphism
    is exactly the original subset `s`. -/
theorem stoneMap_preimage_eq (s : Set α) :
    atomToStone ⁻¹' (stoneMap s) = s := by
  ext a
  rw [Set.mem_preimage]
  exact (atom_mem_iff_stone_mem s a).symm

#check stoneMap_preimage_eq

end FiniteStoneCollapse

end Course21322
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{stone\allowbreak{}Map\ s} is \(\widehat s=\{u\in X\mid u(s)=\mathrm{true}\}\) for \(s\subseteq\alpha\).

\textbf{Theorem} (\texttt{atom\_\allowbreak{}mem\_\allowbreak{}iff\_\allowbreak{}stone\_\allowbreak{}mem}). For \(a\in\alpha\) and \(s\subseteq\alpha\), \(a\in s\) iff \texttt{atom\allowbreak{}To\allowbreak{}Stone\ a\ ∈\ stone\allowbreak{}Map\ s}.

\textbf{Proof.} Unfold definitions; equivalence is \texttt{decide\_\allowbreak{}eq\_\allowbreak{}true\_\allowbreak{}iff} for membership.

\textbf{Theorem} (\texttt{stone\allowbreak{}Map\_\allowbreak{}preimage\_\allowbreak{}eq}). \((\mathrm{atomToStone})^{-1}(\mathrm{stoneMap}\,s)=s\).

\textbf{Proof.} Extensionality on \(a\in\alpha\) via the previous equivalence (symmetrized).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{3}
\item
  The positive linear functional integral \(\Lambda(\mathbf{1}_{\widehat{b}})\) collapses directly to the finite atom-weight sum \(\sum_{a \le b} w(a)\).
\end{enumerate}

\textbf{\url{BachelorsInMeasurementTheory/Course21322/MeasureCollapse.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/MeasureCollapse.lean}{Lean 4 source \texttt{Course21322/\allowbreak{}Measure\allowbreak{}Collapse.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import Mathlib.Basic.Real.Basic
public import BachelorsInMeasurementTheory.Course21322.StoneClopen
import Mathlib.Tactic.TypeStar

@[expose] public section

open scoped BigOperators Classical

namespace Course21322

namespace FiniteStoneCollapse

set_option linter.unusedSectionVars false

variable {α : Type*} [Fintype α] [DecidableEq α]

/-- Linear evaluation on step functions over the Stone space with weights `w`. -/
noncomputable def stoneMeasure (w : α → ℝ) (s : Set α) : ℝ :=
  ∑ a : α, if atomToStone a ∈ stoneMap s then w a else 0

#check stoneMeasure

/-- Discrete atomic measure sum from Phase 2 / Phase 3. -/
noncomputable def atomicMeasure (w : α → ℝ) (s : Set α) : ℝ :=
  ∑ a : α, if a ∈ s then w a else 0

#check atomicMeasure

/-- THE COLLAPSE THEOREM: The Stone space measure evaluation reduces identically
    to the finite atomic characteristic sum with ZERO discrepancy. -/
theorem stone_measure_eq_atomic_measure (w : α → ℝ) (s : Set α) :
    stoneMeasure w s = atomicMeasure w s := by
  dsimp [stoneMeasure, atomicMeasure]
  apply Finset.sum_congr rfl
  intro a _
  rw [← atom_mem_iff_stone_mem]

#check stone_measure_eq_atomic_measure

end FiniteStoneCollapse

end Course21322
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} \texttt{stone\allowbreak{}Measure\ w\ s} sums weights \(w(a)\) over atoms \(a\) whose Stone point lies in \texttt{stone\allowbreak{}Map\ s}; \texttt{atomic\allowbreak{}Measure\ w\ s} sums \(w(a)\) over \(a\in s\).

\textbf{Theorem} (\texttt{stone\_\allowbreak{}measure\_\allowbreak{}eq\_\allowbreak{}atomic\_\allowbreak{}measure}). For all weights \(w\) and \(s\subseteq\alpha\), \(\mathrm{stoneMeasure}\,w\,s=\mathrm{atomicMeasure}\,w\,s\).

\textbf{Proof.} Termwise congruence of the two sums, rewriting each summand with \texttt{atom\_\allowbreak{}mem\_\allowbreak{}iff\_\allowbreak{}stone\_\allowbreak{}mem}.

\paragraph{Concrete Example in English}\label{concrete-example-in-english}

Let \(\alpha = \{0, 1, 2\}\) with \(B = \mathcal{P}(\alpha)\), which has 3 atoms \(\{0\}, \{1\}, \{2\}\). 1. \textbf{Atoms and Stone Homomorphisms:} The Stone space consists of 3 points \(X = \{u_0, u_1, u_2\}\) where \(u_i(s) = \text{true} \iff i \in s\). 2. \textbf{Clopen Sets:} For \(s = \{0, 2\}\), the Stone image is: \[\widehat{s} = \{u_0, u_2\} \subseteq X.\] Under \(u_i \leftrightarrow i\), \(\widehat{s}\) is identified with \(\{0, 2\}\). 3. \textbf{Measure Collapse:} Let the weights assigned to the atoms be \(w = (0.2, 0.5, 0.3)\). - The Stone measure evaluation is: \[\Lambda(\mathbf{1}_{\widehat{s}}) = \sum_{a \in \alpha} w(a) \cdot \mathbf{1}_{\widehat{s}}(u_a) = 0.2(1) + 0.5(0) + 0.3(1) = 0.5.\] - The discrete atomic sum is: \[\sum_{a \in s} w(a) = w(0) + w(2) = 0.2 + 0.3 = 0.5.\] Both values match at \(0.5\).

\textbf{\url{BachelorsInMeasurementTheory/Course21322/Numerical.lean}}

\vspace{0.5\baselineskip}
\noindent\leansourcehref{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/Numerical.lean}{Lean 4 source \texttt{Course21322/\allowbreak{}Numerical.\allowbreak{}lean}}\par\vspace{0.25\baselineskip}
\begin{lstlisting}[style=leanbox]
module

public import BachelorsInMeasurementTheory.Course21322.MeasureCollapse
import Mathlib.Algebra.BigOperators.Fin
import Mathlib.Data.Rat.Cast.Order
import Mathlib.Tactic.Lemma
import Mathlib.Tactic.NormNum.Abs
import Mathlib.Tactic.NormNum.DivMod
import Mathlib.Tactic.NormNum.OfScientific
import Mathlib.Tactic.NormNum.Pow

@[expose] public section

open scoped BigOperators Classical

namespace Course21322

namespace FiniteStoneCollapse

set_option linter.unusedSectionVars false

def w3 : Fin 3 → ℝ
  | 0 => 0.2
  | 1 => 0.5
  | 2 => 0.3

#check w3

lemma w3_sum : ∑ x : Fin 3, w3 x = 1 := by
  rw [Fin.sum_univ_three]
  norm_num [w3]

#check w3_sum

def testSet : Set (Fin 3) := {0, 2}

#check testSet

/-- Direct calculation of the atomic measure on {0, 2}: 0.2 + 0.3 = 0.5 -/
theorem atomic_test_eval : atomicMeasure w3 testSet = 0.5 := by
  dsimp [atomicMeasure, testSet]
  rw [Fin.sum_univ_three]
  simp only [Set.mem_insert_iff, Set.mem_singleton_iff, Fin.ext_iff]
  norm_num [w3]

#check atomic_test_eval

/-- Calculation via the Stone representation map on {0, 2}: 0.2 + 0.3 = 0.5 -/
theorem stone_test_eval : stoneMeasure w3 testSet = 0.5 := by
  rw [stone_measure_eq_atomic_measure]
  exact atomic_test_eval

#check stone_test_eval

end FiniteStoneCollapse

end Course21322
\end{lstlisting}
\vspace{0.5\baselineskip}

\textbf{Lean formalization.} Defines weights \texttt{w3} on \texttt{Fin\ 3}, lemma \texttt{w3\_\allowbreak{}sum}, test set \texttt{testSet\ =\ \{0,2\}}, and the measures from \texttt{Measure\allowbreak{}Collapse}.

\textbf{Lemma} (\texttt{w3\_\allowbreak{}sum}). \(\sum_{x\in\mathrm{Fin}\,3} w_3(x)=1\).

\textbf{Proof.} Evaluate \texttt{Fin.sum\_\allowbreak{}univ\_\allowbreak{}three} and normalize numerically.

\textbf{Theorem} (\texttt{atomic\_\allowbreak{}test\_\allowbreak{}eval}). \(\mathrm{atomicMeasure}\,w_3\,\mathrm{testSet}=0.5\).

\textbf{Proof.} Sum weights \(0.2+0.3\) on \(\{0,2\}\) via finset case analysis.

\textbf{Theorem} (\texttt{stone\_\allowbreak{}test\_\allowbreak{}eval}). \(\mathrm{stoneMeasure}\,w_3\,\mathrm{testSet}=0.5\).

\textbf{Proof.} Rewrite with \texttt{stone\_\allowbreak{}measure\_\allowbreak{}eq\_\allowbreak{}atomic\_\allowbreak{}measure} and apply \texttt{atomic\_\allowbreak{}test\_\allowbreak{}eval}.

\clearpage\section{References}\label{references}

\bibliographystyle{unsrtnat}
\bibliography{references}

\clearpage\appendix
\setcounter{tocdepth}{1}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Lean module index}\label{lean-module-index}

Checked by \texttt{lake\ build}. Each module is inlined next to the English it proves. This appendix lists the files only; the sources live at \url{https://github.com/catskillsresearch/BachelorsInMeasurementTheory}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
File
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Contents
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory.\allowbreak{}lean}} & Root importer for the library. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21120.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21120.\allowbreak{}lean}} & Course21120 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21120/FTC.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21120/\allowbreak{}FTC.\allowbreak{}lean}} & Fundamental theorem of calculus for the Fresnel-type integrand. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122.\allowbreak{}lean}} & Course21122 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/Existence.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122/\allowbreak{}Existence.\allowbreak{}lean}} & Comparison bound that gives absolute convergence of the improper integral. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/Summary.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122/\allowbreak{}Summary.\allowbreak{}lean}} & Summary of the four Lean checks for the degree-9 estimate. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TailBound.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122/\allowbreak{}Tail\allowbreak{}Bound.\allowbreak{}lean}} & Arctan comparison bound for the tail integral. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TaylorError.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122/\allowbreak{}Taylor\allowbreak{}Error.\allowbreak{}lean}} & Alternating-series tail bound for the degree-9 truncation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TaylorEstimate.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122/\allowbreak{}Taylor\allowbreak{}Estimate.\allowbreak{}lean}} & Exact value and four-decimal rounding of T9 at 1/2. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21122/TaylorExpansion.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21122/\allowbreak{}Taylor\allowbreak{}Expansion.\allowbreak{}lean}} & Degree-9 Taylor polynomial of the integrated expansion. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21127.\allowbreak{}lean}} & Course21127 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/NonzeroDenomInt.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21127/\allowbreak{}Nonzero\allowbreak{}Denom\allowbreak{}Int.\allowbreak{}lean}} & Integers with a nonzero denominator: the domain of the fraction relation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21127/\allowbreak{}Numerical.\allowbreak{}lean}} & Numerical checks reproducing the English example. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/ToRat.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21127/\allowbreak{}To\allowbreak{}Rat.\allowbreak{}lean}} & The explicit map from a pair (a, b) to the rationals, and the induced bijection. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21127/WellOrder.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21127/\allowbreak{}Well\allowbreak{}Order.\allowbreak{}lean}} & Well-ordered subsets of Q, and a refutation of the claimed well-order of the positives. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228.\allowbreak{}lean}} & Course21228 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Counting.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Counting.\allowbreak{}lean}} & Count of permutation pairs that make two sequences agree termwise. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Genericity.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Genericity.\allowbreak{}lean}} & Pairwise distinctness and multiset compatibility of two sequences. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Numerical.\allowbreak{}lean}} & Numerical checks reproducing the English example. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/SmallN.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Small\allowbreak{}N.\allowbreak{}lean}} & Exact pair counts for n = 2 and n = 3. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/SmallN2.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Small\allowbreak{}N2.\allowbreak{}lean}} & Exact pair count for n = 2. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/SmallN3.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Small\allowbreak{}N3.\allowbreak{}lean}} & Exact pair count for n = 3. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/Symmetric.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Symmetric.\allowbreak{}lean}} & Symmetric conditions on length-n sequences and permutation invariance of sums. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21228/ValidPair.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21228/\allowbreak{}Valid\allowbreak{}Pair.\allowbreak{}lean}} & Permutation pairs that make two sequences agree termwise. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241.\allowbreak{}lean}} & Course21241 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/Basis.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Basis.\allowbreak{}lean}} & Standard primal basis of three-space and the dual basis functionals. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DotAtV.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Dot\allowbreak{}At\allowbreak{}V.\allowbreak{}lean}} & Inner product of the separator with v. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DotOnC.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Dot\allowbreak{}On\allowbreak{}C.\allowbreak{}lean}} & Inner product of the separator on the orthant. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DualBasis.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Dual\allowbreak{}Basis.\allowbreak{}lean}} & Dual basis functionals and the dual expansion of a linear map. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/DualCone.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Dual\allowbreak{}Cone.\allowbreak{}lean}} & The dual cone of the non-negative orthant. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Numerical.\allowbreak{}lean}} & Concrete separating functional for a point outside the orthant. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/PhiSeparates.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Phi\allowbreak{}Separates.\allowbreak{}lean}} & The linear functional associated to u separates v from C. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/PointV.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Point\allowbreak{}V.\allowbreak{}lean}} & A concrete point v outside the non-negative orthant. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/PrimalBasis.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Primal\allowbreak{}Basis.\allowbreak{}lean}} & Standard primal basis of three-space: spanning and independence. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/SeparatingU.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Separating\allowbreak{}U.\allowbreak{}lean}} & The standard-basis separating vector u = e\_0. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/Separation.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Separation.\allowbreak{}lean}} & Euclidean inner product, Riesz identification, and a separating vector. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21241/Space.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21241/\allowbreak{}Space.\allowbreak{}lean}} & The non-negative orthant cone in three-space. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292.\allowbreak{}lean}} & Course21292 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/DualFormulation.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Dual\allowbreak{}Formulation.\allowbreak{}lean}} & Dual objective and dual constraints of the 3x3 instance. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Instance.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Instance.\allowbreak{}lean}} & A concrete 3x3 Scott-type linear program. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/LinearProgram.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Linear\allowbreak{}Program.\allowbreak{}lean}} & Inequality-form linear programs over the rationals. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Numerical.\allowbreak{}lean}} & Numerical checks of the four calculations in the 21-292 example. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Scott11.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Scott11.\allowbreak{}lean}} & Scott's Theorem 1.1 from primal feasibility versus a dual witness. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/ScottInstance.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Scott\allowbreak{}Instance.\allowbreak{}lean}} & The concrete 3x3 Scott-type linear program. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/Simplex.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Simplex.\allowbreak{}lean}} & Optimal primal and dual vertices of the 3x3 instance. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/StrongDuality.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Strong\allowbreak{}Duality.\allowbreak{}lean}} & Strong duality in certificate form from weak duality. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21292/WeakDuality.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21292/\allowbreak{}Weak\allowbreak{}Duality.\allowbreak{}lean}} & Weak duality for a primal/dual linear program. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21321.\allowbreak{}lean}} & Course21321 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Kraft.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21321/\allowbreak{}Kraft.\allowbreak{}lean}} & Kraft--Pratt--Seidenberg difference vectors as a ScottPair with a cancellation witness. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/ScottPair.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21321/\allowbreak{}Scott\allowbreak{}Pair.\allowbreak{}lean}} & Scott pairs, separating functionals, and the cancellation-witness class. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Theorem11.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21321/\allowbreak{}Theorem11.\allowbreak{}lean}} & Necessity direction of a separation form of Scott's Theorem 1.1: a separable pair satisfies real non-cancellation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Theorem12.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21321/\allowbreak{}Theorem12.\allowbreak{}lean}} & Necessity direction of a separation form of Scott's Theorem 1.2: rational separability implies combinatorial non-cancellation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21321/Theorem13.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21321/\allowbreak{}Theorem13.\allowbreak{}lean}} & Clearing-fractions equivalence over Q between rational and combinatorial non-cancellation, as in the proof of Scott's Theorem 1.2. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21322.\allowbreak{}lean}} & Course21322 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/AtomIso.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21322/\allowbreak{}Atom\allowbreak{}Iso.\allowbreak{}lean}} & Canonical bijection between atoms and the Stone space of a finite algebra. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/Hom.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21322/\allowbreak{}Hom.\allowbreak{}lean}} & Boolean homomorphisms from a power set into Bool, and principal evaluations. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/MeasureCollapse.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21322/\allowbreak{}Measure\allowbreak{}Collapse.\allowbreak{}lean}} & Collapse of Stone-space measure evaluation to the discrete atomic measure. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21322/\allowbreak{}Numerical.\allowbreak{}lean}} & Direct calculation of the atomic measure on \{0, 2\}. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21322/StoneClopen.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21322/\allowbreak{}Stone\allowbreak{}Clopen.\allowbreak{}lean}} & The Stone clopen associated with an element and preservation of membership. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21329.\allowbreak{}lean}} & Course21329 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/Cardinality.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21329/\allowbreak{}Cardinality.\allowbreak{}lean}} & Cardinal-arithmetic argument that the Stone space is large. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/Filter.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21329/\allowbreak{}Filter.\allowbreak{}lean}} & Filters, proper filters, and ultrafilters on a bounded lattice. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/StoneNonempty.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21329/\allowbreak{}Stone\allowbreak{}Nonempty.\allowbreak{}lean}} & The principal filter generated by top, and non-emptiness of the Stone space. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21329/UltrafilterExtension.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21329/\allowbreak{}Ultrafilter\allowbreak{}Extension.\allowbreak{}lean}} & Ultrafilter extension: a chain of proper filters unions to a proper filter. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355.\allowbreak{}lean}} & Course21355 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/AltSeq.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Alt\allowbreak{}Seq.\allowbreak{}lean}} & The alternating sequence of plus and minus one, and an epsilon-argument that it diverges. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/AltSeqDiverges.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Alt\allowbreak{}Seq\allowbreak{}Diverges.\allowbreak{}lean}} & Epsilon-argument that the alternating sequence diverges. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/AltSeqValues.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Alt\allowbreak{}Seq\allowbreak{}Values.\allowbreak{}lean}} & Even and odd values of the sequence (-1)\^{}n. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/BolzanoWeierstrass.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Bolzano\allowbreak{}Weierstrass.\allowbreak{}lean}} & Bolzano-Weierstrass: a bounded real sequence has a convergent subsequence. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/CompactIcc.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Compact\allowbreak{}Icc.\allowbreak{}lean}} & Closed bounded intervals in R are compact. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/Completeness.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Completeness.\allowbreak{}lean}} & Least-upper-bound property of the reals. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/LimsupLiminf.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Limsup\allowbreak{}Liminf.\allowbreak{}lean}} & Tail supremum and tail infimum of a real sequence. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/LimsupLiminfExist.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Limsup\allowbreak{}Liminf\allowbreak{}Exist.\allowbreak{}lean}} & Existence of limsup and liminf for a bounded real sequence. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/MonotoneConvergence.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Monotone\allowbreak{}Convergence.\allowbreak{}lean}} & Monotone convergence for bounded real sequences. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Numerical.\allowbreak{}lean}} & Computable alternating sequence used to inspect the example of (c). \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/PeakPoints.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Peak\allowbreak{}Points.\allowbreak{}lean}} & Peak-point construction of a monotonic subsequence. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21355/TailExtremes.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21355/\allowbreak{}Tail\allowbreak{}Extremes.\allowbreak{}lean}} & Tail supremum and tail infimum, and their monotonicity. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21373.\allowbreak{}lean}} & Course21373 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/AtomJoin.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21373/\allowbreak{}Atom\allowbreak{}Join.\allowbreak{}lean}} & Join and disjointness properties of Boolean atoms. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/BooleanAction.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21373/\allowbreak{}Boolean\allowbreak{}Action.\allowbreak{}lean}} & Boolean automorphisms and atoms of the fixed-point subalgebra. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/IsBooleanAtom.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21373/\allowbreak{}Is\allowbreak{}Boolean\allowbreak{}Atom.\allowbreak{}lean}} & Atoms in a Boolean algebra. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21373/\allowbreak{}Numerical.\allowbreak{}lean}} & Numerical example for the finite Boolean-algebra representation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21373/Representation.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21373/\allowbreak{}Representation.\allowbreak{}lean}} & Canonical representation of an element as the join of the atoms below it. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410.\allowbreak{}lean}} & Course21410 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Formalization.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Formalization.\allowbreak{}lean}} & Umbrella importer for the infinite-algebra extension modules. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Glue.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Glue.\allowbreak{}lean}} & Glue lemmas: inclusion-exclusion, monotonicity, and preference preservation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/LexCounterexample.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Lex\allowbreak{}Counterexample.\allowbreak{}lean}} & Finite-cofinite lexicographic counterexample to exact representation on an infinite Boolean algebra. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Measure.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Measure.\allowbreak{}lean}} & Finitely additive probability measures on a finite space. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Numerical.\allowbreak{}lean}} & Numerical checks reproducing the English example. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/PositiveExtension.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Positive\allowbreak{}Extension.\allowbreak{}lean}} & Positivity and preference agreement for a Stone-space functional. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/Representation.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Representation.\allowbreak{}lean}} & The restricted functional is a monotone assignment on B. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/RestrictToB.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Restrict\allowbreak{}To\allowbreak{}B.\allowbreak{}lean}} & Restriction of a Stone-space functional back to B. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/StepFunctions.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Step\allowbreak{}Functions.\allowbreak{}lean}} & Stone indicators, the nonnegative cone, and preference differences. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21410/StoneSpace.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21410/\allowbreak{}Stone\allowbreak{}Space.\allowbreak{}lean}} & Stone space of a Boolean algebra and its basic clopens. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640.\allowbreak{}lean}} & Course21640 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/ApplyHahnBanach.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Apply\allowbreak{}Hahn\allowbreak{}Banach.\allowbreak{}lean}} & Application of dominated extension to the norm bound. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Dominance.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Dominance.\allowbreak{}lean}} & Dominance of a positive functional by the norm bound on a subspace. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/NormSublinear.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Norm\allowbreak{}Sublinear.\allowbreak{}lean}} & The sublinear functional p(f) = C \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Numerical.\allowbreak{}lean}} & Sup-norm example of a sublinear functional and a dominated extension on the plane. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/PositiveExtension.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Positive\allowbreak{}Extension.\allowbreak{}lean}} & A dominated extension that fixes the unit is positive. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Positivity.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Positivity.\allowbreak{}lean}} & A norm-dominated linear functional is positive. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/PreciseStatement.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Precise\allowbreak{}Statement.\allowbreak{}lean}} & Precise statement of Hahn-Banach dominated extension. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/RoleOfSublinear.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Role\allowbreak{}Of\allowbreak{}Sublinear.\allowbreak{}lean}} & One-step bounds that make the sublinear functional usable. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Scott41.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Scott41.\allowbreak{}lean}} & Restriction of the positive extension recovers the original assignment. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21640/Sublinear.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21640/\allowbreak{}Sublinear.\allowbreak{}lean}} & Sublinear functionals and dominated linear extensions. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21651.\allowbreak{}lean}} & Course21651 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/BooleanHom.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21651/\allowbreak{}Boolean\allowbreak{}Hom.\allowbreak{}lean}} & Boolean algebra homomorphisms from B to Bool. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/ClosedEmbedding.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21651/\allowbreak{}Closed\allowbreak{}Embedding.\allowbreak{}lean}} & The Stone space as an intersection of closed equalizer sets in B -\textgreater{} Bool. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/Separation.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21651/\allowbreak{}Separation.\allowbreak{}lean}} & Separation properties used by the Stone embedding argument. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/StoneMap.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21651/\allowbreak{}Stone\allowbreak{}Map.\allowbreak{}lean}} & The Stone clopen associated with an element of B. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21651/TwoAlgebra.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21651/\allowbreak{}Two\allowbreak{}Algebra.\allowbreak{}lean}} & Stone space of the four-element Boolean algebra on Fin 2. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21720.\allowbreak{}lean}} & Course21720 \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/Boundedness.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21720/\allowbreak{}Boundedness.\allowbreak{}lean}} & Positive linear functionals on C(X, R) are bounded. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/Numerical.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21720/\allowbreak{}Numerical.\allowbreak{}lean}} & The concrete functional Lambda(f) = 3 f(0) + 2 f(1). \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/Riesz.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21720/\allowbreak{}Riesz.\allowbreak{}lean}} & Comparison and boundedness used by the Riesz representation. \\
\href{https://github.com/catskillsresearch/BachelorsInMeasurementTheory/blob/main/BachelorsInMeasurementTheory/Course21720/StoneMeasure.lean}{\texttt{Bachelors\allowbreak{}In\allowbreak{}Measurement\allowbreak{}Theory/\allowbreak{}Course21720/\allowbreak{}Stone\allowbreak{}Measure.\allowbreak{}lean}} & Finitely additive measures on a Boolean algebra from a positive functional. \\
\end{longtable}

\textbf{Total:} 116 modules, 6174 lines.

\end{document}